\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{65a5065b250dfba2b7b557dca558d650e29057a8008f468fa0cbeba23579b903}

\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\nset}[1]{[#1]}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\newcommand{\inner}[2]{\langle #1,#2\rangle}
\newcommand{\pos}[1]{(#1)_+}
\newcommand{\ind}[1]{\mathbf 1_{#1}}
\newcommand{\dd}{\mathrm d}
\newcommand{\Eu}[1]{E_{#1}}
\newcommand{\gam}[1]{\gamma_{#1}}
\newcommand{\sgl}{e_0}
\newcommand{\gaussR}[2]{\mathcal N(#1,#2)}
\newcommand{\push}[2]{#1_{#2}}
\newcommand{\cond}[2]{#1(\,\cdot\mid #2)}
\newcommand{\cE}[2]{\E[#1\mid #2]}
\newcommand{\cEs}[3]{#1[#2\mid #3]}
\newcommand{\sig}[1]{\sigma(#1)}
\DeclareMathOperator{\tvd}{tvDist}
\newcommand{\TV}{T}
\newcommand{\KL}[2]{D(#1\,\Vert\,#2)}
\newcommand{\MI}[2]{I(#1;#2)}
\newcommand{\ofr}[1]{\operatorname{ofReal}(#1)}
\newcommand{\toR}[1]{\operatorname{toReal}(#1)}
\newcommand{\Jm}{J_-}
\newcommand{\Jp}{J_+}
\newcommand{\Rec}[2]{R(#1;#2)}
\newcommand{\HS}[1]{C(#1)}
\newcommand{\Npdf}{\varphi}
\newcommand{\Ncdf}{\Phi}
\newcommand{\Nq}{\Phi^{-1}}
\newcommand{\Fm}{F}
\newcommand{\Dmin}{D_*}
\newcommand{\ret}{\rho}
\newcommand{\lr}[1]{r_{#1}}
\newcommand{\lik}[1]{M_{#1}}
\newcommand{\marg}{S}
\newcommand{\quant}[2]{\operatorname{quant}_{#1}(#2)}
\newcommand{\Qnt}[1]{Q_{#1}}
\newcommand{\psim}{\psi_-}
\newcommand{\psip}{\psi_+}
\newcommand{\astar}{a_*}

\newcommand{\cdfd}[2]{H_{#1,#2}}
\newcommand{\mixd}[2]{B_{#1,#2}}
\newcommand{\Aff}{\Pi}
\newcommand{\clip}[1]{\operatorname{clip}_{#1}}
\DeclareMathOperator{\tr}{tr}

\title{Weak recovery and weak detection in Gaussian channels with sharp relative-entropy and
binary classification bounds}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Weak recovery and weak detection in Gaussian channels}

\hypersetup{
  pdftitle={Weak recovery and weak detection in Gaussian channels with sharp relative-entropy and binary classification bounds},
  pdfauthor={Yifeng Li},
  pdfsubject={Let Y = X + G, where G is standard Gaussian in R\textasciicircum d and independent of (X, V), and V is a strongly measurable target in a real Hilbert space with |V| <= 1. Write R = E|E[V | Y] - EV|\textasciicircum 2. Uniformly over dimensions and joint laws, as either relative entropy J between the observation and noise laws tends to zero, R <= 2 C(V) sqrt(J) + o(sqrt(J)), where C(V) is the Hilbert-Schmidt norm of the covariance of V. The leading coefficient is attained asymptotically by small centred shifts of every fixed Euclidean target with C(V) > 0. We also obtain a dimension-free linear bound in total variation and an O(J) mean-square approximation of the posterior mean by a radially clipped affine map. For a fixed positive distribution on n >= 2 labels, the largest mutual information under divergence budget epsilon is asymptotic to sqrt((n - 1) epsilon). Finally, for two equiprobable classes with optimal classification accuracy Phi(a), we determine the least possible total variation from pure noise. A pair of one-dimensional shifts attains the minimum. The optimal configuration ceases to be centred above a*, where 1.27177370 < a* < 1.27177371. The results are formalised in Lean 4.},
  pdfkeywords={Gaussian channel, weak recovery, weak detection, relative entropy, total variation distance, mutual information, posterior mean, Ehrhard inequality, Gaussian correlation inequality, formal verification}
}

\AtEveryBibitem{\iffieldundef{eprint}{}{\clearfield{url}\clearfield{doi}}}
\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
Let $Y=X+G$, where $G$ is standard Gaussian in $\R^d$ and independent of $(X,V)$, and $V$ is a
strongly measurable target in a real Hilbert space with $\nrm V\le1$. Write
$R=\E\nrm{\E[V\mid Y]-\E V}^2$. Uniformly over dimensions and joint laws, as either relative
entropy $J$ between the observation and noise laws tends to zero,
\[
R\le2C(V)\sqrt J+o(\sqrt J),
\]
where $C(V)$ is the Hilbert--Schmidt norm of the covariance of $V$. The leading coefficient is
attained asymptotically by small centred shifts of every fixed Euclidean target with $C(V)>0$. We
also obtain a dimension-free linear bound in total variation and an $O(J)$ mean-square
approximation of the posterior mean by a radially clipped affine map. For a fixed positive
distribution on $n\ge2$ labels, the largest mutual information under divergence budget $\varepsilon$
is asymptotic to $\sqrt{(n-1)\varepsilon}$. Finally, for two equiprobable classes with optimal
classification accuracy $\Phi(a)$, we determine the least possible total variation from pure
noise. A pair of one-dimensional shifts attains the minimum. The optimal configuration ceases to
be centred above $a_*$, where $1.27177370<a_*<1.27177371$. The results are formalised in Lean~4.
\end{abstract}

\keywords{Gaussian channel, weak recovery, weak detection, relative entropy, total variation distance,
mutual information, posterior mean, Ehrhard inequality, Gaussian correlation inequality, formal
verification}

\section{Introduction}\label{sec:intro}

Let $Y=X+G$ be the observation of an input $X$ in $\R^d$ through additive standard Gaussian noise
$G$, and let $V$ be a quantity with values in a real Hilbert space and norm at most $1$ that is
jointly distributed with $X$ in an arbitrary way, the pair $(X,V)$ being independent of $G$. This
paper compares how much of $V$ can be recovered from $Y$, measured by the \emph{recovery}
$\Rec VY=\E\nrm{\cE VY-\E V}^2$, with how far the law $\push PY$ of the observation is from the law
$\gam d$ of pure noise, measured by the total variation distance $\TV(\push PY,\gam d)$ or by one of
the relative entropies $\Jm=\KL{\gam d}{\push PY}$ and $\Jp=\KL{\push PY}{\gam d}$. All five main
theorems concern the observation law against pure noise: they bound the recoverability of bounded
targets and the information conveyed about fixed finite labels when $\push PY$ is close to $\gam d$,
and the binary theorem determines how close $\push PY$ can be to $\gam d$ when two classes are
separated by a given amount.

The main results are the following. \Cref{thm:sharp} bounds the recovery by
$(2\HS V+\eta)\sqrt J$ when either relative entropy $J$ is small, where $\HS V$ is the
Hilbert--Schmidt norm of the covariance of $V$, with a threshold that depends only on $\eta$, and
shows that the coefficient $2$ is asymptotically sharp in both directions of relative entropy for
every fixed bounded Euclidean target with $\HS V>0$. Part (a) is a bound uniform over all
dimensions, Hilbert spaces and joint laws of $(X,V)$, whereas part (b) is an asymptotic statement
for one fixed input scaled to zero.
\Cref{thm:classification} determines, for two equiprobable classes whose conditional laws of $Y$
are at total variation distance $2\Phi(a)-1$, a lower bound in every dimension for the distance of
$\push PY$ from $\gam d$: the least distance $\Dmin(a)$ from $\gaussR01$ of the equal mixtures of
$\gaussR{h+a}1$ and $\gaussR{h-a}1$ with $0\le h\le a$. Two-point inputs in dimension one realise
each of these distances, and the minimising shift is zero through $a=\astar$ and lies in $(0,a)$
for $a>\astar$, where $1.27177370<\astar<1.27177371$ (\cref{lem:numerics}). In terms of classification accuracy,
\cref{cor:bayes} shows that $\Dmin(a)$ is the least distance of $\push PY$ from $\gam d$ over all
dimensions and all equiprobable binary label data admitting a classifier with success probability
at least $\Ncdf(a)$.
\Cref{thm:label} shows that a label with fixed positive masses on $n$ values has mutual information
with $Y$ at most $(1+\eta)\sqrt{(n-1)\varepsilon}$ when either relative entropy is at most
$\varepsilon$ and $\varepsilon$ is below a threshold depending on $n$, the masses and $\eta$, and that
suitable inputs with both relative entropies at most $\varepsilon$ reach
$(1-\eta)\sqrt{(n-1)\varepsilon}$. \Cref{thm:total-variation} bounds the recovery
linearly by the total variation distance, $\Rec VY\le2^{42}\pi\,\TV(\push PY,\gam d)$, in every
dimension. \Cref{thm:affine} shows that one
affine map, followed by the radial retraction onto the unit ball, approximates the posterior mean
$\cE VY$ in mean square within $11292J$ for either relative entropy $J$.

Three features of the statements are noted here. First, the target $V$ is an arbitrary bounded
strongly measurable map into a real Hilbert space, jointly distributed with $X$ in an arbitrary way,
and no moment condition is imposed on $X$. Second, the error term of \cref{thm:sharp}(a) is
$\eta\sqrt J$ and is not multiplied by $\HS V$; \cref{cor:rare} concerns this form.

Third, closeness to pure noise is a statement about testing. For probability measures $\mu,\nu$ on
a measurable space $E$, the numbers $\mu(A)-\nu(A)$, $A\subseteq E$ measurable, have the greatest
element $\TV(\mu,\nu)$, and
hence the numbers $\nu(A)+\mu(E\setminus A)$ have the least element $1-\TV(\mu,\nu)$: the latter is
the least sum of the two error probabilities of a test between $\mu$ and $\nu$.
Accordingly, a sequence of observations is called \emph{weakly detectable} if
$\TV(\push PY,\gam d)$ stays bounded away from $0$ along it, equivalently if there are tests of
$\push PY$ against $\gam d$, one for each term, whose advantages, one minus the sum of the two error
probabilities, stay bounded away from $0$. In the same way, if $P$ is a probability measure on $\Omega$,
$B\colon\Omega\to\nset2$ is measurable with $P(B^{-1}\{0\})=1/2$, $Y$ is a measurable map from
$\Omega$ to a measurable space $E$ and $P_i$ is the law of $Y$ under $\cond P{B^{-1}\{i\}}$, then
the numbers $P(\{\omega:Y(\omega)\in A\Leftrightarrow B(\omega)=0\})$, for measurable $A\subseteq E$,
the \emph{successes} of the classifiers $A$, have the greatest element $(1+\TV(P_0,P_1))/2$, because
this probability equals $\frac12+\frac12\bigl(P_0(A)-P_1(A)\bigr)$.
By \cref{thm:total-variation}, a recovery bounded away from zero forces weak detection.
A recovery
close to its largest value does not force a total variation close to its largest value: in the
following example $V$ is a real target, and for a binary independent pair $(P,B,G)$ in dimension
$1$ (\cref{def:data}) and $a\in\R$ we put $Y_a(\omega)=\sgl(a)+G(\omega)$ if $B(\omega)=0$ and
$Y_a(\omega)=\sgl(0)+G(\omega)$ otherwise, and $V(\omega)=1$ if $B(\omega)=0$ and $V(\omega)=-1$
otherwise.

\begin{corollary}\label{cor:large-shift}
There is a binary independent pair in dimension $1$. For every binary independent pair $(P,B,G)$
in dimension $1$:
\begin{enumerate}[label=(\alph*)]
\item $\TV(\push P{Y_a},\gam1)<1/2$ for every $a>0$;
\item $\Rec V{Y_a}\to1$ as $a\to\infty$;
\item $\TV(\push P{Y_a},\gam1)\to1/2$ as $a\to\infty$.
\end{enumerate}
\end{corollary}

\begin{proof}
The existence is \cref{thm:classification}(b). Let $a>0$. \Cref{thm:classification}(c) with $a/2$
in place of $a$ and $h=a/2$ gives $\TV(P_0,P_1)=2\Ncdf(a/2)-1$ for the conditional laws of $Y_a$ and
$\TV(\push P{Y_a},\gam1)=\Fm(a/2,a/2)=\Ncdf(a/2)-1/2$ (\cref{lem:mixture}(h)); as $\Ncdf<1$ and
$\Ncdf(a/2)\to1$, this gives (a) and (c). For (b), take a measurable $A$ of greatest success
$\Ncdf(a/2)$ and put $W=1$ on $\{Y_a\in A\}$ and $W=-1$ elsewhere, so that $\int WV\,\dd P=
2\Ncdf(a/2)-1$. Since $\int V\,\dd P=0$, $f=\cE V{Y_a}$ satisfies $\abs f\le1$ almost everywhere and
$\Rec V{Y_a}=\int f^2\,\dd P\le1$, and since $W$ is $\sig{Y_a}$-measurable with $\abs W\le1$, the
Cauchy--Schwarz inequality gives $(\int WV\,\dd P)^2=(\int Wf\,\dd P)^2\le\int f^2\,\dd P$. Hence
$(2\Ncdf(a/2)-1)^2\le\Rec V{Y_a}\le1$, and the left side tends to $1$.
\end{proof}

\subsection{Main results}\label{sec:intro-main}

The objects in the statements are defined in \cref{sec:defs}: target data, label data and
independent pairs in \cref{def:data}, the total variation distance $\TV$ in \cref{def:tv}, the embedding
$\ofr r$ of a real number $r$ into $[0,\infty]$ in \cref{sec:defs-conventions}, relative entropy, mutual
information and the phrase ``represents a divergence'' in \cref{def:kl}, the recovery $\Rec VY$ and the covariance norm
$\HS V$ in \cref{def:recovery}, the normal distribution function $\Ncdf$ in \cref{def:normal}, the
functions $\Fm$ and $\Dmin$ in \cref{def:mixture} and the radial retraction $\ret$ in
\cref{def:retraction}. For target or label data, $Y=X+G$ is the observation and $\Jm$, $\Jp$ are as
in \cref{def:kl}(c); for $t\in\R$, $\sgl(t)\in\Eu d$ is as in \cref{def:euclidean}(a).

\begin{theorem}\label{thm:sharp}
\begin{enumerate}[label=(\alph*)]
\item For every real $\eta>0$ there is a real $\delta>0$ with the following property. For every
$d\in\N$, all target data in dimension $d$ and every real $J$ with $0\le J\le\delta$ that represents
a divergence of these data,
\[
\Rec VY\le2\sqrt J\,\HS V+\eta\sqrt J .
\]
\item Let $d\in\N$, let $P$ be a probability measure on $\Omega$ and let $V,G\colon\Omega\to\Eu d$
be measurable with $\nrm{V(\omega)}\le1$ for every $\omega$, $\push PG=\gam d$, $G$ independent of
$V$ and $\HS V>0$. Put $\bar V=\int V\,\dd P$ and $Y_t=t(V-\bar V)+G$ for $t\in\R$. Then, as $t\to0$
with $t>0$,
\[
\frac{\Rec V{Y_t}}{2\HS V\sqrt{\toR{\KL{\gam d}{\push P{Y_t}}}}}\to1
\qquad\text{and}\qquad
\frac{\Rec V{Y_t}}{2\HS V\sqrt{\toR{\KL{\push P{Y_t}}{\gam d}}}}\to1 .
\]
\end{enumerate}
\end{theorem}

\begin{theorem}\label{thm:classification}
\begin{enumerate}[label=(\alph*)]
\item Let $d\in\N$, let $(P,B,X,G)$ be binary label data in dimension $d$ and let $a$ be a real
number with $a>0$ and $\TV(P_0,P_1)=2\Ncdf(a)-1$. Then $\Dmin(a)\le\TV(\push PY,\gam d)$.
\item There is a binary independent pair in dimension $1$.
\item Let $a,h\in\R$ with $a>0$ and let $(P,B,G)$ be a binary independent pair in dimension $1$. Let
$Y(\omega)=\sgl(h+a)+G(\omega)$ if $B(\omega)=0$ and $Y(\omega)=\sgl(h-a)+G(\omega)$ otherwise, and
let $P_i$ be the law of $Y$ under $\cond P{B^{-1}\{i\}}$ for $i\in\nset2$. Then
$\TV(P_0,P_1)=2\Ncdf(a)-1$ and $\TV(\push PY,\gam1)=\Fm(a,h)$.
\item There is exactly one real number $z$ with $z>0$ and $2\log\cosh z=z/\tanh z$.
\item Let $z>0$ satisfy $2\log\cosh z=z/\tanh z$ and put $\astar=\sqrt{2\log\cosh z}$. Then
$1.271773<\astar<1.271774$ and $0.898273<\Ncdf(\astar)<0.898274$. For every $a$ with
$0<a\le\astar$ and every $h\in[0,a]$, $\Fm(a,h)=\Dmin(a)$ holds if and only if $h=0$. For every
$a>\astar$ there is $h\in(0,a)$ with $\Fm(a,h)=\Dmin(a)$ such that every $h'\in[0,a]$ with
$\Fm(a,h')=\Dmin(a)$ equals $h$.
\end{enumerate}
\end{theorem}

The uniqueness in \cref{thm:classification}(e) refers to shifts $h\in[0,a]$. Over signed shifts,
since $\Fm(a,-h)=\Fm(a,h)$ (\cref{lem:mixture}(f)), part (e) applied to $\abs h$ gives a real $s$
with $1.271773<s<1.271774$ and $0.898273<\Ncdf(s)<0.898274$ such that $\Dmin(a)\le\Fm(a,h)$ for
every $a>0$ and every $h\in[-a,a]$, such that on $[-a,a]$ the unique minimiser of $\Fm(a,\cdot)$ is
$h=0$ for $0<a\le s$, and such that for every $a>s$ there is $h\in(0,a)$ for which the minimisers of
$\Fm(a,\cdot)$ on $[-a,a]$ are exactly $h$ and $-h$.

\begin{theorem}\label{thm:label}
Let $n\ge2$ be a natural number, let $m\colon\nset n\to\R$ satisfy $m_i>0$ for every $i$ and
$\sum_{i<n}m_i=1$, and let $\eta>0$ be real. There is a real $\delta>0$ such that for every real
$\varepsilon$ with $0<\varepsilon\le\delta$ the following hold.
\begin{enumerate}[label=(\alph*)]
\item For every $d\in\N$ and all label data with $n$ labels and masses $m$ in dimension $d$ such
that $\Jm\le\ofr\varepsilon$ or $\Jp\le\ofr\varepsilon$,
\[
\MI BY\le\ofr{(1+\eta)\sqrt{(n-1)\varepsilon}} .
\]
\item There is $x\colon\nset n\to\Eu{n-1}$ such that an independent pair with $n$ labels and masses
$m$ in dimension $n-1$ exists and, for every such pair $(P,B,G)$, the observation
$Y(\omega)=x_{B(\omega)}+G(\omega)$ satisfies $\KL{\gam{n-1}}{\push PY}\le\ofr\varepsilon$,
$\KL{\push PY}{\gam{n-1}}\le\ofr\varepsilon$ and
\[
\ofr{(1-\eta)\sqrt{(n-1)\varepsilon}}\le\MI BY .
\]
\end{enumerate}
\end{theorem}

The upper bound (a) holds for every conditional law of $X$ given $B$, since label data allow any
input jointly distributed with the label, and the lower bound (b) uses inputs $X=x_B$ with
$x_i\in\Eu{n-1}$.

\begin{theorem}\label{thm:total-variation}
For every $d\in\N$ and all target data in dimension $d$,
\[
\Rec VY\le2^{42}\pi\,\TV(\push PY,\gam d) .
\]
\end{theorem}

For target data put $J_{\min}=\min(\Jm,\Jp)\in[0,\infty]$.

\begin{theorem}\label{thm:affine}
Let $d\in\N$ and let target data in dimension $d$ be given, with Hilbert space $H$.
\begin{enumerate}[label=(\alph*)]
\item There is an affine map $L\colon\Eu d\to H$ such that for every real $J\ge0$ that represents a
divergence of these data
\[
\int\nrm{\ret\bigl(L(Y(\omega))\bigr)-\cE VY(\omega)}^2\,\dd P(\omega)\le11292\,J .
\]
\item There is an affine map $L\colon\Eu d\to H$ such that, if $J_{\min}<\infty$,
\[
\int\nrm{\ret\bigl(L(Y(\omega))\bigr)-\cE VY(\omega)}^2\,\dd P(\omega)\le11292\,\toR{J_{\min}} .
\]
\end{enumerate}
\end{theorem}

Part (b) follows from (a) with the same map: if $J_{\min}<\infty$, then $J_{\min}$ is one of
$\Jm,\Jp$ and equals $\ofr J$ for $J=\toR{J_{\min}}\ge0$, which therefore represents a divergence.
The proof of (a) in \cref{sec:posterior-hilbert} gives (a) with the constant $3584\pi+32$ in place
of $11292$, and $3584\pi+32<11292$.

In \cref{thm:sharp}(a) the threshold $\delta$ is chosen before the dimension, the Hilbert space,
the probability space and the law of $(X,V)$; in \cref{thm:label} it is chosen after $n$, $m$ and
$\eta$, and the points $x$ of (b) after $\varepsilon$; in \cref{thm:affine}(a) the map $L$ is
chosen before $J$, so that one map serves both relative entropies.

Three ranges of the parameters are degenerate. For $\eta\ge1$, $\ofr{(1-\eta)\sqrt{(n-1)\varepsilon}}
\le\MI BY$ for all maps $B$ and $Y$, so the last inequality of \cref{thm:label}(b) holds trivially.
If $\Jm=\Jp=\infty$, no real $J\ge0$ represents a divergence, and the inequality of
\cref{thm:affine}(a) holds for every affine map $L$ and every such $J$.
The space $\Eu0$ has a single point, so in dimension $0$ every observation is constant: binary label
data have $\TV(P_0,P_1)=0\ne2\Ncdf(a)-1$ for every $a>0$, so the hypothesis of
\cref{thm:classification}(a) never holds; every $V\colon\Omega\to\Eu0$ has $\HS V=0$, so the
hypothesis $\HS V>0$ of \cref{thm:sharp}(b) fails; and for every probability measure $P$, every map
$V$ into a real Hilbert space, every measurable $B$ and every $Y\colon\Omega\to\Eu0$, $\Rec VY=0$ and
$\MI BY=0$, and if $\nrm V\le1$, some affine map $L$ makes the left-hand side of \cref{thm:affine}(a) zero.

\subsection{Consequences}\label{sec:intro-consequences}

The following statements are derived from the main theorems. For a set $A\subseteq\R$ we write
$\sup A$ for its least upper bound if $A$ is nonempty and bounded above, and $\sup A=0$ otherwise.
A \emph{budget convention} is a relation $b(u,v,\varepsilon)$ between $u,v\in[0,\infty]$ and
$\varepsilon\in\R$ such that, for all $u,v,\varepsilon$, $b(u,v,\varepsilon)$ implies
$u\le\ofr\varepsilon$ or $v\le\ofr\varepsilon$, and $u\le\ofr\varepsilon$ together with
$v\le\ofr\varepsilon$ implies $b(u,v,\varepsilon)$. The four relations $u\le\ofr\varepsilon$;
$v\le\ofr\varepsilon$; $u\le\ofr\varepsilon$ or $v\le\ofr\varepsilon$; $u\le\ofr\varepsilon$ and
$v\le\ofr\varepsilon$ are budget conventions. For a budget convention $b$ and $\varepsilon\in\R$ let
$S_b(\varepsilon)$ be the supremum of the set of the numbers $\Rec VY$ over all $d\in\N$ and all
target data in dimension $d$ with $b(\Jm,\Jp,\varepsilon)$, and, for $n$, $m$ as in
\cref{thm:label}, let $I_b(\varepsilon)$ be the supremum of the set of the numbers $\toR{\MI BY}$
over all $d\in\N$ and all label data with $n$ labels and masses $m$ in dimension $d$ with
$b(\Jm,\Jp,\varepsilon)$.

\begin{corollary}\label{cor:envelope}
Let $b$ be a budget convention.
\begin{enumerate}[label=(\alph*)]
\item $S_b(\varepsilon)/\sqrt\varepsilon\to2$ as $\varepsilon\to0$ with $\varepsilon>0$.
\item Let $n\ge2$ and let $m\colon\nset n\to\R$ satisfy $m_i>0$ for every $i$ and
$\sum_{i<n}m_i=1$. Then $I_b(\varepsilon)/\sqrt{(n-1)\varepsilon}\to1$ as $\varepsilon\to0$ with
$\varepsilon>0$.
\end{enumerate}
In particular (a) and (b) hold for each of the four budget conventions listed above.
\end{corollary}

\begin{proof}
A real function $f$ such that, for every $\eta\in(0,1)$, $1-\eta\le f(\varepsilon)\le1+\eta$ for
all sufficiently small $\varepsilon>0$ tends to $1$ as $\varepsilon\to0$ with $\varepsilon>0$. So it
suffices to show, for every $\eta\in(0,1)$ and all sufficiently small $\varepsilon>0$, that
$(2-\eta)\sqrt\varepsilon\le S_b(\varepsilon)\le(2+\eta)\sqrt\varepsilon$ and
$(1-\eta)\sqrt{(n-1)\varepsilon}\le I_b(\varepsilon)\le(1+\eta)\sqrt{(n-1)\varepsilon}$. In both
cases the upper bound comes from the first part of the corresponding theorem, since
$b(\Jm,\Jp,\varepsilon)$ puts one of $\Jm,\Jp$ below $\ofr\varepsilon$, and the lower bound from a
model with both divergences at most $\ofr\varepsilon$, which satisfies $b(\Jm,\Jp,\varepsilon)$ and
shows that the set in question is nonempty; it is bounded above by the upper bound.

(a) For target data, $\HS V\le\int\nrm{V-\bar V}^2\,\dd P\le\int\nrm V^2\,\dd P\le1$, by the
Cauchy--Schwarz inequality in the double integral of \cref{def:recovery}. Let $\delta$ be given by
\cref{thm:sharp}(a) for $\eta$ and let $0<\varepsilon\le\delta$. If $b(\Jm,\Jp,\varepsilon)$, the
real value $J$ of a divergence at most $\ofr\varepsilon$ satisfies $0\le J\le\varepsilon$ and
represents a divergence, so $\Rec VY\le(2+\eta)\sqrt\varepsilon$. For the lower bound take a binary
independent pair $(P,B,G)$ in dimension $1$ (\cref{thm:classification}(b)) and $V=\sgl(1)$ on
$B^{-1}\{0\}$, $V=\sgl(-1)$ elsewhere, so that $\bar V=0$ and $\HS V=1$. For $Y_t=tV+G$,
the proof of \cref{lem:sharp-expansion}(e) gives, as $t\to0$ with $t>0$, $\Rec V{Y_t}/t^2\to1$ and
$\toR{\KL{\push P{Y_t}}{\gam1}}/t^4\to1/4$, $\toR{\KL{\gam1}{\push P{Y_t}}}/t^4\to1/4$. With
$s=2-\eta/2$ and $t^2=s\sqrt\varepsilon$, so that $2-\eta<s$, $s^2<4$ and $t^4=s^2\varepsilon$, for
all small $\varepsilon>0$ both divergences are finite and at most $\ofr\varepsilon$ and
$\Rec V{Y_t}>(2-\eta)t^2/s=(2-\eta)\sqrt\varepsilon$.

(b) Let $\delta$ be given by \cref{thm:label} for $n$, $m$, $\eta$ and let
$0<\varepsilon\le\delta$. If $b(\Jm,\Jp,\varepsilon)$, \cref{thm:label}(a) gives
$\MI BY\le\ofr{(1+\eta)\sqrt{(n-1)\varepsilon}}$, so $\MI BY$ is finite and
$\toR{\MI BY}\le(1+\eta)\sqrt{(n-1)\varepsilon}$. For the points $x$ and an independent pair of
\cref{thm:label}(b), the maps $B$, $X=x_B$, $G$ are label data with $n$ labels and masses $m$ in
dimension $n-1$ with both divergences at most $\ofr\varepsilon$, and
$\ofr{(1-\eta)\sqrt{(n-1)\varepsilon}}\le\MI BY<\infty$ gives
$\toR{\MI BY}\ge(1-\eta)\sqrt{(n-1)\varepsilon}$.
\end{proof}

\begin{corollary}\label{cor:rare}
For every real $K$ and every real $\delta>0$ there are target data in dimension $1$ with $H=\R$
such that $\Jm\le\ofr\delta$, $\Jp\le\ofr\delta$,
\[
K\,\HS V\sqrt{\toR\Jm}<\Rec VY\qquad\text{and}\qquad K\,\HS V\sqrt{\toR\Jp}<\Rec VY .
\]
\end{corollary}

\begin{proof}
For $0<p<1$ and $b\in\R$ let $(P,B,G)$ be an independent pair with $2$ labels in dimension $1$ and
masses $(1-p,p)$ (\cref{lem:information-atomic}(e)), and put $X=b\,\ind{B^{-1}\{1\}}\sgl(1)$ and
$V=\ind{B^{-1}\{1\}}$. Then $\bar V=p$ and, as in the proof of \cref{cor:envelope},
$\HS V\le\int\abs{V-p}^2\,\dd P=p(1-p)\le p$.

For the divergences put $x=b\sgl(1)$. The density of $\push PY$ with respect to $\gam1$ is
$\marg=1-p+p\,\lr x$ (\cref{lem:information-atomic}), and \cref{lem:divergence}(a) expresses
$\Jp$ and $\Jm$ as the integrals of the $[0,\infty]$-valued functions $\ofr{\psip(\marg)}$ and
$\ofr{\psim(\marg)}$. Convexity of $\psip$ with $\psip(1)=0$ gives $\psip(\marg)\le p\,\psip(\lr x)$,
and the change of measure of \cref{lem:density}(a) gives $\int\psip(\lr x)\,\dd\gam1=b^2/2<\infty$:
it turns $\int\psip(\lr x)\,\dd\gam1=\int\lr x\cdot\psip(\lr x)/\lr x\,\dd\gam1$ into the integral of
$u+e^{-u}-1$ over $z$, where $u=\nrm x^2/2+\inner xz$, and this integral is $\nrm x^2/2=b^2/2$.
Hence $\Jp\le\ofr{p\,b^2/2}$. For the reverse divergence, $\log\marg\ge\log(1-p)$ and
$\pos{\log\marg}\le\marg$, so $\log\marg$ is integrable, and as $\int\marg\,\dd\gam1=1$,
$\Jm=\ofr{-\int\log\marg\,\dd\gam1}\le\ofr{-\log(1-p)}$.

For the recovery, if $W$ is $\sig Y$-measurable with $\abs W\le1$ and $\int W^2\,\dd P>0$, then
$\int W(V-p)\,\dd P=\int W(\cE VY-p)\,\dd P$ and the Cauchy--Schwarz inequality give
$\bigl(\int W(V-p)\,\dd P\bigr)^2\le\int W^2\,\dd P\cdot\Rec VY$. Let $p\le1/4$ and
$e^{-b^2/8}\le p$, let $t=(b/2)\sgl(1)$ and $W=\ind{\{Y\in A\}}$ with $A=\{y:\inner ty\ge b^2/4\}$.
Markov's inequality for $e^{\inner tz}$ gives $\gam1(\{z:\inner tz\ge r\})\le e^{\nrm t^2/2-r}$,
hence $q_0=\gam1(A)\le e^{-b^2/8}\le p$ and, applied to $-t$, $q_1=\gam1(A-b\sgl(1))\ge1-p$. Then
$\int W(V-p)\,\dd P=p(1-p)(q_1-q_0)\ge3p/8$ and $\int W^2\,\dd P=(1-p)q_0+p\,q_1\le2p$, so
$\Rec VY\ge(3p/8)^2/(2p)\ge p/16$.

Finally let $b=\sqrt{8\log(1/p)}$, so that $e^{-b^2/8}=p$ and $p\,b^2/2=-4p\log p$. Both
$-\log(1-p)$ and $-4p\log p$ tend to $0$ as $p\to0$ with $p>0$; choose $p\in(0,1/4)$ such that both
are less than $\delta$ and $(\abs K+1)\sqrt{-\log(1-p)}<1/16$, $(\abs K+1)\sqrt{-4p\log p}<1/16$.
Then $\Jm,\Jp\le\ofr\delta$, and for $J$ either divergence, with $s$ the corresponding bound
$-\log(1-p)$ or $-4p\log p$, $K\HS V\sqrt{\toR J}\le(\abs K+1)\,p\sqrt s<p/16\le\Rec VY$.
\end{proof}

The next corollary concerns the same model with $b=\sqrt{8\log(1/p)}$ as $p\to0$, and a remainder
linear in $J$ in place of $\eta\sqrt J$ in \cref{thm:sharp}(a). For a real $p$ we call a \emph{rare pair at $p$} an independent pair $(P,B,G)$ with $2$ labels in
dimension $1$ such that $P(B^{-1}\{0\})=1-p$ and $P(B^{-1}\{1\})=p$; we put $W=\ind{B^{-1}\{1\}}$ and,
for $p>0$, $b_p=\sqrt{8\log(1/p)}$ and $Y=b_p\,W\sgl(1)+G$.

\begin{corollary}\label{cor:rare-limit}
\begin{enumerate}[label=(\alph*)]
\item Let $0\le p\le1$, let $P$ be a probability measure on $\Omega$ and let $B\colon\Omega\to\nset2$
be measurable with $P(B^{-1}\{0\})=1-p$ and $P(B^{-1}\{1\})=p$. Then $\HS{\ind{B^{-1}\{1\}}}=p(1-p)$.
\item For every real $\varepsilon>0$ there is a real $p_0>0$ such that
$\abs{\Rec WY/p-1}<\varepsilon$ for every $p$ with $0<p<p_0$ and every rare pair at $p$.
\item For every real $K<4$ and every real $\delta>0$ there are a real $p$ with $0<p<1$ and a rare
pair at $p$ such that, for $V=2W-1$, some real $J$ with $0\le J\le\delta$ satisfies $\Jm=\ofr J$ and
\[
2\HS V\sqrt J+KJ<\Rec VY .
\]
\end{enumerate}
\end{corollary}

\begin{proof}
(a) The mean of $W'=\ind{B^{-1}\{1\}}$ is $p$, and for a real target the double integral of
\cref{def:recovery} is $(\int(W'-p)^2\,\dd P)^2$, so $\HS{W'}=(1-p)p^2+p(1-p)^2=p(1-p)$.

(b) Let $0<p<1/2$ with $b=b_p>2$, and let $(P,B,G)$ be a rare pair at $p$. As $\int\cE WY\,\dd P=p$
and $\int\cE WY^2\,\dd P\le\int W^2\,\dd P=p$, $\Rec WY\le p$. For the lower bound we argue as in the
proof of \cref{cor:rare}, with the threshold $c=b/2+1$ in place of $b/2$: for
$U=\ind{\{Y\in A\}}$ with $A=\{y:y_0\ge c\}$, Markov's inequality gives $q_0=\gam1(A)\le e^{-c^2/2}=pr$
with $r=e^{-(b+1)/2}$, because $e^{-b^2/8}=p$, and $q_1=\gam1(A-b\sgl(1))\ge1-e_1$ with
$e_1=e^{-(b/2-1)^2/2}$. If $e_1+pr<1$, then $\int U(W-p)\,\dd P=p(1-p)(q_1-q_0)\ge p(1-p)(1-e_1-pr)>0$
and $\int U^2\,\dd P\le pr+p$, so
\[
\frac{(1-p)^2(1-e_1-pr)^2}{1+r}\le\frac{\Rec WY}p\le1 .
\]
As $p\to0$ with $p>0$, $b_p\to\infty$, so $e_1\to0$ and $r\to0$; hence $e_1+pr<1$ for small $p$,
and the left-hand side, which depends only on $p$, tends to $1$.

(c) Put $K'=\max(K,0)$ and $g=4-K'>0$. By (b) and since $-\log(1-p)\to0$ and $8p+8\sqrt{2p}\to0$ as
$p\to0$, there is $p\in(0,1/2)$ with $-\log(1-p)<\delta$, $8p+8\sqrt{2p}<3g/4$ and
$\Rec WY>(1-g/16)p$ for every rare pair at $p$; take a rare pair at $p$
(\cref{lem:information-atomic}(e)). The proof of \cref{cor:rare} gives $\Jm\le\ofr{-\log(1-p)}$, so
$J=\toR\Jm$ satisfies $\Jm=\ofr J$ and $0\le J\le-\log(1-p)<\delta$; moreover
$-\log(1-p)\le p/(1-p)\le p+2p^2\le2p$. The conditional expectation is affine, so
$\Rec VY=4\Rec WY>(4-g/4)p$, and $\HS V\le\int(V-2p+1)^2\,\dd P=4p(1-p)\le4p$ as in the proof of
\cref{cor:envelope}. Hence
\[
2\HS V\sqrt J+KJ\le8p\sqrt{2p}+K'(p+2p^2)\le K'p+p\,(8p+8\sqrt{2p})<K'p+\tfrac34gp=(4-\tfrac g4)p<\Rec VY .
\]
\end{proof}

The next corollary reads \cref{thm:classification} in terms of classification. For binary label data
$(P,B,X,G)$ the success of a measurable $A\subseteq\Eu d$ is defined as in the paragraph on testing
above, with $E=\Eu d$.

\begin{corollary}\label{cor:bayes}
Let $a>0$. The set of the numbers $\TV(\push PY,\gam d)$, over all $d\in\N$ and all binary label
data in dimension $d$ for which some measurable $A\subseteq\Eu d$ has success at least $\Ncdf(a)$,
has the least element $\Dmin(a)$.
\end{corollary}

\begin{proof}
By the formula for the greatest success above, binary label data have a classifier of success at
least $\Ncdf(a)$ if and only if $\Ncdf(a)\le(1+\tau)/2$, where $\tau=\TV(P_0,P_1)$.

The value $\Dmin(a)$ is attained. By continuity of $\Fm(a,\cdot)$ on the compact interval $[0,a]$
there is $h\in[0,a]$ with $\Fm(a,h)=\Dmin(a)$. Take a binary independent pair in dimension $1$
(\cref{thm:classification}(b)) and the input $X=\sgl(h+a)$ on $B^{-1}\{0\}$, $X=\sgl(h-a)$
elsewhere; by \cref{thm:classification}(c), $\tau=2\Ncdf(a)-1$, so some classifier has success
$\Ncdf(a)$, and $\TV(\push PY,\gam1)=\Fm(a,h)=\Dmin(a)$.

It is a lower bound. Let binary label data in dimension $d$ have a classifier of success at least
$\Ncdf(a)$, so that $\Ncdf(a)\le(1+\tau)/2$. Conditioning on $B=i$ preserves the standard Gaussian
law of $G$ and its independence of $X$, as shown in the proof of \cref{lem:reduction}, so the two
conditional laws have positive densities with respect to $\gam d$ (\cref{lem:density}(b) and (e)
for the two conditional measures); the integral of the smaller of the two densities is positive,
and $\tau<1$. Hence $(1+\tau)/2\in(0,1)$, and there is $a'\in\R$ with $\Ncdf(a')=(1+\tau)/2$. As
$\Ncdf$ is strictly increasing, $a\le a'$, so $a'>0$ and $\tau=2\Ncdf(a')-1$.
\Cref{thm:classification}(a) gives $\Dmin(a')\le\TV(\push PY,\gam d)$, and
$\Dmin(a)\le\Dmin(a')$ by \cref{lem:mixture}(j).
\end{proof}

At success $1/2=\Ncdf(0)$ the distance can vanish: for every $d\in\N$, the set of the numbers
$\TV(\push PY,\gam d)$ over all binary label data in dimension $d$ for which some measurable
$A\subseteq\Eu d$ has success at least $1/2$ has the least element $0$.

\begin{corollary}\label{cor:detection-limits}
\begin{enumerate}[label=(\alph*)]
\item $\Dmin(a)/a^2\to\Npdf(1)$ as $a\to0$ with $a>0$, and $\Dmin(a)\to1/2$ as $a\to\infty$.
\item Let $(P,B,G)$ be a binary independent pair in dimension $1$, let $V=\sgl(1)$ on $B^{-1}\{0\}$
and $V=\sgl(-1)$ elsewhere, and put $Y_t=tV+G$ for $t\in\R$. Then, as $t\to0$ with $t>0$,
\[
\frac{\Rec V{Y_t}}{\TV(\push P{Y_t},\gam1)}\to\sqrt{2\pi e} .
\]
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Let $0<a\le1$. As $1<\astar$, \cref{thm:classification}(e) and \cref{lem:mixture}(e) give
$\Dmin(a)=\Fm(a,0)$. Put $s=s_{a,0}$; then $r_{a,0}=-s$, $\cdfd a0$ is odd, and
\cref{lem:mixture}(c)(iii) gives $\Fm(a,0)=2\Ncdf(s)-\Ncdf(s-a)-\Ncdf(s+a)$. The Cauchy mean value
theorem for $u\mapsto\Ncdf(s+u)+\Ncdf(s-u)$ and $u\mapsto u^2$ on $[0,a]$, followed by the mean
value theorem for $\Npdf$, gives $\zeta\in(s-a,s+a)$ with $\Fm(a,0)=a^2\zeta\Npdf(\zeta)$, since
$\Npdf'(x)=-x\Npdf(x)$. Moreover $\mixd a0(x)=e^{-a^2/2}\cosh(ax)$ and $\cosh(as)=e^{a^2/2}$
(\cref{lem:root-sign}(c)); as
$\cosh y\le e^{y^2/2}$, $s\ge1$, and as $\cosh y\ge1+y^2/2$ and $e^x\le1+x+x^2$ for $0\le x\le1$,
$\cosh(a(1+a^2/4))\ge1+a^2/2+a^4/4\ge e^{a^2/2}$, so $\mixd a0(1+a^2/4)\ge1$ and
$s\le1+a^2/4$ by \cref{lem:mixture}(c)(ii). Hence $\zeta\to1$ and $\Dmin(a)/a^2=\zeta\Npdf(\zeta)
\to\Npdf(1)$ as $a\to0$. For the second limit, $\Dmin(a)\le\Ncdf(a)-1/2<1/2$ by
\cref{lem:mixture}(h). Take $h\in[0,a]$ with $\Fm(a,h)=\Dmin(a)$ (\cref{lem:mixture}(e)). By
\cref{lem:mixture}(b), $\cdfd ah(x)\le\Fm(a,h)$ for every $x$, and at $x=a/2$, as $h\ge0$,
$\cdfd ah(a/2)\ge\Ncdf(a/2)-\frac12\Ncdf(-a/2)-\frac12=\frac32\Ncdf(a/2)-1$, which tends to $1/2$.

(b) As in the proof of \cref{cor:envelope}(a), $\int V\,\dd P=0$, $\HS V=1$ and
$\Rec V{Y_t}/t^2\to1$. By \cref{thm:classification}(c) with $h=0$,
$\TV(\push P{Y_t},\gam1)=\Fm(t,0)$, and $\Fm(t,0)/t^2\to\Npdf(1)$ by the proof of (a). Hence the
ratio tends to $1/\Npdf(1)=\sqrt{2\pi e}$.
\end{proof}

\subsection{Relation to earlier work}\label{sec:intro-earlier}

Mossel, Sly and Sohn ask whether weak recovery is information-theoretically equivalent to detection
in general \cite[Section~1, p.~2]{MosselSlySohn2025}. For the sparse stochastic block model, detection
there means a test that, from a single sample, distinguishes the model from a random graph model
without community structure and with the same average degree, with Type~I and Type~II errors both
tending to zero \cite[Section~1, p.~2]{MosselSlySohn2025}; they treat planted factor graphs as well.
\Cref{thm:total-variation} is a quantitative implication of another kind, valid in every additive
Gaussian model: along every family of target data, a recovery bounded away from zero forces a total
variation distance from pure noise bounded away from zero, linearly.
It does not settle their question, and \cref{cor:large-shift} shows that recovery tending to $1$
is compatible with a total variation distance below $1/2$. For spiked tensor models of order at
least $3$, Perry, Wein and Bandeira discuss the implication from a total variation distance $o(1)$
between the spiked and the unspiked model to the impossibility of weak recovery
\cite[Section~2.1, p.~10]{PerryWeinBandeira2016}.

Banks, Moore, Vershynin, Verzelen and Xu state a non-reconstruction implication under
$D(P\Vert Q)=o(n)$ for additive Gaussian matrix models: for the planted model $X=M+W$ against the
null model $X=W$, with Gaussian or Wigner noise $W$ and a prior with $\E M=0$ for which
$\lim_nn^{-1}\E\nrm M_F^2$ exists, they prove that $D_{\mathrm{KL}}(P\Vert Q)=o(n)$ implies that the
lower limits of $n^{-1}\E_P\nrm{\E[M\mid X]}_F^2$ and of $n^{-1}\E\inner M{\widehat M(X)}_F$, for every
estimator with $\E\nrm{\widehat M(X)}_F^2=O(n)$, are zero, and that these lower limits are limits
when $M=(\mathrm{snr}/\sqrt n)UV^\dagger$ with independent identically distributed rows of $U$ and
$V$ \cite[Section~3.4, Theorem~4, p.~10, (20) and (21)]{BanksEtAl2017}. This is the direct
predecessor of \cref{thm:sharp}. The estimates of \cref{thm:sharp} hold at the observation
signal-to-noise ratio itself, for bounded targets and small absolute divergence, in either
direction of relative entropy, with a threshold that does not depend on the dimension.
Their hypothesis $o(n)$ admits much larger divergences, and \cref{thm:sharp} does not contain their
theorem.

The attainment in \cref{thm:sharp}(b), for a fixed input scaled to zero, belongs to the low
signal-to-noise theory of Gaussian channels. For $Y_s=\sqrt s\,HX+N$ with a fixed matrix $H$, an
input with finite second moment and independent standard Gaussian noise $N$, Guo, Shamai and
Verd\'u prove $\frac{\dd}{\dd s}I(X;Y_s)=\frac12\E\nrm{HX-H\E[X\mid Y_s]}^2$
\cite[Section~II-B, Theorem~2, p.~3]{GuoShamaiVerdu2004}. For finite-power inputs of the vector
channel they also state the low signal-to-noise expansion
$\mathrm{mmse}(s)=\tr(H\Sigma H^T)-s\tr(H\Sigma H^TH\Sigma H^T)+O(s^2)$, with $\Sigma$ the covariance
matrix of the input \cite[Section~II-F, (93), p.~8]{GuoShamaiVerdu2004}. For a real input, Guo, Wu,
Shamai and Verd\'u give formulas for the first three derivatives of the minimum mean-square error
at positive signal-to-noise ratio through conditional moments
\cite[Section~IV-A, Proposition~9, pp.~10--11]{GuoWuShamaiVerdu2010}. For location mixtures of
Gaussians with compactly supported mixing variables $\theta$, $\theta^*$ in a fixed dimension whose
moment tensors $T_k$ agree for $k<m$, Katsevich and Bandeira write the negative log-likelihood as a
term $C_m(\theta^*)$ that does not depend on $\theta$, plus
$\sigma^{-2m}\nrm{T_m(\theta)-T_m(\theta^*)}^2/(2\,m!)$, plus a remainder of order
$(\delta/\sigma)^{2m+2}$ for $\sigma\ge\delta$, where $\sigma$ is the noise level and $\delta$ is the
largest distance between points of the two supports \cite[Section~2.1, Theorem~2.1, p.~8, (2.12) and (2.13)]{KatsevichBandeira2020}.
For the bounded input $t(V-\bar V)$, proportional to the centred target, \cref{lem:sharp-expansion}
expands the density of the observation and the integrals that give the recovery and both relative
entropies to leading order in $t$; its part (e) is \cref{thm:sharp}(b). The main claims of \cref{thm:sharp} are the upper bound (a), uniform over
dimensions, Hilbert spaces, targets and joint laws, and its validity for both directions of
relative entropy.

\Cref{thm:label} is a square-root law of a different kind from that of covert communication. For
the real additive white Gaussian noise channel with a random code shared by transmitter and
receiver, Wang, Wornell and Zheng prove
\[
\lim_{\epsilon\downarrow0}\liminf_{N\to\infty}\frac{K_N(\delta,\epsilon)}{\sqrt{N\delta}}=1
\]
for every $\delta>0$, where $K_N(\delta,\epsilon)$ is the largest logarithm, in nats, of the number
of messages of a code of blocklength $N$ with average error probability at most $\epsilon$ whose
output law $Q_N$ satisfies $D(Q_N\Vert Q_0^{\times N})\le\delta$
\cite[Section~V, Theorem~5, p.~9, with Section~II, (2) and (7), pp.~2--3]{WangWornellZheng2016}.
In \cref{thm:label} the label law is fixed, the dimension of the observation is arbitrary and the
divergence budget $\varepsilon$ tends to zero; the factor $\sqrt{n-1}$ comes from the number of
labels and not from a number of channel uses.

\subsection{Outline of the proofs}\label{sec:intro-outline}

\Cref{sec:defs} fixes the notation, and \cref{app:auxiliary} collects the conventions on
undefined values and the auxiliary estimates. \Cref{sec:densities} writes the law of the
observation, the posterior means of bounded functions of the input and both relative entropies
through the functions $\lik W$ and $\marg$ of \cref{def:likelihood}: $\marg$ is the density of
$\push PY$ with respect to $\gam d$, and for bounded measurable nonnegative $W$ of positive mean $\lik W$ is
positive and log-convex (\cref{lem:density,lem:divergence}). \Cref{sec:gaussian} states the
Ehrhard inequality for two functions and for two sets (\cref{prop:ehrhard}) and the convexity of
the Gaussian quantile of a continuous
convex function of a standard Gaussian vector, which replaces the functions $\lik W$ by monotone
log-convex functions on the line with the same law (\cref{lem:quantile,lem:quantile-limit}); it
then compares integrals under opposite and equal ordering (\cref{lem:ordering}). \Cref{sec:recovery} combines these tools with an elementary
estimate for monotone log-convex pairs on the line (\cref{lem:scalar}) into a bound for the
posterior variance of events (\cref{prop:event}) and proves \cref{thm:total-variation}.
\Cref{sec:correlation} states the Gaussian correlation inequality for closed
origin-symmetric convex sets (\cref{prop:correlation}) and proves a bound of the distance of a
bounded function from its affine projection by a two-point expression in rotated Gaussian
coordinates (\cref{lem:rotation}), and \cref{sec:posterior} applies both to posterior probabilities
of events and then to Hilbert-valued targets (\cref{lem:posterior-event,prop:near-affine}), which
proves \cref{thm:affine}.

The upper bound of \cref{thm:sharp} occupies \cref{sec:limits,sec:finite,sec:sharp}. For a sequence
of finite families of densities whose divergence integral $\tau^4$ tends to zero, \cref{sec:limits}
rescales the deviation of their sum by $\tau^2$ and the deviations of the individual densities by
$\tau$, extracts a subsequence converging in law whose second component has Gaussian linear forms
(\cref{lem:compact,lem:gaussian-limit}), and bounds by $4$ the sum of the squares of the entries of
the limiting normalised covariance matrix (\cref{lem:stein,prop:matrix}). \Cref{sec:finite} deduces
the bound for targets with finitely many values and for bounded targets in a fixed Euclidean space
(\cref{lem:finite-values}(b), \cref{lem:fixed-dimension}), and \cref{sec:sharp} removes the
dimension of the target by random sign projections and coordinatewise clipping, passes to Hilbert
spaces (\cref{lem:projection,prop:hilbert}) and proves the attainment for a fixed centred input
separately (\cref{lem:sharp-expansion}(e)). \Cref{sec:information} applies the limiting matrix to
the mutual information of a label and constructs the extremal constellations
(\cref{prop:label-upper,prop:label-lower}), which proves \cref{thm:label}.

The proof of \cref{thm:classification} has two parts. \Cref{sec:binary} reduces binary label data in
any dimension to a pair of monotone log-convex densities on the line and compares them with two
shifted normal laws of the same separation (\cref{lem:reduction,lem:one-dim}). The
one-dimensional minimisation follows: \cref{sec:mixture} describes $\Fm$ through the two roots of a
convex density (\cref{lem:mixture}) and excludes a crossing point outside the roots by a
minimisation in the endpoint coordinates
(\cref{lem:endpoint-bounds,lem:no-local-min,prop:lower-bound}); \cref{sec:transition} locates the
minimiser through the sign of the sum of the two roots
(\cref{lem:root-sign,lem:bifurcation,prop:minimiser}) and encloses the transition point by rational
bounds (\cref{lem:numerics}).

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib: in
batch \href{https://github.com/clareLab/math/tree/\rev/batches/B0142}{\texttt{B0142}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, where
\cref{thm:sharp,thm:classification,thm:label,thm:total-variation,thm:affine} are, in this order, the
results \texttt{R0347}, \texttt{R0349}, \texttt{R0348}, \texttt{R0346} and \texttt{R0350}, and in the Lake
project \href{https://github.com/yifen9/math/tree/main/papers/P0047/lean}{\texttt{papers/P0047/lean}}
of \cite{li2026math}, which restates the five theorems and contains part (b) of
\cref{thm:affine}, \cref{cor:large-shift,cor:envelope,cor:rare,cor:rare-limit,cor:bayes,cor:detection-limits},
\cref{lem:numerics}, parts (b) and (c) of \cref{prop:lower-bound} and the statements of this
introduction on testing, classification, signed shifts, degenerate ranges and the constant
$3584\pi+32$.
\Cref{app:lean} lists the declarations of every numbered statement.

\section{Notation and the objects of the statements}\label{sec:defs}

This section fixes the conventions of the paper and defines the objects that occur in the statements
of \cref{thm:sharp,thm:classification,thm:label,thm:total-variation,thm:affine}. Further objects are
defined where they are used.

\subsection{Notation}\label{sec:defs-conventions}

The natural numbers $\N$ contain $0$. For $n\in\N$ we write $\nset n=\{0,1,\dots,n-1\}$; this notation
is used only for index sets. All logarithms are natural. We write $[0,\infty]$ for the extended
nonnegative reals, with $\infty\cdot0=0$. For $r\in\R$, $\pos r=\max(r,0)$, and $\ofr r\in[0,\infty]$
is $\pos r$ regarded as an extended nonnegative real; for $x\in[0,\infty]$, $\toR x=x$ if $x<\infty$
and $\toR\infty=0$. Division, square roots, infima and Bochner integrals are total operations, with
the conventions of \cref{app:auxiliary}.

We usually write $P$ for a probability space $(\Omega,\mathcal F,P)$. For a measurable map $T$ from
$\Omega$ to a measurable space, $\push PT$ is the image measure of $P$ under $T$, the law of $T$. For a
measure $\mu$ and a function $f$ with values in a real Banach space, $\int f\,\dd\mu$ is the Bochner
integral. A function with values in a real Banach space is
strongly measurable if it is the pointwise limit of a sequence of simple measurable functions. Two
random variables $U$ and $W$ on $P$ are independent if the $\sigma$-algebras $U^{-1}(\mathcal B)$ and
$W^{-1}(\mathcal B')$ they generate are independent under $P$; independence of $G$ and $(X,V)$ refers
to the pair $\omega\mapsto(X(\omega),V(\omega))$. A real Hilbert space is a complete real inner
product space with its Borel $\sigma$-algebra.

\begin{definition}\label{def:euclidean}
Let $d\in\N$.
\begin{enumerate}[label=(\alph*)]
\item $\Eu d$ is the real vector space of functions $\nset d\to\R$ with the inner product
$\inner xy=\sum_{i<d}x_iy_i$, the norm $\nrm x=\inner xx^{1/2}$ and its Borel $\sigma$-algebra; $d=0$ is
allowed. For $d\ge1$ and $t\in\R$, $\sgl(t)\in\Eu d$ is the vector with coordinate $0$
equal to $t$ and all other coordinates $0$.
\item For $m\in\R$ and $v\ge0$, $\gaussR mv$ is the Dirac measure at $m$ if $v=0$, and otherwise the
measure on $\R$ with density $x\mapsto(2\pi v)^{-1/2}e^{-(x-m)^2/(2v)}$ with respect to Lebesgue
measure. We write $\gamma=\gaussR01$.
\item $\gam d$ is the image of the product measure $\gamma^{\otimes\nset d}$ on $\R^{\nset d}$ under
the map $x\mapsto\sum_{i<d}x_ib_i$, where $(b_i)_{i<d}$ is the orthonormal basis of $\Eu d$ fixed by
Mathlib (\path{stdOrthonormalBasis}). The image measure is independent of the chosen orthonormal
basis. In particular it is also the image under the canonical coordinate identification of
$\R^{\nset d}$ with $\Eu d$.
\end{enumerate}
\end{definition}

\begin{definition}\label{def:conditional}
Let $P$ be a probability measure on $(\Omega,\mathcal F)$.
\begin{enumerate}[label=(\alph*)]
\item For a measurable set $A\subseteq\Omega$, $\cond PA$ is the measure
$E\mapsto P(A)^{-1}P(A\cap E)$, where $0^{-1}=\infty$ and $\infty\cdot0=0$.
\item Let $\mathcal G\subseteq\mathcal F$ be a $\sigma$-algebra and $V\colon\Omega\to H$ a function
into a real Banach space $H$. The conditional expectation $\cEs PV{\mathcal G}$ is $0$ if $V$ is not
integrable; if $V$ is integrable, it is $V$ itself when $V$ is strongly measurable with respect to
$\mathcal G$, and otherwise the $\mathcal G$-strongly measurable representative, fixed by Mathlib, of
the conditional expectation of $V$ in $L^1(P)$ with respect to $\mathcal G$.
\item For a measurable map $Y$ from $\Omega$ to a measurable space $(E,\mathcal E)$,
$\sig Y=\{Y^{-1}(A):A\in\mathcal E\}$, and $\cE VY=\cEs PV{\sig Y}$.
\end{enumerate}
\end{definition}

\begin{definition}\label{def:data}
Let $d,n\in\N$.
\begin{enumerate}[label=(\alph*)]
\item \emph{Target data} in dimension $d$ consist of a real Hilbert space $H$, a probability space
$(\Omega,\mathcal F,P)$ and maps $X,G\colon\Omega\to\Eu d$ and $V\colon\Omega\to H$ such that $X$
and $G$ are measurable, $V$ is strongly measurable, $\nrm{V(\omega)}\le1$ for every
$\omega\in\Omega$, $\push PG=\gam d$, and $G$ is independent of $(X,V)$. The observation is
$Y=X+G$, and $V$ is the target.
\item \emph{Label data} with $n$ labels in dimension $d$ consist of a probability space
$(\Omega,\mathcal F,P)$ and measurable maps $B\colon\Omega\to\nset n$ and
$X,G\colon\Omega\to\Eu d$ such that $\push PG=\gam d$ and $G$ is independent of $(B,X)$; the
observation is $Y=X+G$. For a function $m\colon\nset n\to\R$, the label data have masses $m$ if
$P(B^{-1}\{i\})=\ofr{m_i}$ for every $i\in\nset n$. \emph{Binary label data} are label data with
$n=2$ and $P(B^{-1}\{0\})=1/2$; for them $P_i=\push{\cond P{B^{-1}\{i\}}}Y$ is the conditional law
of $Y$ given $B=i$, for $i\in\nset2$.
\item An \emph{independent pair} with $n$ labels in dimension $d$ consists of a probability space
$(\Omega,\mathcal F,P)$ and measurable maps $B\colon\Omega\to\nset n$ and $G\colon\Omega\to\Eu d$
such that $\push PG=\gam d$ and $G$ is independent of $B$; it has masses $m$ if
$P(B^{-1}\{i\})=\ofr{m_i}$ for every $i$, and for $n=2$ it is binary if $P(B^{-1}\{0\})=1/2$.
\end{enumerate}
\end{definition}

\begin{definition}\label{def:tv}
Let $\mu$ and $\nu$ be measures on a measurable space. If both are finite, $\tvd(\mu,\nu)$ is the
value on the whole space of the total variation of the signed measure $\mu-\nu$; otherwise
$\tvd(\mu,\nu)=0$. We put $\TV(\mu,\nu)=\tvd(\mu,\nu)/2$.
\end{definition}

\begin{definition}\label{def:kl}
\begin{enumerate}[label=(\alph*)]
\item Let $\mu$ and $\nu$ be measures on a measurable space $\mathcal X$, and let
$\ell(x)=\log\toR{\tfrac{\dd\mu}{\dd\nu}(x)}$, where $\tfrac{\dd\mu}{\dd\nu}$ is the Radon--Nikodym
derivative of Mathlib and $\log0=0$. The relative entropy is
\[
\KL\mu\nu=\ofr{\int\ell\,\dd\mu+\nu(\mathcal X)-\mu(\mathcal X)}
\]
if $\mu$ is absolutely continuous with respect to $\nu$ and $\ell$ is $\mu$-integrable, and
$\KL\mu\nu=\infty$ otherwise. The two masses in this formula are $\toR{\nu(\mathcal X)}$ and
$\toR{\mu(\mathcal X)}$, respectively.
\item For a probability space $P$ and measurable maps $B$ and $Y$ on it, the mutual information is
$\MI BY=\KL{\push P{(B,Y)}}{\push PB\otimes\push PY}$, where $(B,Y)$ is the map
$\omega\mapsto(B(\omega),Y(\omega))$.
\item For target or label data in dimension $d$ with observation $Y$ we write
$\Jm=\KL{\gam d}{\push PY}$ and $\Jp=\KL{\push PY}{\gam d}$. A real number $J$ \emph{represents a
divergence} of these data if $\Jm=\ofr J$ or $\Jp=\ofr J$.
\end{enumerate}
\end{definition}

\begin{definition}\label{def:recovery}
Let $P$ be a probability measure on $\Omega$, $H$ a real Hilbert space, $V\colon\Omega\to H$ a
function and $Y$ a measurable map from $\Omega$ to a measurable space. Put $\bar V=\int V\,\dd P$. The
\emph{recovery} of $V$ from $Y$ and the \emph{covariance norm} of $V$ are the real numbers
\[
\Rec VY=\int\nrm{\cE VY(\omega)-\bar V}^2\,\dd P(\omega),\qquad
\HS V=\Bigl(\int\Bigl(\int\inner{V(\omega)-\bar V}{V(\omega')-\bar V}^2\,\dd P(\omega')\Bigr)
\dd P(\omega)\Bigr)^{1/2}.
\]
\end{definition}

\begin{definition}\label{def:normal}
For $t,x,p\in\R$ put
\[
\Npdf(t)=(2\pi)^{-1/2}e^{-t^2/2},\qquad
\Ncdf(x)=\int_{(-\infty,x]}\Npdf(t)\,\dd t,\qquad
\Nq(p)=\inf\{x\in\R:p\le\Ncdf(x)\}.
\]
For every $x\in\R$, $\Ncdf(x)=\gamma((-\infty,x])$, and $\Ncdf$ is the distribution function of
$\gamma$ in Mathlib (\path{cdf (gaussianReal 0 1)}).
\end{definition}

\begin{definition}\label{def:mixture}
For $a,h\in\R$ put
\[
\Fm(a,h)=\TV\Bigl(\tfrac12\gaussR{h+a}1+\tfrac12\gaussR{h-a}1,\ \gamma\Bigr),\qquad
\Dmin(a)=\inf\{\Fm(a,h):h\in[0,a]\}.
\]
\end{definition}

\begin{definition}\label{def:retraction}
For a real inner product space $H$, the radial retraction $\ret\colon H\to H$ is given by
$\ret(x)=x$ if $\nrm x\le1$ and $\ret(x)=\nrm x^{-1}x$ otherwise.
\end{definition}

\begin{definition}\label{def:likelihood}
Let $d\in\N$.
\begin{enumerate}[label=(\alph*)]
\item For $x,y\in\Eu d$ put $\lr x(y)=\exp(\inner xy-\nrm x^2/2)$.
\item Let $P$ be a measure on $\Omega$ and $X\colon\Omega\to\Eu d$ a map. For $W\colon\Omega\to\R$
and $y\in\Eu d$ put
\[
\lik W(y)=\int W(\omega)\,\lr{X(\omega)}(y)\,\dd P(\omega),\qquad
\marg(y)=\int\lr{X(\omega)}(y)\,\dd P(\omega).
\]
When $P$ and $X$ are not clear from the context we write $\lik W^{P,X}$ and $\marg^{P,X}$.
\end{enumerate}
\end{definition}

\section{Densities, posterior coordinates and divergences}\label{sec:densities}

This section expresses the law of the observation, the posterior means of bounded functions of the
input, the recovery of such functions and the two divergences through the functions $\lik W$ and
$\marg$ of \cref{def:likelihood}. Every later section works with these formulas.

All statements below concern the following situation, which we call a \emph{shift model}. Let $d\in\N$,
let $P$ be a probability measure on $\Omega$, let $\alpha$ be a measurable space, and let
$T\colon\Omega\to\alpha$, $G\colon\Omega\to\Eu d$ and $\chi\colon\alpha\to\Eu d$ be measurable maps
such that $\push PG=\gam d$ and $G$ is independent of $T$. We put $X=\chi\circ T$ and $Y=X+G$, and we
write $\lik W$ and $\marg$ for $\lik W^{P,X}$ and $\marg^{P,X}$. Target data are a shift model with
$T=(X,V)$ and $\chi$ the first projection, and label data with $T=(B,X)$ and $\chi$ the second
projection; for target data a real function $w(X,V)$ of the input is a function of $T$.

\begin{lemma}\label{lem:density}
Let $d\in\N$.
\begin{enumerate}[label=(\alph*)]
\item For $x,y\in\Eu d$, $0<\lr x(y)\le\exp(\nrm y^2/2)$. For $x\in\Eu d$ and every measurable
$h\colon\Eu d\to[0,\infty]$,
\[
\int h(x+z)\,\dd\gam d(z)=\int h(y)\,\ofr{\lr x(y)}\,\dd\gam d(y),
\]
and $\int\lr x\,\dd\gam d=1$.
\item Let $P$ be a probability measure on $\Omega$, $X\colon\Omega\to\Eu d$ measurable, $C\in\R$
and $W\colon\Omega\to\R$ with $\abs{W(\omega)}\le C$ for every $\omega$. Then
$\abs{\lik W(y)}\le C\,\marg(y)$ and $\marg(y)>0$ for every $y\in\Eu d$, and $\marg$ is
$\gam d$-integrable with $\int\marg\,\dd\gam d=1$. If moreover $W$ is measurable, then $\lik W$ is
continuous and $\gam d$-integrable, and $\int\lik W\,\dd\gam d=\int W\,\dd P$.
\item Let $P$, $X$, $C$ be as in (b) and let $W$ be measurable with $0\le W(\omega)$ and
$\abs{W(\omega)}\le C$ for every $\omega$. If $\int W\,\dd P>0$, then $\lik W(y)>0$ for every $y$. If
$\lik W(y)>0$ for every $y$, then $y\mapsto\log\lik W(y)$ is convex on $\Eu d$.
\item Let $P$ be a probability measure on $\Omega$ and $X\colon\Omega\to\Eu d$ any map. If
$W\colon\Omega\to\R$ is measurable, $0\le W(\omega)$ and $\abs{W(\omega)}\le1$ for every $\omega$
and $\int W\,\dd P=0$, then $\lik W=0$. If $E\subseteq\Omega$ is measurable and
$\int\ind E\,\dd P=0$, then $\lik{\ind E}=0$.
\item In a shift model, the law of $(T,Y)$ is the measure with density
$(\tau,y)\mapsto\ofr{\lr{\chi(\tau)}(y)}$ with respect to $\push PT\otimes\gam d$, and $\push PY$ is
the measure with density $\ofr{\marg}$ with respect to $\gam d$. If
$F\colon\alpha\times\Eu d\to\R$ is measurable and $\abs{F}\le C$ everywhere, then
\[
\int F(T(\omega),Y(\omega))\,\dd P(\omega)=\int\Bigl(\int F(T(\omega),y)\,\lr{X(\omega)}(y)\,
\dd P(\omega)\Bigr)\dd\gam d(y).
\]
\item In a shift model, let $w\colon\alpha\to\R$ be measurable with $\abs{w(\tau)}\le C$ for every
$\tau$, and put $W=w\circ T$ and $c=\int W\,\dd P$. Then $\cE WY=\lik W(Y)/\marg(Y)$ $P$-almost
everywhere, and
\[
\int\bigl(\cE WY-c\bigr)^2\dd P=\int\frac{(\lik W-c\,\marg)^2}{\marg}\,\dd\gam d .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Positivity is that of the exponential, and the upper bound follows from
$\inner xy-\nrm x^2/2\le\nrm x\nrm y-\nrm x^2/2\le\nrm y^2/2$. The image of $\gamma$ under $z\mapsto x+z$
is $\gaussR x1$, with density $e^{xy-x^2/2}$ with respect to $\gamma$; by Tonelli in each coordinate
and the canonical coordinate identification of \cref{def:euclidean}(c), the image of $\gam d$ under
$z\mapsto x+z$ has the density $\ofr{\lr x}$ with respect to $\gam d$. Taking $h=1$ gives
$\int\ofr{\lr x}\,\dd\gam d=1$, so $\lr x$ is integrable with integral $1$.

(b) At fixed $y$, the absolute-integral inequality and domination by $C\lr{X(\omega)}(y)$ give
$\abs{\lik W(y)}\le C\marg(y)$, with the stipulated zero-integral convention if needed. Positivity of
$\marg$ follows from positivity of $\lr{X(\omega)}(y)$. Tonelli gives $\int\marg\,\dd\gam d=1$.
Suppose now that $W$ is measurable. Then the product integrand defining $\lik W$ is integrable by
domination by $C\lr X$, and Fubini with $\int\lr x\,\dd\gam d=1$ gives
$\int\lik W\,\dd\gam d=\int W\,\dd P$. Continuity follows by dominated convergence on the ball of
radius $1$ about a point $y_0$, where the integrand is bounded by $C\exp((\nrm{y_0}+1)^2/2)$ by (a).

(c) The integrand $W\lr X(y)$ is nonnegative and positive where $W$ is, a set of positive measure
because $\int W\,\dd P>0$; hence $\lik W(y)>0$. For the convexity let $a,b>0$ with $a+b=1$ (the cases $a=0$ and $b=0$ are trivial). Then
$\lr x(ay+by')=\lr x(y)^a\lr x(y')^b$ and $W=W^aW^b$, so Hölder's inequality with the exponents $1/a$
and $1/b$ gives $\lik W(ay+by')\le\lik W(y)^a\lik W(y')^b$; taking logarithms gives the convexity.

(d) In both cases the integrand is nonnegative with integral $0$, so it vanishes almost everywhere,
and then so does $W\lr X(y)$ for every $y$.

(e) Independence gives $\push P{(T,G)}=\push PT\otimes\gam d$, and $(T,Y)$ is the image of $(T,G)$
under $(\tau,g)\mapsto(\tau,\chi(\tau)+g)$. Tonelli and (a) in each fibre give the density of the law
of $(T,Y)$, and integrating out $\tau$, by Tonelli and (b), gives the density $\ofr\marg$ of $\push PY$.
The integral formula follows from the first density by Fubini, since
$\abs{F(\tau,y)}\lr{\chi(\tau)}(y)\le C\lr{\chi(\tau)}(y)$ is integrable, and the change of variables
$\tau=T(\omega)$.

(f) Put $g=\lik W/\marg$. By (b), $g$ is measurable with $\abs g\le C$. For measurable $A$, (e)
applied to $F(\tau,y)=\ind A(y)g(y)$ and to $F(\tau,y)=\ind A(y)w(\tau)$ gives
\[
\int_{Y^{-1}(A)}g(Y)\,\dd P=\int\ind A\,g\,\marg\,\dd\gam d=\int\ind A\,\lik W\,\dd\gam d
=\int_{Y^{-1}(A)}W\,\dd P ,
\]
so $g(Y)=\cE WY$ almost everywhere by the characterisation of the conditional expectation through its
integrals over the sets of $\sig Y$. For the second formula apply (e) to $F(\tau,y)=(g(y)-c)^2$; the
inner integral is $(g(y)-c)^2\marg(y)=(\lik W(y)-c\marg(y))^2/\marg(y)$.
\end{proof}

The divergences of the observation law from $\gam d$ are integrals of two convex functions of
$\marg$. For $s>0$ put
\[
\psim(s)=s-1-\log s,\qquad \psip(s)=s\log s-s+1,
\]
and $\psip(0)=1$ (the value of $s\log s-s+1$ with $0\log0=0$).

\begin{lemma}\label{lem:divergence}
\begin{enumerate}[label=(\alph*)]
\item In a shift model, $\TV(\push PY,\gam d)=\frac12\int\abs{\marg-1}\,\dd\gam d$,
\[
\Jp=\int\ofr{\psip(\marg(y))}\,\dd\gam d(y),\qquad \Jm=\int\ofr{\psim(\marg(y))}\,\dd\gam d(y),
\]
where the last two integrals are integrals of $[0,\infty]$-valued functions.
\item For $\psi\in\{\psim,\psip\}$ and real $s$: if $0<s\le2$ then $(s-1)^2/4\le\psi(s)$; if
$s\ge2$ then $s/8\le\psi(s)$. Moreover $\psip(s)\le(s-1)^2$ for $s\ge0$, $\psim(s)\le2(s-1)^2$ for
$s\ge1/2$, and for $\abs{s-1}\le1/2$
\[
\abs{\psim(s)-(s-1)^2/2}\le2\abs{s-1}^3,\qquad \abs{\psip(s)-(s-1)^2/2}\le4\abs{s-1}^3 .
\]
\item Let $\mu$ be a probability measure on a measurable space, $\marg'$ a measurable function with
$\marg'(x)>0$ for every $x$, and $\psi\colon\R\to\R$ measurable with $(s-1)^2/4\le\psi(s)$ for
$0<s\le2$, $s/8\le\psi(s)$ for $s\ge2$, and $\psi\circ\marg'$ integrable. Then $\abs{\marg'-1}$ is
integrable and
\[
\int\abs{\marg'-1}\,\dd\mu\le2\sqrt{\textstyle\int\psi(\marg')\,\dd\mu}+8\int\psi(\marg')\,\dd\mu .
\]
\item Let $\mu$ be a measure, $f$ a measurable function with $f\ge0$ everywhere and $J\ge0$ real. If
$\int\ofr{f}\,\dd\mu=\ofr J$, then $f$ is integrable and $\int f\,\dd\mu=J$; if
$\int\ofr f\,\dd\mu\le\ofr J$, then $f$ is integrable and $\int f\,\dd\mu\le J$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \cref{lem:density}(e), $\push PY$ has the density $\ofr\marg$ with respect to $\gam d$, where
$\marg$ is positive and integrable. For a finite measure with an integrable density $f$ with respect
to a probability measure, $\tvd$ equals $\int\abs{1-f}$, which gives the first formula. For finite
measures $\mu\ll\nu$, the relative entropy equals $\int\ofr{\psip(\toR{\tfrac{\dd\mu}{\dd\nu}})}\,\dd\nu$.
With the derivative $\marg$ this gives $\Jp$. Since $\marg>0$, also $\gam d\ll\push PY$, with
derivative $1/\marg$ almost everywhere, so $\Jm=\int\ofr{\psip(1/\marg)}\,\ofr\marg\,\dd\gam d$, and
$s\,\psip(1/s)=-\log s+s-1=\psim(s)$ for $s>0$.

(b) We use $1-1/x\le\log x\le x-1$ for $x>0$ and the monotonicity of a function with a derivative of
constant sign. For $\psim$, the function $g(x)=\psim(x)-(x-1)^2/4$ has $g(1)=0$ and
$g'(x)=(x-1)(2-x)/(2x)$, which has the sign of $x-1$ on $(0,2]$; so $g\ge0$ there. For $\psip$,
$g(x)=\psip(x)-(x-1)^2/4$ has $g(1)=0$ and $g'(x)=\log x-(x-1)/2$, which is at most $x-1-(x-1)/2\le0$
on $(0,1]$ and at least $1-1/x-(x-1)/2=(x-1)(2-x)/(2x)\ge0$ on $[1,2]$. For $s\ge2$ the functions
$\tfrac78x-1-\log x$ and $\psip(x)-x/8$ have the derivatives $\tfrac78-1/x\ge0$ and
$\log x-\tfrac18\ge\log2-\tfrac18>0$ on $[2,\infty)$, and they are nonnegative at $2$ by
$0.6931<\log2<0.6932$. Next, $s\log s\le s(s-1)$ gives $\psip(s)\le(s-1)^2$ for $s>0$, and
$\psip(0)=1$. From $\log s\ge1-1/s$, $\psim(s)\le(s-1)^2/s\le2(s-1)^2$ for $s\ge1/2$. For
$\abs x\le1/2$ the logarithm series gives $\abs{\log(1-x)+x+x^2/2}\le\abs x^3/(1-\abs x)\le2\abs x^3$.
With $x=1-s$ this is the bound for $\psim(s)-(s-1)^2/2=-(\log s+(1-s)+(1-s)^2/2)$. For $\psip$ put
$r=\log s+(1-s)+(1-s)^2/2$; then $\psip(s)-(s-1)^2/2=(1-s)^3/2+sr$, and
$\abs{(1-s)^3/2}+\abs{sr}\le\tfrac12\abs{s-1}^3+\tfrac32\cdot2\abs{s-1}^3\le4\abs{s-1}^3$.

(c) The two bounds give $\psi(s)\ge0$ for $s>0$. Pointwise, $\abs{s-1}\le2\sqrt{\psi(s)}+8\psi(s)$
for $s>0$: for $s\le2$, $\abs{s-1}=\sqrt{(s-1)^2}\le\sqrt{4\psi(s)}$, and for $s\ge2$,
$\abs{s-1}\le s\le8\psi(s)$. The function $\sqrt{\psi(\marg')}$ is integrable, being bounded by
$\psi(\marg')+1$, so $\abs{\marg'-1}$ is integrable, and integrating the pointwise bound and using
$\int\sqrt{\psi(\marg')}\,\dd\mu\le(\int\psi(\marg')\,\dd\mu)^{1/2}$ (Cauchy--Schwarz with the
constant $1$ on a probability space) gives the inequality.

(d) In both cases $\int\ofr f\,\dd\mu<\infty$, so $f$ is integrable, and since $f\ge0$,
$\ofr{\int f\,\dd\mu}=\int\ofr f\,\dd\mu$; the claims follow because $\ofr\cdot$ is injective and
monotone on $[0,\infty)$ and $J\ge0$.
\end{proof}

\section{The Ehrhard inequality, quantiles and opposite ordering}\label{sec:gaussian}

This section provides three tools for \cref{sec:recovery}. The first is the Ehrhard inequality for
Lipschitz functions and closed sets in a product of standard normals (\cref{prop:ehrhard}). The second
is its consequence for Gaussian quantiles: a continuous convex function of a standard Gaussian vector
has convex Gaussian quantile, which turns the positive log-convex functions $\lik W$ of
\cref{lem:density}(c) into monotone log-convex functions on the line with the same law
(\cref{lem:quantile}); convexity of Gaussian quantiles passes to limits (\cref{lem:quantile-limit}).
The third compares integrals of functions of a sum of two real variables with given laws under
opposite and equal ordering (\cref{lem:ordering}).

\subsection{Products of standard normals}\label{sec:gaussian-ehrhard}

On $\R^{\nset n}$ we use the distance $\max_{i<n}\abs{x_i-y_i}$, with distance zero on the empty
product, and the product measure $\gamma^{\otimes\nset n}$.

\begin{proposition}\label{prop:ehrhard}
Let $n\in\N$ and $\theta\in(0,1)$.
\begin{enumerate}[label=(\alph*)]
\item Let $K\in\R$, $L\ge0$, and let $u,v,w\colon\R^{\nset n}\to\R$ be $L$-Lipschitz with
$\abs u,\abs v,\abs w\le K$ everywhere and $\theta u(x)+(1-\theta)v(y)\le w(\theta x+(1-\theta)y)$
for all $x,y$. Then
\[
\theta\,\Nq\Bigl(\int\Ncdf\circ u\,\dd\gamma^{\otimes\nset n}\Bigr)
+(1-\theta)\,\Nq\Bigl(\int\Ncdf\circ v\,\dd\gamma^{\otimes\nset n}\Bigr)
\le\Nq\Bigl(\int\Ncdf\circ w\,\dd\gamma^{\otimes\nset n}\Bigr).
\]
\item Let $K,L,M\subseteq\R^{\nset n}$ be closed with $\theta x+(1-\theta)y\in M$ for all $x\in K$ and
$y\in L$, and $\gamma^{\otimes\nset n}(K),\gamma^{\otimes\nset n}(L)\in(0,1)$. Then
\[
\Ncdf\bigl(\theta\,\Nq(\gamma^{\otimes\nset n}(K))+(1-\theta)\,\Nq(\gamma^{\otimes\nset n}(L))\bigr)
\le\gamma^{\otimes\nset n}(M).
\]
\end{enumerate}
\end{proposition}

\Cref{prop:ehrhard} is the case of two functions and of two sets of the Ehrhard inequality in the
form of Barthe and Huet \cite[Theorem~1, assertions~3 and~2, p.~3]{BartheHuet2008}.

\subsection{Gaussian quantiles}\label{sec:gaussian-quantile}

For a probability measure $\nu$ on $\R$ we write $F_\nu(s)=\nu((-\infty,s])$ for its distribution
function, so that $\quant\nu p=\inf\{s:p\le F_\nu(s)\}$ (\cref{def:quantile}).

\begin{lemma}\label{lem:quantile}
\begin{enumerate}[label=(\alph*)]
\item Let $\nu$ be a probability measure on $\R$. For $p\in(0,1)$ and $s\in\R$,
$\quant\nu p\le s$ if and only if $p\le F_\nu(s)$. The function $\Qnt\nu$ is nondecreasing, and
$\push\gamma{\Qnt\nu}=\nu$.
\item Let $n\in\N$ and let $\psi\colon\R^{\nset n}\to\R$ be convex and continuous. Then the law of
$\psi$ under $\gamma^{\otimes\nset n}$ has convex Gaussian quantile.
\item Let $d\in\N$ and let $M\colon\Eu d\to\R$ be continuous with $M(x)>0$ for every $x$ and
$x\mapsto\log M(x)$ convex. Then there is $f\colon\R\to\R$ with $f(z)>0$ for every $z$, $f$
nondecreasing, $f$ and $\log f$ convex, and $\push\gamma f=\push{(\gam d)}M$; and there is
$g\colon\R\to\R$ with the same properties except that $g$ is nonincreasing.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $p\in(0,1)$ the set $\{s:p\le F_\nu(s)\}$ is nonempty and bounded below, because $F_\nu$ tends
to $1$ at $+\infty$ and to $0$ at $-\infty$ and is nondecreasing; by right continuity of $F_\nu$,
$p\le F_\nu(\quant\nu p)$. If $\quant\nu p\le s$ then $p\le F_\nu(\quant\nu p)\le F_\nu(s)$, and if
$p\le F_\nu(s)$ then $\quant\nu p\le s$ by definition of the infimum. Since $\Ncdf$ is increasing with
values in $(0,1)$, $\Qnt\nu$ is nondecreasing, and
$\{z:\Qnt\nu(z)\le s\}=\{z:\Ncdf(z)\le F_\nu(s)\}$, whose $\gamma$-measure is $F_\nu(s)$ because $\Ncdf$
is the continuous increasing distribution function of $\gamma$. Two probability measures on $\R$
with the same values on all half-lines $(-\infty,s]$ coincide.

(b) Assertion (b) is due to Ehrhard \cite[Theorem~4.1, (4.1.2), p.~296]{Ehrhard1983}. Let $\nu$ be the
law of $\psi$, $x,y\in\R$, $a,b>0$ with $a+b=1$, $s_1=\Qnt\nu(x)$ and $s_2=\Qnt\nu(y)$; by (a),
$0<\Ncdf(x)\le F_\nu(s_1)$ and $0<\Ncdf(y)\le F_\nu(s_2)$. By convexity of $\psi$ the closed sublevel
sets satisfy $a\{\psi\le s_1\}+b\{\psi\le s_2\}\subseteq\{\psi\le as_1+bs_2\}$. If $F_\nu(s_1)=1$, then
$\{\psi\le s_1\}$ is the whole space, since it is closed and $\gamma^{\otimes\nset n}$ charges every
nonempty open set, and since $\{\psi\le s_2\}$ is nonempty the inclusion makes
$\{\psi\le as_1+bs_2\}$ the whole space; likewise if $F_\nu(s_2)=1$. Otherwise \cref{prop:ehrhard}(b)
and the monotonicity of $\Nq$ on $(0,1)$ give $\Ncdf(ax+by)\le F_\nu(as_1+bs_2)$. In both cases (a)
gives $\Qnt\nu(ax+by)\le as_1+bs_2$.

(c) Transport $M$ to $\R^{\nset d}$ by the coordinate isometry, which is linear and carries
$\gamma^{\otimes\nset d}$ to $\gam d$. The function $\log M$ is continuous and convex; let $\nu$ be its
law. By (b), $Q=\Qnt\nu$ is convex. Put $f=\exp\circ Q$: it is positive, nondecreasing by (a), convex
because $\exp$ is convex and nondecreasing, and $\log f=Q$ is convex. By (a), $\push\gamma Q=\nu$,
so $\push\gamma f$ is the image of $\nu$ under $\exp$, which is the law of $\exp\log M=M$. For the
second function put $g(z)=f(-z)$, which is nonincreasing, has the same convexity properties, and the
same law because $\gamma$ is symmetric.
\end{proof}

Weak convergence of probability measures on $\R$ is convergence in the topology of probability
measures in which $\nu_k\to\nu$ means $\int h\,\dd\nu_k\to\int h\,\dd\nu$ for every bounded continuous
$h$.

\begin{lemma}\label{lem:quantile-limit}
\begin{enumerate}[label=(\alph*)]
\item A probability measure $\nu$ on $\R$ has convex Gaussian quantile if and only if, for all
$z_1,z_2,s_1,s_2\in\R$ and $a,b\ge0$ with $a+b=1$, $\Ncdf(z_1)\le F_\nu(s_1)$ and
$\Ncdf(z_2)\le F_\nu(s_2)$ imply $\Ncdf(az_1+bz_2)\le F_\nu(as_1+bs_2)$.
\item If probability measures $\nu_k$ on $\R$ converge weakly to a probability measure $\nu$ and
every $\nu_k$ has convex Gaussian quantile, then $\nu$ has convex Gaussian quantile.
\item For $k\in\N$ let $P_k$ be a probability measure on $\Omega_k$ and $A_k,B_k\colon\Omega_k\to\R$
measurable. Let $\nu$ be a probability measure on $\R$ such that the laws $\push{(P_k)}{B_k}$ converge
weakly to $\nu$, the laws $\push{(P_k)}{A_k}$ have convex Gaussian quantile for all sufficiently large
$k$, and $P_k(\{\abs{A_k-B_k}\ge\varepsilon\})\to0$ for every $\varepsilon>0$. Then $\nu$ has convex
Gaussian quantile.
\item Let $\nu$ be a probability measure on $\R$ such that $\nu$ and its image under $x\mapsto-x$
have convex Gaussian quantile. Then there are $\alpha,\beta\in\R$ with $\alpha\ge0$ such that $\nu$ is
the image of $\gamma$ under $z\mapsto\alpha z+\beta$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $Q=\Qnt\nu$. (a) If $Q$ is convex and $\Ncdf(z_i)\le F_\nu(s_i)$, then $Q(z_i)\le s_i$ by
\cref{lem:quantile}(a), so $Q(az_1+bz_2)\le aQ(z_1)+bQ(z_2)\le as_1+bs_2$, and \cref{lem:quantile}(a)
gives the conclusion. Conversely apply the condition with $s_i=Q(z_i)$, for which
$\Ncdf(z_i)\le F_\nu(Q(z_i))$ holds, and translate back by \cref{lem:quantile}(a).

(c) We verify the condition of (a) for $\nu$; write $F_k$ for the distribution function of
$\push{(P_k)}{A_k}$. Two elementary inclusions give, for $u+\varepsilon\le v$,
$P_k(B_k<u)\le P_k(A_k\le v)+P_k(\abs{A_k-B_k}\ge\varepsilon)$ and
$P_k(A_k\le u)\le P_k(B_k\le v)+P_k(\abs{A_k-B_k}\ge\varepsilon)$.

First, if $\varepsilon>0$ and $\Ncdf(z)\le F_\nu(s)$, then $\Ncdf(z-\varepsilon)\le F_k(s+\varepsilon)$
for all large $k$. Indeed, put $\delta=\Ncdf(z)-\Ncdf(z-\varepsilon)>0$. The open half-line
$(-\infty,s+\varepsilon/2)$ has $\nu$-measure at least $F_\nu(s)\ge\Ncdf(z)>\Ncdf(z)-\delta/2$, so by
the lower bound for open sets under weak convergence, $P_k(B_k<s+\varepsilon/2)>\Ncdf(z)-\delta/2$
for large $k$; eventually also $P_k(\abs{A_k-B_k}\ge\varepsilon/2)<\delta/2$, and the first inclusion
gives $F_k(s+\varepsilon)>\Ncdf(z)-\delta=\Ncdf(z-\varepsilon)$.

Now let $z_i,s_i,a,b$ be as in (a) with $\Ncdf(z_i)\le F_\nu(s_i)$, and put $x=az_1+bz_2$,
$r=as_1+bs_2$. We claim $\Ncdf(x-\varepsilon)\le F_\nu(r+2\varepsilon)$ for every $\varepsilon>0$.
Otherwise let $g=\Ncdf(x-\varepsilon)-F_\nu(r+2\varepsilon)>0$. By the upper bound for closed sets
under weak convergence, $P_k(B_k\le r+2\varepsilon)<F_\nu(r+2\varepsilon)+g/2$ for large $k$. Choose
$k$ large enough for this, for the first step at $(z_1,s_1)$ and $(z_2,s_2)$, for the convexity of
the Gaussian quantile of $\push{(P_k)}{A_k}$, and for $P_k(\abs{A_k-B_k}\ge\varepsilon)<g/2$. By (a)
for $\push{(P_k)}{A_k}$ at $(z_i-\varepsilon,s_i+\varepsilon)$, and since $a+b=1$,
\[
\Ncdf(x-\varepsilon)\le F_k(r+\varepsilon)\le P_k(B_k\le r+2\varepsilon)
+P_k(\abs{A_k-B_k}\ge\varepsilon)<F_\nu(r+2\varepsilon)+g=\Ncdf(x-\varepsilon),
\]
by the second inclusion; a contradiction. Letting $\varepsilon\downarrow0$, by continuity of $\Ncdf$
and right continuity of $F_\nu$, $\Ncdf(x)\le F_\nu(r)$.

(b) The same two steps, with $\nu_k$ in place of the laws of both $A_k$ and $B_k$ and without the
closeness terms, verify the condition of (a) for $\nu$.

(d) A convex function on $\R$ is continuous, so $Q$ is continuous. For continuous $Q$,
$\nu((-\infty,u))\le\Ncdf(w)$ holds if and only if $u\le Q(w)$: if $Q(w)<u$, continuity gives
$Q(w+\varepsilon/2)<u$ for some $\varepsilon>0$, and then
$\Ncdf(w+\varepsilon/2)\le F_\nu(Q(w+\varepsilon/2))\le\nu((-\infty,u))\le\Ncdf(w)$, which is false;
if $u\le Q(w)$, then $F_\nu(x)\le\Ncdf(w)$ for every $x<u$ by \cref{lem:quantile}(a), and
$\nu((-\infty,u))=\sup_jF_\nu(u-1/(j+1))$. The distribution function of the reflected law $\nu^-$ is
$s\mapsto1-\nu((-\infty,-s))$, so $\quant{\nu^-}{\Ncdf(z)}\le s$ if and only if
$\nu((-\infty,-s))\le1-\Ncdf(z)=\Ncdf(-z)$, that is, $-s\le Q(-z)$. Hence $\Qnt{\nu^-}(z)=-Q(-z)$, and
convexity of $\Qnt{\nu^-}$ says that $Q$ is concave. So $Q(ax+by)=aQ(x)+bQ(y)$ whenever $a,b\ge0$ and
$a+b=1$. Writing $0$ as a convex combination of $z$ and $1$ for $z\le0$, $z$ as one of $1$ and $0$ for
$0<z\le1$, and $1$ as one of $z$ and $0$ for $z>1$, we get $Q(z)=Q(0)+z(Q(1)-Q(0))$ for every $z$. Put
$\beta=Q(0)$ and $\alpha=Q(1)-Q(0)\ge0$ ($Q$ is nondecreasing); by \cref{lem:quantile}(a),
$\nu=\push\gamma Q$ is the image of $\gamma$ under $z\mapsto\alpha z+\beta$.
\end{proof}

\subsection{Opposite and equal ordering}\label{sec:gaussian-ordering}

In the next lemma all integrals are integrals of $[0,\infty]$-valued functions, with $\ofr\cdot$ as
in \cref{sec:defs-conventions}; no integrability is assumed.

\begin{lemma}\label{lem:ordering}
Let $P$ be a probability measure on $\Omega$, $\mu$ a probability measure on $\R$,
$A,B\colon\Omega\to\R$ measurable, and $f,g\colon\R\to\R$ with $\push\mu f=\push PA$ and
$\push\mu g=\push PB$.
\begin{enumerate}[label=(\alph*)]
\item If $f$ is nondecreasing and $g$ is nonincreasing, then for every $k\in\R$
\begin{gather*}
\int\ofr{f+g-k}\,\dd\mu\le\int\ofr{A+B-k}\,\dd P,\\
\int\ofr{\abs{f+g-k}}\,\dd\mu\le\int\ofr{\abs{A+B-k}}\,\dd P,\\
\int\ofr{(f+g)^2}\,\dd\mu\le\int\ofr{(A+B)^2}\,\dd P.
\end{gather*}
\item If $f$ and $g$ are both nondecreasing or both nonincreasing, then
$\int\ofr{A+B-k}\,\dd P\le\int\ofr{f+g-k}\,\dd\mu$ for every $k\in\R$. If $f$ and $g$ are both
nondecreasing, then $\int\ofr{\abs{A+B}}\,\dd P\le\int\ofr{\abs{f+g}}\,\dd\mu$.
\end{enumerate}
\end{lemma}

\begin{proof}
For real $x,y,k$, $\ofr{x+y-k}$ is the Lebesgue measure of $\{s:k-y<s<x\}$; by Tonelli, for measurable
$A,B$ on any $\sigma$-finite measure space
\[
\int\ofr{A+B-k}\,\dd P=\int_\R P(\{s<A,\ k-s<B\})\,\dd s ,
\]
and likewise for $f,g$ under $\mu$ (monotone functions are measurable). The equalities of laws give
$\mu(\{f>s\})=P(\{A>s\})$ and $\mu(\{g>t\})=P(\{B>t\})$. We compare the integrands for fixed $s$.

(a) The set $U=\{f>s\}$ is an upper set and $V=\{g>k-s\}$ a lower set of $\R$. For such sets either
$U\cup V=\R$ or $U\cap V=\varnothing$, so $\mu(U\cap V)=\mu(U)+\mu(V)-1$ (truncated at $0$). Since
$P(E)+P(E')-1\le P(E\cap E')$ for every two events, $\mu(U\cap V)\le P(\{s<A,\ k-s<B\})$; integrating
in $s$ gives the first inequality. For the second, $\ofr{\abs w}=\ofr w+\ofr{-w}$, and
$\ofr{-(x+y-k)}=\ofr{(-y)+(-x)-(-k)}$; the functions $-g$ and $-f$ are nondecreasing and nonincreasing
and have the laws of $-B$ and $-A$, so the first inequality applies to both summands. For the third,
for every real $x$
\[
\ofr{x^2}=\int_{(0,\infty)}2\bigl(\ofr{x-u}+\ofr{-x-u}\bigr)\,\dd u ,
\]
as one sees for $x\ge0$ by computing $\int_0^x2(x-u)\,\dd u$ and for $x<0$ by symmetry. Insert this for
$x=f+g$ and $x=A+B$, exchange the order of integration (Tonelli), and apply the first inequality at
level $u$ to $(f,g)$ and $(A,B)$ and to $(-g,-f)$ and $(-B,-A)$.

(b) Now $\{f>s\}$ and $\{g>k-s\}$ are both upper sets or both lower sets, hence nested, so
$\mu(\{f>s\}\cap\{g>k-s\})=\min(P(\{A>s\}),P(\{B>k-s\}))\ge P(\{s<A,\ k-s<B\})$. Integrating in $s$
gives the first claim. For the second write $\ofr{\abs w}=\ofr{w-0}+\ofr{-w-0}$ and apply the first
claim at $k=0$ to $(f,g)$, both nondecreasing, and to $(-f,-g)$, both nonincreasing, which have the
laws of $-A$ and $-B$.
\end{proof}

\section{Scalar control and the total variation bound}\label{sec:recovery}

This section proves \cref{thm:total-variation}. For a weight $W$ of the input with $0\le W\le1$ and
$0<\E W<1$, both weighted
densities $\lik W$ and $\lik{1-W}$, whose sum is $\marg$, are positive and log-convex. When the mean is
zero or one the corresponding centred posterior vanishes. By \cref{lem:quantile}(c) and
\cref{lem:ordering} the two weighted densities are compared with a nondecreasing and a nonincreasing
log-convex function on the line whose sum is close to $1$, and an elementary estimate for such pairs
(\cref{lem:scalar}) bounds the posterior term of \cref{lem:density}(f) (\cref{prop:event}). A random
sign of a Gaussian projection then turns the bounds for events into a bound for every
Hilbert-valued target of norm at most one (\cref{lem:recovery-signs}). The estimates for weights under a divergence in
\cref{prop:event}(b)--(e) serve the later sections.

\subsection{Monotone log-convex pairs}\label{sec:recovery-scalar}

\begin{lemma}\label{lem:scalar}
\begin{enumerate}[label=(\alph*)]
\item Let $H\colon\R\to\R$ be convex, let $\abs{H-1}$ be $\gamma$-integrable and
$\int\abs{H-1}\,\dd\gamma\le\eta$. Then $\abs{(H(y)-H(x))/(y-x)}\le5832\eta$ whenever
$-1\le x<y\le1$, and $\abs{H(z)-1}\le16038\eta$ whenever $\abs z\le1$.
\item Let $f\colon\R\to\R$ be positive with $\log f$ convex. Then for all $x,h\in\R$,
$(f(x+h)-f(x))^2\le f(x+h)\bigl(f(x+h)-2f(x)+f(x-h)\bigr)$.
\item Let $f,g\colon\R\to\R$ be positive, with $f$ nondecreasing and $g$ nonincreasing, and $f$, $g$,
$\log f$, $\log g$ convex. Let $f$ and $\abs{f+g-1}$ be $\gamma$-integrable, $p=\int f\,\dd\gamma$, and
$\int\abs{f+g-1}\,\dd\gamma\le\eta$. Then for every $z\in\R$
\[
\abs{f(z)-p}\le60000\bigl(\sqrt{p\eta}+\eta\bigr)(1+\abs z)+\pos{f(z)+g(z)-1}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $H$ is continuous, being convex on $\R$. Since $\Npdf\ge\Npdf(3)\ge1/729$ on $[-3,3]$,
$\gamma([a,b])\ge(b-a)/729$ for $-3\le a\le b\le3$. Let $b\ge a+1/2$. If
$m_{a,b}=\min_{[a,b]}\abs{H-1}$, which the continuous function $\abs{H-1}$ attains, then
$m_{a,b}/1458\le m_{a,b}\gamma([a,b])\le\int_{[a,b]}\abs{H-1}\,\dd\gamma\le\eta$; so some
$z\in[a,b]$ has $\abs{H(z)-1}\le1458\eta$. Choose such points $a\in[-3,-2]$, $a'\in[-3/2,-1]$,
$b'\in[1,3/2]$ and $b\in[2,3]$. The secant slopes over $[a,a']$ and $[b',b]$ are bounded in absolute
value by $2\cdot1458\eta/(1/2)=5832\eta$. For a convex function the slope over $[x_1,x_2]$ is at most
that over $[y_1,y_2]$ when $x_1\le y_1$, $x_2\le y_2$; so every slope over a subinterval of
$[a',b']\supseteq[-1,1]$ lies between the slopes over $[a,a']$ and $[b',b]$, which gives the first
claim. For $\abs z\le1$ with $z<b'$, the slope over $[z,b']$ is bounded by $5832\eta$ and
$b'-z\le5/2$, so $\abs{H(z)-1}\le1458\eta+5832\eta\cdot5/2=16038\eta$. For $z=b'$, use the original
bound $1458\eta$.

(b) Log-convexity at the midpoint of $x-h$ and $x+h$ gives $f(x)^2\le f(x-h)f(x+h)$, and
$(f(x+h)-f(x))^2-f(x+h)(f(x+h)-2f(x)+f(x-h))=f(x)^2-f(x-h)f(x+h)$.

(c) Put $H=f+g$, which is convex, so (a) applies. Write $\Delta_f=f(\tfrac12)-2f(0)+f(-\tfrac12)$
and likewise $\Delta_g$; both are nonnegative by (b), and $\Delta_f+\Delta_g$ is the second difference
of $H$, which by (a) at the points $-\tfrac12,0,\tfrac12$ is at most $5832\eta$; hence
$\Delta_f\le5832\eta$. Since $f$ is nondecreasing and positive,
$p\ge\int_{[1/2,3]}f\,\dd\gamma\ge f(\tfrac12)\gamma([\tfrac12,3])\ge f(\tfrac12)\cdot5/1458$, so
$f(\tfrac12)\le292p$. Put $\sigma=2(f(\tfrac12)-f(0))\ge0$. By (b) with $x=0$, $h=\tfrac12$,
$\sigma^2\le4f(\tfrac12)\Delta_f\le4\cdot292p\cdot5832\eta\le3000^2p\eta$, so
$\sigma\le3000\sqrt{p\eta}$. Since $\Delta_f\ge0$, $2(f(0)-f(-\tfrac12))\le\sigma$.

We claim that for every $x$
\[
\abs{f(x)-f(0)}\le\pos{f(x)+g(x)-1}+16038\eta+(5832\eta+\sigma)+(5832\eta+\sigma)\abs x .
\]
For $0\le x\le\tfrac12$ this follows from $f(0)\le f(x)\le f(\tfrac12)$, and for
$-\tfrac12\le x<0$ from $f(-\tfrac12)\le f(x)\le f(0)$. For $x<-\tfrac12$, $f(x)\le f(0)$ and
convexity of $f$ bounds $(f(0)-f(x))/(-x)$ by the slope $2(f(0)-f(-\tfrac12))\le\sigma$. For
$x>\tfrac12$, $f(x)\ge f(0)$; adjacent slopes of the convex function $g$ give
$g(x)\ge g(\tfrac12)+2(g(\tfrac12)-g(0))(x-\tfrac12)$, and since the slope of $H$ over
$[0,\tfrac12]$ is at least $-5832\eta$ by (a), $-2(g(\tfrac12)-g(0))\le5832\eta+\sigma$. With
$\abs{H(\tfrac12)-1}\le16038\eta$,
\[
f(x)-f(0)\le\pos{H(x)-1}+\bigl(1-H(\tfrac12)\bigr)+\bigl(f(\tfrac12)-f(0)\bigr)
+(5832\eta+\sigma)(x-\tfrac12),
\]
which is at most the claimed bound.

Integrating the claim against $\gamma$, with $\int\pos{H-1}\,\dd\gamma\le\eta$ and
$\int\abs z\,\dd\gamma\le1$, gives $\abs{f(0)-p}\le\eta+16038\eta+2(5832\eta+\sigma)$. Adding this to
the claim at $z$ and using $\sigma\le3000\sqrt{p\eta}$ gives the assertion, since
$2\cdot16038+3\cdot5832+1\le60000$ and $3\cdot3000\le60000$.
\end{proof}

\subsection{Events and weights}\label{sec:recovery-event}

In the next proposition $P$ is a probability measure on $\Omega$, $X\colon\Omega\to\Eu d$ is
measurable, $\lik W=\lik W^{P,X}$ and $\marg=\marg^{P,X}$. For a function $\psi\colon\R\to\R$ we say
that $\psi$ \emph{dominates the square} if $(s-1)^2/4\le\psi(s)$ for $0<s\le2$ and $s/8\le\psi(s)$
for $s\ge2$; by \cref{lem:divergence}(b), $\psim$ and $\psip$ dominate the square.

\begin{proposition}\label{prop:event}
Let $d\in\N$.
\begin{enumerate}[label=(\alph*)]
\item For every measurable $E\subseteq\Omega$, with $p=\int\ind E\,\dd P$,
\[
\int\frac{(\lik{\ind E}-p\marg)^2}{\marg}\,\dd\gam d\le2^{40}\int\abs{\marg-1}\,\dd\gam d .
\]
\item Let $M,N\colon\Eu d\to\R$ be continuous and $\gam d$-integrable, with $M,N>0$ everywhere,
$\log M$ and $\log N$ convex, and $\int(M+N)\,\dd\gam d=1$; let $\psi$ dominate the square with
$\psi\circ(M+N)$ integrable for $\gam d$, let $D\in\R$ with $\int\abs{M+N-1}\,\dd\gam d\le D$, and put
$p=\int M\,\dd\gam d$. Then there are measurable $f,e\colon\R\to\R$ with $\push\gamma f=\push{(\gam d)}M$,
$0\le e\le2$ everywhere, $\int e^2\,\dd\gamma\le32\int\psi(M+N)\,\dd\gam d$, and
\[
\abs{\min(f(z),2)-p}\le60000\bigl(\sqrt{pD}+D\bigr)(1+\abs z)+e(z)\qquad(z\in\R).
\]
\item Under the hypotheses of (b),
\[
\int\bigl(\min(M,2)-p\bigr)^2\dd\gam d\le16\cdot60000^2\,(pD+D^2)+64\int\psi(M+N)\,\dd\gam d .
\]
\item Let $W\colon\Omega\to\R$ be measurable with $0\le W\le1$ everywhere, let $\psi$ be measurable
and dominate the square, let $\psi\circ\marg$ be $\gam d$-integrable, and let
$J=\int\psi(\marg)\,\dd\gam d\le1/64$. Then, with $c=\int W\,\dd P$,
\[
\int\frac{\lik{W-c}^2}{\marg}\,\dd\gam d\le2^{41}\bigl(c\sqrt J+J\bigr).
\]
\item In a shift model let $\psi$ be measurable and dominate the square, let $\psi\circ\marg$ be
$\gam d$-integrable and $J=\int\psi(\marg)\,\dd\gam d\le1/64$, and let $w\colon\alpha\to\R$ be
measurable with $0\le w\le1$. Then $\Rec{w\circ T}Y\le2^{41}\bigl((\int w\circ T\,\dd P)\sqrt J+J\bigr)$.
\end{enumerate}
\end{proposition}

\begin{proof}
We use three elementary inequalities for reals $0\le M\le S$, $S>0$, $0\le p\le1$:
$(M-pS)^2/S\le S$; $(M-pS)^2/S\le4(\min(M,2)-p)^2+4\abs{S-1}$, which for $S\le2$ follows from
$(M-pS)^2/S=S(M/S-p)^2\le2(M/S-p)^2$ and $(M/S-M)^2=(M/S)^2(1-S)^2\le\abs{S-1}$, and for $S>2$ from the
first inequality and $S\le4(S-1)$; and, if $\psi$ dominates the square,
$(M-pS)^2/S\le4(\min(M,2)-p)^2+16\psi(S)$, which for $S>2$ follows from the first inequality and
$S\le8\psi(S)$, for $S<1/2$ from $\psi(S)\ge1/16$, and for $1/2\le S\le2$ from $\min(M,2)=M$,
$(M-pS)^2\le2(M-p)^2+2(S-1)^2$ and $S\ge1/2$.

(a) Let $\Delta=\int\abs{\marg-1}\,\dd\gam d$, $M=\lik{\ind E}$ and $M'=\lik{\ind{E^c}}$, so that
$M+M'=\marg$, $M,M'\ge0$, $\int\marg\,\dd\gam d=1$, $0\le p\le1$ and the complement has mass $1-p$. If
$\Delta\ge1$, the first elementary inequality bounds the integral by $\int\marg\,\dd\gam d=1\le\Delta$.
If $p=0$, then $M=0$ by \cref{lem:density}(d); if $p=1$, then $M'=0$ and $M=\marg$; in both cases the
integrand vanishes. Otherwise $M$ and $M'$ are positive, continuous and log-convex by
\cref{lem:density}(b),(c); let $f$ (nondecreasing) and $g$ (nonincreasing) be the representatives of
\cref{lem:quantile}(c) with $\push\gamma f=\push{(\gam d)}M$ and $\push\gamma g=\push{(\gam d)}{M'}$. By
\cref{lem:ordering}(a) with $k=1$, $\int\abs{f+g-1}\,\dd\gamma\le\Delta$, and the equality of laws gives
$\int f\,\dd\gamma=\int M\,\dd\gam d=p$. By \cref{lem:scalar}(c) with $\eta=\Delta$,
$\abs{f-p}\le u+b$ with $u(z)=60000(\sqrt{p\Delta}+\Delta)(1+\abs z)$ and $b=\pos{f+g-1}$. Since
$\abs{\min(f,2)-p}\le\min(\abs{f-p},2)$, we get $(\min(f,2)-p)^2\le(u+\min(b,2))^2\le2u^2+4b$; and
$u(z)^2\le8\cdot60000^2\Delta(1+z^2)$ because $(\sqrt{p\Delta}+\Delta)^2\le4\Delta$ for $\Delta\le1$ and
$(1+\abs z)^2\le2(1+z^2)$. Integrating with $\int z^2\,\dd\gamma=1$,
$\int(\min(f,2)-p)^2\,\dd\gamma\le(32\cdot60000^2+4)\Delta$, and the left side equals
$\int(\min(M,2)-p)^2\,\dd\gam d$. The second elementary inequality then gives the bound
$4(32\cdot60000^2+4)\Delta+4\Delta\le2^{40}\Delta$.

(b) Let $f$ and $g$ be the representatives of $M$ and $N$ from \cref{lem:quantile}(c), and put
$e=\min(\pos{f+g-1},2)$. As in (a), $\int\abs{f+g-1}\,\dd\gamma\le D$, $\int f\,\dd\gamma=p$, and
$\abs{f(z)-p}\le60000(\sqrt{pD}+D)(1+\abs z)+\pos{f(z)+g(z)-1}$. If $\pos{f+g-1}\le2$ at $z$ this is the
claim, because $\abs{\min(f,2)-p}\le\abs{f-p}$; otherwise $e(z)=2\ge\abs{\min(f(z),2)-p}$ since
$0<\min(f,2)\le2$ and $0\le p\le1$. For the square of $e$: for real $y$, with $y'=\min(\pos y,2)$,
$y'^2=\int_0^{y'}2(y'-u)\,\dd u\le\int_{(0,2]}2\ofr{y-u}\,\dd u$. With $y=f+g-1$, Tonelli and
\cref{lem:ordering}(a) at the levels $1+u$ give
\[
\int e^2\,\dd\gamma\le\int\Bigl(\int_{(0,2]}2\ofr{M+N-(1+u)}\,\dd u\Bigr)\dd\gam d .
\]
For $s>0$ the inner integral at $s$ is at most $(s-1)^2\le4\psi(s)$ if $s\le2$ and at most
$4(s-1)\le32\psi(s)$ if $s\ge2$; hence $\int e^2\,\dd\gamma\le32\int\psi(M+N)\,\dd\gam d$.

(c) Put $A=60000(\sqrt{pD}+D)$. By (b), $(\min(f,2)-p)^2\le2A^2(1+\abs z)^2+2e^2$. Integrate:
$\int(1+\abs z)^2\,\dd\gamma\le\int(2+2z^2)\,\dd\gamma=4$, $A^2\le2\cdot60000^2(pD+D^2)$, and the integral
of $(\min(f,2)-p)^2$ against $\gamma$ equals that of $(\min(M,2)-p)^2$ against $\gam d$.

(d) $\lik{W-c}=\lik W-c\marg$. Put $M=\lik W$ and $N=\lik{1-W}$, so $M+N=\marg$ and $0\le c\le1$. If
$c=0$ then $M=0$, and if $c=1$ then $N=0$ and $M=\marg$, by \cref{lem:density}(d); the integrand
vanishes. Otherwise $M,N$ satisfy the hypotheses of (b) by \cref{lem:density}(b),(c), and
\cref{lem:divergence}(c) gives $\int\abs{\marg-1}\,\dd\gam d\le2\sqrt J+8J\le3\sqrt J$, since
$\sqrt J\le1/8$. Part (c) with $D=3\sqrt J$ and the third elementary inequality give
\[
\int\frac{(M-c\marg)^2}{\marg}\,\dd\gam d\le4\cdot16\cdot60000^2(3c\sqrt J+9J)+4\cdot64J+16J
\le2^{41}(c\sqrt J+J).
\]

(e) By \cref{lem:density}(f), $\Rec{w\circ T}Y=\int(\lik W-c\marg)^2/\marg\,\dd\gam d$ with
$W=w\circ T$ and $X=\chi\circ T$, and (d) applies.
\end{proof}

\subsection{Random signs and Hilbert-valued targets}\label{sec:recovery-hilbert}

Write $c_\gamma=\int\abs t\,\dd\gamma(t)$ and, for $u,\xi$ in a Euclidean space,
$\sigma_\xi(u)=2\cdot\ind{(0,\infty)}(\inner u\xi)-1$, which is $1$ if $\inner u\xi>0$ and $-1$ otherwise. For a real inner product space $H$, $k\in\N$ and an orthonormal family $e=(e_j)_{j<k}$ in $H$, let
$c_e\colon H\to\Eu k$ be the continuous linear map $c_e(v)=(\inner{e_j}v)_{j<k}$.

\begin{lemma}\label{lem:recovery-signs}
Let $m\in\N$ and let $P$ be a probability measure on $\Omega$.
\begin{enumerate}[label=(\alph*)]
\item $c_\gamma^2=2/\pi$. For $v,e\in\Eu m$ with $\nrm v=1$,
$\int\sigma_\xi(v)\inner e\xi\,\dd\gam m(\xi)=c_\gamma\inner ve$.
\item Let $V\colon\Omega\to\Eu m$ be measurable with $\nrm{V(\omega)}=1$ for every $\omega$, and let
$b\colon\Omega\to\R$ be measurable and integrable. Then
\[
c_\gamma^2\Bigl\lVert\int b\,V\,\dd P\Bigr\rVert^2\le\int\Bigl(\int\sigma_\xi(V(\omega))\,b(\omega)\,
\dd P(\omega)\Bigr)^2\dd\gam m(\xi).
\]
\item Let $d,k\in\N$, $X\colon\Omega\to\Eu d$ measurable, and $V\colon\Omega\to\Eu{k+1}$ measurable
with $\nrm{V(\omega)}=1$ for every $\omega$, and let $\marg=\marg^{P,X}$. Then
\[
\sum_{j<k}\int\frac{\bigl(\int V(\omega)_j\,(\lr{X(\omega)}(y)-\marg(y))\,\dd P(\omega)\bigr)^2}{\marg(y)}
\,\dd\gam d(y)\le\frac{2^{42}}{c_\gamma^2}\int\abs{\marg-1}\,\dd\gam d .
\]
\item Let $H$ be a real inner product space, $Q$ a measure on $\Omega$, $U\colon\Omega\to H$ strongly
measurable and $B\in\R$, and suppose that $\sum_{j<k}\int\inner{e_j}{U}^2\,\dd Q\le B$ for every
$k\in\N$ and every orthonormal family $(e_j)_{j<k}$ in $H$. Then $\int\nrm U^2\,\dd Q\le B$.
\item In a shift model, let $H$ be a real Hilbert space and $v\colon\alpha\to H$ measurable such that
$v\circ T$ is strongly measurable and $\nrm{v(T(\omega))}\le1$ for every $\omega$. Then
\[
\int\Bigl\lVert\cE{v\circ T}Y-\int v\circ T\,\dd P\Bigr\rVert^2\dd P\le\frac{2^{42}}{c_\gamma^2}
\int\abs{\marg-1}\,\dd\gam d .
\]
\item Let $H$ be a real inner product space, $k\in\N$ and $e=(e_j)_{j<k}$ orthonormal in $H$. Then
$\nrm{c_e(v)}\le\nrm v$ for every $v\in H$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $\int_0^\infty te^{-t^2/2}\,\dd t=1$, $c_\gamma=2(2\pi)^{-1/2}$ and $c_\gamma^2=2/\pi$. Put
$e'=e-\inner ve\,v$, so that $\inner{e'}v=0$. Since $\sigma_\xi(v)\inner v\xi=\abs{\inner v\xi}$, the
integrand equals $\inner ve\abs{\inner v\xi}+\sigma_\xi(v)\inner{e'}\xi$. The reflection $R$ in the
hyperplane orthogonal to $e'$ (the identity if $e'=0$) preserves $\gam m$, fixes $v$ and sends $e'$ to
$-e'$, so the second term changes sign under $\xi\mapsto R\xi$ and has integral $0$. The law of
$\inner v\xi$ under $\gam m$ is that of $\nrm vt=t$ under $\gamma$, so the first term has integral
$c_\gamma\inner ve$.

(b) Let $F(\xi)=\int\sigma_\xi(V)\,b\,\dd P$; then $\abs F\le\int\abs b\,\dd P$, and $F$ is measurable.
Let $n=\int bV\,\dd P$; if $n=0$ there is nothing to prove. Otherwise let $e=n/\nrm n$. The function
$(\xi,\omega)\mapsto\sigma_\xi(V(\omega))b(\omega)\inner e\xi$ is bounded by
$\abs{\inner e\xi}\abs{b(\omega)}$, hence integrable for $\gam m\otimes P$, and by Fubini and (a)
$\int F(\xi)\inner e\xi\,\dd\gam m=\int b\,c_\gamma\inner{V}{e}\,\dd P=c_\gamma\inner ne=c_\gamma\nrm n$.
Since $\int\inner e\xi^2\,\dd\gam m=\nrm e^2=1$, the Cauchy--Schwarz inequality
$(\int F\varphi)^2\le\int F^2$ for $\int\varphi^2=1$ gives the claim.

(c) Fix $y$ and put $b(\omega)=\lr{X(\omega)}(y)-\marg(y)$, which is measurable, integrable, and
satisfies $\int b\,\dd P=0$ and $\int\abs b\,\dd P\le2\marg(y)$. The sum over $j<k$ of
$(\int V_jb\,\dd P)^2$ is at most $\nrm{\int bV\,\dd P}^2$, since the coordinates of the Bochner integral
are the integrals of the coordinates; by (b),
$c_\gamma^2\sum_{j<k}(\int V_jb\,\dd P)^2\le\int F_y(\xi)^2\,\dd\gam{k+1}(\xi)$ with
$F_y(\xi)=\int\sigma_\xi(V)\,b\,\dd P$. For $E_\xi=\{\omega:\inner{V(\omega)}\xi>0\}$ we have
$\sigma_\xi(V)=2\ind{E_\xi}-1$, so $\int b\,\dd P=0$ and the definitions give
$F_y(\xi)=2\bigl(\lik{\ind{E_\xi}}(y)-P(E_\xi)\marg(y)\bigr)$. All integrands are bounded by multiples
of $\marg$: $\abs{F_y(\xi)}\le2\marg(y)$ and $\abs{\int V_jb\,\dd P}\le2\marg(y)$, so
$F_y(\xi)^2/\marg(y)\le4\marg(y)$, which is integrable for $\gam d\otimes\gam{k+1}$. Divide by $\marg(y)$,
integrate in $y$, exchange the order (Fubini) and apply \cref{prop:event}(a) to the event $E_\xi$ for
each $\xi$:
\[
\sum_{j<k}\int\frac{(\int V_jb\,\dd P)^2}{\marg}\,\dd\gam d\le\frac1{c_\gamma^2}\int\Bigl(\int
\frac{F_y(\xi)^2}{\marg(y)}\,\dd\gam d(y)\Bigr)\dd\gam{k+1}(\xi)\le\frac{4\cdot2^{40}}{c_\gamma^2}
\int\abs{\marg-1}\,\dd\gam d .
\]

(d) The empty family gives $B\ge0$. If $\nrm U^2$ is not $Q$-integrable, its integral is $0\le B$.
Otherwise let $s_n$ be simple functions with $s_n\to U$ pointwise, let $K_n$ be the span of the finite
range of $s_n$, with an orthonormal basis $(b^{(n)}_j)_j$, and put
$g_n=\sum_j\inner{b^{(n)}_j}U^2$, the squared norm of the orthogonal projection of $U$ onto $K_n$. By
Bessel's inequality $0\le g_n\le\nrm U^2$. Since $s_n(\omega)\in K_n$ and the projection is the nearest
point of $K_n$, $\sqrt{g_n(\omega)}\ge\nrm{U(\omega)}-\nrm{U(\omega)-s_n(\omega)}$; hence
$g_n\to\nrm U^2$ pointwise. Dominated convergence with the dominating function $\nrm U^2$ gives
$\int g_n\,\dd Q\to\int\nrm U^2\,\dd Q$, and $\int g_n\,\dd Q\le B$ for every $n$ by hypothesis.

(e) Let $Z=\cE{v\circ T}Y$ and $U=Z-\int v\circ T\,\dd P$, which is strongly measurable. We verify the
hypothesis of (d) with $B=2^{42}c_\gamma^{-2}\int\abs{\marg-1}\,\dd\gam d$.
Let $(e_j)_{j<k}$ be orthonormal in $H$. Put $w_j(\tau)=\max(-1,\min(1,\inner{e_j}{v(\tau)}))$; then
$w_j$ is measurable, $\abs{w_j}\le1$, and $w_j(T(\omega))=\inner{e_j}{v(T(\omega))}$ because
$\abs{\inner{e_j}{v(T(\omega))}}\le\nrm{v(T(\omega))}\le1$. The continuous linear functional
$\inner{e_j}{\cdot}$ commutes with the conditional expectation and with the Bochner integral, so
$\inner{e_j}{U}=\cE{w_j\circ T}Y-\int w_j\circ T\,\dd P$ almost everywhere, and \cref{lem:density}(f)
gives
\[
\int\inner{e_j}U^2\,\dd P=\int\frac{(\lik{w_j\circ T}-c_j\marg)^2}{\marg}\,\dd\gam d
=\int\frac{\bigl(\int w_j(T)\,(\lr X(y)-\marg(y))\,\dd P\bigr)^2}{\marg(y)}\,\dd\gam d(y),
\]
with $c_j=\int w_j\circ T\,\dd P$ and $X=\chi\circ T$. Let $\tilde V(\omega)\in\Eu{k+1}$ have the
coordinates $\inner{e_j}{v(T(\omega))}$ for $j<k$ and $\bigl(1-\sum_{j<k}\inner{e_j}{v(T(\omega))}^2\bigr)^{1/2}$
in the last place. By (f) and $\nrm{v(T(\omega))}\le1$ the radicand is nonnegative, so $\nrm{\tilde V}=1$; and
$\tilde V$ is measurable, being a continuous function of $v\circ T$. Since $\tilde V_j=w_j\circ T$ for
$j<k$, (c) bounds $\sum_{j<k}\int\inner{e_j}U^2\,\dd P$ by $B$.

(f) $\nrm{c_e(v)}^2=\sum_j\inner{e_j}v^2\le\nrm v^2$ by Bessel's inequality.
\end{proof}

\begin{proof}[Proof of \cref{thm:total-variation}]
Target data are a shift model with $T=(X,V)$, which is measurable, $\chi$ the first projection, and
$v$ the second projection, which is measurable with $v\circ T=V$ strongly measurable and of norm at
most $1$. By \cref{lem:recovery-signs}(e), $\Rec VY\le2^{42}c_\gamma^{-2}\int\abs{\marg-1}\,\dd\gam d$.
By \cref{lem:divergence}(a), $\int\abs{\marg-1}\,\dd\gam d=2\,\TV(\push PY,\gam d)$, and by
\cref{lem:recovery-signs}(a), $c_\gamma^{-2}=\pi/2$. Hence $\Rec VY\le2^{42}\pi\,\TV(\push PY,\gam d)$.
\end{proof}

\section{Gaussian correlation and Gaussian rotation}\label{sec:correlation}

This section collects two facts about the standard Gaussian measure that are used only in
\cref{sec:posterior}. The first is the Gaussian correlation inequality for closed origin-symmetric
convex sets (\cref{prop:correlation}), proved by Royen \cite[Section~2, Theorem~1, p.~3, with
$\alpha=1/2$, and Section~1, (1.1) and (1.2)]{Royen2014}. The second (\cref{lem:rotation}) bounds
the distance of a bounded function from the affine function $\Aff f$ of
\cref{def:correlation-projection} in $L^2(\gam d)$ by a two-point expression in rotated Gaussian
coordinates. In \cref{sec:posterior} the correlation inequality is applied to sublevel sets in the
rotated coordinates, and the two facts together bound the affine approximation error of posterior
means.

\subsection{The correlation inequality}\label{sec:correlation-inequality}

\begin{proposition}\label{prop:correlation}
Let $d\in\N$ and let $K,L\subseteq\Eu d$ be closed convex sets such that $-x\in K$ for every $x\in K$
and $-x\in L$ for every $x\in L$. Then
\[
\gam d(K)\,\gam d(L)\le\gam d(K\cap L).
\]
\end{proposition}

\subsection{Rotation and the affine projection}\label{sec:correlation-rotation}

\begin{definition}\label{def:correlation-projection}
Let $d\in\N$. For $f\colon\Eu d\to\R$ and $y\in\Eu d$ put
\[
\Aff f(y)=\int f\,\dd\gam d+\Bigl\langle\int f(x)\,x\,\dd\gam d(x),\,y\Bigr\rangle .
\]
\end{definition}

\begin{lemma}\label{lem:rotation}
Let $d\in\N$, let $f\colon\Eu d\to\R$ be measurable and $C\in\R$ with $\abs{f(y)}\le C$ for every $y$.
\begin{enumerate}[label=(\alph*)]
\item $\displaystyle\int(f-\Aff f)^2\dd\gam d=\int f^2\dd\gam d-\Bigl(\int f\,\dd\gam d\Bigr)^2
-\Bigl\lVert\int f(x)\,x\,\dd\gam d(x)\Bigr\rVert^2$, and
$\nrm{\int f(x)\,x\,\dd\gam d(x)}^2\le\int f^2\dd\gam d$.
\item Let $c\colon\Eu d\to\R$ be measurable and $C'\in\R$ with $\abs{c(u)}\le C'$ for every $u$, and
write $y_\pm(u,z)=2^{-1/2}(u\pm z)$ for $u,z\in\Eu d$. Then
\[
\int(f-\Aff f)^2\dd\gam d\le\int\bigl(f(y_+(u,z))+f(y_-(u,z))-c(u)\bigr)^2
\dd(\gam d\otimes\gam d)(u,z).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write $\gamma'=\gam d$, $a=\int f\,\dd\gamma'$ and $v=\int f(x)\,x\,\dd\gamma'(x)$; both integrals exist
because $f$ is bounded and $\gamma'$ has a first moment. Since integration commutes with the inner
product, $\int\inner vyf(y)\,\dd\gamma'(y)=\inner vv=\nrm v^2$, and $\int\inner vy\,\dd\gamma'(y)=0$,
$\int\inner vy^2\dd\gamma'(y)=\nrm v^2$ because $\inner v\cdot$ has the law $\gaussR0{\nrm v^2}$ under
$\gamma'$. Expanding
$(f-a-\inner v\cdot)^2=f^2+a^2+\inner v\cdot^2+2a\inner v\cdot-2af-2\inner v\cdot f$ and integrating
gives $\int f^2+a^2+\nrm v^2-2a^2-2\nrm v^2$, which is the identity. The left-hand side is nonnegative,
which gives the inequality.

(b) Write $\ell_i(y)=y_i$ for $i<d$, $\pi_1(u,z,z')=2^{-1/2}(u+z)$ and $\pi_2(u,z,z')=2^{-1/2}(u+z')$,
and for $g\in L^2(\gam d)$ put
\[
Q_1(g)=\nrm g^2-\inner1g^2-\sum_{i<d}\inner{\ell_i}g^2,\qquad
Q_2(g)=\nrm{g\circ y_++g\circ y_-}^2-4\inner{g\circ\pi_1}{g\circ\pi_2},
\]
with the norms and inner products of $L^2$ of $\gam d$, $\gam d\otimes\gam d$ and $\gam d^{\otimes3}$.
Since $y_\pm$, $\pi_1$ and $\pi_2$ carry these product measures to $\gam d$, $Q_1$ and $Q_2$ are well
defined and continuous on $L^2(\gam d)$. For a finite exponential sum $g=\sum_ka_ke^{\inner{t_k}\cdot}$
the Gaussian integrals of products of exponentials give, with $c_k=a_ke^{\nrm{t_k}^2/2}$ and
$x_{kl}=\inner{t_k}{t_l}$,
\[
Q_2(g)-Q_1(g)=\sum_{k,l}c_kc_l\,\phi(x_{kl}),\qquad
\phi(x)=e^x+3+x-4e^{x/2}=\sum_{n\ge2}\bigl(1-4\cdot2^{-n}\bigr)\frac{x^n}{n!},
\]
so that $Q_2(g)-Q_1(g)=\sum_{n\ge2}\bigl(1-4\cdot2^{-n}\bigr)\frac1{n!}\sum_{k,l}c_kc_l\,x_{kl}^n$ is
a convergent series of nonnegative terms, because every matrix $(x_{kl}^n)_{k,l}$ is positive
semidefinite as an entrywise power of a Gram matrix. The exponential sums are dense in
$L^2(\gam d)$. Indeed, let $h$ be orthogonal to every $e^{\inner t\cdot}$ and let $\mu_\pm$ be the finite
measures with densities $h^\pm=\max(\pm h,0)$ with respect to $\gam d$. For each $t$ the images of
$\mu_+$ and $\mu_-$ under $x\mapsto\inner xt$ have the same moment generating function, finite on
$\R$, and the same total mass, its value at $0$. Hence their complex moment generating functions agree
on the imaginary axis, the two images coincide, and the measures $\mu_\pm$, which have the same
images under every linear functional, are equal; so $h=0$. By continuity $Q_1\le Q_2$ on
$L^2(\gam d)$. For the bounded measurable $f$, (a) gives $Q_1(f)=\int(f-\Aff f)^2\dd\gam d$. With
$D(u,z)=f(y_+(u,z))+f(y_-(u,z))$, Fubini's theorem and the symmetry $z\mapsto-z$ of $\gam d$ give
$\int f\circ\pi_1\cdot f\circ\pi_2\,\dd\gam d^{\otimes3}=\frac14\int(\int D(u,z)\,\dd\gam d(z))^2\dd\gam d(u)$,
so that
\[
Q_2(f)=\int\Bigl(\int D(u,z)^2\dd\gam d(z)-\Bigl(\int D(u,z)\,\dd\gam d(z)\Bigr)^2\Bigr)\dd\gam d(u).
\]
For each $u$ the inner difference is at most $\int(D(u,z)-c(u))^2\dd\gam d(z)$, because
$\int g^2-(\int g)^2=\int(g-c_0)^2-(\int g-c_0)^2$ for a probability measure, a bounded measurable $g$
and $c_0\in\R$; integrating in $u$ and using $Q_1(f)\le Q_2(f)$ gives the claim.
\end{proof}

\section{Posterior means and affine maps}\label{sec:posterior}

This section proves \cref{thm:affine}. The posterior mean of a bounded real function of the input is
a ratio $\lik w/\marg$ (\cref{lem:density}(f)). For the posterior probability of an event, numerator
and complement are convex functions of the observation, and \cref{prop:correlation} and
\cref{lem:rotation} bound its distance in $L^2(\gam d)$ from its affine projection
(\cref{lem:posterior-event}). The random signs of \cref{lem:recovery-signs} pass from events to
finitely many coordinates of a vector target (\cref{lem:posterior-coordinates}), and a change of
measure on the region $\marg\le2$ together with the radial retraction gives the bound for a
Hilbert-valued target (\cref{prop:near-affine}).

Throughout, $P$ is a probability measure on $\Omega$ and $X\colon\Omega\to\Eu d$ is measurable, and
$\lik w=\lik w^{P,X}$, $\marg=\marg^{P,X}$. Domination of the square by a function $\psi\colon\R\to\R$
is as in \cref{sec:recovery-event}; by \cref{lem:divergence}(b) the functions $\psim$ and $\psip$
dominate the square, and every such $\psi$ is nonnegative on $(0,\infty)$.

\begin{definition}\label{def:posterior-mean}
For $\omega\in\Omega$, $y\in\Eu d$ and $w\colon\Omega\to\R$ put
\[
p_\omega(y)=\frac{\lr{X(\omega)}(y)}{\marg(y)},\qquad q_w(y)=\frac{\lik w(y)}{\marg(y)},\qquad
K_y(\omega)=p_\omega(y)-\int p_\omega\,\dd\gam d-\int\inner yxp_\omega(x)\,\dd\gam d(x).
\]
\end{definition}

By \cref{lem:density}(a), (b) and \cref{def:likelihood}, $p_\omega(y)>0$, $\int p_\omega(y)\,\dd P(\omega)=1$ and
$q_w(y)=\int w(\omega)p_\omega(y)\,\dd P(\omega)$.

\subsection{Posterior probabilities of events}\label{sec:posterior-event}

\begin{lemma}\label{lem:posterior-event}
Let $d\in\N$ and let $\psi\colon\R\to\R$ dominate the square.
\begin{enumerate}[label=(\alph*)]
\item Let $M,N\colon\Eu d\to\R$ be continuous, convex and nonnegative with $M(y)+N(y)>0$ for every
$y$, and let $y\mapsto\psi(M(y)+N(y))$ be $\gam d$-integrable. Put $q=M/(M+N)$. Then
\[
\int(q-\Aff q)^2\dd\gam d\le896\int\psi(M+N)\,\dd\gam d .
\]
\item Let $E\subseteq\Omega$ be measurable and let $\psi\circ\marg$ be $\gam d$-integrable. Then
\[
\int\bigl(q_{\ind E}-\Aff q_{\ind E}\bigr)^2\dd\gam d\le896\int\psi(\marg)\,\dd\gam d .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write $\gamma'=\gam d$, $J=\int\psi(M+N)\,\dd\gamma'$, $S'=M+N$ and $y_\pm=y_\pm(u,z)$ as in
\cref{lem:rotation}(b). The function $q$ is continuous with $0\le q\le1$. Put
\[
A(u,z)=\min\bigl(M(y_+)+M(y_-),4\bigr),\qquad B(u,z)=\min\bigl(N(y_+)+N(y_-),4\bigr),\qquad
c(u)=\int A(u,z)\,\dd\gamma'(z),
\]
and $D(u,z)=q(y_+)+q(y_-)$. Then $A,B,D$ are continuous, $0\le A,B\le4$, $0\le D\le2$, and $c$ is
measurable with $\abs c\le4$. By \cref{lem:rotation}(b) applied to $q$ and $c$, and by
$(D-c)^2\le2(D-A)^2+2(A-c)^2$,
\[
\int(q-\Aff q)^2\dd\gamma'\le\int(D-c)^2\le2\int(D-A)^2+2\int(A-c)^2,
\]
where unlabelled integrals are over $\gamma'\otimes\gamma'$ in $(u,z)$.

Step 1 (correlation in $z$). Fix $u$. For $s\in\R$ the set $K_s=\{z:M(y_+)+M(y_-)\le s\}$ is closed
by continuity, convex because $M$ is convex and $z\mapsto y_\pm(u,z)$ are affine, and symmetric because
$z\mapsto-z$ exchanges $y_+$ and $y_-$; the same holds for the sets $L_t$ formed with $N$. For closed
symmetric convex $K,L$, \cref{prop:correlation} gives
\[
\gamma'(K^c\cap L^c)=1-\gamma'(K)-\gamma'(L)+\gamma'(K\cap L)\ge(1-\gamma'(K))(1-\gamma'(L)).
\]
For $s<4$ we have $\{z:s<A(u,z)\}=K_s^c$, and for $s\ge4$ this set is empty; similarly for $B$. Hence
$\gamma'\{s<A\}\gamma'\{t<B\}\le\gamma'(\{s<A\}\cap\{t<B\})$ for all $s,t\in\R$, in $z$ for fixed $u$.
For bounded nonnegative measurable $f,g$ satisfying
\[
\gamma'\{s<f\}\,\gamma'\{t<g\}\le\gamma'(\{s<f\}\cap\{t<g\})\qquad(s,t\in\R),
\]
the layer cake formula and Tonelli's theorem give
\[
\int f\,\dd\gamma'\int g\,\dd\gamma'=\int_{(0,\infty)^2}\gamma'\{s<f\}\gamma'\{t<g\}\,\dd s\,\dd t
\le\int_{(0,\infty)^2}\gamma'(\{s<f\}\cap\{t<g\})\,\dd s\,\dd t=\int fg\,\dd\gamma'.
\]
The preceding argument establishes this hypothesis for $f=A(u,\cdot)$ and $g=B(u,\cdot)$, so
$\int A(u,\cdot)\,\dd\gamma'\int B(u,\cdot)\,\dd\gamma'\le\int A(u,\cdot)B(u,\cdot)\,\dd\gamma'$. For bounded
measurable $a,b$ on a probability space with $\int a\int b\le\int ab$ and every real $c_0$, expanding the squares
gives
\[
\int(a+b-c_0)^2-\int\Bigl(a-\int a\Bigr)^2\ge\int\Bigl(b-\int b\Bigr)^2+\Bigl(\int a+\int b-c_0\Bigr)^2
\ge0 .
\]
With $a=A(u,\cdot)$, $b=B(u,\cdot)$ and $c_0=2$, and integrating in $u$ (Fubini),
$\int(A-c)^2\le\int(A+B-2)^2$.

Step 2 (pointwise bounds). For $\kappa\ge0$ let $b_\kappa(s)=2(s-1)^2$ if $s\le2$ and $b_\kappa(s)=\kappa$ otherwise. Let
$m,n,m',n'\ge0$ with $m+n>0$ and $m'+n'>0$, standing for $M(y_+),N(y_+),M(y_-),N(y_-)$. If
$m+n\le2$ and $m'+n'\le2$, no minimum is active, and
\[
(m+m'+n+n'-2)^2\le2(m+n-1)^2+2(m'+n'-1)^2;
\]
moreover $(m/(m+n)-m)^2=(m/(m+n))^2(1-(m+n))^2\le(m+n-1)^2$ because $0\le m/(m+n)\le1$, so
$\bigl(\tfrac m{m+n}+\tfrac{m'}{m'+n'}-(m+m')\bigr)^2\le2(m+n-1)^2+2(m'+n'-1)^2$. Otherwise one of the
two terms on the right below equals the constant, and it suffices that
$(\min(m+m',4)+\min(n+n',4)-2)^2\le36$ and
$(\tfrac m{m+n}+\tfrac{m'}{m'+n'}-\min(m+m',4))^2\le16$, which hold since the minima lie in $[0,4]$ and
the quotients in $[0,1]$. Hence
\[
(A+B-2)^2\le b_{36}(S'(y_+))+b_{36}(S'(y_-)),\qquad(D-A)^2\le b_{16}(S'(y_+))+b_{16}(S'(y_-)).
\]
Finally $b_\kappa(s)\le(8+4\kappa)\psi(s)$ for $s>0$: for $s\le2$, $2(s-1)^2\le8\psi(s)$, and for $s>2$,
$\psi(s)\ge s/8\ge1/4$, so $\kappa\le4\kappa\psi(s)$; in both cases $\psi(s)\ge0$.

Step 3 (integration). Since $y_\pm$ carry $\gamma'\otimes\gamma'$ to $\gamma'$, for the bounded measurable
function $b_\kappa\circ S'$ we get
$\int\bigl(b_\kappa(S'(y_+))+b_\kappa(S'(y_-))\bigr)=2\int b_\kappa(S')\,\dd\gamma'\le2(8+4\kappa)J$. Therefore
$\int(A+B-2)^2\le2\cdot152J$ and $\int(D-A)^2\le2\cdot72J$, and
\[
\int(q-\Aff q)^2\dd\gamma'\le2\cdot144J+2\cdot304J=896J .
\]

(b) Let $M=\lik{\ind E}$ and $N=\lik{\ind{E^c}}$. Then $M+N=\marg>0$ by linearity of the integral and
\cref{lem:density}(b), and $q=M/(M+N)=q_{\ind E}$. By \cref{lem:density}(b), $M$ and $N$ are continuous,
and they are nonnegative. They are convex: for $W\in\{\ind E,\ind{E^c}\}$, $a,b>0$ with $a+b=1$ and
$y,y'\in\Eu d$, Hölder's inequality with the exponents $1/a$, $1/b$ and
$\lr x(ay+by')=\lr x(y)^a\lr x(y')^b$ give $\lik W(ay+by')\le\lik W(y)^a\lik W(y')^b$, and the weighted
inequality of the arithmetic and geometric means bounds the right-hand side by
$a\lik W(y)+b\lik W(y')$; the cases $a=0$ or $b=0$ are trivial. Now (a) applies.
\end{proof}

\subsection{Finitely many coordinates}\label{sec:posterior-coordinates}

We use $c_\gamma$ and $\sigma_\xi$ of \cref{sec:recovery-hilbert}.

\begin{lemma}\label{lem:posterior-coordinates}
Let $d\in\N$.
\begin{enumerate}[label=(\alph*)]
\item Let $w\colon\Omega\to\R$ be measurable with $\abs{w(\omega)}\le1$ for every $\omega$. Then $q_w$ is
measurable, $\abs{q_w(y)}\le1$ for every $y$, and for every $y\in\Eu d$ the function $K_y$ is
measurable and $P$-integrable, $\int K_y\,\dd P=0$, and
\[
q_w(y)-\Aff q_w(y)=\int w(\omega)K_y(\omega)\,\dd P(\omega).
\]
\item Let $f\colon\Eu d\to\R$ be measurable with $\abs{f(y)}\le1$ for every $y$. Then
$\abs{f(y)-\Aff f(y)}\le2+\nrm y$ for every $y$, and $(f-\Aff f)^2$ is $\gam d$-integrable.
\item Let $k\in\N$, let $V\colon\Omega\to\Eu{k+1}$ be measurable with $\nrm{V(\omega)}=1$ for every
$\omega$, let $\psi\colon\R\to\R$ dominate the square, and let $\psi\circ\marg$ be
$\gam d$-integrable. Writing $V_j$ for the coordinate $j$ of $V$,
\[
\sum_{j<k}\int\bigl(q_{V_j}-\Aff q_{V_j}\bigr)^2\dd\gam d\le5630\int\psi(\marg)\,\dd\gam d .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Measurability of $q_w$ and $\abs{q_w}\le1$ follow from \cref{lem:density}(b). The function
$(y,\omega)\mapsto p_\omega(y)$ is positive and measurable, and by \cref{lem:density}(b) and Tonelli's
theorem, for every $\gam d$-integrable measurable $g$ the function $(x,\omega)\mapsto g(x)p_\omega(x)$ is
$\gam d\otimes P$-integrable, with $\int\abs{g(x)}p_\omega(x)\,\dd(\gam d\otimes P)=\int\abs g\,\dd\gam d$
because $\int p_\omega(x)\,\dd P(\omega)=1$. We apply this to $g=1$ and to $g=\inner y\cdot$, which is
$\gam d$-integrable. Hence $\omega\mapsto\int p_\omega\,\dd\gam d$ and
$\omega\mapsto\int\inner yxp_\omega(x)\,\dd\gam d(x)$ are $P$-integrable, and measurable as partial
integrals of measurable functions, and so is $K_y$. Since $\abs w\le1$, Fubini's theorem gives
\[
\int q_w\,\dd\gam d=\int w(\omega)\int p_\omega\,\dd\gam d\,\dd P(\omega),\qquad
\int\inner yxq_w(x)\,\dd\gam d(x)=\int w(\omega)\int\inner yxp_\omega(x)\,\dd\gam d(x)\,\dd P(\omega).
\]
By \cref{def:correlation-projection}, $\Aff q_w(y)=\int q_w\,\dd\gam d+\int\inner yxq_w(x)\,\dd\gam d(x)$,
since integration commutes with the inner product; together with $q_w(y)=\int wp_\cdot(y)\,\dd P$ this
gives the identity. For $w=1$, $q_1=1$ and $\Aff1=1$ (the Gaussian measure is centred), so
$\int K_y\,\dd P=0$.

(b) By $\abs f\le1$, $\abs{\int f\,\dd\gam d}\le1$, and $\nrm{\int f(x)x\,\dd\gam d}^2\le\int f^2\le1$ by
\cref{lem:rotation}(a). The Cauchy--Schwarz inequality bounds the linear term by $\nrm y$, which gives
$\abs{f-\Aff f}\le1+1+\nrm y$. The function $(2+\nrm y)^2$ is $\gam d$-integrable because $\gam d$ has a
second moment, and $f-\Aff f$ is measurable.

(c) Fix $y$ and apply \cref{lem:recovery-signs}(b) with $m=k+1$ to $V$ and the integrable measurable
function $b=K_y$. By (a) with $w=V_j$, which is measurable with $\abs{V_j}\le\nrm V=1$,
$q_{V_j}(y)-\Aff q_{V_j}(y)=\int V_jK_y\,\dd P$, the coordinate $j$ of $\int K_yV\,\dd P$; discarding the
last coordinate,
\[
c_\gamma^2\sum_{j<k}\bigl(q_{V_j}(y)-\Aff q_{V_j}(y)\bigr)^2\le\int F(y,\xi)^2\,\dd\gam{k+1}(\xi),\qquad
F(y,\xi)=\int\sigma_\xi(V(\omega))K_y(\omega)\,\dd P(\omega).
\]
Let $E_\xi=\{\omega:\inner{V(\omega)}\xi>0\}$, a measurable set, so that
$\sigma_\xi(V)=2\ind{E_\xi}-1$. By (a) with $w=\ind{E_\xi}$ and $\int K_y\,\dd P=0$,
\[
F(y,\xi)=2\bigl(q_{\ind{E_\xi}}(y)-\Aff q_{\ind{E_\xi}}(y)\bigr),
\]
so $F(y,\xi)^2\le4(2+\nrm y)^2$ by (b). The function $F$ is measurable in $(y,\xi)$ as a partial integral
of a measurable function, so $F^2$ is $\gam d\otimes\gam{k+1}$-integrable, and so is each
$(q_{V_j}-\Aff q_{V_j})^2$ by (b). Integrating in $y$, exchanging the order of integration and applying
\cref{lem:posterior-event}(b) to $E_\xi$ for each $\xi$,
\[
c_\gamma^2\sum_{j<k}\int\bigl(q_{V_j}-\Aff q_{V_j}\bigr)^2\dd\gam d
\le\int\Bigl(\int F(y,\xi)^2\,\dd\gam d(y)\Bigr)\dd\gam{k+1}(\xi)\le4\cdot896\int\psi(\marg)\,\dd\gam d .
\]
By \cref{lem:recovery-signs}(a), $c_\gamma^{-2}=\pi/2$, and since $\pi<3.1416$ and
$\int\psi(\marg)\,\dd\gam d\ge0$, $4\cdot896\cdot\pi/2=1792\pi<5630$ gives the claim.
\end{proof}

\subsection{Hilbert-valued targets}\label{sec:posterior-hilbert}

\begin{proposition}\label{prop:near-affine}
Let target data in dimension $d$ be given (\cref{def:data}(a)), with Hilbert space $H$ and observation
$Y=X+G$. There is an affine map $L\colon\Eu d\to H$ such that for every $\psi\colon\R\to\R$ that
dominates the square and for which $\psi\circ\marg$ is $\gam d$-integrable,
\[
\int\bigl\lVert\ret(L(Y(\omega)))-\cE VY(\omega)\bigr\rVert^2\dd P(\omega)\le11292\int\psi(\marg)\,\dd\gam d .
\]
\end{proposition}

\begin{proof}
Write $\gamma'=\gam d$.

Step 1 (construction of $L$). Let $m(y)=\int p_\omega(y)V(\omega)\,\dd P(\omega)\in H$. The integrand
$(y,\omega)\mapsto p_\omega(y)V(\omega)$ is strongly measurable on the product, as the product of a
measurable real function and the strongly measurable $V$, and its parameter integral $m$ is strongly
measurable by the measurability of partial integrals on a product. The integrand has norm at most
$p_\omega(y)$, so
$\nrm{m(y)}\le\int p_\omega(y)\,\dd P=1$. Hence $m$ and $x\mapsto\inner xym(x)$ are
$\gamma'$-integrable for every $y$, and
\[
L(y)=\int m\,\dd\gamma'+\int\inner xy\,m(x)\,\dd\gamma'(x)
\]
is an affine map $\Eu d\to H$, its second term being linear in $y$. The map $L$ does not depend on
$\psi$. Let $e\in H$ with $\nrm e\le1$ and $w_e=\inner e{V(\cdot)}$, which is measurable with
$\abs{w_e}\le1$. Integration commutes with $\inner e\cdot$, so $\inner e{m(x)}=q_{w_e}(x)$, and by
\cref{def:correlation-projection}
\[
\inner e{L(y)}=\int q_{w_e}\,\dd\gamma'+\int\inner xyq_{w_e}(x)\,\dd\gamma'(x)=\Aff q_{w_e}(y).
\]

Step 2 (conditional coordinates). Let $Z=\cE VY$. Since $\nrm V\le1$, $\nrm Z\le1$ almost everywhere, and
$Z$ is strongly measurable. Target data are a shift model with $T=(X,V)$ and $\chi$ the first
projection, and $w_e=\tilde w\circ T$ for the measurable function
$\tilde w(x,v)=\max(-1,\min(1,\inner ev))$, which is bounded by $1$. The continuous linear functional
$\inner e\cdot$ commutes with the conditional expectation, so \cref{lem:density}(f) gives
$\inner eZ=q_{w_e}(Y)$ almost everywhere. By \cref{lem:density}(e), $\push PY$ has the density $\marg$
with respect to $\gamma'$, so $\int g(Y)\,\dd P=\int\marg g\,\dd\gamma'$ for every measurable
$g\colon\Eu d\to\R$, and $g(Y)$ is $P$-integrable if and only if $\marg g$ is $\gamma'$-integrable.

Step 3 (the region $\marg(Y)\le2$). Let $\theta=\ind{\{\marg(Y)\le2\}}$ and $U=\theta\,(L(Y)-Z)$, which is
strongly measurable because $L$ is continuous. For $\nrm e\le1$,
$\inner eU^2=\theta\,(\Aff q_{w_e}(Y)-q_{w_e}(Y))^2$ almost everywhere, and
\[
\int\inner eU^2\,\dd P=\int\marg\,\ind{\{\marg\le2\}}(q_{w_e}-\Aff q_{w_e})^2\,\dd\gamma'
\le2\int(q_{w_e}-\Aff q_{w_e})^2\,\dd\gamma',
\]
the right-hand side being finite by \cref{lem:posterior-coordinates}(b). Let $(e_j)_{j<k}$ be
orthonormal in $H$ and let $\tilde V(\omega)\in\Eu{k+1}$ have the coordinates $\inner{e_j}{V(\omega)}$
for $j<k$ and $(1-\sum_{j<k}\inner{e_j}{V(\omega)}^2)^{1/2}$ in the last place; as in the proof of
\cref{lem:recovery-signs}(e), $\tilde V$ is measurable with $\nrm{\tilde V}=1$, and $\tilde V_j=w_{e_j}$
for $j<k$. By \cref{lem:posterior-coordinates}(c) applied to $\tilde V$, with
$J_\psi=\int\psi(\marg)\,\dd\gamma'$,
\[
\sum_{j<k}\int\inner{e_j}U^2\,\dd P\le2\sum_{j<k}\int(q_{w_{e_j}}-\Aff q_{w_{e_j}})^2\dd\gamma'
\le2\cdot5630\,J_\psi,
\]
and \cref{lem:recovery-signs}(d) gives $\int\nrm U^2\,\dd P\le2\cdot5630\,J_\psi$. Here $\nrm U^2$ is
integrable: with $C$ the norm of the linear part of $L$, almost everywhere
$\nrm{U}^2\le\theta\,(\nrm{L(0)}+C\nrm Y+1)^2\le g(Y)$ with
$g(y)=\ind{\{\marg(y)\le2\}}\bigl(2(\nrm{L(0)}+C\nrm y)^2+2\bigr)$, and $\marg g\le2\bigl(2(\nrm{L(0)}+C\nrm
y)^2+2\bigr)$ is $\gamma'$-integrable because $\gamma'$ has a second moment.

Step 4 (retraction). For $x,z\in H$ with $\nrm z\le1$, $\nrm{\ret(x)-z}\le\nrm{x-z}$: this is trivial if
$\nrm x\le1$, and otherwise, with $x'=x/\nrm x$, $\nrm{x-z}^2-\nrm{x'-z}^2
=\nrm x^2-1-2(1-\nrm x^{-1})\inner xz\ge\nrm x^2-1-2(\nrm x-1)=(\nrm x-1)^2\ge0$, using
$\inner xz\le\nrm x$. Moreover $\nrm{\ret(x)}\le1$. Hence almost everywhere
\[
\nrm{\ret(L(Y))-Z}^2\le\nrm U^2+4\cdot\ind{\{\marg(Y)>2\}},
\]
the second term bounding $\nrm{\ret(L(Y))-Z}^2\le(1+1)^2$ off the region $\marg(Y)\le2$. Finally
\[
\int4\cdot\ind{\{\marg(Y)>2\}}\,\dd P=\int4\marg\,\ind{\{\marg>2\}}\,\dd\gamma'\le32J_\psi,
\]
because $\psi(s)\ge s/8$ for $s\ge2$ and $\psi\circ\marg\ge0$. Adding, the left-hand side of the claim
is at most $(2\cdot5630+32)J_\psi=11292J_\psi$.
\end{proof}

\begin{proof}[Proof of \cref{thm:affine}(a)]
Let $L$ be the affine map of \cref{prop:near-affine}; it is chosen before $J$. Let $J\ge0$ with
$\Jm=\ofr J$. By \cref{lem:divergence}(a), $\Jm=\int\ofr{\psim(\marg)}\,\dd\gam d$, and
$\psim(\marg)\ge0$ because $\psim$ dominates the square and $\marg>0$. By
\cref{lem:divergence}(d), $\psim\circ\marg$ is $\gam d$-integrable with $\int\psim(\marg)\,\dd\gam d=J$.
Here $\psim$ is extended to $\R$ by the same formula $s-1-\log s$ (with $\log s=\log\abs s$ for $s<0$ and
$\log0=0$), which dominates the square by \cref{lem:divergence}(b). \Cref{prop:near-affine}
with $\psi=\psim$ gives the bound $11292J$. If instead $\Jp=\ofr J$, the same argument with
$\psi=\psip$, extended to $\R$ by $s\log s-s+1$ with the same convention, gives the same bound.

The proof of \cref{lem:posterior-coordinates}(c) gives the bound with $1792\pi$ in place of $5630$.
With this constant, Steps 3 and 4 of the proof of \cref{prop:near-affine} bound the left-hand side
there by $(2\cdot1792\pi+32)J_\psi$, and the argument above gives (a) with the constant $3584\pi+32$,
which is less than $11292$ since $\pi<3.1416$.
\end{proof}

\section{Compactness at two scales and the limiting matrix}\label{sec:limits}

This section studies a sequence of finite families of densities on Gaussian spaces of possibly
varying dimension whose divergence integral tends to zero. The deviations of the densities from their
means are measured at two scales: the deviation of the sum at the scale $\tau^2$ and the deviation of
each density at the scale $\tau$, where $\tau^4$ is the divergence integral. Along a subsequence the
pair of rescaled deviations converges in law; its second coordinate is a centred vector whose linear
forms are Gaussian, and a convexity property of the Gaussian quantiles that survives the limit bounds
by $2$ the Frobenius norm of the covariance matrix of the coordinates normalised by the limiting masses. \Cref{prop:matrix} records the consequence for
the matrix of the integrals $A_{ij}$ below; it is the input of \cref{lem:finite-values}(a) in
\cref{sec:finite}.

\subsection{The setting}\label{sec:limits-setting}

Let $n,d\in\N$. For maps $M_0,\dots,M_{n-1}$ from a set to $\R$ we write $M=(M_i)_{i\in\nset n}$ and
$\marg=\sum_{i\in\nset n}M_i$; in this section $\marg$ always denotes this sum. A function
$\psi\colon\R\to\R$ satisfies the following conditions when the stated inequality holds:
\begin{enumerate}[label=($\psi$\arabic*),leftmargin=*]
\item $(s-1)^2/4\le\psi(s)$ for $0<s\le2$;
\item $s/8\le\psi(s)$ for $s\ge2$;
\item $\abs{\psi(s)-(s-1)^2/2}\le4\abs{s-1}^3$ for $\abs{s-1}\le1/2$.
\end{enumerate}
Together, ($\psi1$) and ($\psi2$) say that $\psi$ dominates the square (\cref{sec:recovery-event}); if
$\psi$ satisfies ($\psi1$) and ($\psi2$), then $\psi(s)\ge0$ for every $s>0$. By \cref{lem:divergence}(b)
both $\psim$ and $\psip$ satisfy ($\psi1$), ($\psi2$) and ($\psi3$).

For $p\in\R^{\nset n}$ and real $\tau>0$ we put, at every point $x$ where $M$ is defined,
\[
U_\tau(x)=\frac{\min(\marg(x),2)-1}{\tau^2},\qquad
Z_{\tau,i}(x)=\frac{\min(M_i(x),2)-p_i}{\tau}\quad(i\in\nset n),
\]
and, when the integrals exist,
\[
A_{ij}=\int\frac{(M_i-p_i\marg)(M_j-p_j\marg)}{\marg}\,\dd\gam d\qquad(i,j\in\nset n).
\]
The minimum with $2$ is always taken before the subtraction. The constants
\[
\Theta(R)=\int\max\bigl(2\cdot300000^2(1+\abs z)^2-R,\,0\bigr)\,\dd\gamma(z)\quad(R\in\R),
\qquad
K_0=\int\max\bigl(2\cdot300000^2(1+\abs z)^2,\,0\bigr)\,\dd\gamma(z)+8
\]
occur in the tail bounds below; $K_0=\Theta(0)+8$.

The two scales are matched to the divergence. Under the standing hypotheses below,
$\int\psi(\marg)\,\dd\gam d=\tau^4$ and ($\psi1$), ($\psi2$) make $\min(\marg,2)-1$ of order $\tau^2$ in
$L^2(\gam d)$, while each $\min(M_i,2)-p_i$ is only of order $\tau$; so the deviation $U_\tau$ of the
sum at the scale $\tau^2$ and the deviations $Z_{\tau,i}$ of the individual densities at the scale
$\tau$ are bounded in $L^2(\gam d)$ (\cref{lem:compact}(e)--(h)). In the proof of \cref{prop:matrix}, for a sequence of such data with
$\tau_k\to0$ and masses $p^{(k)}\to m$, the laws of the pairs $(U_{\tau_k},Z_{\tau_k})$ converge along
a subsequence to the law $\mu$ of a pair $(u,z)$ in which $\sum_iz_i=0$, every linear form of $z$ is
centred Gaussian, and $u-\sum_iz_i^2/(2m_i)+\sum_iv_iz_i$ has convex Gaussian quantile for every
$v\in\R^{\nset n}$; the matrix $C$ of \cref{prop:matrix} is the matrix of the second moments of
$(z_i/\sqrt{m_i})_i$ under $\mu$.

The \emph{standing hypotheses} on $(M,p,\psi,\tau)$ in dimension $d$ with $n$ labels are:
\begin{enumerate}[label=(S\arabic*)]
\item $M_i\colon\Eu d\to\R$ is continuous and $M_i(x)>0$ for all $x$ and $i$;
\item for every nonempty $A\subseteq\nset n$ the function $x\mapsto\log\sum_{i\in A}M_i(x)$ is convex
on $\Eu d$;
\item every $M_i$ is $\gam d$-integrable, $\int M_i\,\dd\gam d=p_i$, and $\sum_ip_i=1$;
\item $\psi$ is measurable and satisfies ($\psi1$) and ($\psi2$), and $\psi\circ\marg$ is
$\gam d$-integrable;
\item $\tau>0$, $\tau^2\le1/8$ and $\int\psi(\marg)\,\dd\gam d=\tau^4$.
\end{enumerate}
In \cref{sec:finite} the densities are $M_i=\lik{\ind{\{B=i\}}}$ for label data, and for labels of positive mass (S1) to (S3)
follow from \cref{lem:density}. Several estimates below hold on an arbitrary probability space in
place of $\gam d$; their hypotheses are stated in full.

\subsection{Estimates at a single scale}\label{sec:limits-single}

\begin{lemma}\label{lem:compact}
\begin{enumerate}[label=(\alph*)]
\item For every $R\in\R$ the function $z\mapsto\max(2\cdot300000^2(1+\abs z)^2-R,0)$ is
$\gamma$-integrable, and $\Theta(R)\to0$ as $R\to\infty$.
\end{enumerate}
In (b) to (d) let $\mu$ be a measure on a measurable space, $\marg$ a measurable function with
$\marg(x)>0$ for every $x$, and $\psi\colon\R\to\R$ a function satisfying ($\psi1$) and ($\psi2$) such
that $\psi\circ\marg$ is $\mu$-integrable. Put $U_\tau=(\min(\marg,2)-1)/\tau^2$.
\begin{enumerate}[label=(\alph*),resume]
\item If $\tau>0$ and $\int\psi(\marg)\,\dd\mu=\tau^4$, then $U_\tau^2$ is $\mu$-integrable and
$\int U_\tau^2\,\dd\mu\le4$.
\item If $\mu$ is a probability measure, then $\mu(\{\marg>2\})\le4\int\psi(\marg)\,\dd\mu$.
\item If $\mu$ is a probability measure, $\psi$ satisfies in addition ($\psi3$), $\tau>0$,
$\int\psi(\marg)\,\dd\mu=\tau^4$, $K\ge0$ and $(K+1)\tau^2\le1/2$, then
\[
\Bigl(\frac12-4(K+1)\tau^2\Bigr)\int U_\tau^2\max\bigl(0,\min(1,K+1-\abs{U_\tau})\bigr)\,\dd\mu\le1 .
\]
\end{enumerate}
In (e) to (h) let $n,d\in\N$ with $n\ge2$, and let $(M,p,\psi,\tau)$ satisfy the standing hypotheses
(S1) to (S5) in dimension $d$ with $n$ labels.
\begin{enumerate}[label=(\alph*),resume]
\item $U_\tau^2$ is $\gam d$-integrable and $\int U_\tau^2\,\dd\gam d\le4$.
\item $\abs{Z_{\tau,i}(x)}\le2/\tau$ for all $x\in\Eu d$ and $i\in\nset n$.
\item For every $i$, $Z_{\tau,i}^2$ is $\gam d$-integrable and $\int Z_{\tau,i}^2\,\dd\gam d\le K_0$.
\item For every $i\in\nset n$ and $R\in\R$,
\[
\int\max\bigl(Z_{\tau,i}^2-R,0\bigr)\,\dd\gam d\le\Theta(R)+64\tau^2 .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The function is continuous and bounded by $4\cdot300000^2(1+z^2)+\abs R$, because
$(1+\abs z)^2\le2(1+z^2)$, and $\gamma$ has a finite second moment. For $R\ge0$ the functions are
dominated by the function at $R=0$, and for each fixed $z$ they vanish once
$R\ge2\cdot300000^2(1+\abs z)^2$; dominated convergence gives $\Theta(R)\to0$.

(b) For $s>0$, $(\min(s,2)-1)^2\le4\psi(s)$: for $s\le2$ this is ($\psi1$), and for $s>2$ the left
side is $1\le s/2\le4\psi(s)$ by ($\psi2$). Hence $U_\tau^2\le4\tau^{-4}\psi(\marg)$, which is
integrable with integral $4$.

(c) For $s>2$, $1<s/2\le4\psi(s)$ by ($\psi2$), and $\psi(s)\ge0$ for $0<s\le2$; so
$\ind{\{\marg>2\}}\le4\psi(\marg)$, and we integrate.

(d) We prove the pointwise inequality
\[
\Bigl(\frac12-4(K+1)\tau^2\Bigr)u^2\theta\le\frac{\psi(s)}{\tau^4},\qquad
u=\frac{\min(s,2)-1}{\tau^2},\ \theta=\max\bigl(0,\min(1,K+1-\abs u)\bigr),
\]
for every $s>0$; integrating it gives the claim, since the function
$u\mapsto u^2\max(0,\min(1,K+1-\abs u))$ is continuous and bounded by $(K+1)^2$ and $\psi(\marg)$ is
integrable with integral $\tau^4$. The right side is nonnegative. If $\abs u\ge K+1$, then $\theta=0$.
Otherwise $s\le2$: for $s>2$ we would have $u=\tau^{-2}$, while $2(K+1)\le\tau^{-2}$ by
$(K+1)\tau^2\le1/2$, so $\abs u\ge K+1$. Thus $s-1=\tau^2u$ and
$\abs{s-1}\le(K+1)\tau^2\le1/2$. By ($\psi3$) and $\abs{s-1}^3\le(K+1)\tau^2(s-1)^2$,
\[
\psi(s)\ge\frac{(s-1)^2}2-4(K+1)\tau^2(s-1)^2=\tau^4u^2\Bigl(\frac12-4(K+1)\tau^2\Bigr).
\]
If the factor $\frac12-4(K+1)\tau^2$ is nonnegative, then $\theta\le1$ gives the inequality; if it is
negative, the left side is at most $0$.

(e) Since $n\ge1$ and every $M_i$ is positive, $\marg>0$, and $\marg$ is continuous, hence
measurable; so (e) is (b).

(f) $p_i=\int M_i\,\dd\gam d\ge0$ and $p_i\le\sum_jp_j=1$, while $0<\min(M_i(x),2)\le2$; hence
$\abs{\min(M_i(x),2)-p_i}\le2$.

(h) Fix $i$ and put $N=\sum_{j\ne i}M_j$, a sum over a nonempty set because $n\ge2$. Then $M_i$
and $N$ are positive, continuous and integrable, $\log M_i$ and $\log N$ are convex by (S2) applied to
$\{i\}$ and to $\nset n\setminus\{i\}$, and $\int(M_i+N)\,\dd\gam d=\sum_jp_j=1$. By
\cref{lem:divergence}(c), $\Delta=\int\abs{\marg-1}\,\dd\gam d\le2\sqrt{\tau^4}+8\tau^4\le3\tau^2$,
because $\tau^2\le1/8$; also $\tau\le1$. By \cref{prop:event}(b), applied to the pair $M_i,N$ with
$D=3\tau^2$, there are measurable $f,e\colon\R\to\R$ such that the law of $f$ under $\gamma$ is the
law of $M_i$ under $\gam d$, $0\le e\le2$, $\int e^2\,\dd\gamma\le32\int\psi(\marg)\,\dd\gam d=32\tau^4$, and
\[
\abs{\min(f(z),2)-p_i}\le60000\bigl(\sqrt{3p_i\tau^2}+3\tau^2\bigr)(1+\abs z)+e(z)\qquad(z\in\R).
\]
Since $p_i\le1$ and $\tau\le1$, $\sqrt{3p_i\tau^2}\le2\tau$ and $3\tau^2\le3\tau$, so the first
term is at most $300000\tau(1+\abs z)$. Squaring with $(a+b)^2\le2a^2+2b^2$ and dividing by $\tau^2$
gives
\[
\Bigl(\frac{\min(f(z),2)-p_i}{\tau}\Bigr)^2\le2\cdot300000^2(1+\abs z)^2+\frac2{\tau^2}e(z)^2,
\]
hence, with $G(s)=\max(((\min(s,2)-p_i)/\tau)^2-R,0)$,
\[
G(f(z))\le\max\bigl(2\cdot300000^2(1+\abs z)^2-R,0\bigr)+\frac2{\tau^2}e(z)^2 .
\]
The function $G$ is continuous and bounded on $(0,\infty)$ by $4/\tau^2+\abs R$, and $f>0$
$\gamma$-almost everywhere because $M_i>0$; so $G\circ f$ is integrable, and
$\int G(M_i)\,\dd\gam d=\int G(f)\,\dd\gamma$ by equality of the laws. Integrating the last display
with (a) gives
$\int G(M_i)\,\dd\gam d\le\Theta(R)+2\tau^{-2}\cdot32\tau^4=\Theta(R)+64\tau^2$, which is (h).

(g) $Z_{\tau,i}^2$ is continuous and bounded by $4/\tau^2$ by (f), hence integrable, and (h) with
$R=0$ gives $\int Z_{\tau,i}^2\,\dd\gam d\le\Theta(0)+64\tau^2\le\Theta(0)+8=K_0$.
\end{proof}

The pointwise covariance estimates of \cref{lem:limits-coordinates} and the logarithmic remainder
of \cref{lem:gaussian-limit} are proved in \cref{app:auxiliary}.

\begin{lemma}\label{lem:limits-weak}
\begin{enumerate}[label=(\alph*)]
\item Let $E$ be a topological space with a measurable structure in which open sets are measurable, and let
$\mu_k$ ($k\in\N$) and $\mu$ be probability measures on $E$ with $\mu_k\to\mu$ in the topology of weak
convergence of probability measures (convergence of the integrals of bounded continuous functions).
Let $g$ be continuous with $g\ge0$, $\mu_k$-integrable for every $k$, and such that for every
$\varepsilon>0$ there is $R$ with $\int\max(g-R,0)\,\dd\mu_k\le\varepsilon$ for all sufficiently large
$k$. Then $g$ is $\mu$-integrable and $\int g\,\dd\mu_k\to\int g\,\dd\mu$.
\item Let $\nu$ be a probability measure on $\R$ with convex Gaussian quantile, and let $\alpha>0$ and
$\beta$ be real. Then the image of $\nu$ under $x\mapsto\alpha x+\beta$ has convex Gaussian quantile.
\item Let $d\in\N$ and let $\Psi\colon\Eu d\to\R$ be convex and continuous. Then
$\push{(\gam d)}\Psi$ has convex Gaussian quantile, and so has $\push{(\gam d)}{\alpha\Psi+\beta}$ for
real $\alpha>0$ and $\beta$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) First, if $h\ge0$ is continuous and $\int h\,\dd\mu_k\le c$ with $h$ $\mu_k$-integrable for all large
$k$, then $h$ is $\mu$-integrable with $\int h\,\dd\mu\le c$: for $L\in\N$, weak convergence applied to
the bounded continuous function $\min(h,L)$ gives $\int\min(h,L)\,\dd\mu\le c$, and the monotone
convergence theorem applied to $\min(h,L)$ as $L\to\infty$ gives the claim. With $R$ chosen for
$\varepsilon=1$, $\int g\,\dd\mu_k\le\abs R+1$ for large $k$, because $g=\min(g,R)+\max(g-R,0)$; so $g$
is $\mu$-integrable. Given $\varepsilon>0$ choose $R$ for $\varepsilon/4$. The same splitting holds
under $\mu$, the first statement of this proof gives $\int\max(g-R,0)\,\dd\mu\le\varepsilon/4$, and
weak convergence applied to $\min(g,R)$, which is continuous and bounded by $\abs R$, makes the
integrals of $\min(g,R)$ under $\mu_k$ and $\mu$ differ by less than $\varepsilon/2$ for large $k$.
Hence $\abs{\int g\,\dd\mu_k-\int g\,\dd\mu}<\varepsilon$ for large $k$.

(b) Let $\nu'$ be the image and $p\in(0,1)$. Since $x\mapsto\alpha x+\beta$ is increasing,
$\nu'((-\infty,s])=\nu((-\infty,(s-\beta)/\alpha])$, so the set $\{s:p\le\nu'((-\infty,s])\}$ is the
image of $\{t:p\le\nu((-\infty,t])\}$ under $t\mapsto\alpha t+\beta$; both sets are nonempty and
bounded below, and $\quant{\nu'}p=\alpha\,\quant\nu p+\beta$. As $\Ncdf(z)\in(0,1)$ for every $z$,
$\Qnt{\nu'}=\alpha\Qnt\nu+\beta$, which is convex.

(c) The map from $\R^{\nset d}$ to $\Eu d$ that sends a family to the vector with these coordinates is
linear and continuous, and by \cref{def:euclidean}(c) it carries the product measure
$\gamma^{\otimes\nset d}$ to $\gam d$. The composition of $\Psi$ with it is convex and continuous on
$\R^{\nset d}$ and has the same image law; \cref{lem:quantile}(b) gives the first claim. The second
follows by (b), as $\push{(\gam d)}{\alpha\Psi+\beta}$ is the image of $\push{(\gam d)}\Psi$ under
$x\mapsto\alpha x+\beta$.
\end{proof}

\subsection{A Gaussian second moment inequality}\label{sec:limits-stein}

The convexity of Gaussian quantiles under a small perturbation yields an inequality for the second
Hermite polynomial. It is the second order constraint that bounds the limiting matrix.

\begin{lemma}\label{lem:limits-hermite}
Let $D\colon\R\to\R$ be convex with $D^2$ $\gamma$-integrable. Then
$\int(z^2-1)D(z)\,\dd\gamma(z)\ge0$.
\end{lemma}

\begin{proof}
A convex function on $\R$ is continuous. For $h\in\R$ let $e_h(z)=\exp(hz-h^2/2)$, the density of
$\gaussR h1$ with respect to $\gamma$; since $e_h^2$ is $\gamma$-integrable, $De_h$ is integrable by
the Cauchy--Schwarz inequality and $\int D(h+z)\,\dd\gamma(z)=\int De_h\,\dd\gamma$. For $h>0$ put
$k_h=(e_h+e_{-h}-2)/h^2$; integrating the convexity inequality $D(z+h)+D(z-h)-2D(z)\ge0$ gives
$\int Dk_h\,\dd\gamma\ge0$. Taylor's formula for the exponential gives, for $0<h\le1$,
\[
\abs{k_h(z)-(z^2-1)}\le h\Bigl(\frac14+2(\abs z+1)^3e^{\abs z+1}\Bigr),
\]
hence $\abs{k_h}\le8w$ with $w(z)=(1+\abs z)^3e^{\abs z}$, by $e^{\abs z+1}\le3e^{\abs z}$ and
$\abs{z^2-1}\le w(z)$; and $Dw$ is integrable by the Cauchy--Schwarz inequality, since $w^2$ is
$\gamma$-integrable. As $k_h\to z^2-1$ pointwise when $h\downarrow0$, dominated convergence gives
$\int(z^2-1)D\,\dd\gamma=\lim_{h\downarrow0}\int Dk_h\,\dd\gamma\ge0$.
\end{proof}

\begin{lemma}\label{lem:stein}
Let $P$ be a probability measure on $\Omega$ and let $Y,V\colon\Omega\to\R$ be measurable with
$\push PY=\gamma$ and $V^2$ $P$-integrable. In (a) and (b) let $s\in\R$, and let $Q\colon\R\to\R$ be
nondecreasing with $\push\gamma Q=\push P{Y+sV}$.
\begin{enumerate}[label=(\alph*)]
\item $z\mapsto(Q(z)-z)^2$ is $\gamma$-integrable and $\int(Q(z)-z)^2\,\dd\gamma(z)\le s^2\int V^2\,\dd P$.
\item Let $h\colon\R\to\R$ be continuous with $\abs{h(x)-h(y)}\le L\abs{x-y}$ and $\abs{h(x)}\le M$ for
all $x,y$. Then
\[
\Bigl\lvert\int h(z)(Q(z)-z)\,\dd\gamma(z)-s\int h(Y)V\,\dd P\Bigr\rvert
\le L\Bigl(\int(Q(z)-z)^2\,\dd\gamma(z)+s^2\int V^2\,\dd P\Bigr).
\]
\item If $Y+sV$ has convex Gaussian quantile for every real $s>0$, then $\int(Y^2-1)V\,\dd P\ge0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The law of $-Y$ is $\gamma$ and equals the image of $\gamma$ under $z\mapsto-z$. The pair
$(Q(z),-z)$ on $(\R,\gamma)$ is oppositely ordered and has the marginals $\push P{Y+sV}$ and
$\push P{-Y}$ of the pair $(Y+sV,-Y)$ on $P$. By \cref{lem:ordering}(a) for $(A+B)^2$, in the form for
integrals of $[0,\infty]$-valued functions,
$\int(Q(z)-z)^2\,\dd\gamma\le\int(Y+sV-Y)^2\,\dd P=s^2\int V^2\,\dd P<\infty$.

(b) Let $H(x)=\int_0^xh(u)\,\dd u$. Then $\abs{H(x)}\le M\abs x$, and the Lipschitz bound gives
$\abs{H(x+\delta)-H(x)-h(x)\delta}\le L\delta^2$ for all $x,\delta$. The functions $z$, $Q$, $Y$ and
$V$ are square integrable, hence integrable, so $H(Q)$, $H(z)$, $H(Y)$, $H(Y+sV)$, $h(z)(Q-z)$ and
$h(Y)V$ are integrable. Equality of laws gives $\int H(Q)\,\dd\gamma=\int H(Y+sV)\,\dd P$ and
$\int H(Y)\,\dd P=\int H\,\dd\gamma$. Therefore
\[
\int h(z)(Q-z)\,\dd\gamma-s\int h(Y)V\,\dd P
=-\int\bigl(H(Q)-H(z)-h(z)(Q-z)\bigr)\dd\gamma+\int\bigl(H(Y+sV)-H(Y)-h(Y)sV\bigr)\dd P,
\]
and the two remainders are bounded by $L\int(Q-z)^2\,\dd\gamma$ and $Ls^2\int V^2\,\dd P$.

(c) Put $v=\int V^2\,\dd P$ and $A=\int(Y^2-1)V\,\dd P$; the integrand is integrable because $Y$ has
finite fourth moment. For $K\in\N$ put $c=K+1$, $g_K(x)=x^2-\min(\abs x,c)^2$ and
$\varepsilon_K=(\int g_K^2\,\dd\gamma)^{1/2}$; then $0\le g_K(x)\le x^2$, so $g_K^2\le(1+\abs x)^4$
is $\gamma$-integrable.

Fix $K$ and $s>0$, and let $Q=\Qnt\nu$ for $\nu=\push P{Y+sV}$. By \cref{lem:quantile}(a), $Q$ is
nondecreasing and $\push\gamma Q=\nu$, and $Q$ is convex by hypothesis. By (a),
$D(z)=(Q(z)-z)/s$ satisfies $\int D^2\,\dd\gamma\le v$, and $D$ is convex. \Cref{lem:limits-hermite}
gives $\int(z^2-1)D\,\dd\gamma\ge0$. The function $h_K(x)=\min(\abs x,c)^2-1$ is continuous, bounded by
$c^2+1$, and $\abs{h_K(x)-h_K(y)}\le2c\abs{x-y}$. By (b) with $L=2c$, after
division by $s$,
\[
\Bigl\lvert\int h_KD\,\dd\gamma-\int h_K(Y)V\,\dd P\Bigr\rvert\le2c(s^2v+s^2v)/s=4cvs .
\]
By the Cauchy--Schwarz inequality and $\push PY=\gamma$, $\abs{\int g_KD\,\dd\gamma}\le\varepsilon_K\sqrt v$
and $\abs{\int g_K(Y)V\,\dd P}\le\varepsilon_K\sqrt v$. Since $x^2-1=h_K(x)+g_K(x)$,
\[
0\le\int(z^2-1)D\,\dd\gamma=\int h_KD\,\dd\gamma+\int g_KD\,\dd\gamma
\le\int h_K(Y)V\,\dd P+4cvs+\varepsilon_K\sqrt v
\le A+2\varepsilon_K\sqrt v+4cvs .
\]
Letting $s\downarrow0$ gives $A\ge-2\varepsilon_K\sqrt v$ for every $K$. Finally $g_K(x)=0$ as soon as
$K+1\ge\abs x$, and $g_K^2\le x^4$, so $\varepsilon_K\to0$ by dominated convergence, and $A\ge0$.
\end{proof}

\begin{lemma}\label{lem:limits-frobenius}
Let $P$ be a probability measure on $\Omega$, $n\in\N$, and let $\zeta\colon\Omega\to\R^{\nset n}$ and
$U\colon\Omega\to\R$ be measurable with $U^2$ $P$-integrable and $\int U^2\,\dd P\le2$. Assume that
for every $w\in\R^{\nset n}$ there is $\sigma\in\R$ such that the law of $\sum_iw_i\zeta_i$ is the
image of $\gamma$ under $z\mapsto\sigma z$, and that
$U-\frac12\sum_i\zeta_i^2+\sum_iw_i\zeta_i$ has convex Gaussian quantile. Then
\[
\sum_{i,j\in\nset n}\Bigl(\int\zeta_i\zeta_j\,\dd P\Bigr)^2\le4 .
\]
\end{lemma}

\begin{proof}
For $w\in\R^{\nset n}$ write $L_w=\sum_iw_i\zeta_i$, which is linear in $w$, and $q(w)=\int L_w^2\,\dd P$.
If the law of $L_w$ is that of $\sigma z$ under $\gamma$, then $L_w^k$ is integrable for every $k$ with
$\int L_w^k\,\dd P=\sigma^k\int z^k\,\dd\gamma$; thus $q(w)=\sigma^2$ and $\int L_w^4\,\dd P=3q(w)^2$.
Put $C(a,b)=\int L_aL_b\,\dd P$. Polarisation gives $C(a,b)=(q(a+b)-q(a-b))/4$, and
$q(a+b)+q(a-b)=2q(a)+2q(b)$. The identity
\[
L_a^2L_b^2=\tfrac1{12}\bigl(L_{a+b}^4+L_{a-b}^4-2L_a^4-2L_b^4\bigr)
\]
and the fourth moments give $\int L_a^2L_b^2\,\dd P=q(a)q(b)+2C(a,b)^2$. For the unit vectors
$e_i$ write $c_{ij}=\int\zeta_i\zeta_j\,\dd P=C(e_i,e_j)$, $\Sigma=\sum_i\zeta_i^2$ and
$m=\sum_ic_{ii}=\int\Sigma\,\dd P$. Then $\int\zeta_i^2\zeta_j^2\,\dd P=c_{ii}c_{jj}+2c_{ij}^2$, hence
\[
\int\Sigma^2\,\dd P=m^2+2\sum_{i,j}c_{ij}^2,\qquad\int(\Sigma-m)^2\,\dd P=2\sum_{i,j}c_{ij}^2 .
\]
Put $W=U-\Sigma/2$, which is square integrable.

We claim $\int(\zeta_i^2-c_{ii})W\,\dd P\ge0$ for every $i$. If $c_{ii}=0$, then $\zeta_i=0$ almost
surely and the integral is $0$. Otherwise let $r=\sqrt{c_{ii}}$ and $w=r^{-1}e_i$, so $L_w=\zeta_i/r$.
Its law is a centred Gaussian by hypothesis, and its variance is one, so its law is $\gamma$. For $s>0$, $L_w+sW=s\bigl(U-\frac12\Sigma+\sum_jw'_j\zeta_j\bigr)$
with $w'=s^{-1}w$; the bracket has convex Gaussian quantile by hypothesis, and so has $L_w+sW$ by
\cref{lem:limits-weak}(b). \Cref{lem:stein}(c) gives $\int(L_w^2-1)W\,\dd P\ge0$, and
$(\zeta_i^2-c_{ii})W=c_{ii}(L_w^2-1)W$. Summing the claim over $i$ gives
$\int(\Sigma-m)W\,\dd P\ge0$.

Let $\kappa=\int U\,\dd P$ and $a=\kappa-m/2=\int W\,\dd P$. Pointwise
\[
U^2=(W-a)^2+(\Sigma-m)W-a(\Sigma-m)+\tfrac14(\Sigma-m)^2+2\kappa U-\kappa^2,
\]
as one checks by substituting $U=W+\Sigma/2$ and $a=\kappa-m/2$. Integrating, with
$\int(\Sigma-m)\,\dd P=0$,
\[
2\ge\int U^2\,\dd P=\int(W-a)^2\,\dd P+\int(\Sigma-m)W\,\dd P+\frac12\sum_{i,j}c_{ij}^2+\kappa^2
\ge\frac12\sum_{i,j}c_{ij}^2 .
\]
\end{proof}

\subsection{The limiting matrix}\label{sec:limits-matrix}

For a sequence of families we write $M^{(k)}$, $p^{(k)}$, $\marg^{(k)}=\sum_iM^{(k)}_i$, and
$U_k$, $Z_{k,i}$, $A^{(k)}_{ij}$ for the functions and integrals of \cref{sec:limits-setting} formed
from $M^{(k)}$, $p^{(k)}$ and $\tau_k$ in dimension $d_k$.

\begin{proposition}\label{prop:matrix}
Let $n\in\N$ with $n\ge2$ and $m\in\R^{\nset n}$ with $m_i>0$ for every $i$. Let $\psi\colon\R\to\R$,
and for every $k\in\N$ let $d_k\in\N$, $M^{(k)}=(M^{(k)}_i)_{i\in\nset n}$ with
$M^{(k)}_i\colon\Eu{d_k}\to\R$, $p^{(k)}\in\R^{\nset n}$ and $\tau_k\in\R$ be such that
$(M^{(k)},p^{(k)},\psi,\tau_k)$ satisfies the standing hypotheses (S1) to (S5) in dimension $d_k$ with
$n$ labels. Assume that $\psi$ satisfies ($\psi3$), that $p^{(k)}_i\to m_i$ for every $i$, and that
$\tau_k\to0$. Then there are a strictly increasing $\phi\colon\N\to\N$ and a matrix
$C\in\R^{\nset n\times\nset n}$ such that
\[
\sum_{i,j}C_{ij}^2\le4,\qquad\sum_jC_{ij}\sqrt{m_j}=0\quad(i\in\nset n),\qquad
\frac{A^{(\phi(k))}_{ij}}{\tau_{\phi(k)}^2}\to C_{ij}\sqrt{m_im_j}\quad(i,j\in\nset n),
\]
and, as $k\to\infty$,
\[
\frac1{\tau_{\phi(k)}^2}\int\sum_i\frac{(M^{(\phi(k))}_i-p^{(\phi(k))}_i\marg^{(\phi(k))})^2}
{\marg^{(\phi(k))}}\min\Bigl(\sum_j\Bigl\lvert\frac{M^{(\phi(k))}_j}{\marg^{(\phi(k))}}
-p^{(\phi(k))}_j\Bigr\rvert,1\Bigr)\dd\gam{d_{\phi(k)}}\to0 .
\]
\end{proposition}

\begin{proof}
Every $\marg^{(k)}$ is positive. Let $F_k=(U_k,Z_k)\colon\Eu{d_k}\to\R\times\R^{\nset n}$, which is
continuous, and let $\nu_k$ be the law of $F_k$ under $\gam{d_k}$. We write $\omega=(u,z)$ for the
points of $\R\times\R^{\nset n}$, with the norm $\max(\abs u,\max_i\abs{z_i})$.

\emph{Step 1: a convergent subsequence.} By \cref{lem:compact}(e) and (g),
$\int(U_k^2+\sum_iZ_{k,i}^2)\,\dd\gam{d_k}\le4+nK_0$. If $r>0$ and $\nrm\omega>r$, then
$r^2\le u^2+\sum_iz_i^2$, so Markov's inequality gives $\nu_k(\{\nrm\omega>r\})\le(4+nK_0)/r^2$ for
every $k$. The family $(\nu_k)$ is therefore tight, and by Prokhorov's theorem its closure in the space
of probability measures with the topology of weak convergence is compact, and this topology is metrisable (by the L\'evy--Prokhorov metric).
Hence there are a strictly increasing $\phi$ and a probability measure $\mu$ on $\R\times\R^{\nset n}$ with
$\nu_{\phi(k)}\to\mu$. Below, $k$ runs along $\phi$: we write $\tau'_k=\tau_{\phi(k)}$, and all limits
are along $\phi$. For a continuous function $g$ on $\R\times\R^{\nset n}$, the integral of $g$ under
$\nu_{\phi(k)}$ is $\int g(F_{\phi(k)})\,\dd\gam{d_{\phi(k)}}$.

\emph{Step 2: $u^2$ is $\mu$-integrable and $\int u^2\,\dd\mu\le2$.} For $K\in\N$ let
$\chi_K(u)=\max(0,\min(1,K+1-\abs u))$; the function $u^2\chi_K(u)$ is continuous and bounded by
$(K+1)^2$. For large $k$, $(K+1)\tau_k'^2\le1/16$, and \cref{lem:compact}(d) gives
$\int U_{\phi(k)}^2\chi_K(U_{\phi(k)})\,\dd\gam{d_{\phi(k)}}\le(1/2-4(K+1)\tau_k'^2)^{-1}$, where
$1/2-4(K+1)\tau_k'^2\ge1/4$; the right side tends to $2$. By weak convergence, applied to this bounded
continuous function, $\int u^2\chi_K(u)\,\dd\mu\le2$. As $K\to\infty$ the functions
$u^2\chi_K(u)$ increase to $u^2$, and monotone convergence gives the claim.

\emph{Step 3: $\sum_iz_i=0$ for $\mu$-almost every $\omega$.} The function
$\min(\abs{\sum_iz_i},1)$ is continuous with values in $[0,1]$. Its integral under $\nu_{\phi(k)}$ is
at most $5\tau'_k+4\tau_k'^4$ by \cref{lem:limits-coordinates}(a), which tends to $0$; by weak
convergence its $\mu$-integral is $0$, so it vanishes $\mu$-almost everywhere.

\emph{Step 4: convergence of integrals of quadratic growth.} Let $G\ge0$ be continuous on
$\R\times\R^{\nset n}$ with $G(\omega)\le a+b\sum_iz_i^2$ for all $\omega$, where $a\ge0$ and $b\ge1$.
Then $G$ is $\mu$-integrable and $\int G\,\dd\nu_{\phi(k)}\to\int G\,\dd\mu$. Indeed $G\circ F_k$ is
integrable by \cref{lem:compact}(g). Given $\varepsilon>0$, choose by \cref{lem:compact}(a) a number
$R'\ge0$ with $\Theta(R')\le\varepsilon/(2bn)$, and put $R=a+nbR'$. Pointwise
$\max(G-R,0)\le b\sum_i\max(z_i^2-R',0)$, and for large $k$, $64\tau_k'^2\le\varepsilon/(2bn)$; by
\cref{lem:compact}(h),
\[
\int\max(G(F_{\phi(k)})-R,0)\,\dd\gam{d_{\phi(k)}}\le bn\Bigl(\frac\varepsilon{2bn}
+\frac\varepsilon{2bn}\Bigr)=\varepsilon .
\]
\Cref{lem:limits-weak}(a) gives the claim.

\emph{Step 5: linear forms.} Let $w\in\R^{\nset n}$ and $\ell_w(\omega)=\sum_iw_iz_i$. By the
Cauchy--Schwarz inequality $\ell_w^2\le(1+\sum_iw_i^2)\sum_iz_i^2$, so Step 4 applies to $\ell_w^2$, and
to $\max(\ell_w,0)$ and $\max(-\ell_w,0)$, which are at most $1+\ell_w^2$. Hence $\ell_w$ is
$\mu$-integrable and $\int\ell_w\,\dd\nu_{\phi(k)}\to\int\ell_w\,\dd\mu$. Since $Z_{k,i}$ is bounded,
$\int\ell_w\,\dd\nu_{\phi(k)}=\sum_iw_i\int Z_{\phi(k),i}\,\dd\gam{d_{\phi(k)}}$, and by
\cref{lem:limits-coordinates}(b) this is at most $8\tau_k'^3\sum_i\abs{w_i}$ in absolute value. So
$\int\ell_w\,\dd\mu=0$.

\emph{Step 6: every linear form of $z$ is centred Gaussian under $\mu$.} Fix $w$ and put
$c=1+\sum_i\abs{w_i}$, so that $c+w_i\ge0$ for every $i$. Each $M^{(k)}_i$ is convex, being positive
with convex logarithm by (S2) with $A=\{i\}$, and a nonnegative combination of convex functions is
convex, so
\[
X_k=\sum_i(c+w_i)\frac{M^{(\phi(k))}_i-p^{(\phi(k))}_i}{\tau'_k}
=\frac1{\tau'_k}\sum_i(c+w_i)M^{(\phi(k))}_i-\frac1{\tau'_k}\sum_i(c+w_i)p^{(\phi(k))}_i
\]
is a positive multiple of a continuous convex function plus a constant, and its law under
$\gam{d_{\phi(k)}}$ has convex Gaussian quantile by \cref{lem:limits-weak}(c). Let
$Y_k=\ell_w\circ F_{\phi(k)}$; its law is the image of $\nu_{\phi(k)}$ under the continuous map
$\ell_w$, and these images converge to the image $\push\mu{\ell_w}$. By
\cref{lem:gaussian-limit}(b), for every $\varepsilon>0$,
$\gam{d_{\phi(k)}}(\{\varepsilon\le\abs{X_k-Y_k}\})\le4\tau_k'^4+4(c\tau'_k)^2/\varepsilon^2\to0$.
\Cref{lem:quantile-limit}(c) shows that $\push\mu{\ell_w}$ has convex Gaussian quantile. The same argument
for $-w$ shows that the image of $\push\mu{\ell_w}$ under $x\mapsto-x$, which is $\push\mu{\ell_{-w}}$,
has convex Gaussian quantile. By \cref{lem:quantile-limit}(d) there are
$\alpha\ge0$ and $\beta$ with $\push\mu{\ell_w}$ equal to the image of $\gamma$ under
$z\mapsto\alpha z+\beta$. Its mean is $\beta$, and it is $0$ by Step 5. Thus for every $w$ there is
$\sigma$ such that $\push\mu{\ell_w}$ is the image of $\gamma$ under $z\mapsto\sigma z$.

\emph{Step 7: a quantile convexity in the limit.} Put $\zeta_i(\omega)=z_i/\sqrt{m_i}$. We show that
for every $w\in\R^{\nset n}$ the law under $\mu$ of
\[
H(\omega)=u-\frac12\sum_i\zeta_i^2+\sum_iw_i\zeta_i=u-\sum_i\frac{z_i^2}{2m_i}+\sum_iv_iz_i,
\qquad v_i=w_i/\sqrt{m_i},
\]
has convex Gaussian quantile. The function $X_k$ below is $\tau_k'^{-2}$ times a nonnegative
combination of the convex functions $\log M^{(\phi(k))}_i$, plus a constant, and its coefficients are
chosen so that the divergent first-order terms combine into $U_{\phi(k)}$. Where $\marg^{(\phi(k))}\le2$ and every $\abs{Z_{\phi(k),i}}$ is at most the constant $R$ chosen below,
\cref{lem:gaussian-limit}(a) expands the $i$-th term of $X_k$ as
$Z_{\phi(k),i}/\tau'_k+v_iZ_{\phi(k),i}-Z_{\phi(k),i}^2/(2m_i)$ up to a small error. Each term
$Z_{\phi(k),i}/\tau'_k$ is of order $1/\tau'_k$, but their sum is $U_{\phi(k)}$, because
$\sum_iZ_{\phi(k),i}=\tau'_kU_{\phi(k)}$ there: the deviation of the sum is of the smaller order
$\tau_k'^2$. So $X_k$ is close to $H\circ F_{\phi(k)}$ off a set of small measure, which is what
\cref{lem:gaussian-limit}(c) quantifies. Every $p^{(k)}_i=\int M^{(k)}_i\,\dd\gam{d_k}$ is positive. For large $k$,
$p^{(\phi(k))}_i>m_i/2$ and $\tau'_k\abs{v_i}\le1$ for every $i$; then the coefficients
$p^{(\phi(k))}_i(1+\tau'_kv_i)$ are nonnegative, and
\[
X_k=\sum_i\frac{p^{(\phi(k))}_i(1+\tau'_kv_i)}{\tau_k'^2}\log\frac{M^{(\phi(k))}_i}{p^{(\phi(k))}_i}
\]
is $\tau_k'^{-2}$ times a nonnegative combination of the continuous convex functions
$\log M^{(\phi(k))}_i$ ((S2) with $A=\{i\}$), plus a constant. By \cref{lem:limits-weak}(c) its law
has convex Gaussian quantile. Let $Y_k=H\circ F_{\phi(k)}$, whose laws converge to $\push\mu H$. Let
$\varepsilon>0$ and $a>0$, and put $R=\sqrt{2nK_0/a}+1$, so that $nK_0/R^2\le a/2$. By Markov's
inequality and \cref{lem:compact}(g), $\gam{d_{\phi(k)}}(\{R<\abs{Z_{\phi(k),i}}\})\le K_0/R^2$ for
every $i$. As $k\to\infty$, $p^{(\phi(k))}\to m$ and $\tau'_k\to0$, so the sum
\[
\sum_i\Bigl(R^2\Bigl\lvert\frac1{2m_i}-\frac1{2p^{(\phi(k))}_i}\Bigr\rvert
+\frac{\tau'_kR^2\abs{v_i}}{2p^{(\phi(k))}_i}+\frac{4\tau'_kR^3}{(p^{(\phi(k))}_i)^2}\Bigr)
\]
tends to $0$; for large $k$ it is smaller than $\varepsilon$, $4\tau_k'^4<a/2$, and
$\tau'_kR<\min_jm_j/4$, whence $\tau'_kR\le p^{(\phi(k))}_i/2$. For such $k$,
\cref{lem:gaussian-limit}(c) and the identity
$H\circ F_{\phi(k)}=U_{\phi(k)}-\sum_iZ_{\phi(k),i}^2/(2m_i)+\sum_iv_iZ_{\phi(k),i}$ give
$\gam{d_{\phi(k)}}(\{\varepsilon\le\abs{X_k-Y_k}\})\le4\tau_k'^4+nK_0/R^2<a$. So these probabilities
tend to $0$, and \cref{lem:quantile-limit}(c) gives the claim.

\emph{Step 8: the Frobenius bound.} Put $C_{ij}=\int\zeta_i\zeta_j\,\dd\mu$. For $w\in\R^{\nset n}$,
$\sum_iw_i\zeta_i=\ell_{w'}$ with $w'_i=w_i/\sqrt{m_i}$, which is Gaussian of the required form by
Step 6. With Steps 2 and 7, \cref{lem:limits-frobenius} applies to $P=\mu$, $\zeta$ and $U=u$, and
gives $\sum_{i,j}C_{ij}^2\le4$.

\emph{Step 9: products of coordinates and the null vector.} For $i,j$, $(z_i\pm z_j)^2\le4\sum_lz_l^2$,
so Step 4 applies to $(z_i+z_j)^2$ and $(z_i-z_j)^2$. By polarisation,
$z_iz_j=((z_i+z_j)^2-(z_i-z_j)^2)/4$ is $\mu$-integrable and
\[
\int Z_{\phi(k),i}Z_{\phi(k),j}\,\dd\gam{d_{\phi(k)}}\to\int z_iz_j\,\dd\mu=C_{ij}\sqrt{m_im_j}.
\]
By Step 3, $\sum_jC_{ij}\sqrt{m_j}=\int z_i\bigl(\sum_jz_j\bigr)/\sqrt{m_i}\,\dd\mu=0$.

\emph{Step 10: the limit of $A_{ij}$.} Since $p^{(k)}_i\ge0$, $\sum_ip^{(k)}_i=1$, and $U_k^2$,
$Z_{k,l}^2$ are integrable with the bounds of \cref{lem:compact}(e) and (g),
\cref{lem:limits-coordinates}(c) with $\mu=\gam{d_{\phi(k)}}$ gives
\[
\Bigl\lvert\frac{A^{(\phi(k))}_{ij}}{\tau_k'^2}-\int Z_{\phi(k),i}Z_{\phi(k),j}\,\dd\gam{d_{\phi(k)}}
\Bigr\rvert\le\tau'_k(2\cdot4+K_0+K_0)+4\tau_k'^2\cdot4+24\tau_k'^2\to0 .
\]
With Step 9 this gives $A^{(\phi(k))}_{ij}/\tau_k'^2\to C_{ij}\sqrt{m_im_j}$.

\emph{Step 11: the last limit.} The quantity in question is nonnegative. Let $a>0$ and choose by
\cref{lem:compact}(a) a number $R\ge0$ with $\Theta(R)\le a/(16n)$. Since $\tau'_k\le1$, and by
\cref{lem:compact}(e)--(h) the hypotheses of \cref{lem:limits-coordinates}(d) hold with $K=K_0$ and
$T=\Theta(R)+64\tau_k'^2$, the quantity is at most
\[
n\bigl(4(\Theta(R)+64\tau_k'^2)+4R\tau'_k(n(1+K_0)+5n)+24\tau_k'^2\bigr)
\le\frac a4+n\bigl(256\tau_k'^2+4R\tau'_k(n(1+K_0)+5n)+24\tau_k'^2\bigr),
\]
and the last term is smaller than $a/2$ for large $k$.
\end{proof}

\Cref{prop:matrix} is used in \cref{sec:finite} through the families $M_i=\lik{\ind{\{B=i\}}}$ of
label data, after the labels of vanishing limiting mass have been merged.

\section{Finite targets and fixed coordinate dimension}\label{sec:finite}

This section proves the bound $\Rec VY\le(2\HS V+\eta)\sqrt J$ for small divergence integrals $J$ in two
cases: targets with finitely many values, given as a function of a label (\cref{lem:finite-values}(b)),
and bounded measurable targets in a fixed Euclidean space $\Eu K$ (\cref{lem:fixed-dimension}). In
both, $J$ is the integral of a function $\psi$ satisfying ($\psi1$), ($\psi2$) and ($\psi3$) of
\cref{sec:limits-setting} at the density $\marg$, and the threshold for $J$ does not depend on the
dimension $d$ of the observation. The first case is reduced to \cref{prop:matrix} by compactness; the
second follows from the first by rounding the coordinates. \Cref{lem:fixed-dimension} is the input of
\cref{sec:sharp}, where the dimension $K$ of the target is removed.

\subsection{Label targets}\label{sec:finite-labels}

For label data $(P,B,X,G)$ with $n$ labels in dimension $d$ (\cref{def:data}(b), without a condition on
the masses) we write
\[
M_i=\lik{\ind{B^{-1}\{i\}}},\qquad p_i=P(B^{-1}\{i\}),\qquad
A_{ij}=\int\frac{(M_i-p_i\marg)(M_j-p_j\marg)}{\marg}\,\dd\gam d ,
\]
with $\lik W$ and $\marg$ formed from $P$ and $X$ (\cref{def:likelihood}). For $p\in\R^{\nset n}$ and
$g\in\R^{\nset n\times\nset n}$ the \emph{centred Gram matrix} is
\[
g^{c}(p)_{ij}=g_{ij}-\sum_lp_lg_{il}-\sum_lp_lg_{lj}+\sum_{l,l'}p_lp_{l'}g_{ll'}
\qquad(i,j\in\nset n).
\]

\begin{lemma}\label{lem:finite-formulas}
Let $P$ be a probability measure on $\Omega$, $n,d\in\N$, and $B\colon\Omega\to\nset n$,
$X\colon\Omega\to\Eu d$ measurable.
\begin{enumerate}[label=(\alph*)]
\item For every $A\subseteq\nset n$ and $y\in\Eu d$, $\sum_{i\in A}M_i(y)=\lik{\ind{B^{-1}(A)}}(y)$,
and $\sum_{i\in\nset n}M_i=\marg$.
\item If $p_i>0$ for every $i$, then every $M_i$ is positive, continuous and $\gam d$-integrable with
$\int M_i\,\dd\gam d=p_i$, and $y\mapsto\log\sum_{i\in A}M_i(y)$ is convex for every nonempty
$A\subseteq\nset n$.
\item If $(P,B,X,G)$ are label data, then $\cE{\ind{B^{-1}\{i\}}}Y=M_i(Y)/\marg(Y)$ $P$-almost
everywhere for every $i$, and for every real Hilbert space $H$ and $w\colon\nset n\to H$,
\[
\Rec{w\circ B}{Y}=\sum_{i,j}\inner{w_i}{w_j}A_{ij}.
\]
\item For every real Hilbert space $H$ and $w\colon\nset n\to H$,
\[
\HS{w\circ B}=\Bigl(\sum_{i,j}p_ip_j\Bigl\langle w_i-\sum_lp_lw_l,\,w_j-\sum_lp_lw_l\Bigr\rangle^2
\Bigr)^{1/2}.
\]
\item For a real inner product space $H$, $w\colon\nset n\to H$, $p\in\R^{\nset n}$ and
$g_{ij}=\inner{w_i}{w_j}$,
$\inner{w_i-\sum_lp_lw_l}{w_j-\sum_lp_lw_l}=g^c(p)_{ij}$.
\item Let $m\in\R^{\nset n}$ with $m_i\ge0$, and $\Gamma,C\in\R^{\nset n\times\nset n}$ with
$C_{ij}=C_{ji}$, $\sum_jC_{ij}\sqrt{m_j}=0$ for every $i$, and $\sum_{i,j}C_{ij}^2\le4$. Then
\[
\sum_{i,j}\Gamma_{ij}C_{ij}\sqrt{m_im_j}\le2\Bigl(\sum_{i,j}m_im_j\,\Gamma^c(m)_{ij}^2\Bigr)^{1/2}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $A\subseteq\nset n$, $\ind{B^{-1}(A)}=\sum_{i\in A}\ind{B^{-1}\{i\}}$ pointwise, and $\lik W$ is
linear in bounded measurable $W$; for $A=\nset n$ the indicator is $1$ and $\lik1=\marg$.

(b) By \cref{lem:density}(b), $M_i$ is continuous and integrable with
$\int M_i\,\dd\gam d=P(B^{-1}\{i\})=p_i$. For nonempty $A$, $\int\ind{B^{-1}(A)}\,\dd P\ge p_i>0$ for
any $i\in A$, so by (a) and \cref{lem:density}(c) the function $\sum_{i\in A}M_i$ is positive and its
logarithm is convex; $A=\{i\}$ gives positivity of $M_i$.

(c) The first claim is \cref{lem:density}(f) applied to the shift model with $T=(B,X)$, $\chi$ the
second projection and $w(b,x)=\ind{\{b=i\}}$. Pointwise $w(B)=\sum_i\ind{B^{-1}\{i\}}w_i$; conditional
expectation is linear, and $\int w(B)\,\dd P=\sum_ip_iw_i$. Hence, almost everywhere,
\[
\cE{w\circ B}Y-\int w(B)\,\dd P=\sum_i\Bigl(\frac{M_i(Y)}{\marg(Y)}-p_i\Bigr)w_i,
\qquad
\Bigl\lVert\cE{w\circ B}Y-\int w(B)\,\dd P\Bigr\rVert^2=\sum_{i,j}\inner{w_i}{w_j}F_{ij}(Y),
\]
with $F_{ij}=(M_i/\marg-p_i)(M_j/\marg-p_j)$. Since $0\le M_i\le\marg$, $\abs{F_{ij}}\le1$, and
\cref{lem:density}(e) gives $\int F_{ij}(Y)\,\dd P=\int F_{ij}\marg\,\dd\gam d=A_{ij}$.

(d) For $g\colon\nset n\to E$ with values in a Banach space, $\int g(B)\,\dd P=\sum_ip_ig_i$. Applying
this to the inner integral and then to the outer one in \cref{def:recovery}, with
$\bar V=\sum_lp_lw_l$, gives the formula.

(e) Expand the inner product bilinearly:
$\inner{w_i}{\sum_lp_lw_l}=\sum_lp_lg_{il}$, $\inner{\sum_lp_lw_l}{w_j}=\sum_lp_lg_{lj}$ and
$\inner{\sum_lp_lw_l}{\sum_{l'}p_{l'}w_{l'}}=\sum_{l,l'}p_lp_{l'}g_{ll'}$.

(f) Put $a_i=\sum_lm_l\Gamma_{il}$, $b_j=\sum_lm_l\Gamma_{lj}$ and $c=\sum_{l,l'}m_lm_{l'}\Gamma_{ll'}$, so that
$\Gamma_{ij}=\Gamma^c(m)_{ij}+a_i+b_j-c$. Since $\sqrt{m_im_j}=\sqrt{m_i}\sqrt{m_j}$,
\[
\sum_{i,j}a_iC_{ij}\sqrt{m_i}\sqrt{m_j}=\sum_ia_i\sqrt{m_i}\sum_jC_{ij}\sqrt{m_j}=0,
\]
likewise for the terms with $c$, and for the terms with $b_j$ after the symmetry $C_{ij}=C_{ji}$.
Hence the left side equals $\sum_{i,j}\sqrt{m_i}\sqrt{m_j}\,\Gamma^c(m)_{ij}\,C_{ij}$, and the
Cauchy--Schwarz inequality on $\nset n\times\nset n$ bounds it by
$(\sum_{i,j}m_im_j\Gamma^c(m)_{ij}^2)^{1/2}(\sum_{i,j}C_{ij}^2)^{1/2}$, with the last factor at most $2$.
\end{proof}

The core of the argument, part (a) of the next lemma, is a statement about sequences of families of
densities: the violation of the bound along divergence integrals tending to zero is impossible.

\begin{lemma}\label{lem:finite-values}
Let $n\in\N$, $r,\eta\in\R$ with $\eta>0$, and $\psi\colon\R\to\R$ measurable satisfying ($\psi1$),
($\psi2$) and ($\psi3$).
\begin{enumerate}[label=(\alph*)]
\item There are no $d_k\in\N$, $M^{(k)}=(M^{(k)}_i)_{i\in\nset n}$ with
$M^{(k)}_i\colon\Eu{d_k}\to\R$, $p^{(k)}\in\R^{\nset n}$, $g^{(k)},I^{(k)}\in\R^{\nset n\times\nset n}$
and $J_k\in\R$ ($k\in\N$) such that for every $k$, writing $M,p,g,I,J,d$ for
$M^{(k)},p^{(k)},g^{(k)},I^{(k)},J_k,d_k$ and $\marg=\sum_iM_i$:
\begin{enumerate}[label=(\roman*)]
\item every $M_i$ is nonnegative, continuous and $\gam d$-integrable with $\int M_i\,\dd\gam d=p_i$,
and $\sum_ip_i=1$;
\item for every $A\subseteq\nset n$ with $\sum_{i\in A}p_i>0$, the function $\sum_{i\in A}M_i$ is
positive everywhere and its logarithm is convex;
\item $\psi\circ\marg$ is $\gam d$-integrable, $\int\psi(\marg)\,\dd\gam d=J$ and $J\le1/(k+64)$;
\item $I_{ij}=\int(M_i-p_i\marg)(M_j-p_j\marg)/\marg\,\dd\gam d$ for all $i,j$, and
$I_{ii}\le2^{41}(p_i\sqrt J+J)$ for every $i$;
\item $\abs{g_{ij}}\le r$ for all $i,j$;
\item $\displaystyle 2\sqrt J\Bigl(\sum_{i,j}p_ip_j\,g^c(p)_{ij}^2\Bigr)^{1/2}+\eta\sqrt J
<\sum_{i,j}g_{ij}I_{ij}$.
\end{enumerate}
\item There is a real $\delta>0$ such that the following holds for every $d\in\N$, all label data
$(P,B,X,G)$ with $n$ labels in dimension $d$, every real Hilbert space $H$ and every
$w\colon\nset n\to H$ with $\nrm{w_i}\le r$ for every $i$: if $\psi\circ\marg$ is $\gam d$-integrable,
where $\marg=\marg^{P,X}$, and $J=\int\psi(\marg)\,\dd\gam d\le\delta$, then
\[
\Rec{w\circ B}{X+G}\le2\sqrt J\,\HS{w\circ B}+\eta\sqrt J .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Suppose such data exist. We write $\marg^{(k)}=\sum_iM^{(k)}_i$ and suppress $k$ where no confusion
arises.

\emph{Step 1: elementary properties.} By (i), $0\le p_i\le1$, and $\marg>0$ by (ii) with
$A=\nset n$. Since $0\le M_i\le\marg$, $\abs{M_i-p_i\marg}\le\marg$; hence for continuous $a,b$ with
$\abs a,\abs b\le\marg$ the function $ab/\marg$ is integrable, being bounded by $\marg$. Thus $I$ is
symmetric, $I_{ii}\ge0$, and the Cauchy--Schwarz inequality for the functions
$(M_i-p_i\marg)/\sqrt\marg$ gives $I_{ij}^2\le I_{ii}I_{jj}$. Also $J\ge0$, since $\psi\ge0$ on
$(0,\infty)$.

\emph{Step 2: $J_k>0$.} If $J_k=0$, then $I_{ii}\le0$ by (iv), so $I_{ii}=0$ and $I_{ij}=0$ for all
$i,j$, and (vi) reads $0<0$.

\emph{Step 3: the scale.} By (iii), $J_k\to0$ and $J_k\le1/64$. Put $\tau_k=J_k^{1/4}>0$; then
$\tau_k^4=J_k$, $\tau_k^2=\sqrt{J_k}\le1/8$ and $\tau_k\to0$. By (i), $n\ge1$, and by (v),
$r\ge\abs{g_{00}}\ge0$.

\emph{Step 4: limits of the masses and Gram coefficients.} The pairs $(p^{(k)},g^{(k)})$ lie in a closed
ball of $\R^{\nset n}\times\R^{\nset n\times\nset n}$, so a subsequence $\phi_1$ converges:
$p^{(\phi_1(k))}\to m$ and $g^{(\phi_1(k))}\to G^0$. Then $m_i\ge0$ and $\sum_im_i=1$, so some
$i_0$ has $m_{i_0}\ne0$.

\emph{Step 5: merging the labels of vanishing limiting mass.} Let $\Lambda=\{i:m_i\ne0\}$, let $n'$ be
its number of elements, let $e\colon\Lambda\to\nset{n'}$ be a bijection, and write $\mathrm{rep}=e^{-1}$.
Define $\sigma\colon\nset n\to\nset{n'}$ by $\sigma(i)=e(i)$ for $i\in\Lambda$ and $\sigma(i)=e(i_0)$
otherwise. Then $\sigma(\mathrm{rep}(j))=j$, $\mathrm{rep}(\sigma(i))=i$ when $m_i\ne0$, and
$\sum_{i:\sigma(i)=j}m_i=m_{\mathrm{rep}(j)}>0$. Choose $k_0$ with $p^{(\phi_1(k))}_{\mathrm{rep}(j)}>0$
for all $j$ and $k\ge k_0$, and put $\phi(k)=\phi_1(k+k_0)$. For the merged families
\[
M'_j=\sum_{i:\sigma(i)=j}M_i,\qquad p'_j=\sum_{i:\sigma(i)=j}p_i,\qquad
I'_{jl}=\sum_{i:\sigma(i)=j}\ \sum_{i':\sigma(i')=l}I_{ii'}\qquad(j,l\in\nset{n'}),
\]
along $\phi$ we have $p'_j\ge p_{\mathrm{rep}(j)}>0$, $\sum_jM'_j=\marg$, $\sum_jp'_j=1$, and, by
linearity of the integral, $I'_{jl}=\int(M'_j-p'_j\marg)(M'_l-p'_l\marg)/\marg\,\dd\gam d$. For
$A'\subseteq\nset{n'}$, $\sum_{j\in A'}M'_j=\sum_{i:\sigma(i)\in A'}M_i$, and likewise for $p'$.

Let $m'_j=m_{\mathrm{rep}(j)}$ and $G'_{jl}=G^0_{\mathrm{rep}(j)\mathrm{rep}(l)}$. Two identities
relate the merged and the original quantities. Since every sum over $\nset n$ of a function vanishing
at the $i$ with $m_i=0$ equals the sum over $j\in\nset{n'}$ of its values at $\mathrm{rep}(j)$,
\[
G'^c(m')_{jl}=G^{0c}(m)_{\mathrm{rep}(j)\mathrm{rep}(l)},\qquad
\sum_{j,l}m'_jm'_l\,G'^c(m')_{jl}^2=\sum_{i,i'}m_im_{i'}\,G^{0c}(m)_{ii'}^2=:F .
\]
Regrouping the double sum along the fibres of $\sigma$ gives, for every $G\in\R^{\nset{n'}\times\nset{n'}}$,
\[
\sum_{j,l}G_{jl}\sum_{i:\sigma(i)=j}\ \sum_{i':\sigma(i')=l}I_{ii'}=\sum_{i,i'}G_{\sigma(i)\sigma(i')}I_{ii'}.
\]

\emph{Step 6: the merged recovery has a limit bounded by $2\sqrt F$.} We show that there are a strictly
increasing $\phi_2$ and $T\le2\sqrt F$ with
\[
\frac1{\sqrt{J_{\phi(\phi_2(k))}}}\sum_{j,l}g^{(\phi(\phi_2(k)))}_{\mathrm{rep}(j)\mathrm{rep}(l)}
I'^{(\phi(\phi_2(k)))}_{jl}\to T .
\]
If $n'\ge2$, we apply \cref{prop:matrix} with $n'$ labels to the families $M'^{(\phi(k))}$, masses
$p'^{(\phi(k))}$, limits $m'$, the function $\psi$ and the scales $\tau_{\phi(k)}$. Its hypotheses hold:
every $M'_j$ is positive by (ii), since its fibre has positive mass; for nonempty $A'\subseteq\nset{n'}$
the set $\{i:\sigma(i)\in A'\}$ has positive mass, so (ii) gives the convexity of
$\log\sum_{j\in A'}M'_j$; continuity, integrability, $\int M'_j\,\dd\gam d=p'_j$ and $\sum_jp'_j=1$
follow from (i); $p'^{(\phi(k))}_j\to\sum_{i:\sigma(i)=j}m_i=m'_j>0$; $\psi$ satisfies ($\psi1$) to
($\psi3$), $\psi\circ\marg$ is integrable with integral $J=\tau^4$, $\tau^2\le1/8$ and $\tau\to0$ by
Step 3. We obtain $\phi_2$ and $C$ with $\sum_{j,l}C_{jl}^2\le4$, $\sum_lC_{jl}\sqrt{m'_l}=0$ and
$I'_{jl}/\tau^2\to C_{jl}\sqrt{m'_jm'_l}$ along $\phi\circ\phi_2$. Since $I'$ is symmetric, uniqueness of
limits gives $C_{jl}=C_{lj}$. As $\tau^2=\sqrt J$ and $g_{\mathrm{rep}(j)\mathrm{rep}(l)}\to G'_{jl}$,
the displayed sequence tends to $T=\sum_{j,l}G'_{jl}C_{jl}\sqrt{m'_jm'_l}$, and
\cref{lem:finite-formulas}(f) gives $T\le2(\sum_{j,l}m'_jm'_lG'^c(m')_{jl}^2)^{1/2}=2\sqrt F$. If $n'=1$, every
$i$ has $\sigma(i)=0$, and
$I'_{00}=\int(\sum_i(M_i-p_i\marg))^2/\marg\,\dd\gam d=0$ because $\sum_iM_i=\marg$ and
$\sum_ip_i=1$; we take $\phi_2$ the identity and $T=0\le2\sqrt F$.

\emph{Step 7: replacing the values by representatives costs nothing in the limit.} Write
$\nu=\phi\circ\phi_2$. By the regrouping identity of Step 5,
\[
\sum_{i,i'}g_{ii'}I_{ii'}-\sum_{j,l}g_{\mathrm{rep}(j)\mathrm{rep}(l)}I'_{jl}
=\sum_{i,i'}\bigl(g_{ii'}-g_{\mathrm{rep}(\sigma(i))\mathrm{rep}(\sigma(i'))}\bigr)I_{ii'} .
\]
We show that every term divided by $\sqrt{J}$ tends to $0$ along $\nu$. If $m_i\ne0$ and $m_{i'}\ne0$,
the term is $0$. Otherwise $m_im_{i'}=0$. The first factor is at most $2r$ in absolute value by (v).
By (iv), $I_{ii}\le2^{41}\sqrt J(p_i+\sqrt J)$, so Step 1 gives
$\abs{I_{ii'}}\le\sqrt{I_{ii}I_{i'i'}}\le2^{41}\sqrt J\bigl((p_i+\sqrt J)(p_{i'}+\sqrt J)\bigr)^{1/2}$.
The term divided by $\sqrt J$ is therefore at most
$2r\cdot2^{41}((p_i+\sqrt J)(p_{i'}+\sqrt J))^{1/2}$ in absolute value, which tends to
$2r\cdot2^{41}\sqrt{m_im_{i'}}=0$. With Step 6,
\[
\frac1{\sqrt{J_{\nu(k)}}}\sum_{i,i'}g^{(\nu(k))}_{ii'}I^{(\nu(k))}_{ii'}\to T .
\]

\emph{Step 8: the contradiction.} The centred Gram matrix is a polynomial in $(p,g)$, so
$g^{(\nu(k))c}(p^{(\nu(k))})\to G^{0c}(m)$ and
$(\sum_{i,j}p_ip_jg^c(p)_{ij}^2)^{1/2}\to\sqrt F$ along $\nu$. Dividing (vi) by $\sqrt J>0$ and passing
to the limit gives $2\sqrt F+\eta\le T\le2\sqrt F$, which contradicts $\eta>0$.

(b) Suppose that no such $\delta$ exists. Then for every $k\in\N$ the choice $\delta=1/(k+64)$ fails, and
we obtain $d_k$, label data $(P,B,X,G)$, a Hilbert space $H$ and $w$ with $\nrm{w_i}\le r$, with
$\psi\circ\marg$ integrable, $J_k=\int\psi(\marg)\,\dd\gam{d_k}\le1/(k+64)$ and
$\Rec{w\circ B}{X+G}>2\sqrt{J_k}\HS{w\circ B}+\eta\sqrt{J_k}$. Put $M^{(k)}_i=\lik{\ind{B^{-1}\{i\}}}$,
$p^{(k)}_i=P(B^{-1}\{i\})$, $g^{(k)}_{ij}=\inner{w_i}{w_j}$, and let $I^{(k)}_{ij}$ be the integral
$A_{ij}$ of these data. We verify (i) to (vi) of (a) with $r^2$ in place of $r$.

(i) $M_i\ge0$ because the indicator is nonnegative, and continuity, integrability and
$\int M_i\,\dd\gam d=p_i$ hold by \cref{lem:density}(b); $\sum_ip_i=1$. (ii) For $A$ with
$\sum_{i\in A}p_i>0$, $\sum_{i\in A}M_i=\lik{\ind{B^{-1}(A)}}$ by \cref{lem:finite-formulas}(a), and
$\int\ind{B^{-1}(A)}\,\dd P=\sum_{i\in A}p_i>0$, so \cref{lem:density}(c) gives positivity and
convexity of the logarithm. (iii) holds by construction, since $\sum_iM_i=\marg$. (iv) By linearity of
$W\mapsto\lik W$, $M_i-p_i\marg=\lik{\ind{B^{-1}\{i\}}-p_i}$, and $J\le1/64$; \cref{prop:event}(d) for $W=\ind{B^{-1}\{i\}}$, which satisfies $0\le W\le1$ and $\int W\,\dd P=p_i$,
gives $I_{ii}=\int(M_i-p_i\marg)^2/\marg\,\dd\gam d\le2^{41}(p_i\sqrt J+J)$. (v)
$\abs{\inner{w_i}{w_j}}\le\nrm{w_i}\nrm{w_j}\le r^2$. (vi) By \cref{lem:finite-formulas}(c),
$\Rec{w\circ B}{X+G}=\sum_{i,j}g_{ij}I_{ij}$, and by \cref{lem:finite-formulas}(d) and (e),
$\HS{w\circ B}=(\sum_{i,j}p_ip_jg^c(p)_{ij}^2)^{1/2}$. So the failure of the bound is (vi), and
(a) shows that these sequences cannot exist.
\end{proof}

\subsection{Targets in a fixed coordinate dimension}\label{sec:finite-fixed}

For a bounded target with values in $\Eu K$ we round the coordinates to a grid. The rounded target
takes finitely many values and is a function of the input, so \cref{lem:finite-values}(b) applies to it,
and the rounding errors are controlled by \cref{prop:event}(e) and by the following two lemmas. The
setting is the shift model of \cref{sec:densities}: $T$, $G$, $\chi$ measurable, $\push PG=\gam d$, $G$
independent of $T$, $X=\chi\circ T$, $Y=X+G$, and $\marg=\marg^{P,X}$.

\begin{lemma}\label{lem:finite-covariance}
Let $P$ be a probability measure on $\Omega$ and $H$ a real Hilbert space.
\begin{enumerate}[label=(\alph*)]
\item If $V,W\colon\Omega\to H$ are strongly measurable and $\nrm{V(\omega)},\nrm{W(\omega)}\le C$ for
every $\omega$, then
\[
\abs{\HS V-\HS W}\le\Bigl(2\int\nrm{V-W}^2\,\dd P\,\Bigl(\int\nrm V^2\,\dd P+\int\nrm W^2\,\dd P\Bigr)
\Bigr)^{1/2}.
\]
\item If $V\colon\Omega\to H$ satisfies $\nrm{V(\omega)}\le\rho$ for every $\omega$, then
$\HS V\le4\rho^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\bar V=\int V\,\dd P$, $\bar W=\int W\,\dd P$, and on $\Omega\times\Omega$ put
$F(\omega,\omega')=\inner{V(\omega)-\bar V}{V(\omega')-\bar V}$ and $F'$ likewise with $W$. Both are
bounded and strongly measurable, so by Fubini $\HS V$ and $\HS W$ are the norms of $F$ and $F'$ in
$L^2(P\otimes P)$, and $\abs{\HS V-\HS W}$ is at most the norm of $F-F'$. With
$\Delta=(V-\bar V)-(W-\bar W)$,
$F-F'=\inner{\Delta(\omega)}{V(\omega')-\bar V}+\inner{W(\omega)-\bar W}{\Delta(\omega')}$, so
$(F-F')^2\le2\nrm{\Delta(\omega)}^2\nrm{V(\omega')-\bar V}^2+2\nrm{W(\omega)-\bar W}^2\nrm{\Delta(\omega')}^2$.
Integrating over the product and using $\int\nrm{U-\int U}^2\,\dd P=\int\nrm U^2\,\dd P-\nrm{\int U}^2$
for $U=V-W$, $V$ and $W$ gives the claim.

(b) The bound $\nrm{\bar V}\le\rho$ holds by the norm-integral inequality when $V$ is integrable and
by the zero-integral convention otherwise. Hence $\nrm{V(\omega)-\bar V}\le2\rho$, the integrand
$\inner{V(\omega)-\bar V}{V(\omega')-\bar V}^2$ is at most $16\rho^4$, and $\HS V\le4\rho^2$. The same
convention applies to either nonintegrable scalar integral in the definition of $\HS V$
(\cref{def:recovery}).
\end{proof}

\begin{lemma}\label{lem:finite-minkowski}
Consider a shift model as above, with $\marg=\marg^{P,\chi\circ T}$.
\begin{enumerate}[label=(\alph*)]
\item If $K\in\N$, $f\colon\alpha\to\Eu K$ is measurable and $\nrm{f(t)}\le\rho$ for every $t$, then
$\Rec{f\circ T}Y=\sum_{a\in\nset K}\Rec{f_a\circ T}Y$, where $f_a$ is the coordinate $a$ of $f$.
\item If $u,v\colon\alpha\to\R$ are measurable with $\abs u,\abs v\le C$ everywhere and $\theta>0$,
then
\[
\Rec{(u+v)\circ T}Y\le(1+\theta)\Rec{u\circ T}Y+(1+1/\theta)\Rec{v\circ T}Y .
\]
\item If $w\colon\alpha\to\R$ is measurable with $\abs w\le C$ everywhere and $c\in\R$, then
$\Rec{c\,w\circ T}Y=c^2\Rec{w\circ T}Y$.
\end{enumerate}
\end{lemma}

\begin{proof}
For real measurable $w$ with $\abs w\le C$ and $c=\int w(T)\,\dd P$, \cref{lem:density}(f) and
linearity of $W\mapsto\lik W$ give
$\Rec{w\circ T}Y=\int\lik{w\circ T-c}^2/\marg\,\dd\gam d$; the integrand is integrable because
$\lik W^2\le\lik{W^2}\marg$ by the Cauchy--Schwarz inequality for the measure
$\lr{X(\omega)}(y)\,\dd P(\omega)$.

(a) Let $Z=\cE{f\circ T}Y$ and $c=\int f(T)\,\dd P$. The coordinate maps $x\mapsto x_a$ are
continuous linear functionals on $\Eu K$, so they commute with the integral and with the conditional
expectation: $(Z-c)_a=\cE{f_a\circ T}Y-\int f_a(T)\,\dd P$ almost everywhere. Since
$\nrm{Z-c}^2=\sum_a(Z-c)_a^2$, integrating gives the claim.

(b) Let $\bar u=\int u(T)\,\dd P$ and $\bar v=\int v(T)\,\dd P$. Then
$\lik{(u+v)\circ T-\bar u-\bar v}=\lik{u\circ T-\bar u}+\lik{v\circ T-\bar v}$, and
$(a+b)^2\le(1+\theta)a^2+(1+1/\theta)b^2$ for real $a,b$ (expand and use
$2ab\le\theta a^2+b^2/\theta$). Divide by $\marg$ and integrate.

(c) $\lik{c\,w\circ T-c\int w(T)}=c\,\lik{w\circ T-\int w(T)}$.
\end{proof}

\begin{lemma}\label{lem:fixed-dimension}
Let $K\in\N$, $\rho,\eta\in\R$ with $\rho\ge0$ and $\eta>0$, and $\psi\colon\R\to\R$ measurable
satisfying ($\psi1$), ($\psi2$) and ($\psi3$). There is a real $\delta>0$ such that the following holds
for every $d\in\N$, every probability space $(\Omega,P)$, every measurable space $\alpha$ and all
measurable $T\colon\Omega\to\alpha$, $G\colon\Omega\to\Eu d$, $\chi\colon\alpha\to\Eu d$ and
$f\colon\alpha\to\Eu K$ with $\push PG=\gam d$, $G$ independent of $T$ and $\nrm{f(t)}\le\rho$ for every
$t\in\alpha$: if $\psi\circ\marg$ is $\gam d$-integrable, where $\marg=\marg^{P,\chi\circ T}$, and
$J=\int\psi(\marg)\,\dd\gam d\le\delta$, then
\[
\Rec{f\circ T}{\chi\circ T+G}\le2\sqrt J\,\HS{f\circ T}+\eta\sqrt J .
\]
\end{lemma}

\begin{proof}
\emph{Constants.} Put $r=\sqrt K(\rho+1)$ and $c=\sqrt{2K(\rho^2+r^2)}$. Choose $\theta\in(0,1]$
with $4\rho^2\theta\le\eta/8$, then $\beta\in(0,1]$ with $\beta c\le\eta/16$ and
$K\beta2^{43}\le\eta\theta/4$, and let $N=\lceil\rho/\beta\rceil$, so that $\rho\le N\beta\le\rho+1$. Let $\delta_1>0$ be given by
\cref{lem:finite-values}(b) for $(2N+1)^K$ labels, the radius $r$, the tolerance $\eta/8$ and $\psi$, and
put $\delta=\min(\delta_1,1/64)$. Given data as in the statement, write $Y=\chi\circ T+G$; then
$J\le1/64$, $J\le\delta_1$, $\sqrt J\le1$ and $J\le\sqrt J$.

\emph{The grid.} For $x\in\R$ let $\mathrm{idx}(x)=\min(\max(\lfloor x/\beta\rfloor+N,0),2N)\in\nset{2N+1}$.
If $\abs x\le N\beta$, then $\lfloor x/\beta\rfloor\in[-N,N]$ and $\mathrm{idx}(x)-N=\lfloor x/\beta\rfloor$.
Identify $\nset{2N+1}^{\nset K}$ with $\nset{(2N+1)^K}$, let $b(t)=(\mathrm{idx}(f_a(t)))_{a\in\nset K}$, and
for a label $\iota=(\iota_a)_a$ let $w_\iota\in\Eu K$ have coordinates $\beta(\iota_a-N)$, the
subtraction $\iota_a-N$ being taken in the integers. Then $b$ is
measurable, $\abs{(w_\iota)_a}\le N\beta\le\rho+1$, so $\nrm{w_\iota}\le r$, and since
$\abs{f_a(t)}\le\nrm{f(t)}\le\rho\le N\beta$,
\[
w_{b(t)}=\bigl(\beta\lfloor f_a(t)/\beta\rfloor\bigr)_{a\in\nset K},\qquad
e_a(t)=f_a(t)-(w_{b(t)})_a\in[0,\beta] .
\]
Let $u_a(t)=(w_{b(t)})_a$. Then $\abs{u_a},\abs{e_a}\le r+1$.

\emph{Rounding errors.} Since $0\le e_a/\beta\le1$, \cref{lem:finite-minkowski}(c) and \cref{prop:event}(e) give
$\Rec{e_a\circ T}Y=\beta^2\Rec{(e_a/\beta)\circ T}Y\le\beta^2\,2^{41}(\sqrt J+J)$. By
\cref{lem:finite-minkowski}(b) for $f_a=u_a+e_a$,
$\Rec{f_a\circ T}Y\le(1+\theta)\Rec{u_a\circ T}Y+(1+1/\theta)\beta^22^{41}(\sqrt J+J)$. Summing over
$a$ with \cref{lem:finite-minkowski}(a), applied to $f$ and to $t\mapsto w_{b(t)}$,
\[
\Rec{f\circ T}Y\le(1+\theta)\Rec{w_b\circ T}Y+K(1+1/\theta)\beta^22^{41}(\sqrt J+J).
\]

\emph{The rounded target.} $(P,b\circ T,\chi\circ T,G)$ are label data with $(2N+1)^K$ labels:
$G$ is independent of $(b(T),\chi(T))$, a measurable function of $T$. The density $\marg$ is the same,
so \cref{lem:finite-values}(b) gives
$\Rec{w_b\circ T}Y\le2\sqrt J\,\HS{w_b\circ T}+(\eta/8)\sqrt J$. Since $\nrm{f-w_b}^2\le K\beta^2$,
$\nrm f^2\le\rho^2$ and $\nrm{w_b}^2\le r^2$, \cref{lem:finite-covariance}(a) gives
$\abs{\HS{f\circ T}-\HS{w_b\circ T}}\le(2K\beta^2(\rho^2+r^2))^{1/2}=\beta c\le\eta/16$, and
\cref{lem:finite-covariance}(b) gives $\HS{f\circ T}\le4\rho^2$, hence $\theta\HS{f\circ T}\le\eta/8$
by the choice of $\theta$.

\emph{Collecting terms.} With $\HS{w_b\circ T}\le\HS{f\circ T}+\eta/16$ and $\theta\le1$,
\[
(1+\theta)\bigl(2\sqrt J\,\HS{w_b\circ T}+\tfrac\eta8\sqrt J\bigr)
\le2\sqrt J\,\HS{f\circ T}+2\sqrt J\,\theta\HS{f\circ T}+\tfrac{\eta}{4}\sqrt J+\tfrac\eta4\sqrt J
\le2\sqrt J\,\HS{f\circ T}+\tfrac{3\eta}4\sqrt J .
\]
For the last term, $1+1/\theta\le2/\theta$, $\sqrt J+J\le2\sqrt J$ and $K\beta2^{43}\le\eta\theta/4$
give
\[
K(1+1/\theta)\beta^22^{41}(\sqrt J+J)\le K\beta2^{43}\cdot\frac\beta\theta\sqrt J
\le\frac{\eta\theta}4\cdot\frac\beta\theta\sqrt J\le\frac\eta4\sqrt J ,
\]
using $\beta\le1$. Adding the two estimates gives the claim.
\end{proof}

\section{Removal of the target dimension and attainment}\label{sec:sharp}

This section proves \cref{thm:sharp}. The first assertion is obtained from the bound for targets of
fixed coordinate dimension in \cref{lem:fixed-dimension} in three steps. A Euclidean target of
arbitrary dimension $N$ is mapped to dimension $K$ by a random sign matrix, normalised so that the
recovery is preserved on average and the average square of the covariance norm grows by at most
$1280/K$ (\cref{lem:projection}); the projected target is clipped coordinatewise at a level $L$, which makes its
norm bounded in terms of $K$ and $L$ alone, and the clipping error is controlled by
\cref{prop:event}. This gives the Euclidean bound \cref{prop:sharp-euclidean}, with a threshold that
does not depend on $N$. Finite orthonormal coordinates then transfer it to Hilbert targets
(\cref{lem:sharp-coordinates,prop:hilbert}). The second assertion is a second-order expansion in the
scale of a centred Euclidean target (\cref{lem:sharp-expansion}(e)).

Throughout we use the shift models of \cref{sec:densities}: $P$ is a probability measure on $\Omega$,
$T\colon\Omega\to\alpha$, $G\colon\Omega\to\Eu d$ and $\chi\colon\alpha\to\Eu d$ are measurable,
$\push PG=\gam d$, $G$ is independent of $T$, $X=\chi\circ T$, $Y=X+G$, and $\lik W$, $\marg$ refer
to $P$ and $X$. Conditions ($\psi1$) to ($\psi3$) on a function $\psi\colon\R\to\R$ are those of
\cref{sec:limits-setting}. For $L\ge0$ and $s\in\R$ we write $\clip L(s)=\max(-L,\min(s,L))$.

\subsection{Random sign projections}\label{sec:sharp-projection}

Let $K,N\in\N$. We write $\mathcal E_{K,N}$ for the set of maps
$\epsilon\colon\nset K\times\nset N\to\{-1,1\}$, so that $\abs{\mathcal E_{K,N}}=2^{KN}$. For
$\epsilon\in\mathcal E_{K,N}$, $x\in\R^{\nset N}$ and $a\in\nset K$ put
\[
\pi_\epsilon(x)_a=\sum_{j<N}\frac{\epsilon(a,j)\,x_j}{\sqrt K},
\]
and regard $\pi_\epsilon(x)=(\pi_\epsilon(x)_a)_{a<K}$ as an element of $\Eu K$; for $x\in\Eu N$ we
use its coordinates. We write $\clip L(\pi_\epsilon(x))\in\Eu K$ for the vector with coordinates
$\clip L(\pi_\epsilon(x)_a)$. If $\abs{x_j}\le c$ for every $j$ and $K\ge1$, then
$\abs{\pi_\epsilon(x)_a}\le Nc$, since $\sqrt K\ge1$; in particular $\nrm{\pi_\epsilon(x)}\le\sqrt KN$
for $\nrm x\le1$, and $\nrm{\clip L(\pi_\epsilon(x))}\le\sqrt KL$ for $L\ge0$.

\begin{lemma}\label{lem:projection}
Let $K,N\in\N$ with $K\ge1$ and write $\mathcal E=\mathcal E_{K,N}$.
\begin{enumerate}[label=(\alph*)]
\item For $x,y\in\R^{\nset N}$,
\[
\sum_{\epsilon\in\mathcal E}\inner{\pi_\epsilon(x)}{\pi_\epsilon(y)}^2\le\abs{\mathcal E}\Bigl(
\Bigl(\sum_jx_jy_j\Bigr)^2+\frac{40}{K}\Bigl(\Bigl(\sum_jx_j^2\Bigr)^2+\Bigl(\sum_jy_j^2\Bigr)^2\Bigr)\Bigr).
\]
\item For $x\in\R^{\nset N}$ with $\sum_jx_j^2\le1$, $a\in\nset K$, $r\ge0$ and $r'\in\R$,
\[
\#\{\epsilon\in\mathcal E:\abs{\pi_\epsilon(x)_a}>r\}\le\abs{\mathcal E}\cdot2e^{-r^2/2},\qquad
\sum_{\epsilon\in\mathcal E}\pos{\abs{\pi_\epsilon(x)_a}-r'}^2\le\abs{\mathcal E}\cdot7e^{-r'} .
\]
\item Let $P$ be a probability measure on $\Omega$, $T\colon\Omega\to\alpha$ measurable and
$f\colon\alpha\to\Eu N$ measurable with $\nrm{f(\tau)}\le1$ for every $\tau$; write
$F=f\circ T$. Then, for $a\in\nset K$, $r\ge0$, $r'\in\R$ and $L\ge0$,
\begin{gather*}
\sum_{\epsilon\in\mathcal E}\HS{\pi_\epsilon\circ F}^2\le\abs{\mathcal E}\Bigl(\HS F^2+\frac{1280}K\Bigr),
\qquad
\sum_{\epsilon\in\mathcal E}\int\nrm{\pi_\epsilon(F)}^2\,\dd P=\abs{\mathcal E}\int\nrm F^2\,\dd P,\\
\sum_{\epsilon\in\mathcal E}P\bigl(\abs{\pi_\epsilon(F)_a}>r\bigr)\le\abs{\mathcal E}\cdot2e^{-r^2/2},
\qquad
\sum_{\epsilon\in\mathcal E}\int\pos{\abs{\pi_\epsilon(F)_a}-r'}^2\,\dd P\le\abs{\mathcal E}\cdot
7e^{-r'},
\end{gather*}
and for every $\epsilon\in\mathcal E$, with
$A_\epsilon=\sum_{a<K}\int\pos{\abs{\pi_\epsilon(F)_a}-L}^2\,\dd P$ and
$B_\epsilon=\int\nrm{\pi_\epsilon(F)}^2\,\dd P$,
\[
\HS{\clip L(\pi_\epsilon\circ F)}\le\HS{\pi_\epsilon\circ F}+2\sqrt{A_\epsilon B_\epsilon} .
\]
\item In a shift model, let $f\colon\alpha\to\Eu N$ be measurable with $\nrm{f(\tau)}\le1$ for every
$\tau$, and $F=f\circ T$. Then
\[
\sum_{\epsilon\in\mathcal E}\sum_{a<K}\Rec{\pi_\epsilon(F)_a}Y=\abs{\mathcal E}\,\Rec FY,
\]
and for every $\epsilon\in\mathcal E$, $L\ge0$ and $\theta>0$,
\[
\Rec{\pi_\epsilon(F)}Y\le(1+\theta)\Rec{\clip L(\pi_\epsilon(F))}Y+\Bigl(1+\frac1\theta\Bigr)
\sum_{a<K}\Rec{\pi_\epsilon(F)_a-\clip L(\pi_\epsilon(F)_a)}Y .
\]
\item In a shift model, let $\psi$ be measurable and satisfy ($\psi1$) and ($\psi2$), let
$\psi\circ\marg$ be $\gam d$-integrable with $J=\int\psi(\marg)\,\dd\gam d\le1/64$, let
$x\colon\alpha\to\R$ be measurable with $\abs{x(\tau)}\le b$ for every $\tau$, and let $L\ge0$ and
$M\in\N$. Write $\xi=x\circ T$. Then
\[
\Rec{\xi-\clip L(\xi)}Y\le3\cdot2^{44}\sqrt J\sum_{m<M}2^mP(\abs\xi>L+m)+3\cdot2^{43}M^2J
+12\int\pos{\abs\xi-L-M}^2\,\dd P .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
For $u\colon\nset K\times\nset N\to\R$ and $\epsilon\in\mathcal E$ write $\sigma_\epsilon(u)=\sum_p\epsilon(p)u_p$. For $a\in\nset K$
and $x\in\R^{\nset N}$ let $u^{a,x}_{(b,j)}=x_j/\sqrt K$ if $b=a$ and $0$ otherwise; then
$\pi_\epsilon(x)_a=\sigma_\epsilon(u^{a,x})$ and $\sum_pu^{a,x}_pu^{a,y}_p=\sum_jx_jy_j/K$.

We first record four facts on sign sums. Let $u,v\colon\nset K\times\nset N\to\R$. (i) If
$F\colon\mathcal E\to\R$ satisfies $F(\epsilon')=F(\epsilon)$ whenever $\epsilon'$ differs from
$\epsilon$ only at a point $p$ with $u_p\ne0$, then
$\sum_\epsilon F(\epsilon)\sigma_\epsilon(u)\sigma_\epsilon(v)=(\sum_\epsilon F(\epsilon))\sum_pu_pv_p$:
expanding the product, a term $u_pv_q\,F(\epsilon)\epsilon(p)\epsilon(q)$ with $q\ne p$ and $u_p\ne0$
changes sign under the involution of $\mathcal E$ that flips the value at $p$, so its sum over
$\epsilon$ vanishes, and $\epsilon(p)^2=1$. (ii) Since the coordinates of $\epsilon$ range
independently over $\{-1,1\}$, $\sum_\epsilon e^{\sigma_\epsilon(u)}=\prod_p2\cosh(u_p)
\le\abs{\mathcal E}e^{\sum_pu_p^2/2}$ by $\cosh s\le e^{s^2/2}$; applied to $\lambda u$ and $-\lambda u$,
$\sum_\epsilon(e^{\lambda\sigma_\epsilon(u)}+e^{-\lambda\sigma_\epsilon(u)})\le
\abs{\mathcal E}\cdot2e^{\lambda^2\beta/2}$ with $\beta=\sum_pu_p^2$. (iii)
$\sum_\epsilon\sigma_\epsilon(u)^4\le80\abs{\mathcal E}\beta^2$: for $\beta>0$ and $c=\beta^{-1/2}$,
$x^4/4!\le e^{\abs x}$ gives $s^4\le24\beta^2(e^{cs}+e^{-cs})$, and (ii) with $\lambda=c$ gives
$48e^{1/2}\beta^2\abs{\mathcal E}\le80\beta^2\abs{\mathcal E}$, using $e^{1/2}<5/3$; for $\beta=0$ both sides vanish. (iv) If
$\beta\le1$ and $r\ge0$, then $\ind{\{\abs s>r\}}\le e^{-r^2}(e^{rs}+e^{-rs})$ and (ii) with
$\lambda=r$ give $\#\{\epsilon:\abs{\sigma_\epsilon(u)}>r\}\le\abs{\mathcal E}\cdot2e^{-r^2/2}$; for
$r'\in\R$, $\pos{\abs s-r'}^2\le2e^{\abs s-r'}\le2e^{-r'}(e^s+e^{-s})$ by $x^2/2\le e^x$ for $x\ge0$,
and (ii) with $\lambda=1$ gives $\sum_\epsilon\pos{\abs{\sigma_\epsilon(u)}-r'}^2\le
4e^{1/2}e^{-r'}\abs{\mathcal E}\le7e^{-r'}\abs{\mathcal E}$.

(a) Write $s=\sum_jx_jy_j$, $A=\sum_jx_j^2$, $B=\sum_jy_j^2$ and
$g_a(\epsilon)=\pi_\epsilon(x)_a\pi_\epsilon(y)_a$, so that
$\inner{\pi_\epsilon(x)}{\pi_\epsilon(y)}^2=\sum_{a,b}g_a(\epsilon)g_b(\epsilon)$. By (iii),
$\sum_\epsilon\pi_\epsilon(x)_a^4\le80\abs{\mathcal E}A^2/K^2$. For $a\ne b$,
$g_a$ does not depend on the signs in row $b$, so (i) with $F=g_a$, $u=u^{b,x}$, $v=u^{b,y}$, followed
by (i) with $F=1$, gives $\sum_\epsilon g_ag_b=\abs{\mathcal E}(s/K)^2$. For $a=b$,
$g_a^2\le(\pi_\epsilon(x)_a^4+\pi_\epsilon(y)_a^4)/2$ gives
$\sum_\epsilon g_a^2\le\abs{\mathcal E}\cdot40(A^2+B^2)/K^2\le\abs{\mathcal E}((s/K)^2+40(A^2+B^2)/K^2)$.
Summing over the $K^2$ pairs gives $\abs{\mathcal E}(s^2+40(A^2+B^2)/K)$.

(b) Here $\sum_p(u^{a,x}_p)^2=\sum_jx_j^2/K\le1$, so (iv) applies to $u^{a,x}$.

(c) Let $\bar F=\int F\,\dd P$ and $x(\omega)=F(\omega)-\bar F$, so that $\sum_jx(\omega)_j^2\le4$;
since $\pi_\epsilon$ is linear and commutes with the integral coordinatewise,
$\pi_\epsilon(F)-\int\pi_\epsilon(F)\,\dd P=\pi_\epsilon(x)$. By Fubini,
$\HS U^2=\int\inner{U(\omega)-\bar U}{U(\omega')-\bar U}^2\,\dd(P\otimes P)(\omega,\omega')$ for every
bounded strongly measurable $U$. Applying (a) to $x(\omega),x(\omega')$ at each point of
$\Omega\times\Omega$, with $40(4^2+4^2)/K=1280/K$, and integrating gives the first inequality. The
identity $\sum_\epsilon\sum_a\pi_\epsilon(z)_a^2=\abs{\mathcal E}\sum_jz_j^2$, which is (i) with $F=1$
summed over $a$, applied at $z=F(\omega)$ and integrated, gives the second. The third and fourth
integrate (b) at $x=F(\omega)$, where $\sum_jF(\omega)_j^2=\nrm{F(\omega)}^2\le1$. For the last,
$U=\clip L(\pi_\epsilon\circ F)$ and $U'=\pi_\epsilon\circ F$ are measurable with norms at most
$\sqrt KN+\sqrt KL$, $\nrm{U'-U}^2=\sum_a\pos{\abs{\pi_\epsilon(F)_a}-L}^2$ because
$\abs{s-\clip L(s)}=\pos{\abs s-L}$, and $\nrm U\le\nrm{U'}$ coordinatewise. \Cref{lem:finite-covariance}(a) gives
$\abs{\HS U-\HS{U'}}\le(2A_\epsilon(\int\nrm U^2+\int\nrm{U'}^2))^{1/2}\le(4A_\epsilon B_\epsilon)^{1/2}$.

(d) Let $c_j=\int F_j\,\dd P$ and $u_j=F_j-c_j$, so that $\abs{u_j}\le2$. By \cref{lem:density}(f),
for every bounded measurable real $w$ on $\alpha$,
$\Rec{w\circ T}Y=\int\lik{w\circ T-\int w\circ T\,\dd P}^2/\marg\,\dd\gam d$, and, for a bounded
$\Eu K$-valued $g$, $\Rec{g\circ T}Y$ is the sum of these quantities over the coordinates (\cref{lem:finite-minkowski}(a)). Since
$\pi_\epsilon(F)_a-\int\pi_\epsilon(F)_a\,\dd P=\pi_\epsilon(u)_a$ and $W\mapsto\lik W(y)$ is linear on
bounded measurable functions, $\lik{\pi_\epsilon(u)_a}(y)=\pi_\epsilon(D(y))_a$ with
$D(y)=(\lik{u_j}(y))_{j<N}$. Hence
\[
\sum_\epsilon\sum_a\Rec{\pi_\epsilon(F)_a}Y=\int\frac{\sum_\epsilon\sum_a\pi_\epsilon(D(y))_a^2}{\marg(y)}
\,\dd\gam d(y)=\abs{\mathcal E}\int\frac{\sum_jD(y)_j^2}{\marg(y)}\,\dd\gam d(y)=\abs{\mathcal E}\,\Rec FY,
\]
where all integrands are integrable because $\lik W^2/\marg\le C^2\marg$ for $\abs W\le C$. For the
second inequality, write the recovery of $\pi_\epsilon(F)$ and of $\clip L(\pi_\epsilon(F))$ as sums
over coordinates, decompose $\pi_\epsilon(F)_a=\clip L(\pi_\epsilon(F)_a)+(\pi_\epsilon(F)_a-
\clip L(\pi_\epsilon(F)_a))$ and apply in each coordinate the inequality
$\Rec{u+v}Y\le(1+\theta)\Rec uY+(1+1/\theta)\Rec vY$ for bounded real functions of $T$
(\cref{lem:finite-minkowski}(b)).

(e) For $s\in\R$ and $L\ge0$, $s-\clip L(s)=\pos{s-L}-\pos{-s-L}$, and for $y\in\R$, by induction on
$M$, $\pos y=\sum_{m<M}\min(\pos{y-m},1)+\pos{y-M}$. Hence $\xi-\clip L(\xi)=U_1-U_{-1}$ with
\[
U_\sigma=\sum_{m<M}s_{\sigma,m}+t_\sigma,\qquad s_{\sigma,m}=\min(\pos{\sigma\xi-L-m},1),\quad
t_\sigma=\pos{\sigma\xi-L-M}\qquad(\sigma\in\{1,-1\}),
\]
all bounded measurable functions of $T$. Optimising $\theta$ in \cref{lem:finite-minkowski}(b) gives
$\sqrt{\Rec{(u+v)\circ T}Y}\le\sqrt{\Rec{u\circ T}Y}+\sqrt{\Rec{v\circ T}Y}$ for bounded measurable
real $u,v$ on $\alpha$ (when one of the two recoveries vanishes, take the corresponding limit
$\theta\downarrow0$ or $\theta\uparrow\infty$), hence also for finite sums, and $\Rec{-u\circ T}Y=\Rec{u\circ T}Y$ by
\cref{lem:finite-minkowski}(c).

Let $p_m=P(\abs\xi>L+m)$ and $E=\int\pos{\abs\xi-L-M}^2\,\dd P$. Since $0\le s_{\sigma,m}\le1$ and
$s_{\sigma,m}>0$ only where $\sigma\xi>L+m$, which implies $\abs\xi>L+m$, we have
$\int s_{\sigma,m}\,\dd P\le p_m$, and \cref{prop:event}(e) gives
$\Rec{s_{\sigma,m}}Y\le2^{41}(p_m\sqrt J+J)$. The recovery of a bounded real function $w\circ T$ is at
most $\int(w\circ T)^2\,\dd P$: by \cref{lem:density}(f) it equals $\int\lik{W'}^2/\marg\,\dd\gam d$
with $W'=w\circ T-\int w\circ T\,\dd P$, the Cauchy--Schwarz inequality
$\lik{W'}(y)^2\le\lik{W'^2}(y)\marg(y)$ and \cref{lem:density}(b) bound this by $\int W'^2\,\dd P$, and
$\int W'^2\,\dd P\le\int(w\circ T)^2\,\dd P$. Since $0\le t_\sigma\le\pos{\abs\xi-L-M}$, we get
$\Rec{t_\sigma}Y\le E$.
By subadditivity,
\[
\sqrt{\Rec{\xi-\clip L(\xi)}Y}\le2\mathcal A+2\sqrt E,\qquad
\mathcal A=\sum_{m<M}\sqrt{2^{41}(p_m\sqrt J+J)}\le X+Y',
\]
with $X=2^{41/2}J^{1/4}\sum_{m<M}\sqrt{p_m}$ and $Y'=2^{41/2}M\sqrt J$, by
$\sqrt{a+b}\le\sqrt a+\sqrt b$. Hence the recovery is at most $4(X+Y'+\sqrt E)^2\le12(X^2+Y'^2+E)$. By
the Cauchy--Schwarz inequality with the weights $2^{-m}$ and $2^m$ and $\sum_{m<M}2^{-m}\le2$,
$(\sum_{m<M}\sqrt{p_m})^2\le2\sum_{m<M}2^mp_m$, so $12X^2\le3\cdot2^{44}\sqrt J\sum_{m<M}2^mp_m$, while
$12Y'^2=3\cdot2^{43}M^2J$.
\end{proof}

\subsection{Euclidean targets of arbitrary dimension}\label{sec:sharp-euclidean}

The next proposition is the bound of \cref{lem:fixed-dimension} with a threshold that does not depend
on the dimension of the target.

\begin{proposition}\label{prop:sharp-euclidean}
Let $\eta>0$ and let $\psi\colon\R\to\R$ be measurable and satisfy ($\psi1$), ($\psi2$) and ($\psi3$).
There is $\delta>0$ such that for all $d,N\in\N$, every shift model in dimension $d$ and every
measurable $f\colon\alpha\to\Eu N$ with $\nrm{f(\tau)}\le1$ for every $\tau$ the following holds: if
$\psi\circ\marg$ is $\gam d$-integrable and $J=\int\psi(\marg)\,\dd\gam d\le\delta$, then
\[
\Rec{f\circ T}Y\le2\sqrt J\,\HS{f\circ T}+\eta\sqrt J .
\]
\end{proposition}

\begin{proof}
\emph{Constants.} Put $\theta=\min(1,\eta/40)$, $\theta'=1+1/\theta$,
$K=\lceil512000/\eta^2\rceil+1$, so that $K\ge1$ and $1280/K\le(\eta/20)^2$, and
\[
c=\min\Bigl(\frac{\eta^2}{11200K},\frac{\eta}{\theta'K2^{52}}\Bigr),\qquad L=\max(2,-\log c),\qquad
c_2=\frac{\eta}{\theta'K2^{51}},
\]
so that $L\ge2$ and $e^{-L}\le c$. Let $\delta_1>0$ be the threshold of \cref{lem:fixed-dimension} for
targets in $\Eu K$ of norm at most $\sqrt KL$, the tolerance $\eta/10$ and the function $\psi$, and
put $\delta=\min(\delta_1,1/64,c_2^4)$.

\emph{Notation.} Fix $d$, $N$, a shift model and $f$ with $J\le\delta$; write $F=f\circ T$,
$s=\sqrt J$, $\mathcal E=\mathcal E_{K,N}$ and $\kappa=\abs{\mathcal E}>0$. Then $J\ge0$ because
$\psi\ge0$ on $(0,\infty)$ and $\marg>0$, and $\HS F\le4$ by \cref{lem:finite-covariance}(b). For
$\epsilon\in\mathcal E$ and $a\in\nset K$ write
\begin{gather*}
R_\epsilon=\Rec{\pi_\epsilon(F)}Y,\quad R'_\epsilon=\Rec{\clip L(\pi_\epsilon(F))}Y,\quad
Q_{\epsilon,a}=\Rec{\pi_\epsilon(F)_a-\clip L(\pi_\epsilon(F)_a)}Y,\\
C_\epsilon=\HS{\pi_\epsilon\circ F},\qquad A_\epsilon,\ B_\epsilon\text{ as in \cref{lem:projection}(c)}.
\end{gather*}
Since $\nrm{f}\le1$, every coordinate satisfies $\abs{f_j}\le1$, so $\abs{\pi_\epsilon(F)_a}\le N$.

\emph{Recovery identity.} The recovery of a bounded $\Eu K$-valued function of $T$ is the sum of the
recoveries of its coordinates (\cref{lem:finite-minkowski}(a)), so \cref{lem:projection}(d) gives
$\kappa\Rec FY=\sum_\epsilon R_\epsilon$ and
$R_\epsilon\le(1+\theta)R'_\epsilon+\theta'\sum_aQ_{\epsilon,a}$.

\emph{The clipped part.} The function $\clip L\circ\pi_\epsilon\circ f$ is measurable with norm at most
$\sqrt KL$ and $J\le\delta_1$, so \cref{lem:fixed-dimension} and \cref{lem:projection}(c) give
\[
R'_\epsilon\le2s\,\HS{\clip L(\pi_\epsilon\circ F)}+\tfrac\eta{10}s\le
2s\bigl(C_\epsilon+2\sqrt{A_\epsilon B_\epsilon}\bigr)+\tfrac\eta{10}s .
\]
By the Cauchy--Schwarz inequality over $\mathcal E$ and \cref{lem:projection}(c),
$(\sum_\epsilon C_\epsilon)^2\le\kappa\sum_\epsilon C_\epsilon^2\le\kappa^2(\HS F^2+1280/K)
\le\kappa^2(\HS F+\eta/20)^2$, so $\sum_\epsilon C_\epsilon\le\kappa(\HS F+\eta/20)$. By
\cref{lem:projection}(c) with $r'=L$, summed over $a$, $\sum_\epsilon A_\epsilon\le K\kappa\cdot7e^{-L}$,
and $\sum_\epsilon B_\epsilon=\kappa\int\nrm F^2\,\dd P\le\kappa$. Since
$7Ke^{-L}\le7Kc\le\eta^2/1600$,
\[
\sum_\epsilon2\sqrt{A_\epsilon B_\epsilon}\le2\Bigl(\sum_\epsilon A_\epsilon\sum_\epsilon
B_\epsilon\Bigr)^{1/2}\le2\kappa\frac\eta{40}=\kappa\frac\eta{20} .
\]
Hence $\sum_\epsilon R'_\epsilon\le2s\kappa(\HS F+\eta/10)+\kappa\eta s/10$.

\emph{The clipping error.} Let $M\in\N$ and $a\in\nset K$. By \cref{lem:projection}(e) applied to
$x=\pi_\epsilon(f)_a$, with the bound $N$, and by \cref{lem:projection}(c) with $r=L+m$,
\[
\sum_\epsilon Q_{\epsilon,a}\le3\cdot2^{44}s\sum_{m<M}2^m\kappa\cdot2e^{-(L+m)^2/2}+\kappa\cdot
3\cdot2^{43}M^2J+12\sum_\epsilon\int\pos{\abs{\pi_\epsilon(F)_a}-L-M}^2\,\dd P .
\]
For $L\ge2$, $(L+m)^2\ge2(L+m)$, so $2^m\cdot2e^{-(L+m)^2/2}\le2e^{-L}(2e^{-1})^m$, and since
$2e^{-1}<3/4$ the geometric series gives $\sum_{m<M}2^m\cdot2e^{-(L+m)^2/2}\le8e^{-L}$. Summing over
$a$,
\[
\theta'\sum_\epsilon\sum_aQ_{\epsilon,a}\le\theta'K\kappa\,3\cdot2^{47}se^{-L}+\theta'\Bigl(K\kappa\,
3\cdot2^{43}M^2J+12\sum_a\sum_\epsilon\int\pos{\abs{\pi_\epsilon(F)_a}-L-M}^2\,\dd P\Bigr).
\]
The first term is at most $\kappa\eta s/10$, because $\theta'Ke^{-L}\le\theta'Kc\le\eta/2^{52}$ and
$3\cdot2^{47}/2^{52}<1/10$. We choose $M$ so that the bracket, multiplied by $\theta'$, is at most
$\kappa\eta s/10$. If $J=0$, take $M=N$: then $s=0$ and
$\pos{\abs{\pi_\epsilon(F)_a}-L-N}=0$ because $\abs{\pi_\epsilon(F)_a}\le N$ and $L\ge0$. If $J>0$, put
$q=J^{1/8}\le1$ and $M=\lceil1/q\rceil$, so that $1\le Mq\le2$; then
$M^2J=(Mq)^2q^6\le4J^{1/4}s$, and $e^M\ge M^4/24$ with $(Mq)^4\ge1$ gives $e^{-M}\le24q^4=24s$. Since
$J\le c_2^4$, $J^{1/4}\le c_2$ and $M^2J\le4c_2s$; also $e^{-L-M}\le24cs$, so by
\cref{lem:projection}(c) with $r'=L+M$ the double sum is at most $K\kappa\cdot7\cdot24cs$. Hence the
bracket times $\theta'$ is at most
\[
\theta'Kc_2\,\kappa s\,3\cdot2^{45}+\theta'Kc\,\kappa s\cdot2016\le\eta\kappa s\Bigl(\frac3{64}+
\frac{2016}{2^{52}}\Bigr)\le\kappa\frac\eta{10}s,
\]
using $\theta'Kc_2=\eta/2^{51}$ and $\theta'Kc\le\eta/2^{52}$. Thus
$\theta'\sum_\epsilon\sum_aQ_{\epsilon,a}\le\kappa\eta s/5$.

\emph{Conclusion.} Combining,
\[
\kappa\Rec FY\le\kappa\Bigl((1+\theta)\bigl(2s(\HS F+\tfrac\eta{10})+\tfrac\eta{10}s\bigr)+
\tfrac\eta5s\Bigr).
\]
Expanding, the right-hand side divided by $\kappa$ equals
$2s\HS F+\eta s/2+2\theta s\HS F+3\theta\eta s/10$. Since $\HS F\le4$ and $\theta\le\eta/40$,
$2\theta s\HS F\le\eta s/5$, and $\theta\le1$ gives $3\theta\eta s/10\le3\eta s/10$; the sum is at
most $2s\HS F+\eta s$. Dividing by $\kappa>0$ gives the claim.
\end{proof}

\subsection{Hilbert targets}\label{sec:sharp-hilbert}

For a real inner product space $H$, $k\in\N$ and an orthonormal family $e=(e_j)_{j<k}$ in $H$, let
$c_e\colon H\to\Eu k$ be the map of \cref{sec:recovery-hilbert}; by \cref{lem:recovery-signs}(f), $\nrm{c_e(v)}\le\nrm v$ for every $v\in H$.

\begin{lemma}\label{lem:sharp-coordinates}
Let $H$ be a real Hilbert space, $k\in\N$, $e=(e_j)_{j<k}$ orthonormal in $H$, $P$ a probability
measure on $\Omega$ and $V\colon\Omega\to H$ strongly measurable with $\nrm{V(\omega)}\le C$ for every
$\omega$.
\begin{enumerate}[label=(\alph*)]
\item $\HS{c_e\circ V}\le\HS V$.
\item If $Y$ is a measurable map from $\Omega$ to a measurable space, then
\[
\Rec{c_e\circ V}Y=\sum_{j<k}\int\inner{e_j}{\cE VY-\textstyle\int V\,\dd P}^2\,\dd P .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\bar V=\int V\,\dd P$, and for $x\in H$ let $q(x)=x-\sum_j\inner{e_j}xe_j$. For $u,w\in H$,
expanding and using orthonormality,
\[
\inner uw=k_A(u,w)+k_B(u,w),\qquad k_A(u,w)=\sum_j\inner{e_j}u\inner{e_j}w,\quad
k_B(u,w)=\inner{q(u)}{q(w)} .
\]
Write $u=V(\omega)-\bar V$ and $w=V(\omega')-\bar V$. Since $c_e$ is continuous and linear, it
commutes with the Bochner integral, so $c_e(V(\omega))-\int c_e\circ V\,\dd P=c_e(u)$ and
$\inner{c_e(u)}{c_e(w)}=k_A(u,w)$. All functions below are bounded and measurable on
$\Omega\times\Omega$, and by Fubini
\[
\HS V^2=\int(k_A+k_B)^2\,\dd(P\otimes P)=\HS{c_e\circ V}^2+2\int k_Ak_B\,\dd(P\otimes P)
+\int k_B^2\,\dd(P\otimes P).
\]
Now $k_A(u,w)k_B(u,w)=\sum_j\inner{\Psi_j(\omega)}{\Psi_j(\omega')}$ with
$\Psi_j(\omega)=\inner{e_j}{V(\omega)-\bar V}\,q(V(\omega)-\bar V)$, and for a bounded strongly
measurable $\Psi$, $\int\inner{\Psi(\omega)}{\Psi(\omega')}\,\dd(P\otimes P)=\nrm{\int\Psi\,\dd P}^2\ge0$.
Hence $\HS{c_e\circ V}^2\le\HS V^2$, and both are nonnegative.

(b) Write $Z=\cE VY$. Since $c_e$ and each functional $\inner{e_j}\cdot$ are continuous linear maps,
they commute with the conditional expectation almost everywhere and with the Bochner integral, so
$\cE{c_e\circ V}Y-\int c_e\circ V\,\dd P=c_e(Z-\bar V)$ almost everywhere, and
$\nrm{c_e(Z-\bar V)}^2=\sum_j\inner{e_j}{Z-\bar V}^2$. Each summand is integrable because
$\abs{\inner{e_j}{Z}}\le C$ almost everywhere (the conditional expectation of a function bounded by $C$
is bounded by $C$) and $\abs{\inner{e_j}{\bar V}}\le C$.
\end{proof}

\begin{proposition}\label{prop:hilbert}
Let $\eta>0$ and let $\psi\colon\R\to\R$ be measurable and satisfy ($\psi1$), ($\psi2$) and ($\psi3$).
There is $\delta>0$ such that for all target data in any dimension $d$ (\cref{def:data}), with
$\marg=\marg^{P,X}$, the following holds: if $\psi\circ\marg$ is $\gam d$-integrable and
$J=\int\psi(\marg)\,\dd\gam d\le\delta$, then
\[
\Rec VY\le2\sqrt J\,\HS V+\eta\sqrt J .
\]
\end{proposition}

\begin{proof}
Let $\delta$ be the threshold of \cref{prop:sharp-euclidean} for $\eta$ and $\psi$, and fix target
data with $J\le\delta$. The function $U=\cE VY-\int V\,\dd P$ is strongly measurable, and
$\Rec VY=\int\nrm U^2\,\dd P$. By \cref{lem:recovery-signs}(d) with $Q=P$, it suffices to prove, for every $k\in\N$ and every
orthonormal family $e=(e_j)_{j<k}$ in $H$,
\[
\sum_{j<k}\int\inner{e_j}U^2\,\dd P\le2\sqrt J\,\HS V+\eta\sqrt J .
\]
By \cref{lem:sharp-coordinates}(b) the left-hand side is $\Rec{c_e\circ V}Y$. Consider the shift model
with $\alpha=\Eu d\times H$, $T=(X,V)$, which is measurable, $\chi$ the first projection, and the
measurable map $f\colon\alpha\to\Eu k$ given by $f(x,v)=c_e(v)$ if $\nrm v\le1$ and $f(x,v)=0$
otherwise. By \cref{lem:recovery-signs}(f), $\nrm f\le1$ everywhere, and $f\circ T=c_e\circ V$
because $\nrm V\le1$. Here $\chi\circ T=X$, so $\marg$ and $J$ are those of the target data, and $G$ is
independent of $T$. \Cref{prop:sharp-euclidean} gives
$\Rec{c_e\circ V}Y\le2\sqrt J\,\HS{c_e\circ V}+\eta\sqrt J$, and \cref{lem:sharp-coordinates}(a) gives
$\HS{c_e\circ V}\le\HS V$.
\end{proof}

\subsection{Attainment}\label{sec:sharp-attainment}

The second assertion of \cref{thm:sharp} is part (e) of the next proposition. It rests on an expansion
of the densities of a shift by $tW$ for a centred bounded $W$ to second order in $t$.

\begin{proposition}\label{lem:sharp-expansion}
Let $d\in\N$ and let $P$ be a probability measure on $\Omega$. In (a) to (d) let $W\colon\Omega\to\Eu d$
be measurable with $\nrm{W(\omega)}\le2$ for every $\omega$ and $\int W\,\dd P=0$. For $t\in\R$ write
$\marg_t=\marg^{P,tW}$ and, for $e,y\in\Eu d$,
\[
N_{e,t}(y)=\int\inner e{W}\,\lr{tW}(y)\,\dd P,\quad
U(y)=\frac12\int\bigl(\inner Wy^2-\nrm W^2\bigr)\dd P,\quad
L_e(y)=\int\inner eW\inner Wy\,\dd P .
\]
\begin{enumerate}[label=(\alph*)]
\item For $t\in\R$ and $y\in\Eu d$, $\marg_t(y)\ge1-2t^2$. For $0\le t\le1$, $y\in\Eu d$ and $e$ with
$\nrm e\le1$, with $c=2\nrm y+2$,
\[
\abs{\marg_t(y)-1-t^2U(y)}\le t^3\bigl(c^3e^c+4\nrm y+2\bigr),\qquad
\abs{N_{e,t}(y)-tL_e(y)}\le t^2\bigl(2c^2e^c+4\bigr).
\]
\item Let $\psi\colon\R\to\R$ be measurable with $0\le\psi(s)\le2(s-1)^2$ for $s\ge1/2$ and
satisfying ($\psi3$). Then, as $t\to0$ with $t>0$,
\[
\frac1{t^4}\int\psi(\marg_t)\,\dd\gam d\to\int\frac{U^2}2\,\dd\gam d .
\]
\item For $e$ with $\nrm e\le1$, as $t\to0$ with $t>0$,
$t^{-2}\int N_{e,t}^2/\marg_t\,\dd\gam d\to\int L_e^2\,\dd\gam d$.
\item With $(b_j)_{j<d}$ the standard basis of $\Eu d$, and without the hypothesis $\int W\,\dd P=0$,
\begin{gather*}
\int\frac{U^2}2\,\dd\gam d=\frac14\iint\inner{W(\omega)}{W(\omega')}^2\,\dd P(\omega')\,\dd P(\omega),
\\
\sum_{j<d}\int L_{b_j}^2\,\dd\gam d=\iint\inner{W(\omega)}{W(\omega')}^2\,\dd P(\omega')\,
\dd P(\omega).
\end{gather*}
\item Let $V,G\colon\Omega\to\Eu d$ be measurable with $\nrm{V(\omega)}\le1$ for every $\omega$,
$\push PG=\gam d$, $G$ independent of $V$ and $\HS V>0$. For $t\in\R$ put
$Y_t=t(V-\int V\,\dd P)+G$. Then, as $t\to0$ with $t>0$,
\[
\frac{\Rec V{Y_t}}{2\HS V\sqrt{\toR{\KL{\gam d}{\push P{Y_t}}}}}\to1\qquad\text{and}\qquad
\frac{\Rec V{Y_t}}{2\HS V\sqrt{\toR{\KL{\push P{Y_t}}{\gam d}}}}\to1 .
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(a) By definition $\lr{tw}(y)=\exp(x)$ with $x=t\inner wy-t^2\nrm w^2/2$, and
$\abs{\inner{W}y}\le2\nrm y$, $\nrm W^2\le4$; also $\int\inner Wy\,\dd P=\inner{\int W\,\dd P}y=0$. From
$e^x\ge1+x$, integration gives $\marg_t(y)\ge1-t^2\int\nrm W^2\,\dd P/2\ge1-2t^2$. For $0\le t\le1$,
$\abs x\le t(2\nrm y+2)=tc\le c$. The algebraic identity
\[
e^x-1-\tfrac{t^2}2\bigl(\inner Wy^2-\nrm W^2\bigr)-t\inner Wy=\bigl(e^x-1-x-\tfrac{x^2}2\bigr)
+t^3\Bigl(\frac{t\nrm W^4}8-\frac{\inner Wy\nrm W^2}2\Bigr),
\]
the Taylor bound $\abs{e^x-1-x-x^2/2}\le\abs x^3e^{\abs x}\le t^3c^3e^c$ and
$\abs{t\nrm W^4/8-\inner Wy\nrm W^2/2}\le2+4\nrm y$ give the first bound after integration, the
term $t\int\inner Wy\,\dd P$ being $0$. Similarly
\[
\inner eWe^x-t\inner eW\inner Wy-\inner eW=\inner eW\bigl(e^x-1-x\bigr)-\tfrac{t^2}2\inner eW\nrm W^2,
\]
with $\abs{\inner eW}\le2$, $\abs{e^x-1-x}\le x^2e^{\abs x}\le t^2c^2e^c$ and
$\abs{\inner eW\nrm W^2/2}\le4$; integration, with $\int\inner eW\,\dd P=0$, gives the second bound.

(b) For $k\in\N$ and $b\in\R$ the function $(1+\nrm y)^ke^{b\nrm y}$ is $\gam d$-integrable: by
Fernique's theorem for Gaussian measures there is $C>0$ with $e^{C\nrm y^2}$ $\gam d$-integrable, and
$(1+r)^ke^{br}$ is at most a constant multiple of $e^{Cr^2}$ for $r\ge0$. Put
$E(y)=(1+\nrm y)^3e^{2\nrm y}$. Since $\abs{U(y)}\le2\nrm y^2+2$ and $c=2(1+\nrm y)$, (a) gives a
constant $A_0$ such that for $0<t<1/2$ and all $y$, $\marg_t(y)\ge1/2$ and
$\abs{\marg_t(y)-1}\le\abs{\marg_t(y)-1-t^2U(y)}+t^2\abs{U(y)}\le A_0t^2E(y)$; hence
$0\le\psi(\marg_t(y))/t^4\le2A_0^2E(y)^2$, an integrable function. By (a),
$u(t)=(\marg_t(y)-1)/t^2\to U(y)$, and once $\abs{t^2u(t)}\le1/2$, ($\psi3$) gives
$\abs{\psi(1+t^2u(t))/t^4-u(t)^2/2}\le4t^2\abs{u(t)}^3\to0$. So the integrands converge pointwise to
$U^2/2$, and dominated convergence gives (b).

(c) For $0<t<1/2$, $\abs{L_e(y)}\le4\nrm y$ and (a) give $\abs{N_{e,t}(y)}\le A_1tE(y)$ for a constant
$A_1$, and $\marg_t(y)\ge1/2$; hence $N_{e,t}^2/(\marg_tt^2)\le2A_1^2E^2$, which is integrable.
Pointwise, $N_{e,t}(y)/t\to L_e(y)$ and $\marg_t(y)\to1$ by (a), so the integrands converge to $L_e^2$,
and dominated convergence applies.

(d) Under $\gam d$ the linear form $\inner v\cdot$ has law $\gaussR0{\nrm v^2}$. Integration by parts
against $\Npdf$ gives $\int z^4\,\dd\gamma=3$, so $\int\inner vy^4\,\dd\gam d=3\nrm v^4$ and
$\int\inner vy^2\,\dd\gam d=\nrm v^2$. Polarisation,
$\inner ay\inner by=\frac14(\inner{a+b}y^2-\inner{a-b}y^2)$ and
$\inner ay^2\inner by^2=\frac1{12}(\inner{a+b}y^4+\inner{a-b}y^4-2\inner ay^4-2\inner by^4)$,
gives
\[
\int\inner ay\inner by\,\dd\gam d=\inner ab,\qquad
\int\inner ay^2\inner by^2\,\dd\gam d=\nrm a^2\nrm b^2+2\inner ab^2,
\]
hence $\int(\inner ay^2-\nrm a^2)(\inner by^2-\nrm b^2)\,\dd\gam d=2\inner ab^2$. If
$F\colon\Omega\times\Eu d\to\R$ is measurable with $\abs{F(\omega,y)}\le C(1+\nrm y)^2$, then by Fubini
$\int(\int F(\omega,y)\,\dd P)^2\,\dd\gam d=\iint\int F(\omega,y)F(\omega',y)\,\dd\gam d(y)\,\dd
P(\omega')\,\dd P(\omega)$. With $F(\omega,y)=\inner{W(\omega)}y^2-\nrm{W(\omega)}^2$, bounded by
$4(1+\nrm y)^2$, and $U^2/2=\frac18(\int F\,\dd P)^2$, the first identity follows. With
$F(\omega,y)=\inner{b_j}{W(\omega)}\inner{W(\omega)}y$ the integral over $y$ is
$\inner{b_j}{W(\omega)}\inner{b_j}{W(\omega')}\inner{W(\omega)}{W(\omega')}$; summing over $j$ inside
the bounded double integral and using $\sum_j\inner{b_j}w\inner{b_j}{w'}=\inner w{w'}$ gives the
second.

(e) Put $\bar V=\int V\,\dd P$ and $W=V-\bar V$, which satisfies the hypotheses of (a) to (d), with
$\HS V^2=\iint\inner{W(\omega)}{W(\omega')}^2\,\dd P(\omega')\,\dd P(\omega)$. For each $t$, $Y_t$ is the
observation of the shift model with $T=V$ and $\chi(v)=t(v-\bar V)$, and its density is $\marg_t$.

\emph{Recovery.} Let $w_j(v)=\clip1(\inner{b_j}v)$, bounded and measurable, so that
$w_j(V)=\inner{b_j}V$ and $w_j(V)-\int w_j(V)\,\dd P=\inner{b_j}W$. The functional $\inner{b_j}\cdot$
commutes with the conditional expectation, so $\inner{b_j}{\cE V{Y_t}-\bar V}=\cE{w_j(V)}{Y_t}-\int
w_j(V)\,\dd P$ almost everywhere, and \cref{lem:density}(f) applied to $w_j$, with
$\lik{w_j(V)}-\inner{b_j}{\bar V}\marg_t=N_{b_j,t}$, gives
$\Rec V{Y_t}=\sum_{j<d}\int N_{b_j,t}^2/\marg_t\,\dd\gam d$. By (c), summed over $j$, and (d),
$t^{-2}\Rec V{Y_t}\to\HS V^2$.

\emph{Divergences.} By \cref{lem:divergence}(a), $\KL{\push P{Y_t}}{\gam d}=\int\ofr{\psip(\marg_t)}\,
\dd\gam d$ and $\KL{\gam d}{\push P{Y_t}}=\int\ofr{\psim(\marg_t)}\,\dd\gam d$, with nonnegative
integrands. For a nonnegative measurable function, $\operatorname{toReal}$ of the integral in
$[0,\infty]$ is the Bochner integral, both being $0$ when the former is infinite; so
$\toR{\KL{\push P{Y_t}}{\gam d}}=\int\psip(\marg_t)\,\dd\gam d$, and likewise for the other direction
with $\psim$. Both functions are measurable, satisfy ($\psi3$) and $0\le\psi(s)\le2(s-1)^2$ for
$s\ge1/2$ (\cref{lem:divergence}(b), with $\psip(s)\le(s-1)^2$ and $\psim(s)\ge0$ by $\log s\le s-1$),
so (b) and (d) give $t^{-4}\toR{\KL{\gam d}{\push P{Y_t}}}\to\HS V^2/4$ and
$t^{-4}\toR{\KL{\push P{Y_t}}{\gam d}}\to\HS V^2/4$.

\emph{Ratios.} After division of numerator and denominator by $t^2$, the numerator tends to $\HS V^2$
and the denominator to $2\HS V\cdot\HS V/2=\HS V^2>0$, for both divergences.
\end{proof}

\begin{proof}[Proof of \cref{thm:sharp}]
(a) Let $\eta>0$. By \cref{lem:divergence}(b) the functions $\psip$ and $\psim$ are measurable and
satisfy ($\psi1$), ($\psi2$) and ($\psi3$) (for $\psim$ the cubic constant $2$ is at most $4$). Let
$\delta_+$ and $\delta_-$ be the thresholds of \cref{prop:hilbert} for $\eta$ and $\psip$, and for $\eta$
and $\psim$, and put $\delta=\min(\delta_+,\delta_-)>0$. Fix target data and a real $J$ with
$0\le J\le\delta$ such that $\Jm=\ofr J$ or $\Jp=\ofr J$. By \cref{lem:divergence}(a),
$\Jp=\int\ofr{\psip(\marg)}\,\dd\gam d$ and $\Jm=\int\ofr{\psim(\marg)}\,\dd\gam d$, and
$\psi(\marg)\ge0$ for both functions because $\marg>0$. If $\Jm=\ofr J$, \cref{lem:divergence}(d) shows
that $\psim\circ\marg$ is integrable with $\int\psim(\marg)\,\dd\gam d=J\le\delta_-$, and
\cref{prop:hilbert} gives $\Rec VY\le2\sqrt J\,\HS V+\eta\sqrt J$; if $\Jp=\ofr J$, the same argument
with $\psip$ and $\delta_+$ applies.

(b) This is \cref{lem:sharp-expansion}(e).
\end{proof}

\section{A fixed positive label law}\label{sec:information}

This section proves \cref{thm:label}. For label data with fixed masses $m$, the mutual information
between the label and the observation is written as an integral of $\psip$ of the ratios of
posterior to prior probabilities, and a third-order bound for $\psip$ reduces it to the diagonal integrals
$A_{ii}$ of \cref{sec:limits-setting} plus a cubic remainder (\cref{lem:information-formula}). Along
a sequence of label data with vanishing divergence, \cref{prop:matrix} extracts a subsequence along
which the normalised diagonal integrals converge, to $C_{ii}m_i$ for a matrix $C$ that has Frobenius
norm at most $2$ and annihilates $(\sqrt{m_i})_i$; the trace of such a matrix is at most
$2\sqrt{n-1}$. This gives the upper bound \cref{prop:label-upper}, which holds for every conditional
law of $X$ given $B$. The lower bound \cref{prop:label-lower} uses inputs $X=x_B$ with $x_i\in\Eu d$,
$d=n-1$: a constellation of $n$ points whose weighted Gram matrix is a multiple of the projection
orthogonal to $(\sqrt{m_i})_i$, scaled to the given divergence.

For label data with $n$ labels in dimension $d$ (\cref{def:data}) we write
$M_i=\lik{\ind{B^{-1}\{i\}}}$ for $i\in\nset n$ and $p_i=P(B^{-1}\{i\})\in[0,1]$, regarded as a real
number. By \cref{lem:finite-formulas}(a), $\sum_iM_i=\marg$, and if $p_i>0$ for every $i$, then $M$
satisfies (S1) to (S3) of \cref{sec:limits-setting} by \cref{lem:finite-formulas}(b). Since
$0\le M_i\le\marg$, the functions $(M_i-p_i\marg)(M_j-p_j\marg)/\marg$ are bounded by $\marg$ and
$\gam d$-integrable.

\subsection{The information integral}\label{sec:information-formula}

\begin{lemma}\label{lem:information-formula}
\begin{enumerate}[label=(\alph*)]
\item Let label data with $n$ labels in dimension $d$ have $p_i>0$ for every $i$. Then
\[
\MI BY=\sum_{i\in\nset n}\int\ofr{p_i\,\marg(y)\,\psip\Bigl(\frac{M_i(y)}{p_i\marg(y)}\Bigr)}\,
\dd\gam d(y).
\]
\item Under the hypotheses of (a), let $m_{\min}>0$ with $m_{\min}\le p_i$ for every $i$. Then
\begin{multline*}
\MI BY\le\operatorname{ofReal}\Bigl(\sum_{i\in\nset n}\frac{A_{ii}}{2p_i}+\frac8{m_{\min}^2}\int\sum_{i\in\nset n}
\frac{(M_i-p_i\marg)^2}{\marg}\min\Bigl(\sum_{j\in\nset n}\Bigl\lvert\frac{M_j}{\marg}-p_j
\Bigr\rvert,1\Bigr)\dd\gam d\Bigr),\\
A_{ii}=\int\frac{(M_i-p_i\marg)^2}\marg\,\dd\gam d .
\end{multline*}
\item For real $x\ge0$, $\psip(x)\le(x-1)^2/2+8\abs{x-1}^3$. For real $p,s,M,m_{\min},\mu$ with $p>0$, $s>0$,
$M\ge0$, $0<m_{\min}\le p$ and $\abs{M/s-p}\le\mu$,
\[
p\,s\,\psip\Bigl(\frac M{ps}\Bigr)\le\frac{(M-ps)^2}{2ps}+\frac8{m_{\min}^2}\cdot\frac{(M-ps)^2}s\,\mu .
\]
\item Let $n\in\N$, $m\colon\nset n\to\R$ with $m_i\ge0$ and $\sum_im_i=1$, and
$C\colon\nset n\times\nset n\to\R$ with $\sum_jC_{ij}\sqrt{m_j}=0$ for every $i$. Then
$\sum_iC_{ii}\le\sqrt{n-1}\,(\sum_{i,j}C_{ij}^2)^{1/2}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Put $g(i,y)=M_i(y)/(p_i\marg(y))\ge0$. We first show that the law of $(B,Y)$ is the measure with
density $\ofr g$ with respect to $\push PB\otimes\push PY$. Both are finite measures, and rectangles
$s\times A$ with $s\subseteq\nset n$ and $A\subseteq\Eu d$ measurable form a $\pi$-system generating the
product $\sigma$-algebra and containing the whole space, so it suffices to compare them on
rectangles. By \cref{lem:density}(e), applied with $T=(B,X)$ and the bounded function
$F((b,x),y)=\ind{s\times A}(b,y)$,
\[
P\bigl((B,Y)\in s\times A\bigr)=\int_A\lik{\ind{B^{-1}s}}\,\dd\gam d=\sum_{i\in s}\int_AM_i\,\dd\gam d .
\]
On the other side, $\push PB(\{i\})=p_i$ and $\push PY$ has density $\marg$ with respect to $\gam d$
(\cref{lem:density}(e)), so the measure of $s\times A$ under the density $\ofr g$ is
$\sum_{i\in s}p_i\int_A\marg\,g(i,\cdot)\,\dd\gam d=\sum_{i\in s}\int_AM_i\,\dd\gam d$. For a finite measure
with nonnegative density $f$ relative to a finite measure $\nu$, the relative entropy is
$\int\ofr{\psip(f)}\,\dd\nu$. Hence $\MI BY=\sum_ip_i\int\ofr{\psip(g(i,y))}\marg(y)\,\dd\gam d(y)$, which is
the claim.

(b) By (c), applied at each $y$ with $M=M_i(y)$, $s=\marg(y)$, $p=p_i$ and
$\mu=\min(\sum_j\abs{M_j/\marg-p_j},1)$, which satisfies $\abs{M_i/\marg-p_i}\le\mu$ because
$0\le M_i/\marg\le1$ and $0<p_i\le1$, each integrand in (a) is at most $\ofr{F_i}$ with
$F_i=(M_i-p_i\marg)^2/(2p_i\marg)+8m_{\min}^{-2}(M_i-p_i\marg)^2\mu/\marg$. The functions $F_i$ are
nonnegative and integrable (they are bounded by multiples of $\marg$), so
$\int\ofr{F_i}=\ofr{\int F_i}$, and summing over $i$ gives (b).

(c) If $\abs{x-1}\le1/2$, \cref{lem:divergence}(b) gives $\psip(x)\le(x-1)^2/2+4\abs{x-1}^3$. Otherwise
$\psip(x)\le(x-1)^2$ (\cref{lem:divergence}(b)) and $(x-1)^2/2\le\abs{x-1}^3$ because
$\abs{x-1}>1/2$. For the second inequality put $q=M/s-p$; then $M/(ps)-1=q/p$ and $M-ps=sq$. The first
inequality at $x=M/(ps)$ gives
$ps\,\psip(M/(ps))\le s^2q^2/(2ps)+8s\abs q^3/p^2$, and $\abs q^3\le q^2\mu$ and $p\ge m_{\min}$ give
$8s\abs q^3/p^2\le8sq^2\mu/m_{\min}^2=8m_{\min}^{-2}(M-ps)^2\mu/s$.

(d) Put $E_{ij}=\ind{\{i=j\}}-\sqrt{m_im_j}$. Since $\sum_jC_{ij}\sqrt{m_j}=0$,
$\sum_jC_{ij}E_{ij}=C_{ii}$, so $\sum_iC_{ii}=\sum_{i,j}C_{ij}E_{ij}$. Moreover
$E_{ij}^2=\ind{\{i=j\}}-2m_i\ind{\{i=j\}}+m_im_j$, so $\sum_{i,j}E_{ij}^2=n-2+1=n-1$. The
Cauchy--Schwarz inequality on $\nset n\times\nset n$ gives the claim.
\end{proof}

\subsection{The upper bound}\label{sec:information-upper}

\begin{proposition}\label{prop:label-upper}
Let $n\in\N$ with $n\ge2$, let $m\colon\nset n\to\R$ with $m_i>0$ for every $i$ and $\sum_im_i=1$, let
$\eta>0$, and let $\psi\colon\R\to\R$ be measurable and satisfy ($\psi1$), ($\psi2$) and ($\psi3$).
There is $\delta>0$ such that for every real $\varepsilon$ with $0<\varepsilon\le\delta$, every $d\in\N$
and all label data with $n$ labels and masses $m$ in dimension $d$ the following holds: if
$\psi\circ\marg$ is $\gam d$-integrable and $\int\psi(\marg)\,\dd\gam d\le\varepsilon$, then
\[
\MI BY\le\ofr{(1+\eta)\sqrt{(n-1)\varepsilon}} .
\]
\end{proposition}

\begin{proof}
Let $m_{\min}=\min_im_i>0$. Suppose that no $\delta>0$ has the property. Then for every $k\in\N$, applied
to $\delta=1/(k+64)$, there are $\varepsilon_k\in(0,1/(k+64)]$, a dimension $d_k$ and label data with
masses $m$ in dimension $d_k$ such that $\psi\circ\marg$ is integrable,
$J_k=\int\psi(\marg)\,\dd\gam{d_k}\le\varepsilon_k$ and
$\MI BY>\ofr{(1+\eta)\sqrt{(n-1)\varepsilon_k}}$. Here $p_i=m_i$. Write
$M_{k,i}$ for the functions $M_i$ of these data, so that $\sum_iM_{k,i}=\marg$, and
$A_{k,ij}=\int(M_{k,i}-m_i\marg)(M_{k,j}-m_j\marg)/\marg\,\dd\gam{d_k}$,
\[
\beta_k=\int\sum_i\frac{(M_{k,i}-m_i\marg)^2}{\marg}\min\Bigl(\sum_j\Bigl\lvert\frac{M_{k,j}}{\marg}
-m_j\Bigr\rvert,1\Bigr)\dd\gam{d_k} .
\]
For every $i$, $M_{k,i}-m_i\marg=\lik{\ind{B^{-1}\{i\}}-m_i}$, and $0\le\ind{B^{-1}\{i\}}\le1$ has
mean $m_i$, so \cref{prop:event}(d), with $J_k\le1/64$, gives $A_{k,ii}\le2^{41}(m_i\sqrt{J_k}+J_k)$.
By \cref{lem:information-formula}(b) with $m_{\min}$, the strict inequality between the two values
$\ofr\cdot$ and $\sqrt{n-1}\sqrt{J_k}\le\sqrt{(n-1)\varepsilon_k}$,
\[
(1+\eta)\sqrt{n-1}\,\sqrt{J_k}<\sum_i\frac{A_{k,ii}}{2m_i}+\frac8{m_{\min}^2}\beta_k .\tag{$*$}
\]
Since $\min(\cdot,1)\le1$, $0\le\beta_k\le\sum_iA_{k,ii}$ with $A_{k,ii}\ge0$; as $J_k\ge0$, $J_k=0$ would give
$A_{k,ii}=0$ and turn ($*$) into $0<0$. So $J_k>0$, $J_k\to0$, and $\tau_k=J_k^{1/4}$ satisfies
$\tau_k^4=J_k$, $\tau_k^2\le1/8$ and $\tau_k\to0$. With the opening of this section, the data satisfy
(S1) to (S5) with the constant masses $m$, and
\cref{prop:matrix} gives a strictly increasing $\phi\colon\N\to\N$ and a matrix $C$ with
$\sum_{i,j}C_{ij}^2\le4$, $\sum_jC_{ij}\sqrt{m_j}=0$ for every $i$,
$A_{\phi(k),ij}/\tau_{\phi(k)}^2\to C_{ij}\sqrt{m_im_j}$ and $\beta_{\phi(k)}/\tau_{\phi(k)}^2\to0$.
Dividing ($*$) at $\phi(k)$ by $\tau_{\phi(k)}^2=\sqrt{J_{\phi(k)}}$ and letting $k\to\infty$,
\[
(1+\eta)\sqrt{n-1}\le\sum_i\frac{C_{ii}m_i}{2m_i}=\frac12\sum_iC_{ii}\le\frac12\sqrt{n-1}\cdot2=\sqrt{n-1}
\]
by \cref{lem:information-formula}(d). Since $n\ge2$, $\sqrt{n-1}>0$, and this contradicts $\eta>0$.
\end{proof}

\subsection{The lower bound}\label{sec:information-lower}

\begin{lemma}\label{lem:information-atomic}
Let $n,D\in\N$ and $m\colon\nset n\to\R$ with $\sum_im_i=1$, and for $x\colon\nset n\to\Eu D$ put
$\marg_x(y)=\sum_im_i\lr{x_i}(y)$ for $y\in\Eu D$.
\begin{enumerate}[label=(\alph*)]
\item If $n\ge1$, $m_i>0$ for every $i$ and $c\ge0$, there is $v\colon\nset n\to\Eu{n-1}$ with
$\inner{v_i}{v_j}=c(\ind{\{i=j\}}/m_i-1)$ for all $i,j$.
\item If $m_i>0$ for every $i$, $c\in\R$ and $v\colon\nset n\to\Eu D$ satisfies
$\inner{v_i}{v_j}=c(\ind{\{i=j\}}/m_i-1)$ for all $i,j$, then $\nrm{v_i}^2=c(1/m_i-1)$,
$\sum_im_iv_i=0$, $\sum_{i,j}m_im_j\inner{v_i}{v_j}^2=c^2(n-1)$ and
$\sum_im_i\nrm{v_i}^2/2=c(n-1)/2$.
\item If $m_i\ge0$ for every $i$ and $x\colon\nset n\to\Eu D$, then with $\rho=\sum_i\nrm{x_i}$,
$e^{-\rho\nrm y-\rho^2/2}\le\marg_x(y)\le e^{\rho\nrm y}$ for every $y$, and $\psip\circ\marg_x$ and
$\psim\circ\marg_x$ are $\gam D$-integrable. If moreover $(P,B,G)$ is an independent pair with $n$
labels in dimension $D$ and $P(B^{-1}\{i\})=m_i$ for every $i$, then $Y=x_B+G$ satisfies
\[
\KL{\push PY}{\gam D}=\ofr{\int\psip(\marg_x)\,\dd\gam D},\qquad
\KL{\gam D}{\push PY}=\ofr{\int\psim(\marg_x)\,\dd\gam D},
\]
and, if $m_i>0$ for every $i$,
\[
\MI BY=\int\operatorname{ofReal}\Bigl(\sum_im_i\marg_x(y)\,\psip\Bigl(\frac{\lr{x_i}(y)}{\marg_x(y)}\Bigr)\Bigr)\dd\gam D(y).
\]
\item Let $m_i>0$ for every $i$, and let $v\colon\nset n\to\Eu D$ satisfy $\nrm{v_i}\le2$ for every $i$
and $\sum_im_iv_i=0$; write $\marg_t=\marg_{tv}$ for $t\in\R$. If $\psi\colon\R\to\R$ is measurable,
$0\le\psi(s)\le2(s-1)^2$ for $s\ge1/2$ and $\psi$ satisfies ($\psi3$), then, as $t\to0$ with $t>0$,
\[
\frac1{t^4}\int\psi(\marg_t)\,\dd\gam D\to\frac14\sum_{i,j}m_im_j\inner{v_i}{v_j}^2 .
\]
If $0<\zeta\le b=\sum_im_i\nrm{v_i}^2/2$, then for all sufficiently small $t>0$
\[
\ofr{(b-\zeta)t^2}\le\int\operatorname{ofReal}\Bigl(\sum_im_i\marg_t(y)\,\psip\Bigl(\frac{\lr{tv_i}(y)}
{\marg_t(y)}\Bigr)\Bigr)\dd\gam D(y).
\]
\item If $m_i>0$ for every $i$, then for every $D\in\N$ there is an independent pair with $n$ labels
and masses $m$ in dimension $D$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $u=(\sqrt{m_k})_{k<n}\in\Eu n$, a unit vector since $\sum_km_k=1$, and
$a_i=m_i^{-1/2}b_i$, where $b_i$ is the $i$-th standard basis vector of $\Eu n$. Then
$\inner{a_i}u=1$ and $\inner{a_i}{a_j}=\ind{\{i=j\}}/m_i$, so $a_i-u$ is orthogonal to $u$ and
$\inner{a_i-u}{a_j-u}=\ind{\{i=j\}}/m_i-1$. The orthogonal complement of $u$ has dimension $n-1$;
an orthonormal basis of it gives a linear isometry onto $\Eu{n-1}$, and $v_i$ is $\sqrt c$ times the
image of $a_i-u$.

(b) The norm is the case $i=j$. For every $j$,
$\inner{\sum_im_iv_i}{v_j}=c\sum_i(\ind{\{i=j\}}-m_i)=c(1-1)=0$, so $\sum_im_iv_i$ is orthogonal to
itself. Next $m_im_j\inner{v_i}{v_j}^2=c^2(\ind{\{i=j\}}(1-2m_i)+m_im_j)$, whose sum is
$c^2(n-2+1)$. Finally $\sum_im_ic(1/m_i-1)/2=c(n-1)/2$.

(c) For every $i$, $\abs{\inner{x_i}y}\le\rho\nrm y$ and $\nrm{x_i}^2\le\rho^2$, so
$e^{-\rho\nrm y-\rho^2/2}\le\lr{x_i}(y)\le e^{\rho\nrm y}$, and averaging with the weights $m_i$ gives the
bounds on $\marg_x$. Then $0\le\psip(\marg_x)\le(\marg_x-1)^2\le2e^{2\rho\nrm y}+2$ and
$0\le\psim(\marg_x)\le\marg_x+\abs{\log\marg_x}\le e^{\rho\nrm y}+\rho\nrm y+\rho^2/2$, which are
integrable by the integrability of $(1+\nrm y)^ke^{\beta\nrm y}$ shown in the proof of
\cref{lem:sharp-expansion}(b). For the independent pair, $Y$ is the
observation of the shift model with $T=B$ and $\chi=x$, and
$\marg^{P,x_B}(y)=\int\lr{x_{B(\omega)}}(y)\,\dd P(\omega)=\marg_x(y)$. \Cref{lem:divergence}(a) writes
both divergences as integrals of $\ofr{\psi(\marg_x)}$, and for nonnegative integrable functions
$\int\ofr f=\ofr{\int f}$. For the information, $(B,x_B)$ is a measurable function of $B$, so $G$ is
independent of it, and these are label data with $p_i=m_i>0$ and
$M_i(y)=\int\ind{\{B=i\}}\lr{x_B}(y)\,\dd P=m_i\lr{x_i}(y)$. \Cref{lem:information-formula}(a), the
identity $M_i/(m_i\marg_x)=\lr{x_i}/\marg_x$ and the exchange of the finite sum with the integral of
nonnegative functions give the formula.

(d) By (e) there is an independent pair with masses $m$; on it, $W=v_B$ is measurable with
$\nrm W\le2$, $\int W\,\dd P=\sum_im_iv_i=0$, $\marg^{P,tW}=\marg_t$ for every $t$, and
$\iint\inner{W(\omega)}{W(\omega')}^2\,\dd P\,\dd P=\sum_{i,j}m_im_j\inner{v_i}{v_j}^2$. The first
limit is then \cref{lem:sharp-expansion}(b) and (d). For the second, let $F_t(y)$ be the real number
inside $\operatorname{ofReal}$. Fix $y$. By \cref{lem:sharp-expansion}(a) for this $W$, $\marg_t(y)\to1$ and
$(\marg_t(y)-1)/t\to0$; also $(\lr{tv}(y)-1)/t\to\inner vy$, the derivative at $t=0$ of
$t\mapsto\exp(t\inner vy-t^2\nrm v^2/2)$. Hence
$u_i(t)=\lr{tv_i}(y)/\marg_t(y)-1$ satisfies $u_i(t)/t\to\inner{v_i}y$. If $u(t)/t\to a$, then
$u(t)\to0$, and once $\abs{u(t)}\le1/2$, ($\psi3$) for $\psip$ (\cref{lem:divergence}(b)) gives
$\abs{\psip(1+u(t))/t^2-(u(t)/t)^2/2}\le4(u(t)/t)^2\abs{u(t)}\to0$, so
$\psip(1+u(t))/t^2\to a^2/2$. Therefore $F_t(y)/t^2\to\sum_im_i\inner{v_i}y^2/2$, a nonnegative
integrable function with integral $\sum_im_i\nrm{v_i}^2/2=b$. If the inequality failed along a
sequence $t_k\downarrow0$, then $\int\ofr{F_{t_k}/t_k^2}\,\dd\gam D=\ofr{t_k^{-2}}\int\ofr{F_{t_k}}\,\dd\gam D
<\ofr{b-\zeta}$ for every $k$, and Fatou's lemma would give $\ofr b\le\ofr{b-\zeta}$, which is false
because $b-\zeta\ge0$ and $\zeta>0$.

(e) Let $\mu$ be the probability measure on $\nset n$ with $\mu(\{i\})=\ofr{m_i}$ (their sum is $1$).
On $\Omega=\nset n\times\Eu D$ with $P=\mu\otimes\gam D$, the two coordinate projections $B$ and $G$
are measurable, $\push PB=\mu$, $\push PG=\gam D$, and they are independent under the product measure.
\end{proof}

\begin{proposition}\label{prop:label-lower}
Let $n\in\N$ with $n\ge2$, let $m\colon\nset n\to\R$ with $m_i>0$ for every $i$ and $\sum_im_i=1$, and
let $\eta>0$. There is $\delta>0$ such that for every real $\varepsilon$ with $0<\varepsilon\le\delta$
there is $x\colon\nset n\to\Eu{n-1}$ with the following two properties: there is an independent pair
with $n$ labels and masses $m$ in dimension $n-1$ (\cref{def:data}); and for every independent pair
$(P,B,G)$ with $n$ labels and masses $m$ in dimension $n-1$, the observation $Y=x_B+G$ satisfies
\[
\KL{\gam{n-1}}{\push PY}\le\ofr\varepsilon,\qquad\KL{\push PY}{\gam{n-1}}\le\ofr\varepsilon,\qquad
\ofr{(1-\eta)\sqrt{(n-1)\varepsilon}}\le\MI BY .
\]
\end{proposition}

\begin{proof}
Let $m_{\min}=\min_im_i>0$ and $c=4m_{\min}$. Take $v\colon\nset n\to\Eu{n-1}$ as in
\cref{lem:information-atomic}(a). By (b), $\nrm{v_i}^2=c(1/m_i-1)\le c/m_i\le4$, so $\nrm{v_i}\le2$, and
$\sum_im_iv_i=0$; moreover
\[
a:=\frac14\sum_{i,j}m_im_j\inner{v_i}{v_j}^2=\frac{c^2(n-1)}4,\qquad
b:=\sum_im_i\frac{\nrm{v_i}^2}2=\frac{c(n-1)}2 .
\]
With $\alpha=c\sqrt{n-1}/2>0$ we have $a=\alpha^2$ and $b=\alpha\sqrt{n-1}$. Put $\eta'=\min(\eta,1/2)$,
$\theta=1-\eta'/2\in(0,1)$ and $\zeta=\eta'b/4\in(0,b]$; then $a<a/\theta$. The functions $\psip$ and
$\psim$ satisfy the hypotheses of \cref{lem:information-atomic}(d) (see the proof of
\cref{lem:sharp-expansion}(e)). By (d), applied to both and to $\zeta$, there is $t_0>0$ such that for
$0<t<t_0$
\begin{gather*}
\frac1{t^4}\int\psip(\marg_t)\,\dd\gam{n-1}<\frac a\theta,\qquad
\frac1{t^4}\int\psim(\marg_t)\,\dd\gam{n-1}<\frac a\theta,\\
\ofr{(b-\zeta)t^2}\le\int\operatorname{ofReal}\Bigl(\sum_im_i\marg_t\,\psip\Bigl(\frac{\lr{tv_i}}{\marg_t}\Bigr)\Bigr)
\dd\gam{n-1} .
\end{gather*}
Put $\delta=at_0^4/2$. Let $0<\varepsilon\le\delta$ and $t=(\theta\varepsilon/a)^{1/4}>0$. Then
$t^4=\theta\varepsilon/a\le\theta t_0^4/2<t_0^4$, so $t<t_0$. Put $x_i=tv_i$; then $\marg_x=\marg_t$.

A real $J$ with $J/t^4<a/\theta$ satisfies $J<at^4/\theta=\varepsilon$. Next,
$t^2=\sqrt{\theta\varepsilon/a}=\sqrt\theta\sqrt\varepsilon/\alpha$, so
\[
(b-\zeta)t^2=\Bigl(1-\frac{\eta'}4\Bigr)b\,\frac{\sqrt\theta\sqrt\varepsilon}\alpha
=\Bigl(1-\frac{\eta'}4\Bigr)\sqrt\theta\,\sqrt{n-1}\,\sqrt\varepsilon\ge(1-\eta)\sqrt{(n-1)\varepsilon},
\]
because $\theta\le\sqrt\theta$ (as $0<\theta\le1$) and
$(1-\eta'/4)(1-\eta'/2)=1-3\eta'/4+\eta'^2/8\ge1-\eta'\ge1-\eta$.

An independent pair with masses $m$ in dimension $n-1$ exists by
\cref{lem:information-atomic}(e). Let $(P,B,G)$ be any such pair. Its masses as real numbers are
$P(B^{-1}\{i\})=m_i$. By \cref{lem:information-atomic}(c), the two divergences of $Y=x_B+G$ are
$\ofr{\int\psim(\marg_t)\,\dd\gam{n-1}}$ and $\ofr{\int\psip(\marg_t)\,\dd\gam{n-1}}$, both at most
$\ofr\varepsilon$ by the first two inequalities, and $\MI BY$ is the integral in the third, which is at
least $\ofr{(b-\zeta)t^2}\ge\ofr{(1-\eta)\sqrt{(n-1)\varepsilon}}$.
\end{proof}

\begin{proof}[Proof of \cref{thm:label}]
Let $n\ge2$, $m$ with $m_i>0$ and $\sum_im_i=1$, and $\eta>0$. Let $\delta_+$ and $\delta_-$ be the
thresholds of \cref{prop:label-upper} for $\psip$ and for $\psim$, which satisfy ($\psi1$) to ($\psi3$)
by \cref{lem:divergence}(b), and $\delta_0$ that of \cref{prop:label-lower}; put
$\delta=\min(\delta_+,\delta_-,\delta_0)>0$ and let $0<\varepsilon\le\delta$.

(a) Let label data with masses $m$ in dimension $d$ satisfy $\Jm\le\ofr\varepsilon$ or
$\Jp\le\ofr\varepsilon$. By \cref{lem:divergence}(a), $\Jm=\int\ofr{\psim(\marg)}\,\dd\gam d$ and
$\Jp=\int\ofr{\psip(\marg)}\,\dd\gam d$, with nonnegative integrands since $\marg>0$. If
$\Jm\le\ofr\varepsilon$, \cref{lem:divergence}(d) shows that $\psim\circ\marg$ is integrable with
$\int\psim(\marg)\,\dd\gam d\le\varepsilon$, and \cref{prop:label-upper} with $\psim$ and
$\varepsilon\le\delta_-$ gives $\MI BY\le\ofr{(1+\eta)\sqrt{(n-1)\varepsilon}}$; the case
$\Jp\le\ofr\varepsilon$ is the same with $\psip$ and $\delta_+$.

(b) This is \cref{prop:label-lower} at $\varepsilon\le\delta_0$.
\end{proof}

\section{From two classes to two shifts}\label{sec:binary}

This section reduces the first assertion of \cref{thm:classification} to a problem on the real line.
For binary label data the two conditional laws of the observation have densities with respect to
$\gam d$ that are positive, continuous and log-convex. Their monotone rearrangements against
$\gamma$ (\cref{lem:quantile}) keep these properties, and the comparisons of \cref{lem:ordering}
show that the rearranged pair is at least as far apart as the original one while its average is at
most as far from $1$ (\cref{lem:reduction}). The rearranged pair on the line is then compared with two
shifted normal laws with the separation of the rearranged pair, which is at least the original
separation, and a convexity argument
bounds the mass of the average of the two shifts on every interval around the crossing point
(\cref{lem:one-dim}). \Cref{sec:mixture} minimises the resulting bound over the shifts.

For $b,h,x\in\R$ we write
\[
\cdfd bh(x)=\Ncdf(x)-\tfrac12\bigl(\Ncdf(x-(h+b))+\Ncdf(x-(h-b))\bigr),\qquad
\mixd bh(x)=\tfrac12\bigl(e^{(h+b)x-(h+b)^2/2}+e^{(h-b)x-(h-b)^2/2}\bigr);
\]
$\mixd bh$ is the density of $\frac12\gaussR{h+b}1+\frac12\gaussR{h-b}1$ with respect to $\gamma$,
and $\cdfd bh$ is differentiable with derivative $\Npdf\,(1-\mixd bh)$, so that
$\cdfd bh(t)-\cdfd bh(s)=\int_s^t\Npdf(x)(1-\mixd bh(x))\,\dd x$ for $s\le t$. For $u\in\R$
the function $e_u(x)=e^{ux-u^2/2}$ is the density of $\gaussR u1$ with respect to $\gamma$; thus
$\int_{(-\infty,c]}e_u\,\dd\gamma=\Ncdf(c-u)$ and $\int e_u\,\dd\gamma=1$.

\begin{lemma}\label{lem:reduction}
Let $d\in\N$, let binary label data in dimension $d$ be given (\cref{def:data}), with conditional laws
$P_0,P_1$ of $Y$, and let $a\in\R$ satisfy $\TV(P_0,P_1)=2\Ncdf(a)-1$. Then there are functions
$f,g\colon\R\to\R$ with $f(z)>0$ and $g(z)>0$ for every $z$, $f$ nondecreasing and $g$ nonincreasing,
$\log f$ and $\log g$ convex on $\R$, $f$ and $g$ $\gamma$-integrable with
$\int f\,\dd\gamma=\int g\,\dd\gamma=1$, and
\[
2\Ncdf(a)-1\le\frac12\int\abs{f-g}\,\dd\gamma,\qquad
\frac12\int\Bigl\lvert\frac{f+g}2-1\Bigr\rvert\,\dd\gamma\le\TV(\push PY,\gam d) .
\]
\end{lemma}

\begin{proof}
\emph{Conditional laws.} Since $B$ takes values in $\nset2$, $B^{-1}\{1\}$ is the complement of
$B^{-1}\{0\}$, so $P(B^{-1}\{1\})=1-\frac12=\frac12$. Fix $i\in\nset2$ and write $Q_i=\cond P{B^{-1}\{i\}}$,
a probability measure. For measurable $A,C\subseteq\Eu d$, independence of $G$ and $(B,X)$ gives
$P(B^{-1}\{i\}\cap G^{-1}A\cap X^{-1}C)=P(G^{-1}A)\,P(B^{-1}\{i\}\cap X^{-1}C)$. With $C=\Eu d$ this shows
$Q_i(G^{-1}A)=P(G^{-1}A)$, so the law of $G$ under $Q_i$ is $\gam d$; in general it shows
$Q_i(G^{-1}A\cap X^{-1}C)=Q_i(G^{-1}A)\,Q_i(X^{-1}C)$, so $G$ and $X$ are independent under $Q_i$. Hence
$Q_i$, $X$, $G$ form a shift model with $T=X$ and $\chi$ the identity, and by \cref{lem:density}(e)
$P_i$ is the measure with density $L_i=\marg^{Q_i,X}$ with respect to $\gam d$. By \cref{lem:density}(b)
and (c), applied to $Q_i$ and $W=1$ (for which $\lik W=\marg^{Q_i,X}$), $L_i$ is positive, continuous,
$\gam d$-integrable with $\int L_i\,\dd\gam d=1$, and $\log L_i$ is convex. Since
$P=\frac12Q_0+\frac12Q_1$, the law of $Y$ under $P$ is $\frac12P_0+\frac12P_1$, the measure with density
$(L_0+L_1)/2$ with respect to $\gam d$.

\emph{Rearrangement.} By \cref{lem:quantile} there are a positive nondecreasing $f$ and a positive
nonincreasing $g$ on $\R$, both with convex logarithm, such that the image of $\gamma$ under $f$ is
the image of $\gam d$ under $L_0$ and the image of $\gamma$ under $g$ is the image of $\gam d$ under
$L_1$. Equality of these laws transfers integrability and the integral of the identity function, so
$f$ and $g$ are $\gamma$-integrable with $\int f\,\dd\gamma=\int L_0\,\dd\gam d=1$ and
$\int g\,\dd\gamma=1$.

\emph{Separation.} For two probability densities $f_0,f_1>0$ with respect to a probability measure
$\nu$, $\tvd$ of the two measures is $\int\abs{f_0-f_1}\,\dd\nu$; so
$\TV(P_0,P_1)=\frac12\int\abs{L_0-L_1}\,\dd\gam d$. The functions $f$ and $-g$ are nondecreasing, and
the image of $\gamma$ under $-g$ is the image of $\gam d$ under $-L_1$. The comparison for equally
ordered representatives in \cref{lem:ordering} gives
$\int\ofr{\abs{L_0-L_1}}\,\dd\gam d\le\int\ofr{\abs{f-g}}\,\dd\gamma$, and since both functions are
integrable this is $\int\abs{L_0-L_1}\,\dd\gam d\le\int\abs{f-g}\,\dd\gamma$. Hence
$2\Ncdf(a)-1=\TV(P_0,P_1)\le\frac12\int\abs{f-g}\,\dd\gamma$.

\emph{Average.} For a measure with a nonnegative integrable density $S'$ with respect to a
probability measure $\nu$, $\TV$ between it and $\nu$ is $\frac12\int\abs{S'-1}\,\dd\nu$; hence
$\TV(\push PY,\gam d)=\frac12\int\abs{(L_0+L_1)/2-1}\,\dd\gam d$. The functions $f/2$ and $g/2$ are
nondecreasing and nonincreasing, with the laws of $L_0/2$ and $L_1/2$ under $\gam d$, and the
comparison for oppositely ordered representatives in \cref{lem:ordering}, with the constant $1$,
gives $\int\ofr{\abs{f/2+g/2-1}}\,\dd\gamma\le\int\ofr{\abs{L_0/2+L_1/2-1}}\,\dd\gam d$, hence the second
inequality.
\end{proof}

\begin{lemma}\label{lem:one-dim}
Let $f,g\colon\R\to\R$ satisfy $f(z)>0$ and $g(z)>0$ for every $z$, $f$ nondecreasing, $g$
nonincreasing, $\log f$ and $\log g$ convex on $\R$, $f$ and $g$ $\gamma$-integrable and
$\int f\,\dd\gamma=\int g\,\dd\gamma=1$. Then there are $b,h,c\in\R$ with $b\ge0$ and $\abs h\le b$ such
that
\[
\frac12\int\abs{f-g}\,\dd\gamma=\Ncdf(c-h+b)-\Ncdf(c-h-b),
\]
and for all $s,t\in\R$ with $s\le c\le t$,
\[
\cdfd bh(t)-\cdfd bh(s)\le\frac12\int\Bigl\lvert\frac{f+g}2-1\Bigr\rvert\,\dd\gamma .
\]
\end{lemma}

\begin{proof}
All integrals are against $\gamma$, and we write $\int_s$ for the integral over a set $s$. Every
nonempty open interval has positive $\gamma$-measure, so a function that is positive on such an
interval and integrable there has positive integral over it.

\emph{Crossing.} A convex function on $\R$ is continuous, so $f$ and $g$ are continuous. The function
$D=f-g$ is nondecreasing, continuous and has integral $0$. It is not positive everywhere and not
negative everywhere, since otherwise its integral over $\R$ would be positive or negative; by the
intermediate value theorem and monotonicity there is $c$ with $D(c)=0$. Hence $f\le g$ on
$(-\infty,c]$ and $g\le f$ on $[c,\infty)$.

\emph{Left masses.} Put $p_L=\int_{(-\infty,c]}f$ and $p_R=\int_{(-\infty,c]}g$; then
$\int_{(c,\infty)}f=1-p_L$ and $\int_{(c,\infty)}g=1-p_R$. We have $p_L>0$ and $\int_{(c,\infty)}g>0$
by positivity. Since $f$ is nondecreasing, $p_L\le f(c)\Ncdf(c)$ and $1-p_L\ge f(c)(1-\Ncdf(c))$; if
$f(c)\le1$ the first gives $p_L\le\Ncdf(c)$, and if $f(c)\ge1$ the second does. Symmetrically, since
$g$ is nonincreasing, $\Ncdf(c)\le p_R$. Thus $0<p_L\le\Ncdf(c)\le p_R<1$, using $\Ncdf(c)<1$ and
$\int_{(c,\infty)}g>0$. Let $\alpha=\Nq(p_L)$ and $\beta=\Nq(p_R)$, so that $\Ncdf(\alpha)=p_L$ and
$\Ncdf(\beta)=p_R$; since $\Ncdf$ is strictly increasing, $\alpha\le c\le\beta$. Put
\[
b=\frac{\beta-\alpha}2\ge0,\qquad h=c-\frac{\alpha+\beta}2 ;
\]
then $\abs h\le b$ is equivalent to $\alpha\le c\le\beta$, and $c-h+b=\beta$, $c-h-b=\alpha$.

\emph{Separation.} By the crossing,
$\int\abs{f-g}=(p_R-p_L)+((1-p_L)-(1-p_R))=2(p_R-p_L)$, so $\frac12\int\abs{f-g}=\Ncdf(\beta)-\Ncdf(\alpha)$,
which is the first claim.

\emph{Comparison with two shifts.} Let $u_1=h+b=c-\alpha$ and $u_2=h-b=c-\beta$. Then
$\int_{(-\infty,c]}e_{u_1}=\Ncdf(\alpha)=p_L$ and $\int_{(-\infty,c]}e_{u_2}=\Ncdf(\beta)=p_R$, and both $e_{u_k}$
have total integral $1$. So $D_1=f-e_{u_1}$ and $D_2=g-e_{u_2}$ are integrable with
$\int_{(-\infty,c]}D_k=0$ and $\int_{(c,\infty)}D_k=0$. Moreover $D_1(x)$ has the sign of
$\psi_1(x)=\log f(x)-(u_1x-u_1^2/2)$ (negative, zero or positive together), and $\psi_1$ is convex as
the difference of a convex and an affine function; likewise for $D_2$ with
$\psi_2=\log g-(u_2x-u_2^2/2)$.

We claim that a function $D$ with these properties ($D$ integrable, $\int_{(-\infty,c]}D=\int_{(c,\infty)}D=0$,
the sign of $D$ that of a convex $\psi$) satisfies $\int_{[s,t]}D\le0$ for $s\le c\le t$. Consider
$[s,c]$. If $D\ge0$ on $(-\infty,s)$, then
$\int_{[s,c]}D=\int_{(-\infty,c]}D-\int_{(-\infty,s)}D\le0$. Otherwise there is $x_0<s$ with
$\psi(x_0)<0$; if $D(x)>0$ for some $x\in[s,c]$, then $\psi(x)>0$, and convexity of $\psi$ with
$x_0<x$ gives $\psi(y)>0$ for every $y>x$, in particular on $(c,\infty)$, so $\int_{(c,\infty)}D>0$,
a contradiction; hence $D\le0$ on $[s,c]$ and $\int_{[s,c]}D\le0$. The interval $(c,t]$ is treated
in the same way, with the roles of the two half-lines exchanged and the reflected convexity
argument. Adding the two parts proves the claim.

\emph{Conclusion.} Let $s\le c\le t$ and $w=(f+g)/2-1$, so that $\int w=0$. Pointwise,
\[
1-\mixd bh=-w+\tfrac12D_1+\tfrac12D_2 .
\]
Hence, by the claim for $D_1$ and $D_2$,
\[
\cdfd bh(t)-\cdfd bh(s)=\int_s^t\Npdf(x)\bigl(1-\mixd bh(x)\bigr)\dd x=\int_{[s,t]}(1-\mixd bh)
\le\int_{[s,t]}(-w).
\]
Finally $-w\le(\abs w-w)/2$, and $(\abs w-w)/2\ge0$ has integral $\frac12\int\abs w$ because
$\int w=0$; so $\int_{[s,t]}(-w)\le\frac12\int\abs w$, which is the second claim.
\end{proof}

\Cref{sec:mixture} combines \cref{lem:reduction,lem:one-dim} with the analysis of $\cdfd bh$ to
bound $\TV(\push PY,\gam d)$ from below by $\Dmin(a)$.

\section{Mixture intervals and a crossing outside the roots}\label{sec:mixture}

This section studies the function $\Fm$ of \cref{def:mixture} and proves the lower bound of
\cref{thm:classification}(a). By \cref{lem:reduction,lem:one-dim}, binary label data produce numbers
$b\ge0$, $\abs h\le b$ and $c$ such that every increment of the function $\cdfd bh$ below across $c$
is bounded by a number $D\le\TV(\push PY,\gam d)$. \Cref{lem:mixture} describes $\Fm$
through the two roots of a convex density and shows that $\Dmin$ is nondecreasing; it settles every
position of $c$ except the one in which $c$ lies outside the two roots, and
\cref{lem:endpoint-bounds,lem:no-local-min} exclude that position by a minimisation in the
endpoint coordinates. \Cref{prop:lower-bound} collects the results used for assertions (a) to (c) of
\cref{thm:classification}. The roots and the formulas of this section are used again in \cref{sec:transition}.

For $a>0$ and $\abs h<a$, with $\cdfd ah$ and $\mixd ah$ as in \cref{sec:binary}, \cref{lem:mixture}(c) below shows that the equation
$\mixd ah(x)=1$ has a solution $x>0$; we write $s_{a,h}$ for a solution of it chosen once and for
all (by choice), we put $s_{a,h}=0$ for all other pairs $(a,h)$, and we put $r_{a,h}=-s_{a,-h}$ for
all $a,h$. On this domain we call $s_{a,h}$ and $r_{a,h}$ the positive and the negative root. Their
assigned values elsewhere are placeholders.

\begin{lemma}\label{lem:mixture}
Let $a,h\in\R$.
\begin{enumerate}[label=(\alph*)]
\item $\mixd ah$ is continuous and convex on $\R$, $\mixd ah(x)\ge0$ and $\mixd ah(-x)=\mixd a{-h}(x)$
for every $x$, and
$\Npdf(x)\mixd ah(x)=\frac12\bigl(\Npdf(x-(h+a))+\Npdf(x-(h-a))\bigr)$. The measure
$\frac12\gaussR{h+a}1+\frac12\gaussR{h-a}1$ has density $\ofr{\mixd ah}$ with respect to $\gamma$, and
$\Fm(a,h)=\frac12\int\abs{1-\mixd ah}\,\dd\gamma$.
\item $\cdfd ah$ has derivative $\Npdf(x)(1-\mixd ah(x))$ at every $x$, and
$\int_s^t\Npdf(x)(1-\mixd ah(x))\,\dd x=\cdfd ah(t)-\cdfd ah(s)$ for all $s,t$. Moreover
$\cdfd ah(x)\to0$ as $x\to-\infty$ and as $x\to\infty$, the function $x\mapsto\Npdf(x)(1-\mixd ah(x))$
is Lebesgue integrable with integral $0$, and
\[
\Fm(a,h)=\int\max\bigl(\Npdf(x)(1-\mixd ah(x)),0\bigr)\,\dd x .
\]
For $s\le t$, $\cdfd ah(t)-\cdfd ah(s)\le\Fm(a,h)$. If $s\le t$, $\mixd ah\le1$ on $[s,t]$ and
$\mixd ah(x)\ge1$ for every $x\notin(s,t)$, then $\Fm(a,h)=\cdfd ah(t)-\cdfd ah(s)$.
\item Let $a>0$. Then $\mixd ah(0)<1$. If moreover $\abs h<a$, there are $r<0<s$ with
$\mixd ah(r)=\mixd ah(s)=1$, $\mixd ah(x)\le1$ for $x\in[r,s]$ and $\mixd ah(x)\ge1$ for
$x\notin(r,s)$. Further:
\begin{enumerate}[label=(\roman*)]
\item $s_{a,h}>0$, $\mixd ah(s_{a,h})=1$, $r_{a,h}<0$ and $\mixd ah(r_{a,h})=1$;
\item $\mixd ah(x)\le1$ for $0\le x\le s_{a,h}$, $\mixd ah(x)<1$ for $0\le x<s_{a,h}$,
$\mixd ah(x)>1$ for $x>s_{a,h}$ and $\mixd ah(x)\ge1$ for $x\ge s_{a,h}$; if $x\ge0$ and
$\mixd ah(x)\ge1$, then $s_{a,h}\le x$;
\item $\Fm(a,h)=\cdfd ah(s_{a,h})-\cdfd ah(r_{a,h})$;
\item $\cdfd ah(r_{a,h})\le\cdfd ah(\sigma)$ for every $\sigma\in\R$, $\cdfd ah(r_{a,h})\le0$, and
$\cdfd ah(\sigma)\ge0$ for $\sigma\ge s_{a,h}$;
\item $(h+a)/2<s_{a,h}$.
\end{enumerate}
\item The set $\{(b,k)\in\R^2:b>0,\ \abs k<b\}$ is open, and the maps $(b,k)\mapsto s_{b,k}$ and
$(b,k)\mapsto r_{b,k}$ are continuous at every point of it. For $a>0$, the maps $k\mapsto s_{a,k}$
and $k\mapsto r_{a,k}$ are continuous on $(-a,a)$.
\item The function $k\mapsto\Fm(a,k)$ is continuous on $\R$. If $a>0$, there is $k\in[0,a]$ with
$\Fm(a,k)=\Dmin(a)$.
\item $\Fm(a,h)\ge0$ and $\Fm(a,-h)=\Fm(a,h)$. If $\abs h\le a$, then $\Dmin(a)\le\Fm(a,h)$.
\item For $m_1,m_2\in\R$, $\TV(\gaussR{m_1}1,\gaussR{m_2}1)=2\Ncdf(\abs{m_1-m_2}/2)-1$.
\item If $a>0$, then $\Fm(a,a)=\Ncdf(a)-1/2$ and $\Dmin(a)\le\Ncdf(a)-1/2$.
\item If $a>0$, $\abs h\le a$ and $0<\theta\le1$, then $\Fm(\theta a,\theta h)\le\Fm(a,h)$.
\item If $0<a\le a'$, then $\Dmin(a)\le\Dmin(a')$.
\item For $b\ge0$ and $m\in\R$, $\Ncdf(m+b)-\Ncdf(m-b)\le2\Ncdf(b)-1$.
\item Let $b,c,D\in\R$ with $a>0$, $b>0$, $\abs h\le b$,
$2\Ncdf(a)-1\le\Ncdf(c-h+b)-\Ncdf(c-h-b)$ and $\cdfd bh(t)-\cdfd bh(s)\le D$ for all $s\le c\le t$.
Suppose that $\Dmin(a)\le D$ holds if $\abs h<b$ and either $c<r_{b,h}$ or $s_{b,h}<c$. Then
$\Dmin(a)\le D$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The function $\mixd ah$ is continuous and convex as the average of two exponentials of
affine functions. Nonnegativity and the symmetry are read off the definition, since
$(h+a)(-x)-(h+a)^2/2=(-h-a)x-(-h-a)^2/2$ and similarly for $h-a$. For $m,x\in\R$,
$\Npdf(x-m)=\Npdf(x)e^{mx-m^2/2}$ by expanding the square, which gives the identity for
$\Npdf\mixd ah$ and shows that $\gaussR m1$ has density $x\mapsto\ofr{e^{mx-m^2/2}}$ with respect to
$\gamma$. Adding the two densities with weights $\frac12$ gives the density $\ofr{\mixd ah}$ of the
mixture. The function $\mixd ah$ is $\gamma$-integrable, since $x\mapsto e^{cx}$ is $\gamma$-integrable
for every $c\in\R$. For a probability measure $\mu$ and a nonnegative $\mu$-integrable $f$, the measure
$f\mu$ satisfies $\tvd(f\mu,\mu)=\int\abs{f-1}\,\dd\mu$; with $\mu=\gamma$ and $f=\mixd ah$ this is the
formula for $\Fm(a,h)=\tvd/2$.

(b) By the chain rule, $\cdfd ah$ has derivative
$\Npdf(x)-\frac12(\Npdf(x-(h+a))+\Npdf(x-(h-a)))$, which equals $\Npdf(x)(1-\mixd ah(x))$ by (a).
This derivative is continuous, and the fundamental theorem of calculus gives the integral over
$[s,t]$. Since $\Ncdf(x)\to0$ as $x\to-\infty$ and $\Ncdf(x)\to1$ as $x\to\infty$, the same holds for
$\Ncdf(x-m)$ for every $m$, so $\cdfd ah$ tends to $0-\frac12(0+0)=0$ and to $1-\frac12(1+1)=0$. The
function $\Npdf(1-\mixd ah)=\Npdf-\frac12(\Npdf(\cdot-(h+a))+\Npdf(\cdot-(h-a)))$ is Lebesgue
integrable as a combination of translates of $\Npdf$, and the fundamental theorem of calculus on the
whole line, with the two limits of $\cdfd ah$, gives $\int\Npdf(1-\mixd ah)\,\dd x=0$. Since $\gamma$
has density $\Npdf$, (a) gives $\Fm(a,h)=\frac12\int\Npdf\abs{1-\mixd ah}\,\dd x$. Pointwise,
$\Npdf\abs{1-\mixd ah}=2\max(\Npdf(1-\mixd ah),0)-\Npdf(1-\mixd ah)$, because $\Npdf>0$; integrating
and using $\int\Npdf(1-\mixd ah)\,\dd x=0$ gives the formula for $\Fm(a,h)$. For $s\le t$,
$\cdfd ah(t)-\cdfd ah(s)=\int\ind{(s,t]}\Npdf(1-\mixd ah)\,\dd x$, and
$\ind{(s,t]}\Npdf(1-\mixd ah)\le\max(\Npdf(1-\mixd ah),0)$ pointwise. Under the further hypotheses
the two functions are equal pointwise: on $(s,t]$ the factor $1-\mixd ah$ is nonnegative, and outside
$(s,t)$ it is nonpositive; this gives the equality.

(c) We have $\mixd ah(0)=\frac12(e^{-(h+a)^2/2}+e^{-(h-a)^2/2})$, both terms are at most $1$, and if
$h\ge0$ the first one is less than $1$ because $h+a>0$, while if $h\le0$ the second one is less than $1$
because $h-a<0$. Thus $\mixd ah(0)<1$.

Let $\abs h<a$; then $h+a>0>h-a$. Put $p=(1+(h+a)^2/2)/(h+a)>0$ and
$q=(1+(h-a)^2/2)/(h-a)<0$. At $x=p$ the first exponent $(h+a)x-(h+a)^2/2$ equals $1$, and
$e\ge2$ gives $\mixd ah(p)\ge\frac12(2+e^{(h-a)p-(h-a)^2/2})\ge1$; in the same way
$\mixd ah(q)\ge1$. By the intermediate value theorem there are $s\in[0,p]$ and $r\in[q,0]$ with
$\mixd ah(s)=\mixd ah(r)=1$, and $s\ne0\ne r$ because $\mixd ah(0)<1$. We use two consequences of
the convexity of a function $f$ on $\R$ with $f(0)<1$ and $f(\rho)=1$, $\rho\ne0$. If $0\le x/\rho\le1$,
then $f(x)\le(1-x/\rho)f(0)+(x/\rho)f(\rho)\le1$, with strict inequality if $x/\rho<1$. If
$x/\rho>1$, then $\rho=(1-\rho/x)\cdot0+(\rho/x)x$ with $0<\rho/x<1$ gives
$1=f(\rho)\le(1-\rho/x)f(0)+(\rho/x)f(x)$, which forces $f(x)>1$; for $x/\rho\ge1$ it gives
$f(x)\ge1$. Applied to $f=\mixd ah$ with $\rho=s$ for $x\ge0$ and with $\rho=r$ for $x\le0$, these
give $\mixd ah\le1$ on $[r,s]$ and $\mixd ah\ge1$ outside $(r,s)$.

In particular a positive solution of $\mixd ah(x)=1$ exists, so $s_{a,h}$ is such a solution, and
since $\abs{-h}<a$ the same holds for $s_{a,-h}$; by the symmetry in (a),
$\mixd ah(r_{a,h})=\mixd a{-h}(s_{a,-h})=1$. This is (i). The four inequalities of (ii) are the two
consequences of convexity above with $\rho=s_{a,h}$. If $x\ge0$ and $\mixd ah(x)\ge1$ but $x<s_{a,h}$,
then $\mixd ah(x)<1$ by (ii); hence $s_{a,h}\le x$.

(iii) We verify the hypotheses of the equality case of (b) with $s=r_{a,h}$, $t=s_{a,h}$. Let
$x\in[r_{a,h},s_{a,h}]$. If $x\ge0$, then $\mixd ah(x)\le1$ by (ii). If $x<0$, then
$\mixd ah(x)=\mixd a{-h}(-x)$ with $0\le-x\le s_{a,-h}$, and (ii) for $(a,-h)$ gives
$\mixd ah(x)\le1$. Let $x\notin(r_{a,h},s_{a,h})$. If $x\ge s_{a,h}$, (ii) gives $\mixd ah(x)\ge1$; if
$x\le r_{a,h}$, then $-x\ge s_{a,-h}$ and (ii) for $(a,-h)$ gives $\mixd ah(x)=\mixd a{-h}(-x)\ge1$.

(iv) For $\sigma\le s_{a,h}$, (b) and (iii) give
$\cdfd ah(s_{a,h})-\cdfd ah(\sigma)\le\Fm(a,h)=\cdfd ah(s_{a,h})-\cdfd ah(r_{a,h})$, that is
$\cdfd ah(r_{a,h})\le\cdfd ah(\sigma)$. Letting $\sigma\to-\infty$ gives $\cdfd ah(r_{a,h})\le0$. For
$\sigma\ge s_{a,h}$ and every $t\ge\sigma$,
$\cdfd ah(t)-\cdfd ah(\sigma)=\int_\sigma^t\Npdf(1-\mixd ah)\,\dd x\le0$ by (ii), and letting
$t\to\infty$ gives $\cdfd ah(\sigma)\ge0$. Hence $\cdfd ah(r_{a,h})\le0\le\cdfd ah(\sigma)$ for
$\sigma\ge s_{a,h}$, and the first claim holds for every $\sigma$.

(v) Suppose $s_{a,h}\le(h+a)/2$. Then $\mixd ah((h+a)/2)\ge1$ by (ii). At $x=(h+a)/2$ the first
exponent is $0$ and the second is $(h-a)(h+a)/2-(h-a)^2/2=(h-a)a<0$, so
$\mixd ah((h+a)/2)=\frac12(1+e^{(h-a)a})<1$, a contradiction.

(d) The set is the intersection of two sets defined by strict inequalities between continuous
functions, hence open. Let $b>0$, $\abs k<b$, put $s_0=s_{b,k}$, let $\varepsilon>0$ and
$\eta=\min(\varepsilon,s_0/2)$. By (ii), $\mixd bk(s_0-\eta)<1<\mixd bk(s_0+\eta)$. For fixed $x$ the
map $(b',k')\mapsto\mixd{b'}{k'}(x)$ is continuous, so there is a neighbourhood of $(b,k)$, contained
in the open set, on which $\mixd{b'}{k'}(s_0-\eta)<1<\mixd{b'}{k'}(s_0+\eta)$. For $(b',k')$ in it,
$s_{b',k'}\le s_0-\eta$ would give $\mixd{b'}{k'}(s_0-\eta)\ge1$ by (ii), and
$s_{b',k'}\ge s_0+\eta$ would give $\mixd{b'}{k'}(s_0+\eta)\le1$ by (ii), as $s_0+\eta\ge0$. Hence
$\abs{s_{b',k'}-s_0}<\eta\le\varepsilon$. The negative root is the composition of the positive root
with the continuous map $(b',k')\mapsto(b',-k')$, which preserves the open set, followed by a change
of sign. The second assertion is the same argument with $b'=a$ fixed.

(e) Fix $k_0$ and put $K=\abs{k_0}+1+\abs a$. If $\abs c\le K$, then
$cx-c^2/2\le K\abs x$, so $e^{cx-c^2/2}\le e^{Kx}+e^{-Kx}$. For $\abs{k-k_0}<1$ both $\abs{k+a}$ and
$\abs{k-a}$ are at most $K$, hence $\abs{1-\mixd ak(x)}\le1+e^{Kx}+e^{-Kx}$, which is
$\gamma$-integrable. Since $k\mapsto\mixd ak(x)$ is continuous for every $x$, dominated convergence
and (a) show that $\Fm(a,\cdot)$ is continuous at $k_0$. For $a>0$ the interval $[0,a]$ is compact
and nonempty, so the continuous function $\Fm(a,\cdot)$ attains its minimum on it at some $k$; then
$\Fm(a,k)$ is the least element of $\{\Fm(a,k'):k'\in[0,a]\}$ and therefore equals its infimum
$\Dmin(a)$.

(f) Nonnegativity holds because the integrand in (b) is nonnegative. The substitution $x\mapsto-x$
in (b), the evenness of $\Npdf$ and $\mixd a{-h}(-x)=\mixd ah(x)$ give $\Fm(a,-h)=\Fm(a,h)$. The set
$\{\Fm(a,k):k\in[0,a]\}$ is bounded below by $0$, so its infimum $\Dmin(a)$ is at most each of its
elements; for $h\in[-a,0)$ apply this to $-h$ and use the evenness.

(g) Let $m_2\le m_1$, $u=(m_1-m_2)/2$ and $S=(-\infty,(m_1+m_2)/2]$. Since
$(x-m_1)^2-(x-m_2)^2=(m_1-m_2)(m_1+m_2-2x)$, the density of $\gaussR{m_1}1$ is at most that of
$\gaussR{m_2}1$ on $S$ and at least that of it on the complement, so $S$ is a Hahn decomposition for
the pair and $\tvd=2(\gaussR{m_2}1(S)-\gaussR{m_1}1(S))=2(\Ncdf(u)-\Ncdf(-u))=2(2\Ncdf(u)-1)$; then
$\TV=\tvd/2$. For $m_1<m_2$ use the symmetry of $\tvd$.

(h) Here $\mixd aa(x)=\frac12(e^{2a(x-a)}+1)$, which is at most $1$ exactly for $x\le a$, so
$\max(\Npdf(1-\mixd aa),0)=\ind{(-\infty,a]}\Npdf(1-\mixd aa)$. By (b) and the limit of $\cdfd aa$ at
$-\infty$, $\Fm(a,a)=\cdfd aa(a)=\Ncdf(a)-\frac12(\Ncdf(-a)+\Ncdf(a))
=\Ncdf(a)-\frac12$. The second claim follows by (f) with $h=a$.

(i) If $\theta=1$ there is nothing to prove. Let first $\abs h<a$ and $\theta<1$, and let
$r<0<s$ be the roots $r_{\theta a,\theta h}$, $s_{\theta a,\theta h}$, so that
$\Fm(\theta a,\theta h)=\cdfd{\theta a}{\theta h}(s)-\cdfd{\theta a}{\theta h}(r)$ by (c)(i),(iii). Put
$\sigma=\sqrt{1-\theta^2}$. The image of $\gaussR m1\otimes\gamma$ under $(y,z)\mapsto\theta y+\sigma z$
is $\gaussR{\theta m}1$, and evaluating it on $(-\infty,t]$ gives
$\int\Ncdf((t-\theta y)/\sigma)\,\dd\gaussR m1(y)=\Ncdf(t-\theta m)$. With
$g(y)=\Ncdf((s-\theta y)/\sigma)-\Ncdf((r-\theta y)/\sigma)\in[0,1]$, this identity for $m=0$, $h+a$,
$h-a$ and (a) give
\[
\cdfd{\theta a}{\theta h}(s)-\cdfd{\theta a}{\theta h}(r)
=\int\Npdf(y)\bigl(1-\mixd ah(y)\bigr)g(y)\,\dd y
\le\int\max\bigl(\Npdf(y)(1-\mixd ah(y)),0\bigr)\,\dd y=\Fm(a,h),
\]
the last equality by (b). For $\abs h\le a$ and $\theta<1$, the set
$\{k:\Fm(\theta a,\theta k)\le\Fm(a,k)\}$ is closed by (e) and contains $(-a,a)$, hence $[-a,a]$.

(j) By (e) there is $h'\in[0,a']$ with $\Fm(a',h')=\Dmin(a')$. With $\theta=a/a'\in(0,1]$, (f) and (i)
give $\Dmin(a)\le\Fm(\theta a',\theta h')\le\Fm(a',h')=\Dmin(a')$.

(k) The function $u(m)=\Ncdf(m+b)-\Ncdf(m-b)$ has derivative $\Npdf(m+b)-\Npdf(m-b)\le0$ for $m\ge0$,
because $\abs{m-b}\le m+b$ and $\Npdf$ decreases in the absolute value of its argument; so
$u(m)\le u(0)=2\Ncdf(b)-1$ for $m\ge0$, and $u(-m)=u(m)$ by $\Ncdf(-x)=1-\Ncdf(x)$.

(l) By (k) with $m=c-h$, $2\Ncdf(a)-1\le2\Ncdf(b)-1$, so $a\le b$, and by (h),
$\Dmin(a)\le\Ncdf(a)-\frac12\le\frac12(\Ncdf(c-h+b)-\Ncdf(c-h-b))$. Let first $\abs h<b$. If
$r_{b,h}\le c\le s_{b,h}$, the hypothesis with $s=r_{b,h}$, $t=s_{b,h}$ and (c)(iii) give
$\Fm(b,h)\le D$, and $\Dmin(a)\le\Dmin(b)\le\Fm(b,h)$ by (j) and (f); otherwise the assumption applies.
If $h=b$, then $\cdfd bb(c)=\frac12(\Ncdf(c)-\Ncdf(c-2b))=\frac12(\Ncdf(c-h+b)-\Ncdf(c-h-b))$, and
letting $s\to-\infty$ in the hypothesis with $t=c$ gives $\cdfd bb(c)\le D$ by (b). If $h=-b$, then
$-\cdfd b{-b}(c)=\frac12(\Ncdf(c-h+b)-\Ncdf(c-h-b))$, and letting $t\to\infty$ with $s=c$ gives
$-\cdfd b{-b}(c)\le D$. In both cases the bound above gives $\Dmin(a)\le D$.
\end{proof}

\subsection{A crossing outside the roots}\label{sec:mixture-outside}

It remains to treat a crossing point $c$ with $s_{b,h}<c$ (the case $c<r_{b,h}$ is reduced to it by
reflection in \cref{prop:lower-bound}). We change from the parameters $(b,h)$ to the endpoint
coordinates $(c,p,U)$ given by $p=c-h-b$ and $U=c-h+b$, so that $b=(U-p)/2$ and $h=c-(p+U)/2$, and we
keep the mass $e=\Ncdf(U)-\Ncdf(p)$ fixed by letting $U$ depend on $p$. For $e,p\in\R$ we put
\[
U_e(p)=\Nq\bigl(\Ncdf(p)+e\bigr).
\]

\begin{lemma}\label{lem:endpoint-bounds}
\begin{enumerate}[label=(\alph*)]
\item Let $b,h,c,p,U\in\R$ with $b=(U-p)/2$ and $h=c-(p+U)/2$. For every $x\in\R$,
\[
\cdfd bh(x)=\Ncdf(x)-\tfrac12\bigl(\Ncdf(x-c+p)+\Ncdf(x-c+U)\bigr),\qquad
\mixd bh(x)=\tfrac12\bigl(e^{(c-p)x-(c-p)^2/2}+e^{(c-U)x-(c-U)^2/2}\bigr),
\]
and $\Npdf(x)\mixd bh(x)=\frac12(\Npdf(x-c+p)+\Npdf(x-c+U))$.
\item Let $e,p\in\R$ with $e\ge0$ and $\Ncdf(p)+e<1$. Then $\Ncdf(p)+e\in(0,1)$,
$\Ncdf(U_e(p))=\Ncdf(p)+e$, the function $U_e$ is continuous at $p$ and has derivative
$\Npdf(p)/\Npdf(U_e(p))$ at $p$. For all $p,y\in\R$, $U_{\Ncdf(y)-\Ncdf(p)}(p)=y$.
\item Let $a,b,h,c\in\R$ with $a>0$, $b>0$, $\abs h<b$, $2\Ncdf(a)-1\le\Ncdf(c-h+b)-\Ncdf(c-h-b)$,
$c\ge0$ and $\mixd bh(c)=1$. Then $\Dmin(a)\le\cdfd bh(c)-\cdfd bh(r_{b,h})$.
\item Let $a,e,D,b,h,c,p,U\in\R$ with $a>0$, $2\Ncdf(a)-1\le e$, $D<\Dmin(a)$, $b=(U-p)/2$,
$h=c-(p+U)/2$, $\Ncdf(U)=\Ncdf(p)+e$, $p<c<U$, $c\ge0$, $\mixd bh(c)\ge1$ and
$\cdfd bh(c)-\cdfd bh(r_{b,h})\le D$. Put $d_0=e/2-D$. Then
\begin{gather*}
d_0<1-\Ncdf(c),\quad d_0\le\frac{U-c}2,\quad d_0<\frac32\Bigl(1-\Ncdf\Bigl(\frac{U-c}2\Bigr)\Bigr),
\\
c-p<2c,\quad \log\bigl(2-e^{-d_0^2/2}\bigr)\le(c-p)c,\quad \mixd bh(c)>1 .
\end{gather*}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Substitute $b$ and $h$: $h+b=c-p$ and $h-b=c-U$; the third identity is \cref{lem:mixture}(a).

(b) Since $\Ncdf>0$ and $e\ge0$, $\Ncdf(p)+e\in(0,1)$. On $(0,1)$, $\Nq$ is the inverse of the
continuous strictly increasing bijection $\Ncdf\colon\R\to(0,1)$, it is continuous, and by the
inverse function rule it has derivative $1/\Npdf(\Nq(t))$ at $t$; the chain rule gives the
derivative of $U_e$, and $\Nq(\Ncdf(y))=y$ gives the last identity.

(c) Since $c\ge0$ and $\mixd bh(c)\ge1$, \cref{lem:mixture}(c)(ii) gives $s_{b,h}\le c$, and
$s_{b,h}<c$ would give $\mixd bh(c)>1$; hence $s_{b,h}=c$. As in the proof of
\cref{lem:mixture}(l), $a\le b$. By \cref{lem:mixture}(c)(iii),(j),(f), $\Dmin(a)\le\Dmin(b)\le\Fm(b,h)=\cdfd bh(c)-\cdfd bh(r_{b,h})$.

(d) From $p<c<U$ we get $b>0$ and $\abs h<b$. By (a) and $\Ncdf(U)=\Ncdf(p)+e$,
$\cdfd bh(c)=\Ncdf(c)-\Ncdf(p)-e/2=\Ncdf(c)-\Ncdf(U)+e/2$. By \cref{lem:mixture}(c)(iv),
$\cdfd bh(r_{b,h})\le0$ and $\cdfd bh(r_{b,h})\le\cdfd bh(\sigma)$ for every $\sigma$. By
\cref{lem:mixture}(h), $\Dmin(a)\le\Ncdf(a)-\frac12\le e/2$, so $d_0>0$. Also
$\Ncdf(U)<1$ and $\Ncdf(c)\ge\Ncdf(0)=\frac12$.

From the last hypothesis and $\cdfd bh(r_{b,h})\le0$, $\cdfd bh(c)\le D$, that is
$d_0\le\Ncdf(U)-\Ncdf(c)$. Since $\Npdf\le\Npdf(0)\le\frac12$,
$\Ncdf(U)-\Ncdf(c)\le\frac12(U-c)$; this gives the second inequality, and $\Ncdf(U)<1$ gives the first.
For the third put $v=U-c$ and $\sigma=-v/2$. By (a), $\sigma-c+U=v/2$, so
$\cdfd bh(-v/2)=1-\Ncdf(v/2)-\frac12\Ncdf(-v/2-c+p)-\frac12\Ncdf(v/2)\le1-\frac32\Ncdf(v/2)$. Hence
$\cdfd bh(c)-D\le\cdfd bh(r_{b,h})\le1-\frac32\Ncdf(v/2)$, and with the formula for $\cdfd bh(c)$,
$d_0\le1-\frac32\Ncdf(v/2)-\Ncdf(c)+\Ncdf(U)<\frac32-\frac32\Ncdf(v/2)$, using $\Ncdf(c)\ge\frac12$ and
$\Ncdf(U)<1$. For the fourth, $s_{b,h}\le c$ by \cref{lem:mixture}(c)(ii) and
$(h+b)/2<s_{b,h}$ by (c)(v) of that lemma, while $h+b=c-p$; so $c-p<2c$. For the fifth, write
$\mixd bh(c)\ge1$ by (a) as $2-e^{(c-U)c-(c-U)^2/2}\le e^{(c-p)c-(c-p)^2/2}$. Since $c\ge0$ and
$c<U$, $(c-U)c\le0$, and $U-c\ge2d_0\ge d_0>0$ gives $(c-U)^2\ge d_0^2$; hence
$e^{(c-U)c-(c-U)^2/2}\le e^{-d_0^2/2}<1$, so $0<2-e^{-d_0^2/2}\le e^{(c-p)c-(c-p)^2/2}$, and taking
logarithms, $\log(2-e^{-d_0^2/2})\le(c-p)c-(c-p)^2/2\le(c-p)c$. For the last, suppose
$\mixd bh(c)=1$. Since $c-h+b=U$ and $c-h-b=p$, the hypothesis of (c) is
$2\Ncdf(a)-1\le\Ncdf(U)-\Ncdf(p)=e$, which holds, and (c) gives
$\Dmin(a)\le\cdfd bh(c)-\cdfd bh(r_{b,h})\le D<\Dmin(a)$, a contradiction.
\end{proof}

In the endpoint coordinates the quantity to be compared with $D$ is the increment
$\cdfd bh(c)-\cdfd bh(r_{b,h})$, a maximum over the second endpoint (\cref{lem:mixture}(c)(iv)). In
the case of \cref{prop:lower-bound}(a) the points are ordered as in the first line below, and the
mass $e$ stays fixed along the two variations of the second line:
\[
\begin{gathered}
r_{b,h}<0<s_{b,h}<c,\qquad p=c-h-b<c<U=c-h+b,\\
\tau\mapsto(c+\tau,\,p)\quad\text{with $U$ fixed},\qquad
\tau\mapsto(c,\,p+\tau)\quad\text{with $U=U_e(p+\tau)$}.
\end{gathered}
\]
The first variation moves the crossing point between fixed endpoints, and stationarity forces
$r_{b,h}=-c$; the second moves the lower endpoint, the upper one following through $U_e$, and
stationarity gives a second equation. The next lemma shows that the two equations are incompatible,
so that, with the mass $e$ fixed, the increment has no local minimum; part (a) is the envelope
argument that allows differentiation with the maximising point held fixed.

\begin{lemma}\label{lem:no-local-min}
\begin{enumerate}[label=(\alph*)]
\item Let $g,g'\colon\R\times\R\to\R$ and $\varsigma\colon\R\to\R$. Suppose that
$\tau\mapsto g(\tau,\varsigma(\tau))$ has a local minimum at $0$, that
$g(0,\sigma)\le g(0,\varsigma(0))$ for every $\sigma$, that $\varsigma$ is continuous at $0$, that for
every $\tau$ in a neighbourhood of $0$ and every $\sigma$ the function $\tau'\mapsto g(\tau',\sigma)$
has derivative $g'(\tau,\sigma)$ at $\tau$, and that $g'$ is continuous at $(0,\varsigma(0))$. Then
$g'(0,\varsigma(0))=0$.
\item Let $C,P,Q,C',P',Q'\colon\R\to\R$, and put $b(\tau)=(Q(\tau)-P(\tau))/2$,
$h(\tau)=C(\tau)-(P(\tau)+Q(\tau))/2$ and $\varrho(\tau)=r_{b(\tau),h(\tau)}$. Suppose that
$\tau\mapsto\cdfd{b(\tau)}{h(\tau)}(C(\tau))-\cdfd{b(\tau)}{h(\tau)}(\varrho(\tau))$ has a local minimum
at $0$, that for every $\tau$ in a neighbourhood of $0$ the functions $C,P,Q$ have derivatives
$C'(\tau),P'(\tau),Q'(\tau)$ at $\tau$, that $C,P,Q,C',P',Q'$ are continuous at $0$, and that
$P(0)<C(0)<Q(0)$. Then, with $c=C(0)$, $p=P(0)$, $U=Q(0)$, $r=\varrho(0)$ and the derivatives
evaluated at $0$,
\[
\Npdf(c)C'-\tfrac12\bigl(\Npdf(p)P'+\Npdf(U)Q'\bigr)
+\tfrac12\bigl(\Npdf(r-c+p)(P'-C')+\Npdf(r-c+U)(Q'-C')\bigr)=0 .
\]
\item Let $c,u,v\in\R$ with $u>0$ and $v>0$. The equations
$\frac12(\Npdf(c+u)+\Npdf(c-v))=\Npdf(c)$ and
$2\Npdf(c-u)\Npdf(c+v)=\Npdf(c+u)\Npdf(c+v)+\Npdf(c-v)\Npdf(c-u)$ do not both hold.
\item If $r<0<c$ and $\Npdf(r)=\Npdf(c)$, then $r=-c$.
\item Let $e,c,p\in\R$ with $e\ge0$, $\Ncdf(p)+e<1$, $p<c<U_e(p)$ and $c>0$. Then the function
\[
W_e(c',p')=\cdfd{b}{h}(c')-\cdfd{b}{h}(r_{b,h}),\qquad b=\frac{U_e(p')-p'}2,\quad
h=c'-\frac{p'+U_e(p')}2,
\]
of $(c',p')\in\R^2$ does not have a local minimum at $(c,p)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Suppose $k=g'(0,\varsigma(0))\ne0$. By the continuity of $g'$ and of $\varsigma$ at the relevant
points and the other hypotheses, there is $t>0$ such that for all $\tau,\xi\in[-t,t]$:
$g(0,\varsigma(0))\le g(\tau,\varsigma(\tau))$, the function $g(\cdot,\varsigma(\tau))$ has derivative
$g'(\xi,\varsigma(\tau))$ at $\xi$, and $g'(\xi,\varsigma(\tau))k>0$. If $k<0$, the mean value theorem
for $\xi\mapsto g(\xi,\varsigma(t))$ on $[0,t]$ gives $\xi\in(0,t)$ with
$g(t,\varsigma(t))-g(0,\varsigma(t))=t\,g'(\xi,\varsigma(t))<0$, whence
$g(t,\varsigma(t))<g(0,\varsigma(t))\le g(0,\varsigma(0))\le g(t,\varsigma(t))$, a contradiction. If
$k>0$, the same argument for $\xi\mapsto g(\xi,\varsigma(-t))$ on $[-t,0]$ gives
$g(0,\varsigma(-t))-g(-t,\varsigma(-t))=t\,g'(\xi,\varsigma(-t))>0$ and the same contradiction.

(b) Apply (a) with $g(\tau,\sigma)=\cdfd{b(\tau)}{h(\tau)}(C(\tau))-\cdfd{b(\tau)}{h(\tau)}(\sigma)$ and
$\varsigma=\varrho$. From $P(0)<C(0)<Q(0)$ we get $b(0)>0$ and $\abs{h(0)}<b(0)$, so
$g(0,\sigma)\le g(0,\varrho(0))$ for every $\sigma$ by \cref{lem:mixture}(c)(iv), and $\varrho$ is
continuous at $0$ by \cref{lem:mixture}(d) and the continuity of $b$ and $h$ at $0$. By
\cref{lem:endpoint-bounds}(a),
$\cdfd{b(\tau)}{h(\tau)}(\sigma)=\Ncdf(\sigma)-\frac12(\Ncdf(\sigma-C(\tau)+P(\tau))+\Ncdf(\sigma-C(\tau)+Q(\tau)))$
and $\cdfd{b(\tau)}{h(\tau)}(C(\tau))=\Ncdf(C(\tau))-\frac12(\Ncdf(P(\tau))+\Ncdf(Q(\tau)))$. By the chain
rule, near $0$ the function $g(\cdot,\sigma)$ has at $\tau$ the derivative
\[
g'(\tau,\sigma)=\Npdf(C)C'-\tfrac12\bigl(\Npdf(P)P'+\Npdf(Q)Q'\bigr)
+\tfrac12\bigl(\Npdf(\sigma-C+P)(P'-C')+\Npdf(\sigma-C+Q)(Q'-C')\bigr),
\]
all functions evaluated at $\tau$. This expression is continuous at $(0,\varrho(0))$, and (a) gives
$g'(0,\varrho(0))=0$, which is the claim.

(c) For $m\in\R$, $\Npdf(c-m)=\Npdf(c)e^{mc-m^2/2}$. Put $k=\Npdf(c)>0$, $A=e^{-uc-u^2/2}$,
$B=e^{vc-v^2/2}$, $X=e^{uc-u^2/2}$ and $Y=e^{-vc-v^2/2}$, so that $\Npdf(c+u)=kA$, $\Npdf(c-v)=kB$,
$\Npdf(c-u)=kX$ and $\Npdf(c+v)=kY$. The two equations become $A+B=2$ and $2XY=AY+BX$, after division
by $k$ and $k^2$. Since $AX=e^{-u^2}<1$ and $BY=e^{-v^2}<1$, we have $A^2XY=(AX)(AY)<AY$ and
$B^2XY<BX$, so $(A^2+B^2)XY<AY+BX=2XY$ and $A^2+B^2<2$. But $A^2+B^2\ge(A+B)^2/2=2$.

(d) If $y^2<x^2$, then $\Npdf(x)<\Npdf(y)$. Hence $\Npdf(r)=\Npdf(c)$ forces $r^2=c^2$, so
$(r+c)(r-c)=0$, and $r<0<c$ gives $r=-c$.

(e) Suppose $W_e$ has a local minimum at $(c,p)$, and put $U=U_e(p)$, $b=(U-p)/2$, $h=c-(p+U)/2$ and
$r=r_{b,h}$. Then $b>0$ and $\abs h<b$, so $r<0$ and $\mixd bh(r)=1$, and by
\cref{lem:endpoint-bounds}(a), $\Npdf(r)=\Npdf(r)\mixd bh(r)=\frac12(\Npdf(r-c+p)+\Npdf(r-c+U))$.

First move $c$: the function $\tau\mapsto W_e(c+\tau,p)$ has a local minimum at $0$, and (b) applies
with $C(\tau)=c+\tau$, $P=p$, $Q=U$ constant, $C'=1$ and $P'=Q'=0$. It gives
$\Npdf(c)=\frac12(\Npdf(r-c+p)+\Npdf(r-c+U))=\Npdf(r)$, and (d) gives $r=-c$.

Next move $p$: by continuity $\Ncdf(p+\tau)+e<1$ for $\tau$ near $0$, and by
\cref{lem:endpoint-bounds}(b) the function $\tau\mapsto U_e(p+\tau)$ is continuous at $0$ and has
derivative $\Npdf(p+\tau)/\Npdf(U_e(p+\tau))$ at $\tau$ near $0$, which is continuous at $0$. The
function $\tau\mapsto W_e(c,p+\tau)$ has a local minimum at $0$, and (b) with $C=c$, $P(\tau)=p+\tau$,
$Q(\tau)=U_e(p+\tau)$, $C'=0$, $P'=1$ and $Q'(\tau)=\Npdf(p+\tau)/\Npdf(U_e(p+\tau))$ gives
\[
-\tfrac12\Bigl(\Npdf(p)+\Npdf(U)\frac{\Npdf(p)}{\Npdf(U)}\Bigr)
+\tfrac12\Bigl(\Npdf(r-c+p)+\Npdf(r-c+U)\frac{\Npdf(p)}{\Npdf(U)}\Bigr)=0 .
\]
Put $u=c-p>0$ and $v=U-c>0$. With $r=-c$ and the evenness of $\Npdf$,
$\Npdf(r-c+p)=\Npdf(c+u)$ and $\Npdf(r-c+U)=\Npdf(c-v)$. The first equation becomes
$\frac12(\Npdf(c+u)+\Npdf(c-v))=\Npdf(c)$. Multiplying the second by $2\Npdf(U)$ and using $p=c-u$ and
$U=c+v$ gives $2\Npdf(c-u)\Npdf(c+v)=\Npdf(c+u)\Npdf(c+v)+\Npdf(c-v)\Npdf(c-u)$. This contradicts (c).
\end{proof}

The following proposition proves the lower bound of \cref{thm:classification}(a), first for a crossing
outside the roots and then for binary label data, together with the existence of a binary
independent pair and the explicit two-shift model.

\begin{proposition}\label{prop:lower-bound}
\begin{enumerate}[label=(\alph*)]
\item Let $a,b,h,c,D\in\R$ with $a>0$, $b>0$, $\abs h<b$,
$2\Ncdf(a)-1\le\Ncdf(c-h+b)-\Ncdf(c-h-b)$, $s_{b,h}<c$ and
$\cdfd bh(c)-\cdfd bh(r_{b,h})\le D$. Then $\Dmin(a)\le D$.
\item Let $a,b,h,c,D\in\R$ with $a>0$, $b>0$, $\abs h<b$,
$2\Ncdf(a)-1\le\Ncdf(c-h+b)-\Ncdf(c-h-b)$, $\cdfd bh(t)-\cdfd bh(s)\le D$ for all $s\le c\le t$, and
$c<r_{b,h}$ or $s_{b,h}<c$. Then $\Dmin(a)\le D$.
\item Let $d\in\N$, let $(P,B,X,G)$ be binary label data in dimension
$d$ with observation $Y=X+G$, and let $a>0$ with $\TV(P_0,P_1)=2\Ncdf(a)-1$. Then
$\Dmin(a)\le\TV(\push PY,\gam d)$.
\item There is a binary independent pair in dimension $1$.
\item Let $a,h\in\R$, let $(P,B,G)$ be a binary independent pair in dimension $1$, suppose $a>0$, and put
$Y=\sgl(h+a)+G$ on $B^{-1}\{0\}$ and $Y=\sgl(h-a)+G$ on its complement. Then, with
$P_i=\push{\cond P{B^{-1}\{i\}}}Y$, $\TV(P_0,P_1)=2\Ncdf(a)-1$ and $\TV(\push PY,\gam1)=\Fm(a,h)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Suppose $D<\Dmin(a)$. Put $e=\Ncdf(c-h+b)-\Ncdf(c-h-b)$. Since $\Ncdf(a)>\Ncdf(0)=\frac12$,
$e\ge2\Ncdf(a)-1>0$; by \cref{lem:mixture}(h), $\Dmin(a)\le e/2$, so $d_0=e/2-D>0$. Since
$\Ncdf(x)\to1$ as $x\to\infty$, there are $C_0,x_0\in\R$ with $1-\Ncdf(C_0)<d_0$ and
$\frac32(1-\Ncdf(x_0))<d_0$. Put $M=\Ncdf(C_0+2x_0)<1$ and $L=\log(2-e^{-d_0^2/2})$; since
$e^{-d_0^2/2}<1$, $L>0$. We write $U=U_e$, $W=W_e$ as in \cref{lem:no-local-min}(e), and
$\beta(c',p')=\mixd bh(c')$ with $b=(U(p')-p')/2$ and $h=c'-(p'+U(p'))/2$.

Step 1. Let $(c',p')$ satisfy $p'<c'<U(p')$, $c'\ge0$, $\Ncdf(p')+e<1$, $\beta(c',p')\ge1$ and
$W(c',p')\le D$. Then
\[
0<c'<C_0,\quad -C_0<p'<C_0,\quad \Ncdf(p')+e<M,\quad L/2<(c'-p')c',\quad d_0<U(p')-c',\quad
\beta(c',p')>1 .
\]
Indeed, $\Ncdf(U(p'))=\Ncdf(p')+e$ by \cref{lem:endpoint-bounds}(b), so \cref{lem:endpoint-bounds}(d)
applies to $(a,e,D)$ and the endpoint coordinates of $(c',p')$. Its fifth inequality and $L>0$ give
$(c'-p')c'\ge L>L/2>0$, and with $c'\ge0$ this forces $c'>0$. Its first inequality gives
$1-\Ncdf(C_0)<d_0<1-\Ncdf(c')$, so $c'<C_0$. Its third gives
$\frac32(1-\Ncdf(x_0))<\frac32(1-\Ncdf((U(p')-c')/2))$, so $U(p')<c'+2x_0<C_0+2x_0$ and
$\Ncdf(p')+e=\Ncdf(U(p'))<M$. Its fourth gives $p'>-c'>-C_0$, and $p'<c'<C_0$. Its second and $d_0>0$
give $d_0<U(p')-c'$, and its last is $\beta(c',p')>1$.

Step 2. Let $K$ be the set of $(c',p')\in[0,C_0]\times[-C_0,C_0]$ with $\Ncdf(p')+e\le M$,
$L/2\le(c'-p')c'$, $d_0\le U(p')-c'$, $\beta(c',p')\ge1$ and $W(c',p')\le D$. The conditions are
closed one after the other. On the set given by the first two, $\Ncdf(p')+e\le M<1$, so $U$ is
continuous there by \cref{lem:endpoint-bounds}(b); the third and fourth conditions are therefore
closed. On the set given by the first four, $c'\ge0$ and $(c'-p')c'\ge L/2>0$ give $p'<c'$, and
$d_0>0$ gives $c'<U(p')$; hence $b>0$ and $\abs h<b$, and $\beta$ and $W$ are continuous at these
points, by the joint continuity of $(b,h,x)\mapsto\mixd bh(x)$ and $(b,h,x)\mapsto\cdfd bh(x)$, the
continuity of $U$, and \cref{lem:mixture}(d) for the negative root. So the last two conditions are
closed as well, and $K$ is compact.

Step 3. The point $(c,c-h-b)$ lies in $K$. By \cref{lem:endpoint-bounds}(b),
$U(c-h-b)=c-h+b$, so its endpoint coordinates give back $b$ and $h$; thus
$W(c,c-h-b)=\cdfd bh(c)-\cdfd bh(r_{b,h})\le D$ and $\beta(c,c-h-b)=\mixd bh(c)>1$ by
\cref{lem:mixture}(c)(ii). Moreover $c>s_{b,h}>0$, $c-h-b<c<c-h+b$ and
$\Ncdf(c-h-b)+e=\Ncdf(c-h+b)<1$. Step 1 gives the strict inequalities, and $(c,c-h-b)\in K$.

Step 4. Since $K$ is compact and nonempty and $W$ is continuous on $K$, $W$ attains its minimum
on $K$ at some $(c_1,p_1)$. The points of $K$ satisfy the hypotheses of Step 1, so $(c_1,p_1)$
satisfies its strict inequalities. These are strict inequalities between functions continuous at
$(c_1,p_1)$, so all points $q$ of a neighbourhood of $(c_1,p_1)$ satisfy every condition of $K$ except
possibly $W(q)\le D$. For such $q$, either $W(q)\le D$, and then $q\in K$ and $W(c_1,p_1)\le W(q)$, or
$W(q)>D\ge W(c_1,p_1)$. Thus $W$ has a local minimum at $(c_1,p_1)$, where $e\ge0$,
$\Ncdf(p_1)+e<1$, $p_1<c_1<U(p_1)$ and $c_1>0$. This contradicts \cref{lem:no-local-min}(e).

(b) Since $r_{b,h}<0<s_{b,h}$, in the case $s_{b,h}<c$ the hypothesis with $s=r_{b,h}$ and $t=c$
gives $\cdfd bh(c)-\cdfd bh(r_{b,h})\le D$, and (a) applies. In the case
$c<r_{b,h}$ we apply (a) to $(a,b,-h,-c,D)$. Here $\abs{-h}<b$; since
$\Ncdf(-x)=1-\Ncdf(x)$, $\Ncdf(-c+h+b)-\Ncdf(-c+h-b)=\Ncdf(c-h+b)-\Ncdf(c-h-b)$; and
$s_{b,-h}=-r_{b,h}<-c$. From the definitions, $\cdfd bh(-x)=-\cdfd b{-h}(x)$ for every $x$, and
$r_{b,-h}=-s_{b,h}$. Hence
$\cdfd b{-h}(-c)-\cdfd b{-h}(r_{b,-h})=\cdfd bh(s_{b,h})-\cdfd bh(c)\le D$, by the hypothesis with
$s=c$ and $t=s_{b,h}$, which is allowed because $c<r_{b,h}<s_{b,h}$.

(c) By \cref{lem:reduction} there are positive functions $f,g$ on $\R$ with the properties stated
there, with $2\Ncdf(a)-1\le\frac12\int\abs{f-g}\,\dd\gamma$ and
$D:=\frac12\int\abs{(f+g)/2-1}\,\dd\gamma\le\TV(\push PY,\gam d)$. By \cref{lem:one-dim} there are
$b\ge0$, $\abs h\le b$ and $c$ with $\frac12\int\abs{f-g}\,\dd\gamma=\Ncdf(c-h+b)-\Ncdf(c-h-b)$ and
$\cdfd bh(t)-\cdfd bh(s)\le D$ for all $s\le c\le t$. The rearranged separation
$\frac12\int\abs{f-g}\,\dd\gamma$ is at least $2\Ncdf(a)-1>0$, so $b=0$ is impossible, since $b=0$
forces $h=0$ and $\Ncdf(c-h+b)-\Ncdf(c-h-b)=0$. Hence $b>0$, and \cref{lem:mixture}(l), whose
remaining hypothesis is (b), gives
$\Dmin(a)\le D\le\TV(\push PY,\gam d)$.

(d) Let $u=\frac12(\delta_0+\delta_1)$ on $\nset2$, a probability measure with $u(\{0\})=1/2$. On
$\Omega=\nset2\times\Eu1$ with $P=u\otimes\gam1$, let $B$ and $G$ be the two coordinate projections.
They are measurable, $P(B^{-1}\{0\})=u(\{0\})=1/2$, $\push PG=\gam1$, and the two coordinates of a
product of probability measures are independent.

(e) Put $x_0=h+a$ and $x_1=h-a$, so that $Y=\sgl(x_B)+G$. The complement of $B^{-1}\{0\}$ is
$B^{-1}\{1\}$, so $P(B^{-1}\{1\})=1/2$ and both conditional probabilities are probability measures.
For a measurable $A\subseteq\Eu1$, independence gives
$P(G^{-1}A\cap B^{-1}\{i\})=P(G^{-1}A)P(B^{-1}\{i\})$, so the law of $G$ under $\cond P{B^{-1}\{i\}}$
is $\gam1$. Under $\cond P{B^{-1}\{i\}}$ we have $Y=\sgl(x_i)+G$ almost surely, so $P_i$ is the image
of $\gam1$ under $y\mapsto\sgl(x_i)+y$. Let $\pi\colon\Eu1\to\R$, $\pi(y)=y_0=\inner{\sgl(1)}y$; it is
a measurable bijection with measurable inverse, and $\nrm{\sgl(1)}=1$, so $\push{(\gam1)}\pi=\gamma$
and the image of $P_i$ under $\pi$ is $\gaussR{x_i}1$. Measurable bijections with measurable inverse
preserve $\tvd$, because they carry a Hahn decomposition of a pair of finite measures to one of the
image pair. By \cref{lem:mixture}(g),
$\TV(P_0,P_1)=\TV(\gaussR{h+a}1,\gaussR{h-a}1)=2\Ncdf(\abs{2a}/2)-1=2\Ncdf(a)-1$. Finally
$P=P(B^{-1}\{0\})\cond P{B^{-1}\{0\}}+P(B^{-1}\{1\})\cond P{B^{-1}\{1\}}$, so
$\push PY=\frac12P_0+\frac12P_1$, whose image under $\pi$ is
$\frac12\gaussR{h+a}1+\frac12\gaussR{h-a}1$; with $\push{(\gam1)}\pi=\gamma$ this gives
$\TV(\push PY,\gam1)=\Fm(a,h)$.
\end{proof}

\section{The change of minimiser and the transition point}\label{sec:transition}

This section determines where $\Fm(a,\cdot)$ attains its minimum $\Dmin(a)$ on $[0,a]$ and proves
\cref{thm:classification}. For $0<h<a$ the sign of the sum $s_{a,h}+r_{a,h}$ of the two roots of
\cref{sec:mixture} decides on which side of $h$ the function $\Fm(a,\cdot)$ takes larger values near $h$
(\cref{prop:minimiser}). \Cref{lem:root-sign} gives the sign near the two ends of $(0,a)$ and the
transition equation $2\log\cosh z=z/\tanh z$, \cref{lem:bifurcation} shows that the sum vanishes at
most once and only above the transition, and \cref{lem:numerics} encloses the transition point.

\begin{lemma}\label{lem:root-sign}
\begin{enumerate}[label=(\alph*)]
\item For every $z\in\R$, $z/\tanh z=z\cosh z/\sinh z$. For $z>0$, $\sinh z<z\cosh z$. The function
$g(z)=2\log\cosh z-z\cosh z/\sinh z$ is continuous and strictly increasing on $(0,\infty)$, and
$g(1/2)<0<g(2)$. There is exactly one $z\in\R$ with $z>0$ and $2\log\cosh z=z/\tanh z$.
\item Let $a>0$ and $h\in(0,a)$. Then $s_{a,h}\le(1+2a^2)/a$ and
$(a-h)r_{a,h}\le-\log(2-e^{-a^2/2})$. For every $a>0$ there is $h_1\in(0,a)$ such that
$s_{a,h}+r_{a,h}<0$ for every $h\in(h_1,a)$.
\item For $a,h,x\in\R$,
\[
\mixd ah(-x)-\mixd ah(x)=e^{-(a-h)^2/2}\sinh((a-h)x)-e^{-(a+h)^2/2}\sinh((a+h)x),\qquad
\mixd a0(x)=e^{-a^2/2}\cosh(ax).
\]
If $a>0$, then $\cosh(as_{a,0})=e^{a^2/2}$. If $a>0$, $\abs h<a$ and $\mixd ah(-s_{a,h})>1$, then
$s_{a,h}+r_{a,h}>0$.
\item Let $z>0$ with $2\log\cosh z=z/\tanh z$, and let $a>\sqrt{2\log\cosh z}$. Then
$s_{a,0}\cosh(as_{a,0})<a\sinh(as_{a,0})$, and there is $\eta>0$ with $\eta\le a$ such that
$s_{a,h}+r_{a,h}>0$ for every $h\in(0,\eta)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The first identity is $\tanh=\sinh/\cosh$. The function $t\mapsto t\cosh t-\sinh t$ vanishes at
$0$ and has derivative $t\sinh t>0$ for $t>0$, so it is positive on $(0,\infty)$. On $(0,\infty)$ the
function $g$ is continuous and has derivative
\[
g'(x)=\frac{2\sinh x}{\cosh x}-\frac{(\cosh x+x\sinh x)\sinh x-x\cosh^2x}{\sinh^2x}.
\]
Multiplying by $\sinh^2x\cosh x>0$ and using $\cosh^2x-\sinh^2x=1$, $g'(x)>0$ is equivalent to
$2\sinh^3x-(\cosh x\sinh x-x)\cosh x=\sinh^3x+(x\cosh x-\sinh x)>0$, which holds. So $g$ is strictly
increasing. At $1/2$, $\frac12\cosh\frac12/\sinh\frac12\ge1$ by the second claim, and
$\cosh\frac12=\frac12(e^{1/2}+e^{-1/2})<e^{1/2}$ gives $2\log\cosh\frac12<1$; hence $g(1/2)<0$. At
$2$, $e^2\ge3$ by $e^x\ge1+x$, and with $e^{-2}=1/e^2$ the inequality
$2\cosh2<2.6\sinh2$ is equivalent to $4.6<0.6e^4$, which holds since $e^4\ge9$. Moreover
$e^{2-\log2}=e^2/2<\cosh2$, so $\log\cosh2>2-\log2>2-0.6931471808$, using the bound
$\log2<0.6931471808$; hence $2\log\cosh2>2.6>2\cosh2/\sinh2$ and $g(2)>0$. By the intermediate value
theorem $g$ has a zero in $[1/2,2]$, which is a positive solution of $2\log\cosh z=z/\tanh z$ by the
first identity, and strict monotonicity makes it the only positive one.

(b) Put $s=s_{a,h}$ and $r=r_{a,h}$. From $\mixd ah(s)=1$ and the positivity of the second exponential,
$e^{(h+a)s-(h+a)^2/2}\le2$, and $e^x\ge1+x$ gives $(h+a)s\le1+(h+a)^2/2$. Since $a\le h+a<2a$ and
$s>0$, $as\le(h+a)s\le1+2a^2$. For the negative root, $(h+a)r<0$ and $(h+a)^2\ge a^2$ give
$e^{(h+a)r-(h+a)^2/2}\le e^{-a^2/2}<1$, so $\mixd ah(r)=1$ gives
$0<2-e^{-a^2/2}\le e^{(h-a)r-(h-a)^2/2}$; taking logarithms,
$(a-h)r\le-\log(2-e^{-a^2/2})-(h-a)^2/2\le-\log(2-e^{-a^2/2})$.

For the last claim put $l=\log(2-e^{-a^2/2})>0$, $K=(1+2a^2)/a>0$, $\eta=\min(a/2,l/(2K))>0$ and
$h_1=a-\eta\in(0,a)$. For $h\in(h_1,a)$ we have $0<a-h<\eta$, so $(a-h)K<l/2<l$ and, by the two bounds,
$(a-h)(s_{a,h}+r_{a,h})\le(a-h)K-l<0$; since $a-h>0$, $s_{a,h}+r_{a,h}<0$.

(c) The two identities follow from $\sinh y=(e^y-e^{-y})/2$ and $\cosh y=(e^y+e^{-y})/2$ after
expanding the exponents of $\mixd ah(\pm x)$. With $h=0$ and $x=s_{a,0}$, $\mixd a0(s_{a,0})=1$ gives
$\cosh(as_{a,0})=e^{a^2/2}$. For the last claim suppose $s_{a,h}+r_{a,h}\le0$, that is
$s_{a,h}\le s_{a,-h}$. Then $\mixd ah(-s_{a,h})=\mixd a{-h}(s_{a,h})\le1$ by
\cref{lem:mixture}(a),(c)(ii) applied to $(a,-h)$, a contradiction.

(d) Here $a>0$; put $s_0=s_{a,0}>0$ and $y=as_0>0$. By (c), $2\log\cosh y=a^2$, and
$a^2>2\log\cosh z$. Since $\cosh$ is strictly increasing on $[0,\infty)$, $z<y$, and (a) gives
$g(z)<g(y)$, where $g(z)=0$ by the root equation and the first identity of (a). Hence
$y\cosh y/\sinh y<2\log\cosh y=a^2$, that is $as_0\cosh y<a^2\sinh y$, and dividing by $a$ gives the
first claim.

Let $\Delta(w,x)=e^{-w^2/2}(x\cosh(wx)-w\sinh(wx))$, the derivative of
$w\mapsto e^{-w^2/2}\sinh(wx)$. By the first claim, $\Delta(a,s_0)<0$, and $\Delta$ is continuous, so
there is $\varepsilon>0$ with $\Delta(w,x)<0$ whenever $\abs{w-a}<\varepsilon$ and
$\abs{x-s_0}<\varepsilon$. By \cref{lem:mixture}(d) there is $\delta>0$ with
$\abs{s_{a,h}-s_0}<\varepsilon$ for $\abs h<\delta$, $h\in(-a,a)$. Put $\eta=\min(\delta,\varepsilon,a)$
and let $h\in(0,\eta)$, $s=s_{a,h}$. By the mean value theorem on $[a-h,a+h]$ there is
$\xi\in(a-h,a+h)$ with
\[
\Delta(\xi,s)=\frac{e^{-(a+h)^2/2}\sinh((a+h)s)-e^{-(a-h)^2/2}\sinh((a-h)s)}{2h}.
\]
Since $\abs{\xi-a}<h<\varepsilon$ and $\abs{s-s_0}<\varepsilon$, $\Delta(\xi,s)<0$, so the numerator
is negative. By the identity of (c) and $\mixd ah(s)=1$, $\mixd ah(-s)>1$, and (c) gives
$s_{a,h}+r_{a,h}>0$.
\end{proof}

At a zero of the root sum the two roots are $\pm s$, and the two root equations can be solved for the
two Gaussian factors. For $c>0$ and $0<\tau<1$ we put $f(x)=\log\sinh x$ for $x>0$,
$L(c)=\log\sinh(2c)-\log2$ and
\[
K(c,\tau)=(1+\tau)^2\bigl(L(c)-f((1+\tau)c)\bigr)-(1-\tau)^2\bigl(L(c)-f((1-\tau)c)\bigr),\qquad
A(c,\tau)=\frac{f((1+\tau)c)-f((1-\tau)c)}{2\tau}.
\]
We also write $\kappa(x)=x^2\log\sinh x$ and $\vartheta(x)=x\cosh x/\sinh x$ for $x>0$. By (b) of the
next lemma, a zero $h=a\tau$ of the root sum gives a point $(c,\tau)$ with $K(c,\tau)=0$ and
$A(c,\tau)=a^2$. By (e), $K$ is nondecreasing in $c$ while $K/\tau$ is strictly decreasing in $\tau$,
and $A$ is nondecreasing in $c$ and strictly increasing in $\tau$. Two zeros $\tau_1<\tau_2$ would
therefore need $c_1<c_2$ to keep $K=0$ at both, and then $A(c_1,\tau_1)<A(c_2,\tau_2)$, so that $A$
cannot equal $a^2$ at both; this is (g). In (f) the two equations are compared with the transition
equation through the convexity statements (c) and (d).

\begin{lemma}\label{lem:bifurcation}
\begin{enumerate}[label=(\alph*)]
\item Let $a,h,s\in\R$ with $a>0$, $s>0$, $\mixd ah(s)=1$ and $\mixd ah(-s)=1$. Then
\[
e^{-(a+h)^2/2}=\frac{2\sinh((a-h)s)}{\sinh(2as)},\qquad e^{-(a-h)^2/2}=\frac{2\sinh((a+h)s)}{\sinh(2as)}.
\]
\item Let $a>0$ and $h\in(0,a)$ with $s_{a,h}+r_{a,h}=0$. Then there are $c>0$ and $\tau\in(0,1)$ with
$h=a\tau$, $K(c,\tau)=0$ and $a^2=A(c,\tau)$.
\item Let $c,T\in\R$ and $\psi,\psi'\colon\R\to\R$ such that $\psi$ has derivative $\psi'(y)$ at every
$y\in(c-T,c+T)$ and $\psi'$ is strictly convex on $(c-T,c+T)$. Then
$t\mapsto(\psi(c+t)-\psi(c-t))/t$ is strictly increasing on $(0,T)$, and
$2\psi'(c)<(\psi(c+t)-\psi(c-t))/t$ for $t\in(0,T)$.
\item On $(0,\infty)$ the function $f$ has derivative $\cosh/\sinh$, and $\cosh/\sinh$ is strictly
convex; $\kappa$ has derivative $\kappa'(x)=2x\log\sinh x+x^2\cosh x/\sinh x$, and $\kappa'$ is strictly
convex; $\vartheta$ is strictly increasing and convex.
\item Let $0<\tau<1$. The functions $c\mapsto K(c,\tau)$ and $c\mapsto A(c,\tau)$ are nondecreasing on
$(0,\infty)$. If $c>0$ and $0<\tau_1<\tau_2<1$, then $K(c,\tau_2)/\tau_2<K(c,\tau_1)/\tau_1$ and
$A(c,\tau_1)<A(c,\tau_2)$.
\item Let $z>0$ with $2\log\cosh z=z/\tanh z$, and let $0<a\le\sqrt{2\log\cosh z}$. Then
$s_{a,h}+r_{a,h}\ne0$ for every $h\in(0,a)$.
\item Let $a>0$ and $h_1,h_2\in(0,a)$ with $s_{a,h_1}+r_{a,h_1}=0$ and $s_{a,h_2}+r_{a,h_2}=0$. Then
$h_1=h_2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Put $u=a+h$, $v=a-h$, $\alpha=e^{-u^2/2}$, $\beta=e^{-v^2/2}$, $P=e^{us}$ and $Q=e^{vs}$. Since
$h+a=u$ and $h-a=-v$, the equations $\mixd ah(s)=1$ and $\mixd ah(-s)=1$ read $\alpha P+\beta Q^{-1}=2$
and $\alpha P^{-1}+\beta Q=2$. Hence
$\alpha(PQ-(PQ)^{-1})=Q(\alpha P+\beta Q^{-1})-Q^{-1}(\alpha P^{-1}+\beta Q)=2(Q-Q^{-1})$ and, in the same
way, $\beta(PQ-(PQ)^{-1})=2(P-P^{-1})$. Now $PQ-(PQ)^{-1}=2\sinh(2as)$, $Q-Q^{-1}=2\sinh(vs)$ and
$P-P^{-1}=2\sinh(us)$, and $\sinh(2as)>0$; dividing gives the two identities.

(b) Put $s=s_{a,h}>0$; then $r_{a,h}=-s$, and $\mixd ah(s)=\mixd ah(-s)=1$ by \cref{lem:mixture}(c)(i).
The arguments $(a\pm h)s$ and $2as$ are positive, so taking logarithms in (a) gives
$(a+h)^2/2=\log\sinh(2as)-\log2-\log\sinh((a-h)s)$ and the same with $h$ replaced by $-h$. With
$c=as$ and $\tau=h/a$ we have $(a\pm h)s=(1\pm\tau)c$ and $(a\pm h)^2=a^2(1\pm\tau)^2$, which gives
$\frac{a^2(1+\tau)^2}2=L(c)-f((1-\tau)c)$ and $\frac{a^2(1-\tau)^2}2=L(c)-f((1+\tau)c)$. Substituting
these into $K$ gives
$K(c,\tau)=(1+\tau)^2\frac{a^2(1-\tau)^2}2-(1-\tau)^2\frac{a^2(1+\tau)^2}2=0$, and their difference is
$a^2((1+\tau)^2-(1-\tau)^2)/2=2\tau a^2=f((1+\tau)c)-f((1-\tau)c)$.

(c) For $\abs t<T$ the function $\epsilon(t)=\psi(c+t)-\psi(c-t)$ has derivative
$\psi'(c+t)+\psi'(c-t)$. Let $0\le t_1<t_2<T$ and put $\lambda=(t_2+t_1)/(2t_2)$ and
$\mu=(t_2-t_1)/(2t_2)$, positive with $\lambda+\mu=1$. Then $c-t_1=\lambda(c-t_2)+\mu(c+t_2)$ and
$c+t_1=\mu(c-t_2)+\lambda(c+t_2)$, and strict convexity gives two inequalities whose sum is
$\psi'(c+t_1)+\psi'(c-t_1)<\psi'(c+t_2)+\psi'(c-t_2)$. For $t\in(0,T)$, since $\epsilon(0)=0$, the mean
value theorem gives $\xi\in(0,t)$ with $\epsilon(t)/t=\psi'(c+\xi)+\psi'(c-\xi)$. The derivative of
$\epsilon(t)/t$ is $(t\epsilon'(t)-\epsilon(t))/t^2
=\bigl(\psi'(c+t)+\psi'(c-t)-\psi'(c+\xi)-\psi'(c-\xi)\bigr)/t>0$, so the quotient is strictly
increasing; and with $t_1=0$, $t_2=\xi$, $\epsilon(t)/t>2\psi'(c)$.

(d) Let $x>0$, so $\sinh x>0$. The derivative of $f$ is $\cosh x/\sinh x$, and that of
$\cosh/\sinh$ is $-1/\sinh^2x$, by $\cosh^2-\sinh^2=1$; since $\sinh$ is positive and increasing on
$(0,\infty)$, $-1/\sinh^2$ is strictly increasing, so $\cosh/\sinh$ is strictly convex. The product
rule gives $\kappa'$, and differentiating once more,
$\kappa''(x)=2\log\sinh x+4x\cosh x/\sinh x-x^2/\sinh^2x$, which has derivative
\[
\frac{6\cosh x\sinh^2x-6x\sinh x+2x^2\cosh x}{\sinh^3x}
=\frac{6\sinh x(\sinh x\cosh x-x)+2x^2\cosh x}{\sinh^3x}>0,
\]
because $\sinh x>x$ and $\cosh x\ge1$; so $\kappa''$ is strictly increasing and $\kappa'$ is strictly
convex. Finally $\vartheta'(x)=(\sinh x\cosh x-x)/\sinh^2x>0$, and $\vartheta'$ has derivative
$2(x\cosh x-\sinh x)/\sinh^3x>0$ by \cref{lem:root-sign}(a); so $\vartheta$ is strictly increasing and
convex.

(e) Write $p=1+\tau$ and $m=1-\tau$, so $0<mc<pc<2c$. By (d), $c\mapsto f(kc)$ has derivative
$k\cosh(kc)/\sinh(kc)$ for $k>0$, and
\[
c\,\partial_cK(c,\tau)=p^2\bigl(\vartheta(2c)-\vartheta(pc)\bigr)-m^2\bigl(\vartheta(2c)-\vartheta(mc)\bigr).
\]
Since $\vartheta$ is convex, its secant slopes to the point $2c$ increase with the other endpoint, so
$(\vartheta(2c)-\vartheta(mc))/(2c-mc)\le(\vartheta(2c)-\vartheta(pc))/(2c-pc)$; as $2c-mc=pc$ and $2c-pc=mc$, this
is $m(\vartheta(2c)-\vartheta(mc))\le p(\vartheta(2c)-\vartheta(pc))$. Hence
$c\,\partial_cK\ge pm(\vartheta(2c)-\vartheta(mc))-m^2(\vartheta(2c)-\vartheta(mc))=2\tau m(\vartheta(2c)-\vartheta(mc))\ge0$,
using $\vartheta(2c)>\vartheta(mc)$. Similarly $c\,\partial_cA(c,\tau)=(\vartheta(pc)-\vartheta(mc))/(2\tau)>0$. Both
functions are therefore nondecreasing on $(0,\infty)$. For the second assertion, from the definitions,
\[
\frac{K(c,\tau)}\tau=4L(c)-\frac1c\cdot\frac{\kappa(c+\tau c)-\kappa(c-\tau c)}{\tau c},\qquad
A(c,\tau)=\frac c2\cdot\frac{f(c+\tau c)-f(c-\tau c)}{\tau c}.
\]
By (c) with $T=c$, applied to $\kappa$ and to $f$ (whose derivatives are strictly convex on
$(0,2c)$ by (d)), both quotients are strictly increasing in $t=\tau c\in(0,c)$; this gives both
inequalities.

(f) Suppose $s_{a,h}+r_{a,h}=0$, and take $c,\tau$ from (b); put $t=\tau c\in(0,c)$. By (c) and (d)
applied to $\kappa$ and to $f$ with $T=c$,
\[
\frac{\kappa((1+\tau)c)-\kappa((1-\tau)c)}{\tau c}>2\kappa'(c),\qquad
\frac{f((1+\tau)c)-f((1-\tau)c)}{\tau c}>\frac{2\cosh c}{\sinh c}.
\]
From $K(c,\tau)=0$, $(1+\tau)^2f((1+\tau)c)-(1-\tau)^2f((1-\tau)c)=4\tau L(c)$; multiplying by $c^2$
shows that the first quotient equals $4cL(c)$. Since $\sinh2c=2\sinh c\cosh c$,
$L(c)=f(c)+\log\cosh c$, and the first inequality becomes
$4cf(c)+4c\log\cosh c>4cf(c)+2c^2\cosh c/\sinh c$, that is $\vartheta(c)<2\log\cosh c$. With the notation
of \cref{lem:root-sign}(a) this says $g(c)>0=g(z)$, so $z<c$ since $g$ is increasing. The second
inequality and $a^2=A(c,\tau)=\frac c2\cdot\frac{f((1+\tau)c)-f((1-\tau)c)}{\tau c}$ give
$a^2>\vartheta(c)>\vartheta(z)$ by (d). But $a\le\sqrt{2\log\cosh z}$ and $2\log\cosh z=z/\tanh z=\vartheta(z)\ge0$
give $a^2\le\vartheta(z)$, a contradiction.

(g) Suppose $h_1<h_2$, and take $(c_1,\tau_1)$ and $(c_2,\tau_2)$ from (b). Then $\tau_1<\tau_2$
because $h_i=a\tau_i$. If $c_2\le c_1$, then by (e) $K(c_2,\tau_2)\le K(c_1,\tau_2)$ and
$K(c_1,\tau_2)/\tau_2<K(c_1,\tau_1)/\tau_1=0$, so $K(c_2,\tau_2)<0$, a contradiction; hence
$c_1<c_2$. Then (e) gives $a^2=A(c_1,\tau_1)\le A(c_2,\tau_1)<A(c_2,\tau_2)=a^2$, a contradiction. By
symmetry $h_2<h_1$ is impossible as well.
\end{proof}

The sign of the root sum now decides the shape of $\Fm(a,\cdot)$ on $[0,a]$.

\begin{proposition}\label{prop:minimiser}
Let $z>0$ with $2\log\cosh z=z/\tanh z$.
\begin{enumerate}[label=(\alph*)]
\item For every $a$ with $0<a\le\sqrt{2\log\cosh z}$ and every $h\in[0,a]$, $\Fm(a,h)=\Dmin(a)$ if and
only if $h=0$.
\item For every $a>\sqrt{2\log\cosh z}$ there is $h\in(0,a)$ with $\Fm(a,h)=\Dmin(a)$ such that every
$h'\in[0,a]$ with $\Fm(a,h')=\Dmin(a)$ equals $h$.
\end{enumerate}
\end{proposition}

\begin{proof}
Write $\sigma_a(h)=s_{a,h}+r_{a,h}$. For $a>0$ the function $\sigma_a$ is continuous on $(0,a)$ by
\cref{lem:mixture}(d).

Step 1 (one-sided comparison). Let $a>0$ and $h\in(0,a)$. If $\sigma_a(h)<0$, there is $\delta>0$ with
$\Fm(a,h)<\Fm(a,k)$ for every $k\in(h,h+\delta)$; if $\sigma_a(h)>0$, there is $\delta>0$ with
$\Fm(a,h)<\Fm(a,k)$ for every $k\in(h-\delta,h)$. Indeed, put $s=s_{a,h}$ and $r=r_{a,h}$, so that
$r<0<s$, $\mixd ah(r)=\mixd ah(s)=1$ and $\Fm(a,h)=\cdfd ah(s)-\cdfd ah(r)$ by \cref{lem:mixture}(c).
For fixed $x$, the function $k\mapsto\cdfd ak(x)$ has derivative
$\frac12(\Npdf(x-k-a)+\Npdf(x-k+a))=\Npdf(x)\mixd ak(x)$ at $k$, by \cref{lem:mixture}(a). Hence
$\Gamma(k)=\cdfd ak(s)-\cdfd ak(r)$, with the roots of $(a,h)$ held fixed, has derivative
$\Npdf(s)-\Npdf(r)$ at $k=h$. By \cref{lem:mixture}(b), $\Gamma(k)\le\Fm(a,k)$ for every $k$, and
$\Gamma(h)=\Fm(a,h)$. If $\sigma_a(h)<0$, then $0<s<-r$, so $s^2<r^2$ and $\Npdf(s)>\Npdf(r)$; the
difference quotients $(\Gamma(k)-\Gamma(h))/(k-h)$ are then positive for $0<\abs{k-h}<\delta$ with some
$\delta>0$, and for $k\in(h,h+\delta)$ we obtain $\Fm(a,k)\ge\Gamma(k)>\Gamma(h)=\Fm(a,h)$. If
$\sigma_a(h)>0$, then $\Npdf(r)>\Npdf(s)$, the difference quotients of $-\Gamma$ are positive near $h$,
and for $k\in(h-\delta,h)$ we obtain $\Gamma(k)>\Gamma(h)$ and $\Fm(a,k)>\Fm(a,h)$.

Step 2 (from one-sided to global comparison). Let $\alpha<\beta$ and let $J$ be continuous on
$[\alpha,\beta]$ such that every $h\in(\alpha,\beta)$ has $\delta>0$ with $J(h)<J(k)$ for
$k\in(h,h+\delta)$. Then $J$ is strictly increasing on $[\alpha,\beta]$. Indeed, if $J(h)>J(k)$ for
some $\alpha<h<k\le\beta$, let $t$ be the largest $x\in[h,k]$ with $J(x)\ge(J(h)+J(k))/2$, which
exists by continuity and satisfies $t<k$; the hypothesis at $t$ gives a point of $(t,k)$ with a larger
value of $J$, contradicting the choice of $t$. So $J(h)\le J(k)$ for $\alpha<h<k\le\beta$, and inserting
a point $k'\in(h,k)$ with $J(h)<J(k')$ makes the inequality strict; for $h=\alpha$ use $J(\alpha)\le
J((\alpha+k)/2)<J(k)$, the first inequality by continuity. Applied to $x\mapsto J(-x)$, the same holds
with left neighbourhoods and ``strictly decreasing''.

Step 3 (a strict minimiser). Let $a>0$ and $m\in[0,a]$ with $\Fm(a,m)<\Fm(a,h)$ for every
$h\in[0,a]\setminus\{m\}$. By \cref{lem:mixture}(e) some $h'\in[0,a]$ has $\Fm(a,h')=\Dmin(a)$, and
$\Dmin(a)\le\Fm(a,m)$ by \cref{lem:mixture}(f); hence $h'=m$, and for $h\in[0,a]$,
$\Fm(a,h)=\Dmin(a)$ holds if and only if $h=m$.

(a) Let $0<a\le\sqrt{2\log\cosh z}$. By \cref{lem:bifurcation}(f), $\sigma_a$ has no zero in $(0,a)$,
and by \cref{lem:root-sign}(b) there is $h_1\in(0,a)$ with $\sigma_a<0$ on $(h_1,a)$. For $h\in(0,a)$
choose $y$ with $\max(h_1,h)<y<a$; then $\sigma_a(y)<0$, and since $\sigma_a$ is continuous without
zero on $[h,y]$, the intermediate value theorem gives $\sigma_a(h)<0$. By Steps 1 and 2 and the
continuity of $\Fm(a,\cdot)$ (\cref{lem:mixture}(e)), $\Fm(a,\cdot)$ is strictly increasing on
$[0,a]$, and Step 3 with $m=0$ gives (a).

(b) Let $a>\sqrt{2\log\cosh z}$, so $a>0$. Take $\eta\in(0,a]$ from \cref{lem:root-sign}(d), with
$\sigma_a>0$ on $(0,\eta)$, and $h_2\in(0,a)$ from \cref{lem:root-sign}(b), with $\sigma_a<0$ on
$(h_2,a)$. Choose $q$ with $\max(h_2,\eta/2)<q<a$. Then $\sigma_a(\eta/2)>0>\sigma_a(q)$, and the
intermediate value theorem gives $h_1\in[\eta/2,q]\subseteq(0,a)$ with $\sigma_a(h_1)=0$. By
\cref{lem:bifurcation}(g), $h_1$ is the only zero of $\sigma_a$ in $(0,a)$. For $h\in(0,h_1)$, either
$h<t=\min(\eta,h_1)/2$ and $\sigma_a(h)>0$ directly, or $\sigma_a(t)>0$ and $\sigma_a$ has no zero on
$[t,h]$, so $\sigma_a(h)>0$. For $h\in(h_1,a)$, choose $t$ with $\max(h_2,h)<t<a$; then
$\sigma_a(t)<0$ and $\sigma_a$ has no zero on $[h,t]$, so $\sigma_a(h)<0$. By Steps 1 and 2,
$\Fm(a,\cdot)$ is strictly decreasing on $[0,h_1]$ and strictly increasing on $[h_1,a]$, so
$\Fm(a,h_1)<\Fm(a,h)$ for every $h\in[0,a]\setminus\{h_1\}$, and Step 3 with $m=h_1$ gives (b).
\end{proof}

The transition point is enclosed by a certified evaluation in exact rational arithmetic.

\begin{lemma}\label{lem:numerics}
Let $z>0$ with $2\log\cosh z=z/\tanh z$. Then $1.4480888715<z<1.448088873$,
\[
1.27177370<\sqrt{2\log\cosh z}<1.27177371\qquad\text{and}\qquad
0.89827323<\Ncdf\bigl(\sqrt{2\log\cosh z}\bigr)<0.89827324 .
\]
\end{lemma}

\begin{proof}
Let $p_{13}(x)=\sum_{j=0}^{13}x^j/j!$. For $\abs x\le1$, bounding the tail of the exponential series by a
geometric series gives $\abs{e^x-p_{13}(x)}\le\abs x^{14}\cdot15/1220496076800$, where
$1220496076800=14\cdot14!$. For $x\ge0$ with $x^2/2\le1$, integrating this bound for $e^{-t^2/2}$ over
$[0,x]$ shows that $I(x)=\int_0^xe^{-t^2/2}\,\dd t$ differs from
$\sum_{j=0}^{13}(-1/2)^jx^{2j+1}/(j!\,(2j+1))$ by at most $(x^2/2)^{14}\cdot15x/1220496076800$, and
$\Ncdf(x)=\frac12+I(x)/\sqrt{2\pi}$. Comparing the squares of $2.506628274631000$ and
$2.506628274631001$ with $2\pi$, by the bounds
\[
3.14159265358979323846<\pi<3.14159265358979323847
\]
gives $2.506628274631000\le\sqrt{2\pi}\le2.506628274631001$. For $0\le w\le2$ and
$0<\lambda\le e^{w/2}\le\Lambda$, the identities $e^{\pm w}=(e^{\pm w/2})^2$ give
$\frac12(\lambda^2+\Lambda^{-2})\le\cosh w\le\frac12(\Lambda^2+\lambda^{-2})$ and
$\frac12(\lambda^2-\lambda^{-2})\le\sinh w\le\frac12(\Lambda^2-\Lambda^{-2})$. With $l=1.4480888715$,
$u=1.448088873$, $\mu_-=1.61740834679$, $\mu_+=1.61740834794$, $x_-=1.27177370$ and
$x_+=1.27177371$, the arguments $l/2$, $u/2$, $\mu_\pm/2$ and $x_\pm^2/2$ lie in $[0,1]$, $l,u\le2$,
and these estimates, evaluated in exact rational arithmetic, give the following outward bounds.
\[
\begin{array}{ll}
2.06275905909716\le e^{l/2}\le2.06275905909744 & 2.06275906064423\le e^{u/2}\le2.06275906064451\\
2.24499697329536\le\cosh l\le2.24499697329598 & 2.24499697631033\le\cosh u\le2.24499697631095\\
\sinh l\le2.00997796259262 & \sinh u\ge2.00997796595949\\
l\cosh l/\sinh l\ge\mu_- & u\cosh u/\sinh u\le\mu_+\\
e^{\mu_-/2}\ge2.24499697419154 & e^{\mu_+/2}\le2.24499697548368\\
e^{x_-^2/2}\le2.24499697107416 & e^{x_+^2/2}\ge2.24499699962417\\
I(x_-)\ge0.998322944371708 & I(x_+)\le0.998322948827658
\end{array}
\]
Since $2\log\cosh w<\mu$ if and only if $\cosh w<e^{\mu/2}$, the second, fourth and fifth rows give
$2\log\cosh l<\mu_-\le l\cosh l/\sinh l$ and $2\log\cosh u>\mu_+\ge u\cosh u/\sinh u$.
Thus $g(l)<0<g(u)$ for the function $g$ of \cref{lem:root-sign}(a), which is strictly increasing on
$(0,\infty)$ with $g(z)=0$; hence $l<z<u$. As $\cosh$ is strictly increasing on $[0,\infty)$,
\[
e^{x_-^2/2}<\cosh l<\cosh z<\cosh u<e^{x_+^2/2},
\]
by the second and sixth rows, so $x_-<\sqrt{2\log\cosh z}<x_+$. Finally the last row and the bounds
for $\sqrt{2\pi}$ give
\[
\Ncdf(x_-)\ge\frac12+\frac{0.998322944371708}{2.506628274631001}>0.89827323,\qquad
\Ncdf(x_+)\le\frac12+\frac{0.998322948827658}{2.506628274631000}<0.89827324,
\]
and since $\Ncdf$ is strictly increasing, the last two bounds of the claim follow.
\end{proof}

\begin{proof}[Proof of \cref{thm:classification}]
By \cref{def:normal}, the distribution function of $\gamma$ in the statement is $\Ncdf$.
Assertion (a) is \cref{prop:lower-bound}(c). Assertion (b) is \cref{prop:lower-bound}(d), and
assertion (c) is \cref{prop:lower-bound}(e). Assertion (d) is the last
claim of \cref{lem:root-sign}(a). For assertion (e) let $z>0$ with $2\log\cosh z=z/\tanh z$; the four
decimal bounds follow from \cref{lem:numerics}, and the two statements on the minimisers are
\cref{prop:minimiser}(a) and (b).
\end{proof}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Conventions of the statements and auxiliary estimates}\label{app:auxiliary}

This appendix states the conventions that make the operations in the statements total, the
definition of Gaussian quantiles, and two auxiliary estimates used in the proof of
\cref{prop:matrix}.

\subsection{Total operations and quantiles}

Division of real numbers is total, with $x/0=0$, and $\sqrt x=0$ for real $x<0$. The infimum
$\inf A$ of a set $A\subseteq\R$ is the greatest lower bound if $A$ is nonempty and bounded below,
and $\inf A=0$ otherwise. For a measure $\mu$ and a function $f$ with values in a real Banach space,
the Bochner integral $\int f\,\dd\mu$ is $0$ when $f$ is not integrable.

\begin{definition}\label{def:quantile}
Let $\nu$ be a probability measure on $\R$. For $p\in\R$ put
\[
\quant\nu p=\inf\{s\in\R:p\le\nu((-\infty,s])\},
\]
where $s\mapsto\nu((-\infty,s])$ is the distribution function of $\nu$ (\path{cdf} of Mathlib, by
\path{cdf_eq_real}). The \emph{Gaussian quantile} of $\nu$ is the function
$\Qnt\nu(z)=\quant\nu{\Ncdf(z)}$ of $z\in\R$, and $\nu$ has \emph{convex Gaussian quantile} if
$\Qnt\nu$ is convex on $\R$. A real random variable has convex Gaussian quantile if its law has.
\end{definition}

\subsection{Pointwise covariance estimates and the logarithmic remainder}

The next estimates hold for a finite family of positive functions on an arbitrary probability space;
in them $U_\tau$, $Z_{\tau,i}$ and $\marg$ are defined by the formulas of
\cref{sec:limits-setting}, and ($\psi1$) and ($\psi2$) are the conditions stated there.

\begin{lemma}\label{lem:limits-coordinates}
Let $\mu$ be a probability measure on a measurable space $\alpha$, $n\in\N$, $M_i\colon\alpha\to\R$
measurable with $M_i(x)>0$ for all $x$ and $i\in\nset n$, $p\in\R^{\nset n}$, $\psi\colon\R\to\R$ a
function satisfying ($\psi1$) and ($\psi2$) such that $\psi\circ\marg$ is $\mu$-integrable, and $\tau>0$
with $\int\psi(\marg)\,\dd\mu=\tau^4$.
\begin{enumerate}[label=(\alph*)]
\item If $\sum_ip_i=1$, then
$\int\min\bigl(\abs{\textstyle\sum_iZ_{\tau,i}},1\bigr)\,\dd\mu\le5\tau+4\tau^4$.
\item If every $M_i$ is $\mu$-integrable with $\int M_i\,\dd\mu=p_i$, then
$\abs{\int Z_{\tau,i}\,\dd\mu}\le8\tau^3$ for every $i\in\nset n$.
\item In this part $\mu$ may be any measure on $\alpha$. Suppose that every $M_i$ is
$\mu$-integrable, $p_i\ge0$ for every $i$, $\sum_ip_i=1$, and that
$U_\tau^2$ and every $Z_{\tau,l}^2$ are $\mu$-integrable. Then for all $i,j\in\nset n$
\begin{multline*}
\Bigl\lvert\frac1{\tau^2}\int\frac{(M_i-p_i\marg)(M_j-p_j\marg)}{\marg}\,\dd\mu
-\int Z_{\tau,i}Z_{\tau,j}\,\dd\mu\Bigr\rvert\\
\le\tau\Bigl(2\!\int U_\tau^2\,\dd\mu+\!\int Z_{\tau,i}^2\,\dd\mu+\!\int Z_{\tau,j}^2\,\dd\mu\Bigr)
+4\tau^2\!\int U_\tau^2\,\dd\mu+24\tau^2 .
\end{multline*}
\item Suppose that every $M_i$ is $\mu$-integrable, $p_i\ge0$ for every $i$, $\sum_ip_i=1$, $\tau\le1$,
$U_\tau^2$ is $\mu$-integrable with $\int U_\tau^2\,\dd\mu\le4$, and that for real $K$, $R$ and $T$
with $R\ge0$ every $Z_{\tau,l}^2$ is $\mu$-integrable with $\int Z_{\tau,l}^2\,\dd\mu\le K$ and
$\int\max(Z_{\tau,l}^2-R,0)\,\dd\mu\le T$. Then
\[
\frac1{\tau^2}\int\sum_i\frac{(M_i-p_i\marg)^2}{\marg}
\min\Bigl(\sum_j\Bigl\lvert\frac{M_j}{\marg}-p_j\Bigr\rvert,1\Bigr)\dd\mu
\le n\bigl(4T+4R\tau(n(1+K)+5n)+24\tau^2\bigr).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Write $U=U_\tau$, $Z_i=Z_{\tau,i}$, $q_i=M_i/\marg$ and $\sigma=\marg-1$. In (a), (c) and (d),
the mass constraint implies $n\ge1$. In (b) fix $i\in\nset n$, which already implies $n\ge1$. Thus
in every nonvacuous argument $\marg>0$. Two facts are used repeatedly. First, on
$\{\marg\le2\}$ every $M_i\le\marg\le2$, so $\min(M_i,2)=M_i$, $\min(\marg,2)=\marg$,
\[
M_i-p_i=\tau Z_i,\qquad \sigma=\tau^2U,\qquad\sum_iZ_i=\tau U\ \text{ if }\sum_ip_i=1 .
\]
Second, for $s\ge2$, ($\psi2$) gives $s\le8\psi(s)$ and $1\le4\psi(s)$, and $\psi(s)\ge0$ for $s>0$.

(a) On $\{\marg\le2\}$, $\min(\abs{\sum_iZ_i},1)\le\tau\abs U\le\tau(1+U^2)$; on $\{\marg>2\}$ it is at
most $1\le4\psi(\marg)$. Hence the integrand is at most $\tau(1+U^2)+4\psi(\marg)$, and
\cref{lem:compact}(b) gives the bound $\tau(1+4)+4\tau^4$.

(b) Pointwise $\min(M_i,2)-p_i=M_i-p_i-\max(M_i-2,0)$, and $\int(M_i-p_i)\,\dd\mu=0$; hence
$\int Z_i\,\dd\mu=-\tau^{-1}\int\max(M_i-2,0)\,\dd\mu$. Since $M_i\le\marg$ and
$\max(s-2,0)\le8\psi(s)$ for $s>0$ (trivial for $s\le2$, and $s-2\le s\le8\psi(s)$ for $s\ge2$), the
integral is at most $8\tau^4$, and $\abs{\int Z_i\,\dd\mu}\le8\tau^3$.

(c) Put $X_{ij}=(M_i-p_i\marg)(M_j-p_j\marg)/\marg$. Since $0<M_i\le\marg$ and $0\le p_i\le1$,
$\abs{M_i-p_i\marg}\le\marg$, so $\abs{X_{ij}}\le\marg$ and $X_{ij}$ is integrable. We show the
pointwise bound
\[
\Bigl\lvert\frac{X_{ij}}{\tau^2}-Z_iZ_j\Bigr\rvert\le\tau(2U^2+Z_i^2+Z_j^2)+4\tau^2U^2+
\frac{24\,\psi(\marg)}{\tau^2},
\]
whose integral is the claim. On $\{\marg>2\}$, $\abs{X_{ij}}/\tau^2\le\marg/\tau^2\le8\psi(\marg)/\tau^2$
and $\abs{Z_iZ_j}\le4/\tau^2\le16\psi(\marg)/\tau^2$, because $0<\min(M_l,2)\le2$ and
$0\le p_l\le1$ give $\abs{Z_l}\le2/\tau$. On $\{\marg\le2\}$ we have $X_{ij}=\marg(q_i-p_i)(q_j-p_j)$, and the
identity
\[
\marg(q_i-p_i)(q_j-p_j)-(M_i-p_i)(M_j-p_j)=\sigma(q_i-p_i)(q_j-p_j)-\sigma(q_i-p_i)q_j
-\sigma q_i(q_j-p_j)-q_iq_j\sigma^2
\]
(expand $M_i-p_i=(q_i-p_i)+\sigma q_i$), together with $0\le q_i,q_j\le1$, $\abs{q_i-p_i}\le1$ and
$\abs{q_i-p_i}\le\abs{M_i-p_i}+\abs\sigma$, gives
\[
\bigl\lvert X_{ij}-(M_i-p_i)(M_j-p_j)\bigr\rvert\le\abs\sigma\bigl(2\abs{M_i-p_i}+\abs{M_j-p_j}\bigr)
+4\sigma^2 .
\]
Substituting $M_i-p_i=\tau Z_i$, $\sigma=\tau^2U$, dividing by $\tau^2$ and using
$2\abs U\abs{Z_i}\le U^2+Z_i^2$ and $\abs U\abs{Z_j}\le U^2+Z_j^2$ gives the pointwise bound.

(d) Fix $i$ and put $m=\min(\sum_j\abs{q_j-p_j},1)\in[0,1]$ and
$W=\sum_j(1+Z_j^2)+n(1+U^2)$. We show
\[
\frac{(M_i-p_i\marg)^2}{\marg}\,\frac m{\tau^2}\le4\max(Z_i^2-R,0)+4R\tau W+4\tau^2U^2
+\frac{8\,\psi(\marg)}{\tau^2}.
\]
On $\{\marg>2\}$ the left side is at most $\marg/\tau^2\le8\psi(\marg)/\tau^2$. On $\{\marg\le2\}$,
$q_j-p_j=\tau Z_j-q_j\tau^2U$, so $\abs{q_j-p_j}\le\tau\abs{Z_j}+\tau^2\abs U$, and
\[
\frac{(M_i-p_i\marg)^2}{\marg}=\marg(q_i-p_i)^2\le2(\tau\abs{Z_i}+\tau^2\abs U)^2
\le4\tau^2Z_i^2+4\tau^4U^2 .
\]
With $Z_i^2\le\max(Z_i^2-R,0)+R$ and $m\le1$ this gives
$(M_i-p_i\marg)^2m/\marg\le4\tau^2(\max(Z_i^2-R,0)+Rm)+4\tau^4U^2$, and
$m\le\sum_j(\tau\abs{Z_j}+\tau^2\abs U)\le\tau W$ by $\abs x\le1+x^2$ and $\tau^2\le\tau$. Dividing by
$\tau^2$ gives the pointwise bound. The left side is integrable, being bounded by $\marg/\tau^2$.
Summing over $i$ and integrating, with $\int W\,\dd\mu\le n(1+K)+n(1+4)$ and
$\int\psi(\marg)\,\dd\mu=\tau^4$, gives at most $n(4T+4R\tau(n(1+K)+5n)+16\tau^2+8\tau^2)$.
\end{proof}

The following lemma compares two kinds of convex functions of the densities with the rescaled
coordinates: a positive combination of the densities with the linear forms in $Z_\tau$, and a
positive combination of their logarithms with a quadratic polynomial in $(U_\tau,Z_\tau)$. Off small
sets the differences are small. Through \cref{lem:quantile,lem:quantile-limit} this transfers the
convexity of Gaussian quantiles to the limit in the proof of \cref{prop:matrix}.

\begin{lemma}\label{lem:gaussian-limit}
\begin{enumerate}[label=(\alph*)]
\item Let $z,p,m,v,\tau,R$ be real with $p>0$, $m>0$, $\tau>0$, $\abs z\le R$, $\tau R\le p/2$ and
$\tau\abs v\le1$. Then
\[
\Bigl\lvert\frac{p(1+\tau v)}{\tau^2}\log\frac{p+\tau z}p-\Bigl(\frac z\tau+vz-\frac{z^2}{2m}\Bigr)
\Bigr\rvert\le R^2\Bigl\lvert\frac1{2m}-\frac1{2p}\Bigr\rvert+\frac{\tau R^2\abs v}{2p}
+\frac{4\tau R^3}{p^2}.
\]
\end{enumerate}
In (b) and (c) let $\mu,n,M,p,\psi,\tau$ be as in \cref{lem:limits-coordinates}, and assume
$\sum_ip_i=1$.
\begin{enumerate}[label=(\alph*),resume]
\item For every $c\in\R$, $w\in\R^{\nset n}$ and real $\varepsilon>0$,
\[
\mu\Bigl(\Bigl\{\varepsilon\le\Bigl\lvert\sum_i(c+w_i)\frac{M_i-p_i}\tau-\sum_iw_iZ_{\tau,i}\Bigr\rvert
\Bigr\}\Bigr)\le4\tau^4+\frac{4(c\tau)^2}{\varepsilon^2}.
\]
\item Assume moreover $p_i>0$ for every $i$, and let $m,v\in\R^{\nset n}$ with $m_i>0$ for every $i$
and $R,\varepsilon\in\R$ with $\tau R\le p_i/2$ and $\tau\abs{v_i}\le1$ for every $i$ and
\[
\sum_i\Bigl(R^2\Bigl\lvert\frac1{2m_i}-\frac1{2p_i}\Bigr\rvert+\frac{\tau R^2\abs{v_i}}{2p_i}
+\frac{4\tau R^3}{p_i^2}\Bigr)<\varepsilon .
\]
Then
\[
\mu\Bigl(\Bigl\{\varepsilon\le\Bigl\lvert\sum_i\frac{p_i(1+\tau v_i)}{\tau^2}\log\frac{M_i}{p_i}
-\Bigl(U_\tau-\sum_i\frac{Z_{\tau,i}^2}{2m_i}+\sum_iv_iZ_{\tau,i}\Bigr)\Bigr\rvert\Bigr\}\Bigr)
\le4\tau^4+\sum_i\mu(\{R<\abs{Z_{\tau,i}}\}).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Put $y=\tau z/p$, so $\abs y\le\tau R/p\le1/2$ and $(p+\tau z)/p=1+y$. By
\cref{lem:divergence}(b) for $\psim$ at $s=1+y$, the remainder $r=\log(1+y)-y+y^2/2$ satisfies
$\abs r\le2\abs y^3$. Substituting $\log(1+y)=y-y^2/2+r$,
\[
\frac{p(1+\tau v)}{\tau^2}\log(1+y)-\Bigl(\frac z\tau+vz-\frac{z^2}{2m}\Bigr)
=z^2\Bigl(\frac1{2m}-\frac1{2p}\Bigr)-\frac{\tau vz^2}{2p}+\frac{p(1+\tau v)r}{\tau^2}.
\]
The three terms are bounded by $R^2\abs{1/(2m)-1/(2p)}$, by $\tau R^2\abs v/(2p)$, and, since
$0\le1+\tau v\le2$ and $\abs y^3\le\tau^3R^3/p^3$, by $4p\tau^3R^3/(p^3\tau^2)=4\tau R^3/p^2$.

(b) Off the set $\{\marg>2\}$ we have $\min(M_i,2)=M_i$, so the difference inside the set equals
$c\sum_iZ_{\tau,i}=c\tau U_\tau$ by the first fact in the proof of \cref{lem:limits-coordinates}.
Hence the set is contained in $\{\marg>2\}\cup\{\varepsilon^2\le(c\tau)^2U_\tau^2\}$. By
\cref{lem:compact}(c) the first set has measure at most $4\tau^4$, and by Markov's inequality and
\cref{lem:compact}(b) the second has measure at most $4(c\tau)^2/\varepsilon^2$.

(c) If $R<0$, the union of the coordinate exceptional sets $\{R<\abs{Z_{\tau,i}}\}$ is the entire
space. Otherwise apply (a) off this union: let $x$ lie outside $\{\marg>2\}$ and outside every
$\{R<\abs{Z_{\tau,i}}\}$. Then
$M_i(x)=p_i+\tau Z_{\tau,i}(x)$ with $\abs{Z_{\tau,i}(x)}\le R$, and
$U_\tau(x)=\sum_iZ_{\tau,i}(x)/\tau$. Applying (a) to $z=Z_{\tau,i}(x)$, $p=p_i$, $m=m_i$, $v=v_i$ for
every $i$ and summing, the absolute difference at $x$ is at most the sum in the hypothesis, which is
smaller than $\varepsilon$. So the set in question is contained in the union of $\{\marg>2\}$ and the
sets $\{R<\abs{Z_{\tau,i}}\}$, and \cref{lem:compact}(c) bounds the measure of the first by
$4\tau^4$.
\end{proof}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that
contain them. For \cref{thm:sharp,thm:classification,thm:label,thm:total-variation,thm:affine} they
are declarations of batch \texttt{B0142} of \cite{clarelab2026math} at commit
\texttt{\StrLeft{\rev}{8}} and of the Lake project \texttt{papers/P0047/lean} of
\cite{li2026math}, which requires Mathlib and batch \texttt{B0142}; for the other numbered statements
they are declarations of batch \texttt{B0142}, except where a row names a file of that Lake project or
of Mathlib. A path such as \texttt{B0142/Statements/Main.lean} denotes the file
\path{batches/B0142/B0142/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, the commit of the tag
\texttt{B0142}, and the names in it are relative to the namespace \texttt{B0142}; the five
propositions stated in that file are in the namespace \texttt{B0142.Statements}. A path such as
\texttt{P0047/Theorems.lean} denotes the file \path{papers/P0047/lean/P0047/Theorems.lean} of
\cite{li2026math}, and the names in it are relative to the namespace \texttt{P0047}. A path such as
\path{Mathlib/InformationTheory/KullbackLeibler/Basic.lean} denotes that file of Mathlib at the
commit \texttt{fc4f59e5} recorded in \path{papers/P0047/lean/lake-manifest.json}, which is also the
commit of Mathlib required by batch \texttt{B0142}. A declaration marked private is written
\texttt{name (private, File.lean)}.

\input{leanmap}

\end{document}